\documentclass[
  a4paper,oneside,DIV=12,
  12pt,
  headsepline,
  ]{scrartcl}

\usepackage{etoolbox}
\usepackage{ifdraft}
\usepackage{iftex}
\usepackage{subfiles}

\ifluatex
  \usepackage[utf8]{luainputenc}
\else
  \usepackage[utf8]{inputenc}
  \usepackage[T1]{fontenc}
\fi

\usepackage[english]{babel}
\usepackage[autostyle=true]{csquotes}

\usepackage{lmodern}
\usepackage{fourier}

\usepackage{amsfonts}
\usepackage{mathrsfs} % script characters (\mathscr)
\usepackage{dsfont}

\usepackage{amssymb}
\usepackage{amsmath}
\usepackage{mathtools}
\usepackage[thmmarks, amsmath]{ntheorem}
\usepackage{nccmath}    % !include after amsmath!
\usepackage{tensor}

\usepackage[
  hscale=0.8,vscale=0.875,
  includehead,footskip=2\baselineskip,
]{geometry}

\usepackage[draft=false]{scrlayer-scrpage}
\usepackage{needspace}

\usepackage[cmyk,dvipsnames]{xcolor}

\ifdraft{%
  \usepackage[textsize=scriptsize,colorinlistoftodos]{todonotes}
  \usepackage{lineno}
}{%
  \usepackage[disable]{todonotes}
}

\usepackage{booktabs}
\usepackage[inline]{enumitem}
\usepackage{lettrine}
\usepackage{scrtime}
\usepackage{url}
\usepackage{xspace}

\usepackage[backend=biber,style=numeric-comp,giveninits,url=false,sortcites=true,maxbibnames=99]{biblatex}

\usepackage[final,
  pdfborder={0 0 0}, colorlinks=true,
  linkcolor=BrickRed, citecolor=black, urlcolor=RoyalBlue]{hyperref}
\usepackage{zref-clever}

\ifdraft{%
  \linenumbers
  \newcommand*\patchAmsMathEnvironmentForLineno[1]{%
    \expandafter\let\csname old#1\expandafter\endcsname\csname #1\endcsname
    \expandafter\let\csname oldend#1\expandafter\endcsname\csname end#1\endcsname
    \renewenvironment{#1}%
    {\linenomath\csname old#1\endcsname}%
    {\csname oldend#1\endcsname\endlinenomath}}%
  \newcommand*\patchBothAmsMathEnvironmentsForLineno[1]{%
    \patchAmsMathEnvironmentForLineno{#1}%
    \patchAmsMathEnvironmentForLineno{#1*}}%
  \AtBeginDocument{%
    \patchBothAmsMathEnvironmentsForLineno{equation}%
    \patchBothAmsMathEnvironmentsForLineno{align}%
    \patchBothAmsMathEnvironmentsForLineno{flalign}%
    \patchBothAmsMathEnvironmentsForLineno{alignat}%
    \patchBothAmsMathEnvironmentsForLineno{gather}%
    \patchBothAmsMathEnvironmentsForLineno{multline}%
  }}

\clearmainofpairofpagestyles
\automark[section]{subsection}

\renewcommand{\subsectionmark}[1]{}

\lohead{{\small\normalfont \headertitle}}
\rohead{{\small \headerauthors}}

\RedeclareSectionCommand[%
  font=\Large\sffamily\bfseries,%
  beforeskip=1\baselineskip,%
  afterskip=0.5\baselineskip,%
  indent=0em,%
  afterindent=false,%
  tocbeforeskip=0.3\baselineskip plus 1pt minus 1pt%
]{section}

\RedeclareSectionCommands[%
  font=\normalfont\bfseries,%
  beforeskip=3pt,%
  afterskip=-1em%
]{subsection,subsubsection}

\RedeclareSectionCommands[%
  font=\normalfont\itshape,%
  beforeskip=2pt,%
  afterskip=-1em,%
  indent=0pt,%
]{paragraph}

\setitemize{itemsep=0.02\baselineskip}

\newenvironment{enumeratearabic}{
  \begin{enumerate}[label=(\arabic*),%
  leftmargin=2.5em,itemindent=0pt,%
  labelindent=.5em,labelwidth=1.5em,labelsep=!,%
  noitemsep]
  }{
  \end{enumerate}
}

\newenvironment{enumeratearabic*}{
  \begin{enumerate*}[label=(\arabic*)] %%, leftmargin=0pt,labelindent=2em,itemindent=!]
    }{
  \end{enumerate*}
}

\newenvironment{enumerateroman*}{
  \begin{enumerate*}[label=(\roman*)] %%, leftmargin=0pt,labelindent=2em,itemindent=!]
    }{
  \end{enumerate*}
}

\numberwithin{equation}{section}

\theoremnumbering{arabic}
\newtheorem{theoremcounter}{theoremcounter}[section]
\theoremnumbering{Alph}

\theoremnumbering{arabic}

\theoremstyle{plain}
\theoremheaderfont{\normalfont\bfseries}
\theorembodyfont{\itshape}
\theoremseparator{.}

\theoremstyle{plain}
\theoremheaderfont{\normalfont\bfseries}
\theorembodyfont{\normalfont}
\theoremseparator{.}

\theoremstyle{plain}
\theoremheaderfont{\itshape}
\theorembodyfont{\normalfont}
\theoremseparator{.}

\newtheorem{remark}[theoremcounter]{Remark}

\newtheorem*{mainremark}{Remark}

  {\zcsetup{countertype = {theoremcounter = remark}}\remark\enumeratearabic}{\endenumeratearabic\endremark}
  {\zcsetup{countertype = {theoremcounter = remark}}\mainremark\enumeratearabic}{\endenumeratearabic\endmainremark}

\theoremstyle{nonumberplain}
\theoremheaderfont{\itshape}
\theorembodyfont{\upshape}
\theoremseparator{.}

\theoremsymbol{\rule{1ex}{1ex}}

\theoremsymbol{\ensuremath{\bullet}}

\zcsetup{
  cap = true,
}

\zcLanguageSetup{english}{
  type = assumption ,
    Name-sg = Assumption ,  name-sg = assumption ,
    Name-pl = Assumptions , name-pl = assumptions ,
  type = claim ,
    Name-sg = Claim ,  name-sg = claim ,
    Name-pl = Claims , name-pl = claims ,
  type = conjecture ,
    Name-sg = Conjecture ,  name-sg = conjecture ,
    Name-pl = Conjectures , name-pl = conjectures ,
  type = notation ,
    Name-sg = Notation ,  name-sg = notation ,
    Name-pl = Notations , name-pl = notations ,
  type = problem ,
    Name-sg = Problem ,  name-sg = problem ,
    Name-pl = Problems , name-pl = problems ,
  type = question ,
    Name-sg = Question ,  name-sg = question ,
    Name-pl = Questions , name-pl = questions ,
  type = maintheorem ,
    Name-sg = Theorem ,  name-sg = theorem ,
    Name-pl = Theorems , name-pl = theorems ,
  type = maincorollary ,
    Name-sg = Corollary ,  name-sg = corollary ,
    Name-pl = Corollaries , name-pl = corollaries ,
  type = mainassumption ,
    Name-sg = Assumption ,  name-sg = assumption ,
    Name-pl = Assumptions , name-pl = assumptions ,
  type = maindefinition ,
    Name-sg = Definition ,  name-sg = definition ,
    Name-pl = Definitions , name-pl = definitions ,
  type = mainremark ,
    Name-sg = Remark ,  name-sg = remark ,
    Name-pl = Remarks , name-pl = remarks ,
}

\newcommand{\zctheoremtype}[2]{%
  \AddToHook{env/#1/begin}{\zcsetup{countertype = {#2 = #1}}}%
}

\zctheoremtype{maintheorem}{maintheoremcounter}
\zctheoremtype{maincorollary}{maintheoremcounter}
\zctheoremtype{mainassumption}{maintheoremcounter}
\zctheoremtype{maindefinition}{maintheoremcounter}

\zctheoremtype{assumption}{theoremcounter}
\zctheoremtype{claim}{theoremcounter}
\zctheoremtype{conjecture}{theoremcounter}
\zctheoremtype{corollary}{theoremcounter}
\zctheoremtype{definition}{theoremcounter}
\zctheoremtype{example}{theoremcounter}
\zctheoremtype{exercise}{theoremcounter}
\zctheoremtype{lemma}{theoremcounter}
\zctheoremtype{notation}{theoremcounter}
\zctheoremtype{problem}{theoremcounter}
\zctheoremtype{proposition}{theoremcounter}
\zctheoremtype{question}{theoremcounter}
\zctheoremtype{remark}{theoremcounter}
\zctheoremtype{theorem}{theoremcounter}

\AtEveryBibitem{\clearfield{doi}}
\AtEveryBibitem{\clearfield{isbn}}
\AtEveryBibitem{\clearfield{issn}}
\AtEveryBibitem{\clearfield{pages}}
\AtEveryBibitem{\clearlist{language}}

\renewbibmacro*{in:}{}
\DeclareFieldFormat
[article,inbook,incollection,inproceedings,patent,thesis,unpublished,misc]
{title}{#1}

\newcommand{\tx}{\text}
\newcommand{\nbd}{\nobreakdash-\hspace{0pt}}
\newcommand{\minwidthmathbox}[2]{%
  \mathmakebox[{\ifdim#1<\width\width\else#1\fi}]{#2}%
}

\newcommand{\tbf}{\bfseries}

\newcommand{\bbC}{\mathbb{C}}

\newcommand{\bbF}{\mathbb{F}}

\newcommand{\bbN}{\mathbb{N}}

\newcommand{\bbP}{\mathbb{P}}
\newcommand{\bbQ}{\mathbb{Q}}
\newcommand{\bbR}{\mathbb{R}}

\newcommand{\bbZ}{\mathbb{Z}}

\newcommand{\cO}{\mathcal{O}}

\newcommand{\mrelspace}[1]{\mathrel{\mspace{#1}}}

\NewCommandCopy{\rightarroworig}{\rightarrow}
\renewcommand{\rightarrow}{%
  \protect\relbar\mrelspace{-9.7mu}\rightarroworig}
\renewcommand{\hookrightarrow}{%
  \protect\lhook\mrelspace{-3.1mu}\relbar\mrelspace{-11.9mu}\rightarroworig}
\NewCommandCopy{\leftarroworig}{\leftarrow}
\renewcommand{\leftarrow}{%
  \protect\leftarroworig\mrelspace{-9.7mu}\relbar}

\renewcommand{\longrightarrow}{%
  \protect\relbar\mrelspace{-3.2mu}\relbar\mrelspace{-9.5mu}\rightarroworig}

\renewcommand{\Re}{\mathrm{Re}}

\NewCommandCopy{\slashorig}{\slash}
\renewcommand{\slash}{\mathbin{\slashorig}}

\renewcommand{\pmod}[1]{\;(\mathrm{mod}\, #1)}

\renewcommand{\ker}{\operatorname{ker}}

\newenvironment{smatrix}{\begin{smallmatrix}}{\end{smallmatrix}}

\newcommand{\GL}[1]{\mathrm{GL}_{#1}}

\newcommand{\PGL}[1]{\mathrm{PGL}_{#1}}
\newcommand{\SL}[1]{\mathrm{SL}_{#1}}

\renewcommand{\det}{\mathrm{det}}

\newcommand{\leanname}[1]{\nolinkurl{#1}}

\title{%
  Langlands reciprocity and related conjectures in the Lean repository \texttt{constantterm/gln}
}
\author{%
  Martin Raum%
  \thanks{The author was partially supported by Vetenskapsr\aa det Grant~2023-04217.}%
}
\newcommand{\headertitle}{%
  Langlands reciprocity in \texttt{constantterm/gln}
}
\newcommand{\headerauthors}{%
  M.~Raum%
}
\date{}

\begin{document}

\thispagestyle{scrplain}
\begingroup
\deffootnote[1em]{1.5em}{1em}{\thefootnotemark}
\maketitle
\endgroup

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%% Abstract
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\begin{abstract}
\small
\noindent
The GitHub repository \texttt{constantterm/gln} uses the Lean proof assistant to formulate Langlands reciprocity and the conjectures of Ramanujan and Selberg for~$\mathrm{GL}_n$ over number fields.
Its file \texttt{Challenge.lean} collects these and related assertions in twenty-nine theorem statements whose proofs are left open in that file.
We interpret the statements in classical mathematical terms without assessing proofs elsewhere in the repository.
We ask which classical conclusions follow from the statements as written and which require further comparisons.
For instance, one statement contains the Riemann hypothesis as a conjunct.
Another would force the analytic order of the completed zeta function to vanish off the critical line by identifying it with a spectral multiplicity for an isometric action.
For Galois representations, even agreement of Frobenius polynomials at all but finitely many primes need not determine the dimension of inertia invariants at a ramified prime.
In the geometric statements we explain what remains to be checked in passing from inverse limits of finite-coefficient cohomology to continuous adic cohomology.
\\[.2\baselineskip]
\textsf{\textbf{%
    MSC Primary: 11R39
  }}%
~{\tiny$\blacksquare$}\ %
\textsf{\textbf{%
    MSC Secondary: 11F66, 11F70, 11F80, 68V20
  }}
\end{abstract}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%% Table of contents
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\vspace{-2.5\baselineskip}
\renewcommand{\contentsname}{}
\DeclareTOCStyleEntry[pagenumberwidth=2.4em]{section}{section}
\setcounter{tocdepth}{\sectiontocdepth}
\tableofcontents
\setcounter{tocdepth}{\subsectiontocdepth}
\vspace{1.5\baselineskip}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%% Sections
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\Needspace*{4em}
\phantomsection
\label{sec:introduction}
\addcontentsline{toc}{section}{Introduction}
\markright{Introduction}

\lettrine[lines=2,nindent=.2em]{\tbf L}{anglands} reciprocity over number fields relates Galois representations to automorphic representations.
The GitHub repository \leanname{constantterm/gln}~\cite{ChallengeLean} presents formulations of this correspondence and of the Ramanujan and Selberg conjectures for~$\mathrm{GL}_n$ in the proof assistant Lean.
The repository directs readers to \leanname{Challenge.lean} for the precise statements.
This file also contains assertions about zeta functions and arithmetic geometry.

We study the twenty-nine theorems grouped under the name \leanname{Results} in three blocks of this file.
Each ends in \texttt{:= sorry}, which tells Lean to accept the statement without a proof.
We explain what would follow from each statement and which comparisons with classical objects remain to be made.
We do not assess proofs elsewhere in the repository.

A zero of the Riemann zeta function, for example, occurs in two quite different ways.
One assertion contains Mathlib's Riemann hypothesis as a conjunct.
Another proposes a Hilbert space in which the order of a zero of the completed zeta function is a spectral multiplicity.
In \S\ref{ssec:rh} projection gives the ordinary Riemann hypothesis, with its stated exceptions.
In \zcref{ssec:points}, one clause supplies an isometric Hilbert realization on a common example and another identifies the spectral multiplicities of that realization with the analytic orders.
The isometric action then forces the natural analytic order of the completed function to vanish off the critical line.

To read these statements we must keep track of the scope of each quantifier.
An existential quantifier preceding a conjunction supplies a single witness for every clause in its scope.
To use a statement quantified over correspondences satisfying an axiom system, one must first obtain a correspondence satisfying those axioms.
For example, \leanname{Results.words} supplies a local correspondence satisfying the axioms used as hypotheses in the separate Ramanujan assertion (\S\ref{ssec:words}).
On a nonempty type, \leanname{Classical.epsilon} selects an element even when none satisfies its defining predicate.
Only existence of a witness justifies ascribing the predicate to that object.
Finally, \texttt{type\_of\%} copies the type of its argument.
Thus \leanname{Results.ramanujan} repeats the entire type of \leanname{Results.ramanujan_selberg}, including its ancillary existence statements.

These distinctions matter even when both sides already have classical models.
For a spherical Hecke eigenclass with a smooth lift, averaging this lift over the integral compact group gives a fixed representative.
At a ramified place one may instead have an inverse Euler polynomial equal to one, with no nonzero fixed vector to which the spherical bound applies.
On the Galois side even equality of every characteristic polynomial can lose the inertia invariants of a nonsplit extension (\S\ref{ssec:rec}).
The subspace tested by a ramified Euler factor and the finite set of places omitted by cofinite matching are separate data. The latter affects the comparison of completed products in \zcref{ssec:rh}.

We use~$F$ for a number field, $v$ for a finite place, $q_v$ for its residue cardinality and~$G_F$ for its absolute Galois group.
Some clauses work with arbitrary number fields, others with number subfields~$k$ of a fixed~$\overline{\bbQ}$, and transport between them is sometimes part of the conclusion.
A condition holds at \emph{cofinitely many} places if the exceptional set is finite.
Frequency in the cofinite filter asks that it hold at \emph{infinitely many} places.
For natural density one the quotient
\[
  \frac{\#\{v\in S:q_v\le X\}}{\#\{v:q_v\le X\}}
\]
must tend to one.
The denominator counts all finite places of the same field.
A condition at infinitely many places supplies neither this limit nor a finite exceptional set.
The source calls several distinct structures a representation, a form or a parameter.
In each case we specify the data on which its conclusion depends.

Appendix~\ref{sec:index} lists each declaration by source line and links it both to its mathematical discussion and to its formulation in Appendix~\ref{sec:statements}. Appendices~\ref{sec:localdata}--\ref{sec:internaldata} collect the data used in those formulations.
In the accompanying graph \leanname{components/results.md} links these names to statements retaining the original parentheses and binders.
Line numbers refer to the source whose digest is printed in the index.
Mathlib comparisons use commit \leanname{90d9428711efbb615138785930f555e73aa6a57a}, whose toolchain file specifies \leanname{v4.38.0-rc2}~\cite{MathlibSnapshot}.
The supplied file imports Mathlib without a project pin or manifest.
We read the written declarations.
Their elaborated types, inferred instances and axiom dependencies received no separate check here.

For a classical interpretation, a local comparison must transport its integral and parameter tests at the required places, and a geometric comparison must transport the objects carrying those tests.
For example, compatible finite-coefficient cohomology classes give an ordinary inverse limit.
To identify it with a cohomology group of a derived inverse limit one must also check the possible derived-limit term (\S\ref{ssec:wm}).
For the heighted systems in \S\ref{ssec:shtuka}, even reconstructing the underlying bundle from the stated reductions remains open.

We begin with the finite local factors, where the distinction turns on the choice of Frobenius and the subspace on which it acts.

\paragraph*{Acknowledgment}
These notes were entirely machine-generated using MathInery~\cite{RaumMathInery} on OpenAI Astra~6.3.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{The local correspondence and the global spaces}\label{sec:local}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

%%%%%%%%%%%%%%%%%%%%
\subsection{Finite places and the sign of reciprocity}\label{ssec:local}\label{ssec:local:local}
%%%%%%%%%%%%%%%%%%%%
In the matrix model of \leanname{LocalCorrespondence}, the field~$K$ at~$v$ is the completion of~$F$ and $q=q_v$ is the absolute ideal norm.
The finite places are the height-one primes of $\cO_F$.
In Mathlib's \leanname{IsDedekindDomain} namespace these form the \leanname{HeightOneSpectrum}.
Its \leanname{adicCompletion} gives the valued field, and \leanname{FiniteAdeleRing} gives the restricted product with respect to the valuation rings.
A unit of \leanname{NumberField.AdeleRing} gives an idèle by taking the components of the unit and its inverse.
Conversely an idèle and its componentwise inverse are both adeles and multiply to one.
In the global idèle norm the factor at a complex place is the square of the usual absolute value.
At a finite place it is the residue size $q$ that determines the Weil degree.

Put $G_K=\operatorname{Gal}(\overline K/K)$.
The group $W$ at line~8032 is generated in $G_K\times\bbZ$ by the pairs $(g,1)$ satisfying $g\zeta=\zeta^q$ whenever $\zeta^{q^m}=\zeta$ for some $m>0$.
Every positive integer prime to the residue characteristic divides some $q^m-1$.
The corresponding roots of unity generate the maximal unramified extension, so the generators are precisely $(ig,1)$ for $i$ in inertia~$I$ and $g$ a lift of arithmetic Frobenius, acting by the $q$-power map on the residue algebraic closure.
Their quotients give $I\times\{0\}$, and the degree-$d$ slice is $Ig^d\times\{d\}$.
Projection thus identifies $W$ with the usual Weil subgroup, with inverse $w\mapsto(w,\deg w)$.
With the Krull topology on $G_K$ the discrete second coordinate gives the usual open-inertia topology.
Harris specifies geometric Frobenius and gives the reciprocity isomorphism~\cite[pp.~584--585, (0.1)--(0.4)]{Harris2002}.
Here the geometric lift $\Phi = g^{-1}$ has degree~$-1$ and the Weil norm character is $w\mapsto q^{\deg w}$.

A parameter of size~$n$ is a complex matrix representation~$r$ of~$W$ with open kernel together with a nilpotent matrix~$N$ satisfying
\begin{gather*}
  r(w)Nr(w)^{-1}=q^{\deg w}N \tx{.}
\end{gather*}
The source requires semisimplicity of each $r(w)$.
For a smooth representation, inertia has finite image.
A positive power of a Frobenius lift centralizes this image, so a suitable positive power of each $r(ig^a)$ is the product of commuting finite-order and semisimple factors if $r(g)$ is semisimple.
An invertible complex matrix with semisimple positive power is semisimple.
The converse follows by testing~$g$.
The inverse Euler polynomial is
\begin{gather*}
  P(T)
  =
  \det\bigl(1 - T r(\Phi) \mid (\ker N)^I\bigr)
  \tx{.}
\end{gather*}
Inertia acts trivially on this space, so the determinant is independent of the geometric lift.
For $N=0$ and trivial inertia action it is the determinant on the full representation.
Over $\bbQ_p$ this is Taylor's geometric Frobenius normalization, with the local factor the reciprocal of the determinant on the inertia-fixed kernel of monodromy~\cite[\S1, pp.~451--453 and \S2, p.~457]{Taylor2002}.
The local $L$-factor is $P(q^{-s})^{-1}$ wherever the denominator is nonzero.
Lean's pointwise inverse takes the value zero at a zero of the denominator.

Three functions $(a,\varepsilon,\mathrm{rec})$ together constitute local Langlands data.
They give a surjective reciprocity map~$a:W\to K^\times$ satisfying $|a(w)|=q^{\deg w}$, an epsilon factor normalized on rank-one characters and multiplicative for sums and relative induction of virtual dimension zero, and a bijection between isomorphism classes of smooth irreducible representations and isomorphism classes of Frobenius-semisimple parameters.
The last function must respect determinants, twists, contragredients, generic-pair factors, supercuspidals, segments and Langlands quotients.
In the upper parabolic let $l_i$ be the $i$th Levi block, $d_i$ its rank and $z_i$ the exponent of its additional determinant twist.
The total inducing exponent on $|\det l_i|$ is
\begin{gather*}
  z_i+\tfrac12\Big(\sum_{j>i}d_j-\sum_{j<i}d_j\Big) \tx{.}
\end{gather*}
Indeed conjugation on the upper $(i,j)$-block has modulus $|\det l_i|^{d_j}|\det l_j|^{-d_i}$, giving normalized induction in the convention $f(pg)=\delta_P(p)^{1/2}\sigma(p)f(g)$.
For an unramified parameter of positive rank with $N=0$, its characters are unramified.
Induce them from the Borel in any order.
The normalized induction has a unique irreducible spherical subquotient~\cite[p.~586, before (1.2)]{Harris2002}.
The Ramanujan condition in \zcref{ssec:ram} instead asks for a Hecke eigenclass with a fixed representative in a specified global quotient.
Identifying the full bijection also uses admissibility of smooth irreducibles and identification of the specified local integrals.
More explicitly, reciprocity requires $w$ to fix a finite abelian extension $L/K$ exactly when $a(w)$ is a norm from $L$.
The epsilon factor is nonzero for the trace of every Weil--Deligne datum and every tested additive character.
Addition of traces gives multiplication of epsilon values.
For two upstairs data of equal rank with induced data $U,U'$ and upstairs character $\psi\circ\operatorname{Tr}$, the quotient of the downstairs constants for $U,U'$ equals that of the corresponding upstairs constants.
In rank one the epsilon factor on the norm-twisted trace enters the local functional equation.

The pair test uses a generic ordered pair $(\sigma,\tau)$ of ranks $(n,m)$, $m>0$, dual tensor parameters $U,U^\vee$, a geometric lift and a character $\psi$ with self-dual additive measure.
Write $P(T),P^\vee(T)$ for the inverse Euler polynomials of $U,U^\vee$.
In multiplying an integral at $s$ by its polynomial, evaluate the polynomial at $T=q^{-s}$.
For each pair of Rankin--Selberg integrals $(J,J')$ the products $PJ$ and $P^\vee J'$ must agree far to the right with Laurent polynomials $e(s),e'(s)$ in $q^s$, and
\begin{gather*}
  e'(1-s)=\omega_\tau(-1)^{n-1}\varepsilon_U(s,\psi)e(s) \tx{.}
\end{gather*}
For $0<m\le n$, each of the two spans of integrals must contain a combination for which the corresponding Laurent polynomial is one.
When $m<n$ the two lower-rank integrals use rows $j=0$ and $j=n-m-1$, the latter on the Weyl-translated dual Whittaker function.
Equal positive ranks use a Schwartz function and its Fourier transform.
At ranks $(3,1)$ both row indices occur.
At $(1,3)$ the matrix predicate imposes no integral test.
On input of ranks $(1,3)$ the character model \leanname{WeilDeligneTheory} exchanges the representations.
Even when $m<n$ its dual generating ideal uses the zero-row integral, while row $n-m-1$ enters its functional equation.
This row coincides with row zero for $n=m+1$ and is higher for $n\ge m+2$.
Flipping Weil--Deligne tensor factors identifies the tensor parameters but does not identify the spans of these two families of integrals.
One all-rank comparison would have to transport those spans, the Fourier transforms and the normalized factors simultaneously.
The existence of the full triple is itself a conjunct of \leanname{Results.words}.

The character model \leanname{WeilDeligneTheory} uses a prime in an algebraic closure of~$\bbQ$ and a second reciprocity construction.
At a genuine finite point, residue Frobenius lifts to the decomposition group and the degree is unique on its Weil subgroup.
The reciprocity predicate on the map from $K^\times$ to the topological abelianization of the decomposition group requires every representative of the image of a uniformizer to lift arithmetic Frobenius.
This residue action specifies an inertia coset in the decomposition group.
On the image of reciprocity, the map from $W$ to $K^\times$ applies inverse reciprocity to the inverse class, so a geometric lift goes to a uniformizer modulo units.
This conclusion requires the reciprocity and norm-subgroup identifications in this model.
For $\chi=|\cdot|^t$ the common rank-one value at geometric Frobenius is $q^{-t}$.
The opposite convention gives $q^t$, already different for $t=1$.
This only tests valuations.
Ramified characters require agreement of the reciprocity maps on units as well.
For arbitrary ideals or Galois elements outside the Weil group the choice of degree or lift has no such guarantee.
The decomposition into bounded characters is defined by a choice, so its domain matters.
For genuine parameters the primitive characters are differences of traces on $\ker N\cap\operatorname{im}N^j$ and $\ker N\cap\operatorname{im}N^{j+1}$, hence traces on the quotient.
The selected decomposition into real unramified twists of bounded irreducibles has witnesses for those traces because each irreducible can be twisted to unitary determinant, after which finite inertia and Schur's lemma on a power of Frobenius give boundedness.
A sum of irreducible-character traces takes a nonnegative integral value at the identity, the sum of their dimensions.
A function taking value $-1$ there therefore lies outside this decomposition.

%%%%%%%%%%%%%%%%%%%%
\subsection{Global representations and measures}\label{ssec:global}\label{ssec:local:global}
%%%%%%%%%%%%%%%%%%%%
In \leanname{AutomorphicRepresentation.Rep}, an irreducible is given by subspaces $W<V$ of the prescribed space of automorphic functions, both stable under finite-adelic translations, the archimedean maximal compact and infinitesimal translation, with irreducible quotient $V/W$.
The functions satisfy growth and finiteness conditions.
Cuspidality requires $n>0$, $W=0$, and vanishing of every proper maximal-parabolic constant term of every vector.
The fundamental-domain condition uses \leanname{MeasureTheory.IsFundamentalDomain}, which gives covering and disjoint translates almost everywhere.
In the \hyperref[data:682]{norm-one cusp model}, the domain of the unipotent average must lie in a compact set and have Haar mass one.
The \hyperref[data:8648]{automorphic quotient model} uses every additive fundamental domain for the rational block lattice.
A universal vanishing condition over these choices alone supplies no domain.
For a \leanname{Rep}, \emph{unitary central action} means that each central idèle acts on the quotient by a scalar of modulus one.
To realize the quotient as a unitary representation of the global group one also needs the invariant Petersson inner product on the cuspidal realization.
A different predicate \leanname{RamanujanBound.Statement.IsCuspForm} requires nonzero bounded continuous left-invariant functions with the specified vanishing unipotent integrals.
Already in rank one, bounded continuous functions of the idèle norm descend to the quotient and can fail smoothness or the Hecke eigenrelations.
The dictionaries must identify the spaces and operators before an assertion in one can be applied in another.

The integral \leanname{AutomorphicRepresentationsGL.intN} at line~929 uses a measure on an integral matrix group.
To normalize its integral one must choose a Haar measure on the subgroup.
The definition calls \leanname{SymplecticTransfer.normalizedHaar}.
The choice predicate requires both Haar invariance and mass one on the designated set.
The subgroup generated by integral matrices with integral inverses is $H=\GL{m}(\cO_v)$ since this set is itself closed under products and inverses.
The completion has finite residue field, so $\cO_v$ is covered at every depth by finitely many residue balls and is complete, hence compact.
Pairs $(A,B)$ with $AB=BA=1$ form a closed subset of two matrix spaces over this compact ring.
They give $H$ its compact units topology and the inherited Borel structure.
The designated set here is all of $H$, a compact set with interior in $H$, even for $m=0$.
Mathlib's \leanname{MeasureTheory.Measure.haarMeasure_self} and \leanname{MeasureTheory.Measure.isHaarMeasure_haarMeasure} therefore supply a Haar probability, which justifies the selection at this use.
The same argument applies to the additive compact open lattices with additive Haar.
The general selector accepts any set, including the empty set, and the distinct field \leanname{LocalCorrespondence.Ms.dk} requires a Haar measure on the integral subgroup, with its mass unspecified.

A second normalization uses a nontrivial continuous additive character~$\psi$.
If $d$ is the greatest integer for which $\psi$ kills $\varpi^{-d}\cO_v$, the annihilator of $\cO_v$ is $\varpi^{-d}\cO_v$.
The self-dual mass of $\cO_v$ is $q^{-d/2}$, since the two volumes multiply to one.
Rescaling Haar gives the selected measure, and nontriviality supplies the upper bound defining~$d$.
For the trivial character there can be no Fourier inversion.
The source's further global choice of a function on points, characters, measures and zero-extended traces requires the full Deligne axioms, including its specified Tate integral.
The normalization of a single measure supplies only part of these requirements.

%%%%%%%%%%%%%%%%%%%%
\subsection{What the dictionaries assert}\label{ssec:words}\label{ssec:local:words}
%%%%%%%%%%%%%%%%%%%%
The declaration \leanname{Results.words} asserts existence and uniqueness at several levels.
It asserts \leanname{LocalCorrespondence.LLC}, including existence of a valid triple, uniqueness of $a$, equality of epsilon factors on the stated traces and nontrivial characters, and uniqueness up to parameter isomorphism.
The proposition also supplies the field realizations and auxiliary local data, and requires Henniart-type uniqueness on supercuspidals and naturality under local-field identifications for every valid triple.
A second function \leanname{AutomorphicRepresentationsGL.rec'} is selected on all local representations at once.
Its classification properties apply to the smooth irreducibles.
The assertion that it satisfies \leanname{IsRecs} is another conjunct.
For the finite component of a global cusp representation this model selects a local representation with a nonzero intertwiner into the prescribed adelic functions.
At infinity the selectors return parameter multisets.
At a real place choose ordered blocks of dimensions equal to their parameter dimensions and nonincreasing real exponents.
The real standard module is the span of compact-finite inducing functions whose rotation Fourier coefficients vanish through the bound for each two-dimensional block.
At a complex place order the characters by decreasing real exponent and take the span of the compact-finite principal series for those characters.
In either case a linear map from the local functions to adelic functions must be nonzero on the standard module, carry it into the global cusp space, and intertwine compact translation and infinitesimal translation through the local embedding.
The separate local classification assertion requires the mapping property and uniqueness of the multiset.
Factorization, admissibility and uniqueness are substantive prerequisites for identifying these choices.
The assertion includes the Weil, reciprocity, constituent, local-component and norm-twist laws, sphericity at cofinitely many places, and the finite and infinite parameter tests for temperedness of the indicated unitary isobaric sums.
It compares local factors, including the two reciprocity conventions above.

For every number field $F$ and $c\in F^\times$ there is an auxiliary datum with scalar $c$, including compatible additive characters, geometric Frobenii and archimedean embeddings.
Separately over $F$, each parameter family has a dual and each pair has a tensor family.
For each valid triple a cuspidal function space determines a cuspidal representation, and every such representation is realized by a cusp space.
For the resulting isobaric sums the \hyperref[detail:23579]{form dictionary} compares local inverse factors everywhere and epsilon factors with their corresponding auxiliary and unitarity hypotheses.
Under that same premise, every $F$ satisfies multiplicity one for $\mathrm{rec}$ and a field-choice statement.
The latter asks for a field model, embedding charts and coefficient-field isomorphisms, using only $F$ and its own binders.
Two isobaric parameter families are isomorphic if their components are locally isomorphic at all but finitely many finite places.
Passing from this to equality of automorphic representation classes requires the asserted dictionary.
Further conjuncts concern extension data, Flath factorization, the independent form dictionary, the identification of Deligne constants, period rings and their applications and weights, Weil--Deligne and de Rham comparisons, existence data and representatives of arithmetic Frobenius at every finite place in the indicated Galois extensions.
The period comparison is discussed in \zcref{ssec:periods}.
If we assume \leanname{Results.words}, its existence clause gives a valid triple to which the Ramanujan assertion applies.
Its proof in the file is admitted.
The distinct statements on local factors, choices, periods and cohomology are set out in \zcref{stmt:01}.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Automorphic spectra and zeros of completed functions}\label{sec:spectrum}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

%%%%%%%%%%%%%%%%%%%%
\subsection{Three meanings of temperedness}\label{ssec:ram}
%%%%%%%%%%%%%%%%%%%%
Sarnak's generalized Ramanujan conjecture asks for temperedness at each place of each unitary cuspidal representation of $\GL{n}(\mathbb A_F)$.
At a spherical finite place this is equivalent to unit modulus for the normalized Satake parameters.
At a spherical real place the exponents are imaginary~\cite[\S1, (9)--(10) and Remarks~1, 3]{Sarnak2003}.
The first conjunct of \leanname{Results.ramanujan_selberg} quantifies over a valid local triple, a number field, a rank and a cuspidal \leanname{Rep}~$\pi$ with unitary central action.
It makes three assertions about~$\pi$.

First, at each finite, real and complex place there exist a nonzero vector of $V$ and an invariant probability on the adelic quotient by the rational group and center such that its Petersson self-coefficient on $\SL{n}(F_v)$ belongs to $L^p$ for every Haar measure and every real $p>2$.
The vector and measure may depend on the place.
The inner Bochner integral is total.
Mathlib's \leanname{MeasureTheory.integral_undef} sets it to zero in the nonintegrable case.
Rational invariance gives descent on the rational subgroup. Cuspidality gives $W=0$, so the central quotient character already acts pointwise on $V$. Its unit scalar cancels with its conjugate in the integrand.
If the two translates in the integral lie in quotient $L^2$, Cauchy--Schwarz gives integrability.
This is a further reason to verify square integrability in the actual function model.
Identifying this condition with the usual temperedness test for all suitable coefficients needs a representation-theoretic argument.
Second, every matching family satisfies the parameter test for temperedness.
At infinity the complex weights on the radial factor $|z|^{2u}$ have $\Re u=0$, with the angular weights and real-place conditions retained.
Use the finite-place Weil identification of \S\ref{ssec:local}, in particular its topology and an arithmetic Frobenius lift of degree one, and write $\nu(w)=q^{\deg w}$.
A special block of length $k+1$ is generated by successive images under~$N$ of an irreducible Weil constituent, with twists
\[
  V\nu^{-k/2},\quad V\nu^{1-k/2},\quad\ldots,\quad V\nu^{k/2}.
\]
The relation with $N$ gives the exponents, their determinant moduli distinguish the distinct twists, and the spanning and dimension conditions give the full string.
Conversely such a string supplies the required embedding and monodromy.
The shifts sum to zero, so the centered determinant condition amounts to $|\det V|=1$.
A power of Frobenius centralizes the finite image of inertia, hence acts on the irreducible $V$ by a scalar of modulus one.
This bounds the image of $V$ on all degree slices.
Boundedness gives unit determinant modulus by taking powers.
This identifies the parameter criterion, including nonzero monodromy.
Showing that a given $\pi$ actually has such a local family uses the correspondence.

Third, at every finite~$v$, each member of every realized spherical Satake multiset~$A$ has modulus one.
Realization requires $|A|=n$ and a representative in $V$ outside $W$ fixed by $\GL{n}(\cO_v)$, whose class in $V/W$ is a simultaneous Hecke eigenvector with eigenvalues
\[
  T_{v,i}=q_v^{i(n-i)/2}e_i(A)
\]
for the double cosets of $\operatorname{diag}(\varpi I_i,I_{n-i})$, for every uniformizer and $i\le n$.
This is the classical spherical bound in this normalization.
Indeed suppose a fixed quotient class has a lift $u\in V$ smooth under the compact integral group $K_v$.
Its stabilizer in $K_v$ is open of finite index. Averaging its finite orbit gives a $K_v$-fixed lift of exactly the same class. Hence the quotient eigenrelations survive the averaging.
The $n$ eigenvalues determine the multiset uniquely by the coefficients of $\prod_{\alpha\in A}(X-\alpha)$.
This argument uses smoothness of the lift and existence of the quotient class.
For instance a rank-one character of $\bbQ_3^\times$ nontrivial on the residue units has no such vector.
The separate selector \leanname{AutomorphicTensorProduct.sat}, defined using a spherical induced subquotient, has no witness there either.
Its fallback value yields no ramified parameter.
For its Weil--Deligne parameter $N=0$ and $(\ker N)^I=0$, so the inverse Euler polynomial is~$1$.

The second outer conjunct concerns every number subfield of $\overline{\bbQ}$ and every positive rank~$n$.
Its seven fields give the forms dictionary, local temperedness of the indicated unitary cusp forms, $L^2$ cusp-spectrum coefficient bounds, hyperspecial Hecke bounds, spherical archimedean Selberg bounds, local equivalences and Artin matching in rank~$n$.
For a smooth irreducible local representation with invariant inner product, the Casselman bound is equivalent to almost-square-integrability of all the indicated coefficients.
If the representation is also generic, the Casselman bound is equivalent to vanishing of every exponent of its selected parameter.
The designated global cuspidal representations with unitary central action have admissible finite components with invariant inner products and Whittaker models.
The Casselman test on a separately supplied smooth irreducible with invariant inner product assumes genericity at the comparison with its parameter.
The norm of a coefficient descends to $\PGL{n}$ in the integrability test.
At a spherical place the bound on $|T_{v,i}|$ is $\binom ni q_v^{i(n-i)/2}$, by the triangle inequality for $e_i$.
At every finite place the reciprocal Euler parameters have absolute values $q_v^{-j/2}$ for nonnegative integers~$j$, and each $U_i$ eigenvalue on the nonzero integral-unipotent-fixed vectors of the \hyperref[clause:03.02]{ramified block test} has absolute value at most $q_v^{i(n-i)/2}$ for $0<i<n$.
Across archimedean places the general infinitesimal-character restriction is $2\Re z\in\bbZ$.
The purely imaginary assertion has an additional compact-fixed-vector hypothesis.
The Artin assertion includes a unique corresponding isobaric datum, transport by inverse transpose, and comparisons cofinitely and at the spherical places.

Four further conjuncts are independent of the local triple.
For every number field the archimedean classification clause supplies a cuspidal representation with unitary central action in every positive rank for each embedding, components and Petersson coefficients, and identifies eight tests on matching local unitary representations, including bounds for parameters, almost-square-integrable coefficients, the Harish-Chandra $\Xi$ estimate and comparison with the regular convolution operator.
The real Laplace clause gives $\Re z=0$ or a real eigenvalue at least $(n^3-n)/24$ for the indicated nonzero bounded congruence-cuspidal functions on $\GL{n}(\bbR)$ invariant under orthogonal similitudes, according to which eigenrelation is imposed.
At $n=2$ this gives $1/4$.
A separate conjunct supplies a Haar measure on $\SL{n}$ over each completion, $\bbR$ and $\bbC$ in every rank.
The classical-forms conjunct compares its adelic and classical realizations, hyperbolic operators and Hecke action, supplies forms at prescribed archimedean weights and a rational-field dictionary at each positive level.
For a nonzero cuspidal function fixed by the embedded local unitary group at the complex place, the Laplacian eigenrelation $\Delta f=cf$ implies $c\in\bbR$ and $c\ge(n^3-n)/6$.
With a unitary local datum and the required compact-fixed vector in the second conjunct the complex Casimir has eigenvalue $-x$, where $x\ge(n^3-n)/12$.
The bare Ramanujan bound supplies neither these operator identifications nor the existence and Artin clauses.

%%%%%%%%%%%%%%%%%%%%
\subsection{The eigenvalue one quarter}\label{ssec:quarter}
%%%%%%%%%%%%%%%%%%%%
The first clause of \leanname{Results.eigenvalue_one_quarter_implies_artin} concerns a nonzero smooth bounded Maass form on $\Gamma_0(N)$, $N>0$, with nebentypus $\chi(d)$, zero constant integral at every rational cusp and $-y^2\Delta f=f/4$.
If $f$ is a simultaneous eigenfunction of the $n^{-1/2}$-normalized $T_n$ for every $n>0$, every eigenvalue is algebraic over~$\bbQ$.
The finite-image conclusion occurs in a different conjunct.
For an adelic algebraic Hecke eigenform with both exponents zero at every embedding it supplies one continuous irreducible finite-image two-dimensional representation whose arithmetic Frobenius characteristic polynomial is the specified Hecke quadratic outside the level.
The predicate called \leanname{ArtinAtEveryPrime} excludes primes dividing the level in this equation.

The \hyperref[clause:07.02]{normalization and coefficient laws} fix the level and the action of the determinant-minus-one element. The other clauses compare adelic and classical realizations, oldforms and newforms, even Artin representations over~$\bbQ$, Fourier coefficients and the isobaric singleton attached to a normalized newform. For each normalized input there is a cusp $\pi$ with all the local and global comparisons, and an isobaric multiset $A$ has its eigenvalues if and only if $A=\{\pi\}$.
Over each embedded number field they give matching, uniqueness up to conjugation, a converse for continuous irreducible complex representations of rank two, and existence.
They also assert parity and integrality, local conductor exponents and the level inequality, with simultaneous exact level and uniqueness up to scalar when parity fits.
Passing from the rational eigenvalue equation to the adelic hypothesis needs the Hecke normalization, adelization and parity comparisons among these clauses.

%%%%%%%%%%%%%%%%%%%%
\subsection{Arthur shape and generic temperedness}\label{ssec:arthur}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.arthurForm} starts from a finite Cartan matrix and a Chevalley matrix realization with integral weights, raising and lowering operators, commutators, divided powers and a positive adjoint form.
The concrete group over each ring is generated algebraically by truncated root exponentials.
The split variant also includes the torus and pairs roots and coroots in a character lattice.
Identification of these generated groups on local rings and adèles with points of the intended group scheme remains necessary.
The asserted $\GL n$ specialization includes equality with the full group over fields.

For a finite place~$v$, the stipulated plane wave on $u\varpi^\mu k$ is $\prod_i(g_i/q_v)^{\mu_i}$ in the Chevalley coordinates, or $g^\mu q_v^{-\sum_i \rho_i\langle\alpha_i,\mu\rangle}$ in the split coordinates, with $\sum_i\rho_i A_{ij}=1$ for every $j$.
One measure and one such plane wave for $g$ must work for every finite set of local elements and every positive tolerance.
For each set and tolerance there must be a unit vector on $G(\mathbb A)/G(F)$, fixed by the image of the concrete integral points, approximately realizing the prescribed orbit-sum Hecke eigenvalues.
In \S\ref{ssec:ram} the unit-modulus assertion tests exact simultaneous eigenvalues at the hyperspecial subgroup of the general linear group.
For the generated group here, even identifying its integral subgroup as hyperspecial requires the group-scheme comparison above.
The Chevalley version uses invariant probability, the split version a $\sigma$-finite invariant measure.
The quotient includes the full spectrum.
For a local element $h$ the eigenvalue to be approximated is the sum of the plane wave over representatives in its integral-group orbit on cosets, using the generalized finite sum. If the integral subgroup is compact and the coset stabilizer is open, the orbit is finite.
An actual measurable unit joint eigenvector with an integral-invariant representative gives the approximate condition by using that vector at every tolerance.

The converse already fails for the split one-dimensional torus over $\bbQ$.
With one weight $1$ and no roots the generated group over each ring is its unit group.
The full adelic quotient is $\bbR_{>0}\times\prod_\ell\bbZ_\ell^\times$: adjust a representative by a rational number with the prescribed valuations and then fix its sign.
In the logarithm $t$ of the positive coordinate take Lebesgue measure times probability on the compact factor.
The unit tuple has constant plane wave one.
Each local element translates $t$ by $h$ of absolute value $|\operatorname{ord}_p(x)\log p|$.
The integral-invariant vector $(2T)^{-1/2}\mathbf 1_{[-T,T]}(t)$ has squared norm one and squared translation error at most $|h|/T$.
One $T$ suffices for each finite set of shifts.
An exact fixed vector for the uniformizer would have the same squared mass in every slab of width $\log p$. Since the disjoint slabs cover the quotient, any such $L^2$ vector vanishes.
This example concerns the split model with a $\sigma$-finite invariant measure.

The general Arthur assertion applies to every spectral tuple. For each such tuple and every qualifying dual Lie algebra with a basis for the transposed Cartan matrix there must be a Lie automorphism, scalars $|u_i|=1$, integers $d_i$, and an $\mathfrak{sl}_2$ triple $(h,e,f)$, possibly zero.
One requires $h$ to lie in the designated Lie subalgebra attached to the basis, $[h,e_i]=d_i e_i$, the automorphism to scale the simple root vectors by $u_i^{\pm1}$ and fix $e,f$, and $g_i=u_i q_v^{d_i/2}$.
The split version tests the simple coroots and requires unit modulus on cocharacters annihilated by all roots.
This gives a local shape restriction.
A global Arthur homomorphism, packet and multiplicity still require separate data.
The assertion also includes existence of realizations, measures and dual Lie algebras and the independent inclusion of every unitary tuple in the spectrum.
Compare the almost-everywhere packet statement for cuspidals in Shahidi~\cite[\S6, Conj.~6.1]{Shahidi2010}.

At a finite place $v$, \leanname{Results.genericTempered} assumes, in each realization, an irreducible isometric local action on a complete complex Hilbert space weakly contained in the indicated full adelic quotient action.
On compact sets its diagonal coefficients are uniformly approximable by finite sums of diagonal coefficients of the latter.
Assume a nonzero vector fixed by the Iwahori specified by the integral weight-matrix conditions.
Assume also a linear functional on the Hilbert space that is nonzero on some smooth vector and transforms on smooth vectors under the indicated unipotent matrices by a product of nontrivial simple-root additive characters.
The conclusion is weak containment in the left regular action for some local Haar measure.
This is the customary temperedness test once local compactness, strong continuity and the matrix models have been identified.
Strong continuity is not separately a field of the input homomorphism.
The occurrence premise is tested for each qualifying quotient measure.
The vector fixed by the Iwahori and the smooth vector detected by the functional may differ.
In the split torus example the interval vectors also approximate the trivial coefficient uniformly on a compact set, since valuations there take finitely many values.
Thus compact-uniform approximation need not give a Hilbert subrepresentation of the quotient.
The statement assumes local genericity and weak occurrence, with neither a global Whittaker functional nor a cuspidal-spectrum restriction.
Shahidi's local genericity hypothesis for a cuspidal automorphic representation of a quasisplit group with unitary central character ranges over every place.
At an archimedean place the ambient space carries a Banach or Fréchet topology, with the Hilbert norm available in the unitary case.
The nonzero Whittaker functional on its smooth vectors must be continuous for their seminorm topology and must transform by a generic character of the unipotent group.
The local characters can be chosen independently at different places~\cite[\S2, p.~7, (2.5)]{Shahidi2010}.
Under Conjecture~6.1 these hypotheses give temperedness almost everywhere.
The additional Conjecture~6.4 gives temperedness at every place, yielding Corollary~6.5~\cite[\S6, Thm.~6.2, Conj.~6.4 and Cor.~6.5]{Shahidi2010}.

%%%%%%%%%%%%%%%%%%%%
\subsection{Isobaric sums, pairs and the Riemann hypothesis}\label{ssec:rh}
%%%%%%%%%%%%%%%%%%%%
Among the consequences of \leanname{Results.riemann_hypothesis_standard_and_pairs} is the ordinary Riemann hypothesis.
The final conjunct is literally Mathlib's \leanname{_root_.RiemannHypothesis}, which uses its function \leanname{riemannZeta}.
A zero distinct from $1$ and the negative even integers $-2(n+1)$ has real part $1/2$.
This consequence requires only conjunction elimination.
The spectral argument in \S\ref{ssec:points} concerns the order of the completed zeta function and uses a Hilbert realization on a specified example.
The Selberg-class predicate elsewhere in the file instead makes exceptions for the poles of its supplied gamma factors.

For every valid triple the family formulation treats a nonempty isobaric sum of cuspidals of central exponent zero.
The multiplicity of a real shift $t$ counts constituents with cofinite Satake family $\{q_v^{it}\}$.
For two such sums and every matching tensor family it asserts unitary isobaricity and counts the pairs whose cofinite Satake multisets are related by $z\mapsto q_v^{it}/z$.
For the global interpretation, the norm characters and twisted contragredients must realize these cofinite multisets.
After multiplicity one identifies the corresponding families at every place, passage to classes of global representations still requires the dictionary of \S\ref{ssec:words}.
Set $P_T(s)=\prod_{t\in T}(s-it)(s-1-it)$, counting multiplicity.
For each compatible additive and Frobenius datum and each dual family there must be two entire functions.
On every closed vertical strip each of these two functions is bounded independently of imaginary height.
On $\Re s>1$ they agree with the original and dual Euler products multiplied by $P_T(s)$ and $P_T(1-s)$, respectively.
They satisfy the functional equation with the specified global epsilon factor, and the first function must be nonzero throughout $\Re s\le0$ and $\Re s\ge1$.
The Euler product is Mathlib's \leanname{HasProd} applied to the reciprocals of the local inverse factors, including the infinite factors.
Every entire function with that cleared product on the right half-plane must have order at most one and all its zeros on $\Re s=1/2$.
The root-number clauses also specify conductors and epsilon factors.
Compare the analytic continuation and functional equation for an irreducible $\ell$-adic representation of $G_{\bbQ}$, de Rham at $\ell$ and pure of integral weight, in Taylor~\cite[\S2, Conjecture~2.1]{Taylor2002}.
The zero assertions are additional.

The nonunitary model supplies the central exponents and constituents themselves.
For real shifts $x_i$ the permitted real parts are $1/2-x_i$, and for a pair they are $1/2-x_i-x'_j$.
There are further, independently scoped isobaric, cuspidal and pair statements in the second model.
They include a realization of a cuspidal as a twist of a unitary cuspidal and existence of an isobaric object of product rank matching the tensor parameters and duals at all places, together with growth, order, product, local Rankin--Selberg and conductor identities.
A critical-line condition on an existing function gives no such transfer.
Nor does equality of unramified families outside a finite set give equality of completed products.
At one omitted place two unramified rank-one Weil data with geometric eigenvalues $1$ and $c\ne1$ have inverse factors $1-T$ and $1-cT$. Degree characters provide either local datum while all other places of a bare parameter family remain fixed.
The ratio changes the product wherever its other factors give a nonzero value.
The example uses the unrestricted family type.
To identify the entire numerators it suffices to have the same local factors, archimedean factors and pole-clearing polynomial. They then agree on the right half-plane and everywhere by analytic continuation. Identifying their functional-equation data also requires compatible conductors and epsilon factors.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Global parameter groups, base change and functoriality}\label{sec:groups}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

%%%%%%%%%%%%%%%%%%%%
\subsection{The group in the global parameter correspondence}\label{ssec:lg}
%%%%%%%%%%%%%%%%%%%%
The global datum $D$ contains a topological group~$Z$ mapping onto $G_{\bbQ}$, chosen primes above $p$, Weil lifts and commuting maps from $\mathrm{SU}(2)$, an embedding $\overline{\bbQ}\hookrightarrow\bbC$, complex multiplicative-group data and a lift of complex conjugation.
Let $H_k$ be the inverse image of $G_k$.
In one presentation a matrix function on~$Z$ is required to be a continuous unitary homomorphism only on~$H_k$.
Restriction gives such a homomorphism and arbitrary extension gives a function of the required kind, without determining its values elsewhere.
Over every field and embedding the predicate $D.\texttt{IsLanglands}$ already includes forward parameter existence for a unitary isobaric system having Satake parameters cofinitely, a converse, uniqueness of characters, unramified and infinitesimal matching, a functional equation and critical-line condition, an Artin criterion and rank-one separation.
Its consequences are thus conditional on substantial automorphic and analytic premises.
The condition called compactness specifies $Z\simeq\bbR\times C$ with $C$ compact metrizable Hausdorff and a logarithmic modulus of the prescribed degree.

\leanname{Results.cusp_forms_equiv_irreducible_representations} includes existence of a single $D$ satisfying both properties.
For every such $D$ and embedded~$k$ it asserts a bijection between rank-$n$ isobaric sums and continuous semisimple $H_k\to\GL{n}(\bbC)$ up to conjugacy, singleton cuspidals corresponding exactly to irreducibles.
Arthur conjectures a surjection from dual-group conjugacy classes of global parameters onto automorphic families up to almost-everywhere agreement~\cite[\S3, p.~469]{Arthur2002}.
The all-place data and the analytic hypotheses on the group above are additional requirements.
The source specifies $W\times\mathrm{SU}(2)$ and archimedean decompositions, a cofinite Frobenius characterization, operations, extension, induction and class-field characters.
For each valid local correspondence and field chart it also gives uniqueness for matching pairs up to conjugacy and family isomorphism.
Another clause requires a single choice of two group data and a comparison for all fields and laws, with contragredient $r(z^{-1})^{\mathsf t}$ in this comparison.
For every two rational models with splittings satisfying their model assumptions, the Frobenius, character and quotient data must agree in the specified senses.
The source's isogeny relation compares quotients by the designated flat subgroups.
A second adapted quotient isomorphism may differ by precomposition with conjugation by an element in the kernel of the Galois map.
Full topological group isomorphism does not follow from this terminology.

The theorem also includes all-field Weil and group uniqueness, model corollaries on equidistribution, lifts and zeros, nonemptiness conditional on input forms, foundations, extension laws including tensor induction and Asai, and a unique isobaric recipient for every Artin datum.
The characterization of weakly automorphic systems in the same declaration uses a cover and a Frobenius label. We give it in \S\ref{ssec:represents} after defining these objects.

%%%%%%%%%%%%%%%%%%%%
\subsection{Base change, induction and Artin representations}\label{ssec:bc}
%%%%%%%%%%%%%%%%%%%%
In \leanname{Results.base_change_induction_strong_artin}, fix a valid triple and a number field~$F$.
An isobaric family has cuspidal summands, matching local families, ordered central exponents in a specified $U\subset\bbR$, and the matching irreducible quotient of the global induction.
Another model uses just a multiset of positive-rank cuspidals, retaining repetitions and identifying permutations.
Realizing that multiset as the induced quotient requires existence and uniqueness.
For every extension $K/F$ each such family has a restriction, and every family realizing that restriction is isobaric with exponents in~$U$.
In the other direction a family of rank $n[K:F]$ realizing induction exists.
Every candidate of that stipulated rank realizing induction is isobaric with exponents in~$U$.
The local induction predicate also admits other rank arguments. Extending the assertion to them requires a dimension comparison.
These equations use compatible local embeddings, induction summed over the places above $v$ and coinduction at infinity.
Existence of the local comparison data and agreement of the global realization both enter the classical interpretation.
There is no cyclicity assumption in these two existence and preservation statements.

For each continuous $r:G_F\to\GL{n}(\bbC)$ a matching family~$\psi$ exists and every such family is isobaric of exponent zero, cuspidal exactly when $r$ is irreducible.
For every continuous $r':G_F\to\GL{n}(\bbC)$ of that same rank, matching this $\psi$ is equivalent to existence of one global intertwining isomorphism from $r$ to $r'$.
The finite matching uses zero monodromy and the comparison at each place and embedding, with analogous archimedean restrictions.
A continuous $r$ has finite image because the preimage of a neighborhood containing no nontrivial subgroup contains an open subgroup of the profinite group, so the kernel is open.
Conversely continuous finite-quotient representations occur in this domain.
Identification with strong Artin thus depends on the automorphic target and matching.
For $n>0$ the same family must satisfy the completed-function and critical-line conclusions with $\dim r^{G_F}$ copies of the shift zero.
For an exponent-zero isobaric family the existence of a matching continuous~$r$ is characterized by triviality on $\bbC^\times$ at each infinite place.
Outside the valid-triple implication, \leanname{ArithmeticGeometry.Transfers} asserts existence of a global datum satisfying \leanname{IsLanglands} and imposes transfer and parameter laws for every such datum.
The other conjuncts impose factor inductivity, Mackey formulas, cuspidality, cyclic and twisted descent, and Galois constituent multiplicities.
For a Galois extension $K/F$, let $B$ be a base change of a singleton $\{\tau\}$, and $A$ an induction of an upstairs singleton $\{\pi\}$.
The common multiplicity $e$ of $\pi$ in $B$ and $\tau$ in $A$, when positive, gives $B=eO$ and $e^2|O|\le[K:F]$, where $O$ is the Galois orbit of $\pi$.
Ordinary cyclic transfer alone yields neither the unrestricted extension assertion nor the zero condition.

%%%%%%%%%%%%%%%%%%%%
\subsection{Functoriality for the specified dual groups}\label{ssec:funct}
%%%%%%%%%%%%%%%%%%%%
For extensions $E_i/k$ and ranks $n_i$, the $L$-groups in \leanname{Results.functoriality_all_representations} have the form
\[
  \left(\prod_i\prod_{t:E_i\hookrightarrow\overline k}\GL{n_i}(\bbC)\right)\rtimes G_k
\]
with embeddings taken over~$k$.
The product of general linear groups is the complex dual group.
The Galois group acts on its coordinates by the inverse permutation of the embeddings.
A representation $r$ kills an open subgroup on the Galois factor and is regular in entries of $g$ and $g^{-1}$ on the dual factors.
These generate the coordinate algebra, since inverse entries are cofactors divided by determinants and $\det(g^{-1})=(\det g)^{-1}$.
An open kernel on the Galois factor is equivalently factorization there through a finite quotient.
For a split torus of rank $d$ the dual is $(\bbC^\times)^d$ with trivial Galois action.
The map $(z,\gamma)\mapsto(z^2,\gamma)$ preserves projection. Pullback under the square map preserves Laurent polynomials and leaves the Galois restriction unchanged.
An idèle class character $\chi$ and its square give a pair of rank-one classes: at an unramified place $\chi^2(\varpi)=\chi(\varpi)^2$.
The source tests an $L$-homomorphism by preservation of the projection and pullback of all qualifying algebraic representations.
The source itself asserts three further equivalences.
It equates this pullback test with preserving the Galois projection and passing respectively a coordinate-polynomial test, an analytic test, or a test by induced standard representations.
Their equivalence inside the declaration is an additional assertion.
A classical interpretation must identify the actual groups and their admissible maps.

For each isobaric family $(A_i)$ and each admissible $r$ there is a unique lift~$Y$, characterized at all but finitely many places $v$ by the roots of $r(a_v)$, where $a_v$ represents the simultaneous unramified parameters of the input tuple with its prescribed Weil coordinate.
Each admissible $L$-homomorphism between displayed groups has a unique family transfer compatible with composition of admissible morphisms and testing by~$r$.
The conjunction further requires operations and comparisons for finite and infinite parameters, tensor induction and the signed Asai cases, twists, blocks and sums, Weil groups, geometric subquotients and inductions above~$\ell$, adic and homological realizations, pole orders and completed functions and their zeros.
Premises on a global group or local triple apply only in the subclaims where bound.
The product of restrictions of scalars here excludes, for example, an exceptional connected dual group as an input.
Arthur's conjectural formulation allows two quasi-split connected reductive groups and an $L$-homomorphism, with $c_v(\pi)=r(c_v(\pi'))$ modulo inertia almost everywhere~\cite[\S2, pp.~467--468, (2.1)]{Arthur2002}.
It asserts existence, with no general uniqueness clause there.
The recipient in the classical formulation is an automorphic family up to almost-everywhere agreement.
In one split general linear factor a characteristic multiset specifies a semisimple conjugacy class by diagonalization.
The identity and a nontrivial unipotent block have the same characteristic roots.
For a lift or transfer the forward assertion tests every admissible Satake representative on a cofinite set. The converse requires some suitable representative at each place of a cofinite set. Its projection has degree $-1$ and its residue-degree powers give the required upstairs roots. In this semidirect product the tests use particular components of those powers. Transport to a conjugacy class modulo inertia requires these powers, the Weil coordinate and its Galois projection to match.
Passage between the two formulations needs both a comparison of admissible morphisms and attention to which groups and uniqueness properties they cover.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Adic representations, cohomology and equidistribution}\label{sec:galois}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

%%%%%%%%%%%%%%%%%%%%
\subsection{Period rings and arithmeticity}\label{ssec:periods}
%%%%%%%%%%%%%%%%%%%%
In \leanname{PadicHodge}, the identifier \leanname{Qp} means $\overline{\bbQ}_p$.
For the integers of its completion $\bbC_p$, $A_{\mathrm{inf}}$ is the Witt ring of the specified pretilt, $\theta$ is literally \leanname{WittVector.fontaineTheta}, and the two de Rham rings abbreviate \leanname{BDeRhamPlus} and \leanname{BDeRham}.
At the comparison revision Mathlib completes the Witt ring after inverting $p$ at the extended theta kernel and localizes the positive ring.
Let $O_a$ and $O_c$ be the integers of $\overline{\bbQ}_p$ and $\bbC_p$, respectively.
For $m\ge1$, $O_a/p^m\to O_c/p^m$ is bijective.
If $x/p^m$ is integral in $O_c$ for algebraic $x$, it belongs to $O_a$.
For surjectivity approximate an integral $y$ by an algebraic integer to precision $|p|^m$.
These isomorphisms commute with the isometric Galois action.
At $m=1$ they identify the Frobenius inverse sequences, hence the Witt rings of the pretilts and their localizations at $p$.
If the finite-precision theta maps commute with the comparison and are reductions of the completed theta, separatedness identifies their kernels.
An identification of the rational de Rham rings also requires that inverting the specified period gives the fraction field.
By contrast \leanname{FontaineMazurTheory.DeRhamPeriods} starts with the integral closure in the uncompleted algebraic closure, constructs its positive ring by another kernel and completion, then takes a fraction ring.
Its global de Rham test says, for each embedding, that the tensors invariant under every compatible triple of Galois actions and action lifts span after extension to this period ring.
A different local predicate uses $G_K$-fixed vectors and the dimension $n[K:\bbQ_p]$ over the coefficient field in degree~$n$.
An action given on all of $G_{\bbQ_p}$ is only constrained on $G_K$.
One recovers an ordinary local homomorphism by restriction and can extend one arbitrarily outside $G_K$.
Identifying the span and dimension tests needs filtered equivariant comparison, control of all lifts, constants and coefficient extension.
The first fixed space is an intersection of equalizers over all triples.
If each assigned $G_K$-operator occurs among them, it lies in the fixed space of the single action.
Equality requires every extra operator to fix that latter space.
On a rational line the identity alone fixes the whole line, whereas adjoining negation reduces the fixed space to zero.
An invertible semilinear intertwiner carrying the two full operator families to one another identifies their fixed spaces and preserves dimensions upon scalar transport.
Compare Berger's fixed-vector definition and the de Rham and semistable rings~\cite[I.2.3, II.2.3, II.3.3]{Berger2002}.

For crystalline periods the first model adjoins $x^n/n!$ for $x\in\ker\theta$, completes $p$-adically and localizes by the designated nontrivial Teichmüller differences.
One still needs comparison with inverting $p,t$ in the standard construction.
Its semistable ring is polynomial, with $N=-d/dX$, $\varphi(X)=pX$ and an additive Kummer logarithm term in the Galois action on $X$.
The second model uses divided-power approximants and subrings inside its fraction ring.
The comparison asserted in \leanname{Results.words} asks for simultaneous maps per~$\ell$ on tilts, kernels, filtrations and actions.
The invariant-space comparison uses those same maps for every $K,\rho$ satisfying \leanname{IsRep}, including finiteness of $K/\bbQ_\ell$ and multiplicativity and continuity on $G_K$.
The two maps used to compare Frobenius are not asserted to be inverse, and monodromy is compared to the negative derivation.
The classical comparison cannot be inferred from these admitted statements.

\leanname{Results.periodRings} itself asserts, for every~$p$, divided-power universal properties, action laws, fundamental exactness, invariant fields and regularity.
For each finite $K/\bbQ_p$, each rank and each function defining a representation on $G_K$, its clauses treat admissibility and coefficient change.
Fontaine Weil--Deligne data exist for that representation if and only if it is de Rham.
Any two such data admit one conjugacy intertwining their monodromy operators and their actions on every Galois element satisfying the specified Weil degree condition.
The filtered Hodge--Tate result assumes de Rham.
Weak admissibility and full faithfulness have a semistability premise.
These laws, along with potential semistability where required, go beyond the construction of the rings.

\leanname{Results.arithmetic_representations_de_rham} first fixes number fields $F,E$, a prime $\ell$, an embedding $j:E\hookrightarrow\overline{\bbQ}_\ell$ and a natural weight $w$.
For a continuous semisimple~$\rho$, a finite set $S$ of places and polynomials~$P_v$, it assumes unramifiedness off~$S$, geometric Frobenius polynomials $j(P_v)$ with integral coefficients and the weight bound as an equality at every embedding.
It concludes the global span test. We describe cofinite matching with an isobaric family in \S\ref{ssec:rec}.
This is a one-prime assertion with no compatible-system hypothesis.
Separate Fontaine--Mazur packages compare geometricity with algebraic isobaric matching, compatible companions for every prime and embedding, cofinite polynomial equality with a geometric representation, and pointwise factorization of every characteristic polynomial into those of irreducible factors with the specified arithmetic Tate twists.
Passing from the polynomial identities to an isomorphism with a direct sum requires a semisimple character argument.
One package is conditional on valid local data and adds charts and its trace criterion.
An adic dictionary completes the conjunction.
Over $\bbQ$, Taylor's formulation starts from an irreducible finitely ramified representation de Rham at~$\ell$ and predicts a cohomological origin~\cite[p.~454, Conj.~1.1]{Taylor2002}.

%%%%%%%%%%%%%%%%%%%%
\subsection{What is detected by a Frobenius test?}\label{ssec:purity}
%%%%%%%%%%%%%%%%%%%%
For an embedded $k\subseteq\overline{\bbQ}$, \leanname{IntermediateField.fixingSubgroupEquiv} identifies its fixing subgroup with the group of $k$-automorphisms of the same closure.
Passage to a separately chosen algebraic closure of~$k$ requires transport.
At a prime above~$v$, the decomposition group stabilizes the ideal and \leanname{Ideal.inertia} tests $\sigma x-x\in\mathfrak P$ on all integral~$x$, equivalently triviality on the residue quotient.
The operation also accepts arbitrary ideals, so for the unit ideal that congruence holds for every~$\sigma$.
Geometricity of a global matrix representation in the family model and the corresponding field model has the same three conditions.
Passing between them amounts to copying the fields for continuity, finite ramification (tested at primes above the base ideals), and the source de Rham predicate of \S\ref{ssec:periods}.
Semisimplicity asks for invariant complements.
A subquotient is an invariant subspace with a surjective intertwiner given there by an ambient linear map.
Restriction and passage to the kernel give the usual quotient.
Conversely extend the quotient map across a vector-space complement, since equivariance is required only on the subspace.

The predicate \leanname{Field.IsPure} is the weight test at one embedding at infinitely many places.
Fix $\iota:\overline{\bbQ}_\ell\simeq\bbC$ and $w\in\bbZ$.
At infinitely many~$v$, for every prime above~$v$ and every arithmetic Frobenius lift~$g$ there, every characteristic root~$\alpha$ of geometric Frobenius $\rho(g^{-1})$ must satisfy
\[
  |\iota(\alpha)|^2=q_v^w.
\]
The arithmeticity test takes a natural weight and a single coefficient number field.
At cofinitely many places it requires unramifiedness, a geometric Frobenius polynomial with algebraic-integer coefficients in that field, and the weight equality at every complex embedding.
Those conditions imply the displayed test after transport.
They are not fields of \leanname{IsPure}.
In rank zero the polynomial is~$1$ everywhere, so every weight passes.
The untwisted converse fails even in rank one in the classical geometric setting.
At $q\ne\ell$ the cyclotomic character on geometric Frobenius has polynomial $X-1/q$.
Its root has squared modulus $q^{-2}$, so the weight is $-2$, and its rational coefficient $-1/q$ is not an algebraic integer.
To apply this classical example to the source's global de Rham predicate, one needs the comparison with local de Rham periods discussed in \zcref{ssec:periods}.
For its specified geometric inputs the source instead asks for a twist by $\chi_\ell^{-m}$ with $m\ge0$ and natural weight $u=w+2m$ (lines~25622--25636).
With the convention $V(j)=V\otimes\chi_\ell^j$, the source twist is $V(-m)$.
Compare the cofinite, all-embedding purity formulation over $\bbQ$ in Taylor~\cite[pp.~453--456, Conjs.~1.1 and 1.3]{Taylor2002}.

The density-one integer trace condition in \leanname{IntegralRep} concerns the trace on the full representation space~$V$.
It asks for real $C,\theta$ such that the places where every arithmetic Frobenius lift has trace in~$\bbZ$ of absolute value at most $Cq_v^\theta$ have natural density one in prime-norm order.
This condition can fail for a representation preserving a lattice.
For example, $\chi_\ell^{-1}$ preserves $\bbZ_\ell$ but has trace $1/q$ at every rational prime $q\ne\ell$.
For each prime above~$v$ with inertia group~$I$ and each arithmetic Frobenius lift~$g$ there, the predicate for the selected polynomial specifies $\det(X-\rho(g)\mid V_I)$ on the inertia coinvariants $V_I = V / \langle ix - x \mid i\in I,\ x\in V\rangle$.
The separate \leanname{Basics.localPolynomial} field asserts existence and uniqueness at each finite place.
In the usual Galois realization, any two lifts have the same action on inertia coinvariants and transport between primes above $v$ conjugates that action, giving independence of the polynomial.
The Hasse--Weil true-factor clause specifies $\det(X-\rho(g^{-1})\mid V^I)$ on the inertia invariants for every such prime and lift.
On the dual representation, $(V^\vee)^I=(V_I)^\vee$ and $g^{-1}$ acts there by the transpose of the action of $g$ on $V_I$.
Thus the Hasse--Weil polynomial for the dual agrees with the polynomial specified on $V_I$.
For $V=\chi_\ell$ itself the eigenvalues at a good place are $q$ and $q^{-1}$.
The adic dictionary in the assertion indeed puts a dual on one side, and its third arithmetic predicate instead uses an auxiliary rational adic representation with bounded, Tate-scaled integral traces.

\leanname{Results.purity_and_riemann_hypothesis} gives an integral-representation package with pieces, purity, prime sums, zero counts, continuation, a functional equation with uniqueness and coefficient bounds.
A piece only tests which irreducible subquotients can occur.
Two trivial characters together qualify as a weight-zero piece for the single trivial character, although their dimension is larger.
The independent Hasse--Weil branch assumes continuity, cofinite unramifiedness, integral coefficient-field polynomials and weight $w\in\bbN$ at all embeddings.
Its polynomials $Q_v$ of geometric Frobenius on $V^I$, separate parameters $\beta$, archimedean data, conductor, pole multiplicity, sign and entire normalized function must satisfy the functional equation and the critical-line condition.
Only $v\nmid\ell$ use $Q_v$ in this product.
At the coefficient prime there is one aggregate factor $\prod_i(1-\beta_i\ell^{-s})^{-1}$ with $|\beta_i|\le1$ and at most $r[F:\bbQ]$ entries.
The datum need not divide this multiset among the places above $\ell$.
Equality to the $Q_v$ there would require a further statement.
For each valid local triple and geometric~$\rho$ passing the weight test at the chosen embedding at infinitely many places, a common family~$\psi$, factor datum and multiplicity must realize its $L$-function and Galois-side compatibility, and the dual must be geometric of weight $-w$.
Further independent conjuncts give the functional equation, companions, purity and the dictionary above.

%%%%%%%%%%%%%%%%%%%%
\subsection{Cohomology and weight--monodromy}\label{ssec:wm}
%%%%%%%%%%%%%%%%%%%%
The finite-coefficient cohomology groups here are Ext groups in module-valued sheaves on \leanname{AlgebraicGeometry.Scheme.smallEtaleTopology}, from the constant rank-one module to a constant coefficient sheaf.
The integral group at line~7493 consists of reduction-compatible families in the product of these groups, hence is their ordinary inverse limit by taking components and assembling a family.
Extending scalars from $\bbZ_\ell$ to $\bbQ_\ell$ gives the rational cohomology group.
The map on inverse limits falls back to zero unless the component maps commute with reduction.
The realization predicate requires a $\bbQ_\ell$-basis and literal equality of matrices after scalar extension.
Conjugating $\operatorname{diag}(1,-1)$ by a shear with entry outside $\bbQ_\ell$ can give a matrix with a nonrational off-diagonal entry, despite isomorphism over $\overline{\bbQ}_\ell$.
At the inspected revision \leanname{AlgebraicGeometry.Scheme.EllAdicCohomology} uses pro-étale cohomology of the sheaf of continuous $\bbZ_\ell$-valued functions, and \leanname{CategoryTheory.Sheaf.H} uses abelian sheaves.
Comparison needs the coefficient adjunction, comparison of sites at finite level, control of the possible $\varprojlim^1$ in the preceding degree, and compatibility with pullbacks, Galois actions and traces.
To see the limit obstruction, suppose the finite-level comparison gives a compatible tower $C_m$ of complexes computing the asserted cohomology and the target computes its derived inverse limit.
The comparison in degree $i$ then fits into
\[
  0\longrightarrow \varprojlim{}^1 H^{i-1}(C_m)\longrightarrow H^i(R\!\varprojlim C_m)
  \longrightarrow\varprojlim H^i(C_m)\longrightarrow0 .
\]
The last arrow takes a derived class to its compatible reductions. Vanishing of the first term, for instance under a Mittag--Leffler hypothesis on the preceding cohomology groups, makes it bijective. Comparing Galois actions and traces still requires naturality of the cycle and pullback maps.
A levelwise identification alone gives no inverse to that arrow.
These questions affect the cohomological assertions here and in \S\ref{ssec:satotate}.

\leanname{Results.weight_monodromy_theorem} concerns smooth proper $X$ of given relative dimension over a finite extension of $\bbQ_p$.
For each $i$ and $\ell\ne p$ it requires existence of a realization and local purity for each one.
At $\ell=p$ it requires de Rham, purity of the Weil--Deligne realization and potential semistability.
The statement chooses a subgroup of the fixing subgroup. Semistability there includes the local representation predicate, which requires the chosen subgroup to be open.
For each lift $\Phi$ of the positive residue degree $j$, local purity chooses a nilpotent $N$ with $N\rho(\Phi)=p^j\rho(\Phi)N$. The \hyperref[condition:9665]{inertia conditions} govern that same choice.
Let $V_{w+a}$ be the sum of all generalized eigenspaces of weight $w+a$, as tested by the eigenvalue moduli under every complex embedding.
These weight subspaces must span, and $N^a:V_{w+a}\to V_{w-a}$ must be bijective for every $a\ge0$.
For $\ell\ne p$ and genuine Weil weights this is the centered filtration identity of the weight--monodromy conjecture~\cite[\S2.4, Conj.~2.3]{Ito2003}.
A second weight-space predicate also requires algebraic integrality.
For example, $q^{-1}$ has absolute weight $-2$ but is not integral.
Whether integrality follows for the actual geometric inputs is a separate question.
The global branches concern geometric positive-rank representations irreducible or satisfying the stated agreement of root moduli at infinitely many places, and assert unique weight, common integral twists, automorphy and semisimplicity under further hypotheses.
They include arithmetic and cohomological variants at every place, with distinct procedures above and away from~$\ell$.

If $F$ represents geometric $q$-Frobenius and $NF=qFN$, then
\[
  (F-\alpha/q)N=q^{-1}N(F-\alpha).
\]
Thus $N$ sends the generalized $\alpha$-space into the generalized $\alpha/q$-space, lowering the weight by two when $|\iota\alpha|^2=q^w$. From $N\varphi=p\varphi N$ one obtains the $q=p^f$ relation for the $f$-fold Frobenius on the corresponding linearized space.
At $p=3$, $f=2$, the eigenvalue $9$ has weight two. Dividing it by $9$ gives weight zero, while dividing by $3$ gives weight one.
In the residue-action test a geometric generator has absolute exponent $f$, its square has exponent $2f$, and the corresponding bases are $q$ and $q^2$.
This computation leaves integrality of the new eigenvalues and the required isomorphisms of opposite graded pieces to be established.

%%%%%%%%%%%%%%%%%%%%
\subsection{Reciprocity in the two directions}\label{ssec:rec}
%%%%%%%%%%%%%%%%%%%%
The weak matching of \leanname{Model.Matching} compares one family of automorphic eigenvalue multisets to the characteristic roots of geometric Frobenius $\rho(g^{-1})$ at cofinitely many places, for every prime above each place and every arithmetic lift~$g$ there.
An extension and its semisimplification have the same characteristic polynomials because the matrices of the extension can be made block upper triangular.
No local monodromy or nonsplit extension class can be recovered merely by expanding this equality.

For example, on $G_{\bbQ}$ choose compatible $3^m$th roots $a_m$ of $2$ and compatible primitive $3^m$th roots $\zeta_m$ of unity. Define $\sigma(a_m)/a_m=\zeta_m^{c_m(\sigma)}$.
The inverse limit satisfies $c(\sigma\tau)=c(\sigma)+\chi_3(\sigma)c(\tau)$.
The two continuous representations
\[
  \begin{pmatrix}\chi_3&c\\0&1\end{pmatrix},
  \qquad \begin{pmatrix}\chi_3&0\\0&1\end{pmatrix}
\]
have the same characteristic polynomial on every element.
Both are unramified outside $2,3$, by simple-root lifting in the maximal unramified field.
At $2$ the roots of unity are unramified, whereas $a_1$ has valuation $1/3$. Some inertia element thus acts by a nonidentity unipotent in the first representation.
Their inertia-fixed dimensions there are one and two.
For a common bare parameter family take $N=0$, $r_v(w)=\operatorname{diag}(q_v^{\deg w},1)$ and trivial archimedean actions.
The good geometric eigenvalues for both are $q_v^{-1},1$.
The example concerns weak matching before an isobaric or geometric realization is imposed.

For two continuous representations over the same algebraically closed $\ell$-adic field, unramified cofinitely, Frobenius density upgrades cofinite polynomial equality to equality of traces on the group. Use continuity before any field identification with $\bbC$.
On the semisimplifications the image algebra is split semisimple.
The trace of the central idempotent for each simple factor is its module dimension times its multiplicity.
Each such idempotent is a linear combination of group images.
Thus under these classical density and characteristic-zero algebra hypotheses the semisimplifications are isomorphic.
If both original representations are semisimple the isomorphism identifies them.

In \leanname{Results.galois_to_automorphic} all five assertions share the same hypothesis of a valid triple over a number field.
Algebraicity of a family is the condition $u+l/2\in\bbZ$ on each nonzero archimedean weight space indexed by $(l,u)$.
Every geometric~$\rho$ gives an algebraic isobaric $\psi$ such that a further isobaric $\psi'$ matches~$\rho$ exactly when $\psi'\simeq\psi$.
Irreducibility implies existence of a weight in the test at the specified embedding at infinitely many places.
Semisimplicity is unnecessary for this weak existence statement.
For matching geometric pairs the other clauses give local Weil--Deligne traces, isomorphism with the additional global semisimplicity hypothesis, Frobenius semisimplification and weights when pure, Hodge--Tate data, signs, ramification, constituent filtrations, ranks of monodromy powers and fixed vectors.
The pure-representation package recurs here.
The cohomological clause requires existence of twists and geometricity and purity of weight $i+2m$ for each subquotient of each indicated twist of smooth projective cohomology.
Here the subquotient passes the weight test at each specified embedding, with the set of infinitely many places allowed to depend on the embedding.
The twist uses $\chi_\ell^{-m}$.
Geometric Frobenius acts on it by $q_v^m$, giving precisely the displayed weight shift.

\leanname{Results.automorphic_to_galois} quantifies, in its first clause, over a valid triple, a number field, every prime, rank and coefficient isomorphism~$\iota$.
It asserts a correspondence in both directions between algebraic isobaric families and geometric semisimple~$\rho$, conjugacy uniqueness of semisimple matches, family uniqueness, the cusp/irreducible equivalence and comparison across field models.
Its cuspidal-to-Galois direction resembles the conjecture for integral infinitesimal character over~$\bbQ$ in Taylor~\cite[\S3, Conj.~3.3]{Taylor2002}.
Independent clauses give full local Weil--Deligne compatibility for matching geometric semisimple representations across coefficient primes, Frobenius semisimplicity, rationality and coefficient models, including a finite totally real or CM trace field, and conjugation by automorphisms of~$\bbC$.
For matching irreducible geometric positive-rank cuspidal pairs the Iwahori criterion uses unipotent inertia away from~$\ell$ and semistability above~$\ell$.
The spherical criterion uses trivial inertia away from~$\ell$ and crystallinity above~$\ell$, with polynomial comparisons where the prescribed fixed vectors exist.
One multiset is chosen after the upstairs prime away from $\ell$, and one multiset per place above $\ell$ works for all the Fontaine pairs and degree-$-1$ lifts. The \hyperref[condition:31978]{global de Rham criterion} separately requires an attached pair at every finite place.
Requiring every such local restriction to be crystalline would remove the fixed-vector test.

%%%%%%%%%%%%%%%%%%%%
\subsection{Sato--Tate and lifts}\label{ssec:satotate}
%%%%%%%%%%%%%%%%%%%%
For the completed functions of \S\ref{ssec:rh}, a real exponent shifts the line allowed for zeros.
The declaration \leanname{Results.riemann_hypothesis_automorphic_and_sato_tate} treats lifts by holomorphic representations of the specified $L$-groups, their existence, local matching, pole orders in both factor models and a formulation for global Weil groups.
For lift exponents $y_j$ the mixed conclusion permits zeros on the union of the lines $\Re s=1/2-y_j$.
The single-exponent statement assumes scalar central action, and zero exponents give the ordinary critical line.
Local Langlands data occur as an outer premise for \leanname{Gb.GrandRiemann} and in the definition of \leanname{Gr.Result}, among other specific clauses.
For an embedded field~$k$, the assertion on twists comes before the quantifier over a global datum~$D$.
The laws on systems, groups, cohomology, cases and conjugation then share the same hypothesis on~$D$ (\S\ref{ssec:lg}).

The separate \leanname{Field.SatoTate} conjunct fixes a valid local triple and an arbitrary number field.
The full collection supplies such a triple through \leanname{Results.words}, and one can then specialize this conjunct even for the Galois law whose formula does not use the correspondence.
Under those hypotheses, each geometric representation must satisfy the Galois equidistribution law, and each specified degree-$i$ cohomological realization must satisfy that law and have weight~$i$.
Here the weight condition requires, at cofinitely many places, unramifiedness and a geometric Frobenius polynomial over~$\bbZ$ all of whose complex roots have modulus~$q_v^{i/2}$.
For each algebraic isobaric parameter, allowing real exponents, it supplies one closed $K\subset U(r)$ and representatives $x_v\in K$ whose eigenvalues cofinitely are the normalized $\alpha/|\alpha|$ of matching parameters.
For every continuous class function $f$ the prime-norm average of $f(x_v)$ over $q_v\le X$ tends to its Haar-probability integral.
On the Galois side, take the Zariski closure of $(\rho(g),\chi_\ell(g))$ and its fiber over cyclotomic coordinate~$1$.
The law requires existence and conjugacy of maximal compact subgroups in the stipulated model and representatives for each, with geometric Frobenius matching at unramified places away from~$\ell$.
The representatives match the unitary parts $\alpha/|\alpha|$ of the geometric roots. Substitution of $q_v^{-w/2}\alpha$ requires the modulus relation at those places.
For $\chi_\ell^{-1}$ the raw good geometric eigenvalue is $q_v$ and its phase is one.
A continuous surjective group homomorphism $p:K\to H$ of compact groups transports this equidistribution law. For each continuous class function $f$ on $H$, the pullback $f\circ p$ is a continuous class function on $K$. Surjectivity and left invariance make the pushforward of Haar probability left invariant on $H$, hence equal to Haar probability. Projection of $\{1,-1\}$ to the trivial group illustrates the converse obstruction.
The constant sequence at $1$ has the image law, but its average on the sign character is one while the Haar integral is zero.
In Serre's construction for smooth projective cohomology over $\bbQ$, one adjoins $H^2(\mathbb P^1)=\bbQ_\ell(-1)$, takes the kernel of the norm in the joint algebraic monodromy group, and uses its maximal compact with Haar probability.
Serre normalizes geometric Frobenius by $p^{-w/2}$ in weight $w$.
The added Tate coordinate is inverse cyclotomic, with value $p$ where the cyclotomic coordinate above has value $p^{-1}$.
Inverting this coordinate preserves the fiber above $1$.
The norm-ordered averaging and class functions therefore have a precise precedent, while identification of the source's group for all its designated geometric and isobaric inputs still requires a comparison~\cite[pp.~109--110, 114--115 and 145--146]{Serre2014}.

Three clauses apply these comparisons to cohomology.
Under one embedded field $k$ and one valid global datum $D$, the joint assertion chooses a Weil system for each eligible variety.
In each degree it gives a normalized family and relates every parameter of it to each cohomological realization.
In the final arbitrary-field block one valid local triple governs three conclusions.
The first gives the Galois law for geometric representations, and the law and weight for each actual cohomological realization.
The second requires a global datum, field choices and twist assertions.
For every valid global datum and chart it gives a common Weil system and a degreewise unitary family.
Each parameter of that family must give both the prescribed part and the governing law on every eligible realization.
The third compares two valid data with their charts on the same family or finite family of families.
It requires agreement of laws and cofinite Frobenii, alignment, and conjugacy under the further rigidity hypotheses.
Their precise scopes are recorded in \S\ref{stmt:11}.

%%%%%%%%%%%%%%%%%%%%
The \hyperref[clause:11.15]{joint distribution laws} give both the unconditional logarithmic mean and the multiset of exponents in the prime sum. Untwistedness enters the separate equivalence governing natural equidistribution. The \hyperref[clause:11.12]{rigidity test} specifies when the cyclic comparisons can be made with a single conjugating matrix over all components, as in \hyperref[clause:11.13]{the compact-group comparison}.

\subsection{Finite image and abelian varieties}\label{ssec:artin}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.artin_type_implies_artin} includes a correspondence with unramified factors, roots of unity, holomorphy and critical-line assertions and a rank-two clause.
Its Artin predicate requires matrices already unitary and trivial on a finite-index fixing subgroup.
A continuous finite-image representation has such a subgroup and can be conjugated into the unitary group by averaging an inner product.
Under a valid local triple, fix a unitary isobaric sum and an Artin-type family for it.
One exponent $M>0$ works in two tests.
Every eigenvalue in each realized Satake multiset is killed by $M$.
At each place there also exists a multiset giving the inverse factor for all auxiliary data and all $s$, whose entries are killed by $M$.
Its cardinality need not equal the rank.
Take $r(w)=\operatorname{diag}(1,q^{-\deg w})$, $N=E_{12}$.
The whole geometric spectrum is $\{1,q\}$, while $(\ker N)^I$ is the first line and the inverse factor is $1-T$.
A ramified Euler factor thus tests less than the full Frobenius spectrum.
For matching geometric semisimple~$\tau$ and isobaric~$\psi$, the clause equates the exponent-zero and archimedean Artin condition with complex Galois realization, finite image and zero Hodge--Tate multisets in the sense that all weights are zero.
There are also coefficient-transport and Sen-theory statements.
Abstract field isomorphisms $\overline{\bbQ}_\ell\simeq\bbC$ preserve matrices and can change continuity.
Finite continuous quotients avoid this problem.
The clause \leanname{WeightZeroImpliesFiniteImage} assumes continuity, finite ramification and finite inertia above~$\ell$.
It contains no independent weight, de Rham or semisimplicity hypothesis.

\leanname{Results.weights_zero_one_iff_abelian_varieties} includes an equivalence over every number field between semisimple representations with cofinite integral arithmetic-Frobenius polynomials over one number field, all roots of absolute value $q_v^{1/2}$ at every embedding, and direct sums of constituents associated to simple abelian varieties and embeddings of their centers.
It requires existence and uniqueness up to permutation and isogeny.
The variety data give a proper geometrically integral group scheme.
The usual abelian variety interpretation invokes characteristic-zero smoothness and the commutativity and projectivity of proper connected group varieties.
The Tate-module model uses an equivariant surjection to the $\ell$-power torsion with full-lattice kernel.
For $H^1$ the matrices are dual to the Tate-module matrices.
The declared facts about endomorphism lattices, semisimplicity and centralizers are assertions.
The automorphic correspondence includes rank, index, trace field and Hodge and real data, cuspidals modulo cofinite matching with infinite parameters $\pm1/2$, examples of central exponent $-1/2$, reduction tests and all-place factors.
The family predicate uses $u+l/2\in\{0,-1\}$ in its convention.
For a geometric irreducible with just the restriction on Hodge--Tate weights, one conjunct allows the representation to have finite image, to have finite image after multiplication by $\chi_\ell$, or to be dual to an abelian constituent.
The stronger pure weight-one hypothesis belongs to the cohomological formulation comparing $H^1$ of simple abelian and smooth projective varieties.

%%%%%%%%%%%%%%%%%%%%
\subsection{Hasse--Weil for schemes and projectors}\label{ssec:hw}
%%%%%%%%%%%%%%%%%%%%
In \leanname{Results.hasse_weil_smooth_proper}, one branch assumes local Langlands data and a smooth projective presentation, namely smoothness of a specified relative dimension and a closed immersion into a projective space, with no geometric integrality condition.
It first chooses all the Betti numbers $b_i$ and integral polynomials $P_{iv}$, then for each $i$ a rank-$b_i$ automorphic family, factor data and pole multiplicity.
The same $b_i,P_{iv}$ are chosen for all coefficient primes.
The direct characteristic-polynomial test on a realization at $\ell$ uses good places $v\nmid\ell$.
Separately, at every $v$ the Euler-factor clause gives a polynomial and requires it to equal $P_{iv}$ when reduction is good.
It requires good reduction cofinitely, vanishing for $i>2\dim X$, good-place weights $q_v^{i/2}$, reciprocal duality, alternating traces counting points over finite extensions, all-place local factors, Hodge comparisons and a completed function with sign $\pm1$, symmetry $s\leftrightarrow i+1-s$ and zero line $\Re s=(i+1)/2$.
Other conjuncts treat all smooth proper morphisms via \leanname{AlgebraicGeometry.IsProper}, without a projective presentation in the hypothesis.
Projective implies proper by a theorem.
There are additionally endomorphisms and correspondences, idempotent images after twisting, homological realizations, tensor products, Künneth and duality formulas, traces, finite-type compactifications and isotypic parts.
For example, fix a projective variety, a finite combination of correspondences, a degree $i$ and a twist $m$.
In \hyperref[clause:17.02]{the complete-motives assertion}, idempotence on degree $i$ at one coefficient prime and embedding suffices.
One automorphic motive must then realize the twisted images for all coefficient places.
This is a different quantifier from preservation of a chosen presentation under change of base in \hyperref[clause:17.09]{the final base-change assertion}.
The last base-change assertion ranges over every intermediate field of $\overline{\bbQ}/\bbQ$, including infinite-degree ones.
Neither the common choices across primes nor these geometric constructions follow from the usual continuation and functional equation alone.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Covers, spectral models, curves and connections}\label{sec:other}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

%%%%%%%%%%%%%%%%%%%%
\subsection{Forms as covers}\label{ssec:cover}
%%%%%%%%%%%%%%%%%%%%
In these assertions the word \emph{cover} refers to an action of a metric group on a system of subgroups.
A \leanname{GaussianFoundations.Lin} structure consists of an additive group $M$ with distinguished subgroups of its finite powers, including the whole power, closed under intersections and images and inverse images by integer matrices.
A world adds real ranks, completeness, site permutations, tensors, degrees and slope conditions.
A \leanname{SubField} is a class of distinguished subgroups closed under the stated operations, closed in rank topology and invariant under site permutations.
To recover an ordinary scalar field one would have to reconstruct field operations from this data.

A flow is a group $Z$ with a proper bi-invariant metric, a $1$-Lipschitz additive real coordinate $a$, compact kernel $C$ and a central isometric homomorphic section $s$ of $a$.
The maps $(c,t)\mapsto c\,s(t)$ and $z\mapsto(s(-a(z))z,a(z))$ are inverse topological group isomorphisms between $C\times\bbR$ and $Z$.
This splitting leaves the specified metric as additional data.
The \leanname{Lie} condition asks for a neighborhood of the identity containing no nontrivial subgroup.
A flow with compact factor $\prod_{j\ge1}\bbZ/2$ in its usual compact metric has nontrivial tail subgroups in every such neighborhood.

A theta datum includes a nonconstant uniformly continuous family $A(t)$ of distinguished unary subgroups with height and prime-translation conditions.
Its generated class includes both the neutral constants and the members of this family.
A cover enlarges its generated subgroup class and equips that enlargement with a right action by partial embeddings, continuous on each orbit.
The action translates $A(t)$ to $A(t+a(z))$, fixes neutral members and is faithful on $C$.
Every member fixed by all of $C$ must belong to the subgroup class generated by the theta family.
Absoluteness further requires a Galois closure in this system of classes, with its prescribed fixed class and maximality after ambient embeddings.

Take a number field~$K$, $n\ge1$, and an eigenform in the source sense, consisting of a bounded continuous, left $\GL{n}(K)$-invariant nonzero cuspidal function, a finite set~$S$, and an ordered list of parameters at each finite place, with hyperspecial invariance and the Hecke eigenrelations required outside~$S$.
The structure by itself imposes no archimedean smoothness or compact-finiteness.
\leanname{Results.cusp_forms_are_covers} first quantifies over every specified ambient arithmetic and flow model, equipped in the prescribed sense, and every absolute cover there.
There must be a label for~$K$, and for each label a continuous irreducible unitary rank-$n$ representation of the corresponding open subgroup.
The label specifies an open subgroup of index $[K:\bbQ]$, a continuous homomorphism into $C_K/U_K(1)$ and a cycle condition in this quotient. Here $U_K(1)$ is the image in the idèle class group of the finite integral units with infinite component one.
Frobenius is tested by powers of the model's flow with the prescribed prime class in $C_K/U_K(1)$.
The matrix targets here use Mathlib’s \leanname{Matrix.unitaryGroup}, with eigenvalues counted by characteristic-polynomial multiplicity.
Cofinitely there exists a labeled Frobenius and every such element has precisely the prescribed characteristic roots.
The second conjunct includes \leanname{OneGroup}, which supplies a large equipped world, a theta datum, a flow, an absolute cover and a real Weil homomorphism together.
Use this witness in the universal first conjunct.
For every input field and eigenform there is then a label and, for each label, a matching irreducible representation.
At its cofinite set of places the labeled Frobenius actually exists and acts unitarily, so all the assigned roots have modulus one.
The cofinite set can depend on the form and label.
The assertion gives no restriction at the arbitrary exceptional parameters in~$S$.
Recovering an étale or classical global group would require an identification of these models, labels and Frobenii.

The second conjunct asserts group and Weil--Deligne identifications, eigenforms of every positive rank, and their matching to singleton cusp data.
For a Langlands datum $D$ satisfying its laws and an identified flow satisfying the specified all-place compatibility (\leanname{Everywhere}), one family of embeddings into $\overline{\bbQ}_p$ realizing the designated primes of $D$ must work for all labels and charts.
The conjugating element may depend on the chart, and the parameter comparison uses inverse transpose.
The third gives cuspidals of every positive rank and every prescribed real central exponent, uniqueness up to conjugation for matching semisimple representations under its cover hypotheses, the converse for irreducibles, and the unitarizability criterion.

%%%%%%%%%%%%%%%%%%%%
\subsection{Weak automorphy and Frobenius labels}\label{ssec:represents}
%%%%%%%%%%%%%%%%%%%%
In \leanname{Results.cusp_forms_equiv_irreducible_representations} (\S\ref{ssec:lg}), a conjunct in each positive rank identifies each eigenform with the unique cuspidal representation having unitary central action and realizing its spherical Satake multisets at cofinitely many places.
In reverse it gives some matching eigenform for each such cuspidal representation. Enlarge the finite exceptional set of an existing eigenform by one place and change its tuple there.
The function and all remaining good-place tests still satisfy the definition. Hence cofinite matching does not determine the input eigenform record uniquely. Weakly automorphic systems are characterized by sums of such families at cofinitely many places.
In \leanname{IsWeaklyAutomorphic}, the roots of every constituent already have modulus one off a finite set.
The rank-one idèle norm, with Satake system $\{q_v\}$ or $\{q_v^{-1}\}$ according to reciprocity, is automorphic and fails this condition.
For every number field and every large equipped world with theta datum, the source asserts that each Satake system is weakly automorphic if and only if it satisfies \leanname{Represents}.
For this latter predicate some flow, cover, label, dimension and unitary representation suffice.
At cofinitely many places, every element satisfying the label's Frobenius predicate must have the required roots.
Here there is no existential Frobenius conjunct.
For a fixed label, the full asserted equivalence nevertheless implies cofinite existence of such elements in every large equipped world with its chosen theta datum.
Indeed the trivial one-dimensional representation of the label's group represents the constant multiset $\{1\}$. Replace $\{1\}$ by $\{2\}$ precisely at the places where no labeled Frobenius exists.
The same label and representation still pass the defining test.
The equivalence makes the modified system weakly automorphic, so all its entries have modulus one outside a finite set.
Every place at which the multiset was changed belongs to that finite set.
This argument uses the equivalence for arbitrary systems of multisets.

%%%%%%%%%%%%%%%%%%%%
\subsection{Points and zeros}\label{ssec:points}
%%%%%%%%%%%%%%%%%%%%
In \leanname{Results.points_are_zeros_definition} the initial ground field is algebraically closed, has $2\ne0$ and carries a specified square root of $-1$.
The input curve $y^2=x^3-x$ uses Mathlib's Weierstrass points, including infinity.
To a finite point one attaches the line of $(1,x,x^2,y)$ and at infinity that of $(0,0,1,0)$.
A new object called a point is a rule sending families of subspaces on this curve to distinguished additive subgroups in powers of the given module.
It preserves specified units, products, linear images and kernels and sends nonbundles to zero.
The rationality condition constrains the pullbacks and the coordinate line.
No evaluation bijection with rational points of an elliptic curve over a number field is given.

The forward assertion gives scalar data assuming largeness, existence of a theta datum and some $x$ with $2x\ne0$.
For each ground field, qualified world of distinguished subgroups, sheaves, places, scalars, theta family, flow satisfying the no-small-subgroups condition, and internal cover with its flow action on the subgroup class, it requires coordinate, copy and translation laws and unique sums for rational points with independent coordinate lines.
It also requires convergence of heights under doubling and existence of a Hilbert realization.
Every such realization has density, duality and multiplicity bounds.
The flow has a central real section and a coordinate $a(z)$.
It acts by linear isometries in reverse multiplication order.
For each qualifying irreducible unitary representation of the compact kernel and real frequency~$t$, the order predicate chooses one Frobenius sequence, a cutoff, exponent and function with matching incomplete Euler product and specified order at $1/2-it$.
Its function predicate already requires its right-half-plane zeros to have real part $1/2$.
A separate multiplicity bound compares the dimension of a weighted eigenspace with the natural analytic order of \leanname{completedRiemannZeta}.
The point approximation uses a sequence indexed by the natural numbers. For each prescribed finite tuple of Hilbert vectors, point classes converge coordinatewise to those vectors and naive heights to their squared norms; at each stage the point lines satisfy the site and pairwise independence conditions of \hyperref[clause:25.04]{the fourth clause}. The bundle presentation is a separate existential assertion. Further clauses govern cup forms and duality.

The reverse statement assumes characteristic zero and the existence of flags of the prescribed ranks, distortions and Gaussian gaps at all sufficiently large levels for one fixed positive constant (the predicate \leanname{Hard}).
It gives equality of multiplicities and the conjugate-linear isometry squaring to $-1$.
The third conjunct supplies a single large world with sheaves, places, characteristic-zero scalars, a theta datum, a flow satisfying the no-small-subgroups condition and a cover whose field class equals the field class of the theta datum.
It supplies the required flags in this same world. Apply the forward assertion to choose a Hilbert realization there and the reverse assertion to that very realization.
For a generating eigenvector $v$ in it the equation is
\[
  e^{a(z)/2}U_zv=e^{s a(z)}v .
\]
At the real section of $1$, taking norms gives $e^{1/2}\lVert v\rVert=e^{\Re s}\lVert v\rVert$.
Thus off the critical line the eigenspace has dimension zero, and equality forces the natural analytic order of the completed zeta function to vanish there.
For an analytic non-identically-zero germ this excludes an ordinary zero.
The forward inequality alone leaves its order unrestricted when that dimension is zero.
The final conjunct requires presentations of the bundles and one countable set of sites and one permutation working simultaneously for approximation of every finite tuple of Hilbert vectors.
A zero-location statement alone provides none of these Hilbert, point or presentation witnesses.

%%%%%%%%%%%%%%%%%%%%
\subsection{Shtukas and Frobenius scaling}\label{ssec:shtuka}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.shtukas_definition} first requires existence of indexed noise realizations, a base with two worlds, theta, flow, curve, packets and Galois comparisons, a conull measurable set of sites, and one heighted system of flags realized there.
This base contains a theta datum in the first world and an extension whose internal cover carries a flow action on an enlarged subgroup class.
The base also contains a realization of that cover in the second world.
It has its own existential witnesses, independent of those supplied in \S\ref{ssec:cover} and \S\ref{ssec:points}.
This same system must satisfy the reduction and Frobenius scaling law, the representation-to-shtuka assertion, an integral Lang assertion and positivity for every designated motive.
The scaling law compares reductions at $ps$ and $s$ with inverse Frobenius translation under good-prime, disjoint-support, level and zero-height conditions.
For a qualifying prime $p\ge5$ outside the level set, those hypotheses must be available at each iteration.
Applying the law twice on that domain identifies the reduction at $p^2s$ with twice inverse Frobenius translation of the reduction at $s$.
This is an identity of reduced flags in one fibre.
For a nonzero finite-dimensional continuous semisimple $\bbQ_\ell$-representation of $G_K$ over a number field, assume cofinite unramifiedness, compatible integral scalar action and the following trace bound.
At cofinitely many~$v$, every arithmetic Frobenius lift must have trace in~$\bbZ$ on the whole $\bbQ_\ell$-space, of absolute value at most $Cq_v^\theta$ for the given real $C,\theta$ with $\theta\ge0$.
The output includes one integral trace map and one family of boxes indexed by a real scale.
They must work for every index equipped with an ultrafilter and a real gauge at least one tending to infinity along that ultrafilter, and for every positive scale function on it.
They meet lattice, uniqueness, short-vector, Frobenius-boundedness and trace-duality conditions.
The integral Lang assertion gives a natural $k$, elements $x_1,\ldots,x_k$ indexed along the ultrafilter and real bounds $\tau_1,\ldots,\tau_k$.
This same family spans at every threshold $T$ in the fibre at scale zero. Besides smallness of the traces and goodness of the places, one assumes stability of every partial reduction at sufficiently large modulus sizes when $1\le s_i\le p_i$ eventually.
Its hypotheses include eventual surjectivity of the indicated maps, eventual centralization of their kernels by Frobenius, and a finite free factorization of the indexed maps.
For boxes on $M$ and maps $g_i:M\to M'$, choose one finite free $R$-module $P$ with boxes and a family $f_i:M\to P$ with one common bound.
There must be maps $u_i:M'\to P$ for which $f_i-u_i g_i$ is null and maps $v_i:P\to M'$ and integers $m_i$ of the stipulated common size for which $m_i g_i-v_i f_i$ is null.
For every modulus, nullity requires divisibility by the corresponding power of the distinguished squarefree integer $L>1$ eventually along the ultrafilter.
Positivity is eventual nonnegativity for a specified $2$-adic algebra, trace and anti-involution.

Independently, for \emph{every} base, the second conjunct copies the type asserting the specification of the selected crossing measures~$\kappa$ on its curve, and asserts nontriviality of its thin filter.
It requires measurability, zero mass at the identity, finite mass on compact subsets away from the identity, s-finiteness and almost-everywhere local convolution and thin-limit identities.
Nontriviality means finite collections of the positive-thickness diagonal-profile tests can be met together.
The choice of~$\kappa$ itself does not prove this specification.

In Lafforgue's function-field setting, let $X$ be a smooth projective geometrically irreducible curve over $\bbF_q$, with function field $F$, and $G$ a split connected reductive group over $F$.
Fix a finite set of legs $I$ and an irreducible $\bbQ_\ell$-linear representation $W=\boxtimes_{i\in I}W_i$ of $\widehat G^I$, with each $W_i$ irreducible.
Write $\mu_i$ for the dominant coweight of $G$ corresponding to its highest weight.
For an $\bbF_q$-scheme $S$, put $X_S=X\times_{\bbF_q} S$ and $\tau=1_X\times\operatorname{Frob}_S$.
The data comprise legs $x_i:S\to X$, a $G$-bundle $E$ on $X_S$ and an isomorphism from $E$ to $\tau^* E$ off the leg graphs.
On the disjoint-leg locus the relative position is read at each leg and bounded by $\mu_i$~\cite[\S7, pp.~12--13, (7.1)]{Lafforgue2018}.
For an ordered partition $(I_1,\ldots,I_k)$ the legs lie outside the level subscheme $N$.
The iterated reduced stack uses bundles $E_0,\ldots,E_k$ with $E_k=\tau^*E_0$.
At step $j$ the modification identifies $E_{j-1}$ and $E_j$ off the graphs indexed by $I_j$, with relative position at $x_i$ bounded by $\mu_i$ for $i\in I_j$.
The one-block partition gives the original stack~\cite[\S7, p.~14, Def.~7.3]{Lafforgue2018}.

Even a single flagged fibre cannot determine a bundle.
On $\bbP^1/\bbF_p$ with base $\operatorname{Spec}\bbF_p$, one rational leg and bound zero, $\mathcal O$ and $\mathcal O(1)$ both have the identity base-Frobenius identification and trivial modification, with isomorphic one-dimensional flagged fibres but degrees zero and one.
Conversely a construction from classical shtukas would have to recover the real-indexed boxes, compatible reductions and common positivity and trace witnesses.
For the asserted boxes one still needs to extract these legs, the bundle, modifications and Frobenius isomorphism and recover the flags and morphisms in the reverse direction.
No such identification follows from the scaling formula.

%%%%%%%%%%%%%%%%%%%%
\subsection{Sections of curves and towers of groups}\label{ssec:sections}
%%%%%%%%%%%%%%%%%%%%
We now use finite étale covers of schemes.
The first clause of \leanname{Results.section_conjecture_theorem} specifies a point-to-section correspondence over every number field~$K$.
For a smooth proper geometrically connected curve~$X/K$ of genus at least two, it identifies $X(K)$ with the conjugacy classes of continuous sections of
\[
  1\longrightarrow\pi_1(X_{\overline K})\longrightarrow
  \pi_1(X)\longrightarrow G_K\longrightarrow1
\]
under the geometric kernel.
It also asserts existence of a curve in this domain over each~$K$.
The genus is the rank of compatible Kähler one-forms over affine opens, hence $\dim_K H^0(X,\Omega^1)$ by gluing.
The rational and geometric points are maps from the corresponding spectra over the base.
A cover is a morphism satisfying Mathlib's \leanname{AlgebraicGeometry.IsFinite} and \leanname{AlgebraicGeometry.Etale}.
Its fiber consists of lifts of the geometric point, identified in both directions with the geometric points of its base-changed fiber.
Natural automorphisms of this functor give the usual fiber-functor group.
After bundling the finite fibers, its pointwise topology agrees with that on automorphisms of \leanname{CategoryTheory.PreGaloisCategory.FiberFunctor}, since the value of a permutation on a finite set is fixed by finitely many evaluation conditions.
The relation specifying the image in $G_K$ tests maps of covers into spectra of finite extensions $L/K$.
They factor over constant covers $X\times_K L$.
Conversely these covers and their second projections are tests.
Thus the relation prescribes precisely the usual action on constant fibers.
Identification of its kernel uses the étale homotopy exact sequence.
Let $F_x$ be the fibre functor based at a rational point $x$, and $F_\xi$ the functor at the chosen geometric basepoint. For a section $s$ to represent $x$, there must be a path $b:F_x\simeq F_\xi$ above the identity on constant covers such that, for every $\sigma\in G_K$, every cover $Y$ and every $y\in F_x(Y)$,
\begin{gather*}
  s(\sigma)_Y(b_Y y)=b_Y\bigl(x.\mathrm{act}(\sigma)y\bigr)\tx{.}
\end{gather*}
Here $x.\mathrm{act}(\sigma)$ precomposes a geometric lift with $\operatorname{Spec}(\sigma)$. This componentwise equality is precisely $s(\sigma)=b s_x(\sigma)b^{-1}$, since automorphisms of the fibre functor agree exactly when they agree on all fibres. Conversely that conjugacy gives the displayed equality on each $Y,y$. Changing the path above the identity conjugates $s$ by an element of the geometric kernel.
Under these identifications the asserted bijection gives the formulation of Stix~\cite[\S1, Conj.~1 and (1.1)--(1.2)]{Stix2008}.

The open version assumes $2<2g+\#(X\setminus U)(\overline K)$.
It associates each section to a rational closed point and a decomposition subgroup, identifies interior classes with $U(K)$, separates them from cuspidal sections, and requires a section at every rational cusp.
The birational statement has no genus bound.
For each embedding of algebraic closures and each section it requires a rational center and a uniquely characterized valuation ring whose decomposition group contains the section image.
Every rational point must have such a section and valuation.
Uniqueness of the section over a given point is a different condition.

The remainder of this single declaration contains several independent proposals.
A profinite extension of $G_K$ with marked cusp groups is tested by the universal property of a profinite surface presentation of type $(g,n)$.
For a hyperbolic marked extension the source equates realization by a curve, local realization at a set of places of natural density one in prime-norm order with its finite-ramification condition, specified Hodge--Tate conditions, Weil-number layers and automorphic layers.
Each open level has its own field and layer witnesses, and the required forms at a geometric level must work for all primes and all specified identifications.
Further clauses treat covers, Jacobians, local and nodal realizations, geometric and nongeometric examples, and entireness or absence of a pole at two.
For each hyperbolic marked extension and prime the noncommutative $L$-object clause chooses a unit character and an element unique for each order of the places and each assigned function to $G_K$, with an evaluation formula under its Frobenius assumption and polynomial specializations in degrees zero through two.
Identifying the unit character with the cyclotomic character requires curve realization.

The proposed curve $L$-group uses outer automorphisms of a profinite surface group constrained by the thrice-punctured sphere.
There are arithmetic-action, parameter and spectral multiplicity-one assertions.
The Ihara assertion requires a surjective topological isomorphism from $G_{\bbQ}$ to the specified group of outer classes satisfying two-cycle, hexagon, pentagon and generator equations.
An injection does not supply this conclusion.
Identifying the exact equations and image with a literature version of the Grothendieck--Teichmüller group remains open here.

For $p$ prime and $g\ge2$, the closed pro-$p$ clauses concern the geometric maximal pro-$p$ quotient in an arithmetic extension.
Geometricity tests cofinite unramifiedness and local curve realization at every place over~$p$.
The source asserts the two directions of the curve criterion and asks separately for a geometric extension and an everywhere unramified nongeometric one.
There are analogous punctured claims with marked cusps.
Taking a maximal pro-$p$ quotient can already lose a nontrivial kernel: a cyclic group of prime order different from $p$ has trivial maximal pro-$p$ quotient. Realizing a quotient therefore does not reconstruct the given marked extension by itself.
The towers use successive closed derived subgroups of a pro-$p$ surface group and lifts over the previous levels.
Metabelian and higher lifting have hypotheses including $p\ge4g-1$, and higher lifting has $k\ge2$.
Other clauses specify inverse limits, outer actions, characters and eigenforms, exact matches, integrality and de Rham tests, examples in which the similitude image contains the full symplectic group, asymmetric towers and removal of twists.
The asymmetry construction may first enlarge the number field.
The final claims include Weil and automorphic detection and, with the required identifications fixed, uniqueness of an identification-preserving curve isomorphism.
None of these tower criteria is contained in the proper rational-point bijection.

%%%%%%%%%%%%%%%%%%%%
\subsection{The curvature conditions}\label{ssec:pcurv}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.p_curvature_theorem} includes geometric, differential Galois, function-field, line and integral formulations.
Take a locally free sheaf of finite type with integrable connection on a smooth integral variety over a characteristic-zero field~$k$.
The geometric criterion chooses a common finitely generated coefficient ring $R\subset k$, a smooth model algebra $B$ on one nonempty affine, and a basis for its curvature test.
Every $k$-derivation preserving $B$ must have connection matrix over~$B$.
Eventually for rational primes $p$, for each pair of such derivations $D,D'$ with $D^p b\equiv D'b\pmod {pB}$ for all $b\in B$, it tests the matrix of $\nabla_D^p-\nabla_{D'}$ modulo~$pB$.
For target zero this is the usual $p$-curvature on these lifted derivations.
The left side is the existence of a nonempty affine open and some basis passing the vanishing test. This is equivalent to existence of a finite étale surjection with a horizontal trivialization, tested on every compatible pair of derivations.
For a smooth connected complex variety, Katz's formulation predicts finite étale horizontal trivialization from vanishing of the reduced $p$-curvature for all local derivations on the model over $R/pR$, for every sufficiently large prime $p$~\cite[X, Conj.~10.1]{Katz1982}.
Comparing this test with lifted derivations requires a lifting argument.
Passing to individual fibers or proving the converse by spreading a trivialization are further steps.
The model-independence clauses are themselves among the assertions.

For an integrable connection over an essentially finite-type field extension $L/k$ of characteristic zero, one closed matrix group over $L$ must preserve the differential subspaces of the tensor constructions on the module in the prescribed universal sense.
Its Lie algebra, tested by $1+\epsilon M$ over dual numbers, contains the curvatures in the model sense and is contained in the Lie algebra of every closed group satisfying that test.
For $L=\bbC(X)$, Katz conjectures a smallest algebraic Lie algebra characterized by the reduced curvature tests~\cite[IX, Criterion~9.1 and Conj.~9.2]{Katz1982}.
The minimality by inclusion agrees in form.
Identifying the two minima still requires equivalence of the model containment test with preservation of the defining families by all the reduced local curvatures.
The function-field version assumes integrability of the matrices defining $\nabla_Dv=Dv+\sum F_jv\,Dg_j$, and equates zero curvature with the horizontal vectors spanning after finite extension.
The divisibility test may choose the finite-type ring and prime bound separately for each $D,v$ and coefficient being tested.
A single ring for the geometric criterion does not follow by exchanging these quantifiers.
For example, on $\bbC(x)$ the integrable connection $\nabla_Dv=x^{-1}D(xv)$ has horizontal basis $1/x$.
For fixed $D,v$ the difference in the raw test is
\[
  c_p=x^{-1}\sum_{j=1}^{p-1}\binom pj (D^jx)(D^{p-j}v).
\]
Every middle coefficient is divisible by $p$. Adjoin $x,x^{-1}$, the finitely many coefficients of $Dx,v$, and inverses of their denominator polynomials.
This finitely generated ring is stable under $D$ and contains $c_p/p$ for each prime.
Now fix $D=x\,d/dx$ and vary $v=\lambda x$.
Then $c_p/p=((2^p-2)/p)\lambda x$.
For any proposed common finitely generated ring $R$, choose $\lambda\in\bbC$ outside $\operatorname{Frac}(R)(x)$. Membership of any one of these nonzero quotients would recover $\lambda$ in that field. Nevertheless $\bbZ[x,x^{-1}]$ is a smooth common geometric model, on which the reduced curvature vanishes on qualifying lifts.
A separate coordinate implication fixes a transcendence basis, its dual derivations $D_i$ and compatible connection matrices $A_i$.
The specified divisibility of every entry of $(D_i+A_i)^p e_j$ on the basis vectors implies trivializability after finite extension.

On the line, write $qy'=Ay$, $q\ne0$.
With $H_0=I$ one obtains
\[
  H_{j+1}=qH'_j-jq'H_j+H_jA
\]
by differentiating $q^j y^{(j)}=H_j y$.
On the generic fiber modulo $p$, $(d/dx)^p=0$ and $H_p/q^p$ gives the $p$-fold iterate on constant rows for the dual connection.
Its vanishing is consequently the usual zero test.
Outside ramified rational primes and primes killing~$q$, coefficient divisibility by $p$ in $\cO_K$ is equivalent to vanishing at every prime above~$p$ by factorization of $p\cO_K$.
The line assertions give algebraicity of every component of every supplied formal solution after coefficient extension and translation to any center.
The field version gives an invertible horizontal matrix over a finite extension of $K(x)$.
Its reduction variant assumes a polynomial fundamental matrix of nonzero determinant cofinitely.
Clearing a rational denominator by its $p$-th power preserves horizontality.
For a scalar operator $\sum_{j=0}^r a_j(x)(d/dx)^j$ with $a_j\in\bbZ[x]$ and $a_r\ne0$, the scalar version assumes $r$ reduced polynomial solutions, independent over the algebra generated by $x^p$ or with nonzero Wronskian at sufficiently large primes.
It concludes algebraicity of each actual formal solution over every characteristic-zero coefficient field and at every expansion center.
Further conjuncts assert model and basis independence and linearity of the tangent space.
Matching all model and coordinate tests in both directions remains open.
For the order-two scalar operator $y''-y'$ the leading coefficient is one. Modulo $p$ a polynomial solution has $u=y'$ with $u'=u$, whence $u=0$ by degree.
The polynomial solutions form $\bbF_p[X^p]$, of rank one over this ring, and each pair has zero Wronskian.
In characteristic zero the formal solution $e^x$ at the origin is transcendental over $\mathbb Q(x)$. Indeed a polynomial relation would give a nonzero sum $\sum_{j=0}^d p_j(x)e^{jx}=0$ with polynomial coefficients and $p_d\ne0$. By analyticity the identity holds on the real axis. After division by $e^{dx}$ the lower terms tend to zero as $x\to+\infty$, whereas the nonzero polynomial $p_d$ cannot tend to zero. Thus asking only for one reduced solution would give a false implication.

\appendix

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Declaration index}\label{sec:index}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
The names below all have prefix \leanname{Results.}
Each line number identifies the start of an admitted declaration in \leanname{external_material/Challenge.lean} with SHA-256 digest
\begin{center}\small\ttfamily
7192667d9446d5714487fb3907e57df3\allowbreak
184e74b949f0810ab0477fc7f0b54e1d.
\end{center}
The first entry identifies \leanname{Results.words} at source line~37621. In the companion directory, start at \leanname{components/results.md} and follow its link to \leanname{components/content/Result_words.md}.
Each such record displays the entire Lean type.
The accompanying \leanname{components/declarations.tsv} lists source bindings, \leanname{components/inventory.md} describes their status, and \leanname{components/open-questions.md} records outstanding comparisons.
For each of the five repeated types, open its record there and follow its links to the constituent assertions to reach the corresponding definitions and comparisons.
The source lines in the first column link to the formulations in \zcref{sec:statements}.
The last column links to the corresponding mathematical discussion.

\begingroup\small
\noindent\makebox[3.3em][l]{\hyperref[stmt:01]{37621}}\leanname{words}\nobreak\hfill\zcref{ssec:words}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:02]{37627}}\leanname{cusp_forms_are_covers}\nobreak\hfill\zcref{ssec:cover}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:03]{37630}}\leanname{ramanujan_selberg}\nobreak\hfill\zcref{ssec:ram}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:04]{37634}}\leanname{riemann_hypothesis_standard_and_pairs}\nobreak\hfill\zcref{ssec:rh}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:05]{37639}}\leanname{base_change_induction_strong_artin}\nobreak\hfill\zcref{ssec:bc}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:06]{37643}}\leanname{purity_and_riemann_hypothesis}\nobreak\hfill\zcref{ssec:purity}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:07]{37647}}\leanname{eigenvalue_one_quarter_implies_artin}\nobreak\hfill\zcref{ssec:quarter}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:08]{37650}}\leanname{cusp_forms_equiv_irreducible_representations}\nobreak\hfill\zcref{ssec:lg}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:09]{37658}}\leanname{functoriality_all_representations}\nobreak\hfill\zcref{ssec:funct}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:10]{37661}}\leanname{galois_to_automorphic}\nobreak\hfill\zcref{ssec:rec}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:11]{37664}}\leanname{riemann_hypothesis_automorphic_and_sato_tate}\nobreak\hfill\zcref{ssec:satotate}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:12]{37672}}\leanname{automorphic_to_galois}\nobreak\hfill\zcref{ssec:rec}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:13]{37677}}\leanname{arithmetic_representations_de_rham}\nobreak\hfill\zcref{ssec:periods}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:14]{37681}}\leanname{weight_monodromy_theorem}\nobreak\hfill\zcref{ssec:wm}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:15]{37684}}\leanname{artin_type_implies_artin}\nobreak\hfill\zcref{ssec:artin}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:16]{37686}}\leanname{weights_zero_one_iff_abelian_varieties}\nobreak\hfill\zcref{ssec:artin}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:17]{37692}}\leanname{hasse_weil_smooth_proper}\nobreak\hfill\zcref{ssec:hw}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:18]{37699}}\leanname{section_conjecture_theorem}\nobreak\hfill\zcref{ssec:sections}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:19]{37725}}\leanname{p_curvature_theorem}\nobreak\hfill\zcref{ssec:pcurv}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:20]{37730}}\leanname{ramanujan}\nobreak\hfill\zcref{ssec:aliases}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:21]{37732}}\leanname{riemannForMotives}\nobreak\hfill\zcref{ssec:aliases}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:22]{37734}}\leanname{automorphyOfMotives}\nobreak\hfill\zcref{ssec:aliases}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:23]{37736}}\leanname{grandRiemann}\nobreak\hfill\zcref{ssec:aliases}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:24]{37738}}\leanname{eigenvalueOneQuarter}\nobreak\hfill\zcref{ssec:aliases}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:25]{37753}}\leanname{points_are_zeros_definition}\nobreak\hfill\zcref{ssec:points}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:26]{37755}}\leanname{shtukas_definition}\nobreak\hfill\zcref{ssec:shtuka}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:27]{37757}}\leanname{periodRings}\nobreak\hfill\zcref{ssec:periods}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:28]{37770}}\leanname{arthurForm}\nobreak\hfill\zcref{ssec:arthur}\par
\noindent\makebox[3.3em][l]{\hyperref[stmt:29]{37775}}\leanname{genericTempered}\nobreak\hfill\zcref{ssec:arthur}\par
\endgroup

%%%%%%%%%%%%%%%%%%%%
\subsection{Repeated types}\label{ssec:aliases}\label{ssec:index:aliases}
%%%%%%%%%%%%%%%%%%%%
In the following five declarations write~$P_a$ for the entire type of the assertion whose first source line is~$a$.
The propositions in source order are
\begin{align*}
  \texttt{ramanujan}            & \colon\quad P_{\hyperref[stmt:03]{37630}}\tx{,}                                                                    \\
  \texttt{riemannForMotives}    & \colon\quad P_{\hyperref[stmt:06]{37643}}\land (P_{\hyperref[stmt:10]{37661}}\land P_{\hyperref[stmt:17]{37692}}), \\
  \texttt{automorphyOfMotives}  & \colon\quad P_{\hyperref[stmt:10]{37661}}\land P_{\hyperref[stmt:17]{37692}}\tx{,}                                 \\
  \texttt{grandRiemann}         & \colon\quad P_{\hyperref[stmt:04]{37634}}\land P_{\hyperref[stmt:11]{37664}}\tx{,}                                 \\
  \texttt{eigenvalueOneQuarter} & \colon\quad P_{\hyperref[stmt:07]{37647}}\land P_{\hyperref[stmt:15]{37684}}\tx{.}
\end{align*}
Thus the two motive declarations both include the Galois-to-automorphic and Hasse--Weil assertions.
The declaration \leanname{riemannForMotives} also includes the whole purity assertion, including the common coefficient and place data of \hyperref[clause:06.01]{its integral-trace clause}.
Both already include the purity required by \hyperref[clause:17.01]{the Hasse--Weil assertion}.
In \texttt{grandRiemann}, the first operand treats standard functions and pairs. The second treats lifts and Sato--Tate.
The operands of \texttt{eigenvalueOneQuarter} treat Maass forms and Artin-type representations.
Each operand retains its own binders and hypotheses.
In particular the regroupings create no common choice of correspondence or geometric realization across the operands.
The explicit admissions on these five lines add declarations of the displayed types, with no additional comparison or proof of their component assertions.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Formulations of the declarations}\label{sec:statements}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
Each subsection corresponds to a single admitted declaration.
Its hypotheses apply within that declaration and within the scope of their binders.
The \hyperref[sec:index]{declaration index} gives the same source order.

The numbered clauses of each statement are conjoined.
A premise governing several clauses is indicated at the first of them.
In particular, independent occurrences of an existential quantifier permit different witnesses. References in parentheses give the definitions of the constituent data in Appendices~\ref{sec:localdata}--\ref{sec:internaldata}.

%%%%%%%%%%%%%%%%%%%%
\subsection{Correspondences and dictionaries}\label{stmt:01}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.words} (source lines 37621--37625). See \zcref{ssec:words}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:01.01}\phantomsection\label{data:22785}The selected all-point correspondence satisfies the following laws.
        Twisting a cusp space by $z$ multiplies its functions by $|\det|_{\mathbb A}^{z}$.
        The contragredient pulls back by inverse transpose.
        The space of the rank-one norm power is the span of $|\det|_{\mathbb A}^{z}$.
        At $z=-it$ this is unitary and its multiplicity in the multiset equals the pole multiplicity at $t$.
        For a unitary input every finite and real parameter has second coordinate zero, and every complex parameter has second coordinate of real part zero.
        \textup{(\hyperref[data:1008]{C4}, \hyperref[data:1590]{C8}, \hyperref[data:1597]{C9}, \hyperref[data:6026]{C15}, \hyperref[data:6030]{C17})}
        \par\smallskip\noindent\phantomsection\label{law:1558}\emph{Laws at one point.} Fix a point $x=(k,v,P)$ and write $K=k_v$.
        A good complex action of $\mathrm{GL}_I(K)$ is smooth and irreducible.
        Its parameter is a multiset of triples $((a,j),t)$ with $a$ a bounded irreducible Weil character, $j\ge0$ a segment index and $t\in\mathbb R$.
        The dimension contribution is $(j+1)\lfloor\operatorname{Re}a(1)\rfloor_+$.
        For every finite index set $I$ the correspondence $r_I$ preserves rank, is surjective onto all parameters of dimension $|I|$ by good actions, and assigns equal parameters to two good actions of this index set only if they are isomorphic.
        Given any bijection $I'\simeq I$, transporting a good action on $I$ and replacing it by an isomorphic action on $I'$ preserves its parameter.

        For every continuous $\chi:K^\times\to\mathbb C^\times$, the rank-one action $\chi\circ\det$ has the parameter obtained from the Weil character $w\mapsto\chi(a_x(w))$, with $a_x$ the pointed Weil-to-multiplicative map.
        Twisting any good action by $\chi\circ\det$ tensors its parameter by this rank-one parameter.
        If $\omega$ is its central character, any smooth matrix Weil action $u$ whose extended trace equals the parameter character satisfies $\det u(w)=\omega(a_x(w))$ for every $w$.
        For a good dual pair the parameters are dual.
        For any nonempty linearly ordered finite index set, a good action is supercuspidal exactly when its parameter is a singleton $\{((a,0),t)\}$.
        Supercuspidality means that, for each proper two-block cut, the differences $\pi(u)v-v$ for its unipotent radical span the representation space.

        Let $\pi,\pi'$ be good actions of arbitrary positive ranks $n,m$ and $\psi$ a continuous nontrivial additive character.
        Suppose that both admit a nonzero Whittaker coefficient for $\psi$ and that $(P,P^\vee,e)$ are their Rankin--Selberg factors in the pointed model.
        Set $U=r_n(\pi)\otimes r_m(\pi')$.
        Then, for every $s\in\mathbb C$,

        \begin{gather*}
          P(q^{-s})=L^{-1}(U,s),\qquad P^\vee(q^{-s})=L^{-1}(U^\vee,s),\qquad e(s)=\varepsilon_\psi(U,s).
        \end{gather*}
        Here $q=|\mathcal O_k/v|$.
        The pointed pair test puts the larger rank first for unequal ranks and uses the equal-rank integral with a Schwartz--Bruhat function when the ranks agree.
        The Weil functions on a multiset are products over its segments, evaluated at $s+t$ on $((a,j),t)$.

        For any ordered block decomposition into $h$ blocks of positive total rank, suppose all the block actions are good with the same singleton parameter $\{((a,0),t)\}$.
        Every good quotient of the normalized induction with extra exponents $i-(h-1)/2$, $0\le i<h$, has parameter $\{((a,h-1),t)\}$.
        For any ordered block decomposition with good block actions having singleton parameters $\{u_i\}$, if $u_i$ never precedes $u_j$ for $i<j$, every good quotient of normalized induction with zero extra exponents has parameter $\sum_i\{u_i\}$.
        Write $d_i=j_i+1$ for the length of $u_i=((a_i,j_i),t_i)$.
        Precedence requires $a_i=a_j$ and some integer $1\le h\le d_i$ such that $t_j-(d_j-1)/2=t_i-(d_i-1)/2+h$ and $d_i<h+d_j$.
        For both inductions a quotient is the image of the inducing function space under a linear map intertwining right translations.

        \par\smallskip\noindent\phantomsection\label{law:1590}\emph{Transport between points.} For every pair of points $x,y$, take an absolute Galois element $s$ with $P_y=sP_x$ and $s(k_x)=k_y$, and a continuous field isomorphism $c:K_x\simeq K_y$ inducing $s$ on $k_x$.
        For each finite $I$ and good action $\pi$ of $\mathrm{GL}_I(K_y)$, pull $\pi$ back along $\mathrm{GL}_I(c)$.
        To obtain its parameter at $y$ from this pullback's parameter at $x$, replace each bounded character $a$ in $((a,j),t)$ by all bounded constituents of $w\mapsto a(s^{-1}ws)$ on $W_y$, retaining $j,t$ and multiplicity.
        The selected family $\mathrm{rec}'$ fulfills these conditions at every point and between all such pairs.

        \par\smallskip\noindent\phantomsection\label{law:7982}\emph{Extent of uniqueness.} Fix $x$ and two arbitrary correspondences $r,r'$ satisfying all the single-point laws at $x$.
        Then $r_I(\pi)=r'_I(\pi)$ for every finite index set $I$ and every smooth irreducible complex action $\pi$ of $\mathrm{GL}_I(K_x)$.
        These are equal multisets.
        The hypothesis on each correspondence is local to $x$.

        \par\smallskip\noindent\phantomsection\label{law:22741}\emph{Reciprocity, degrees, additive characters and local constants.} At a point $x$ the local map $K_x^\times\to D_x^{\mathrm{ab}}$ is uniquely characterized as follows.
        Every representative of the image of a uniformizer is arithmetic Frobenius.
        For each pointed extension $y/x$ with the same prime in $\overline{\mathbb Q}$ and $[D_x,D_x]\subseteq D_y$, whenever $a\mapsto[g]$ one has $g\in D_y$ exactly when $a$ is a norm from $K_y^\times$, and every coset modulo $D_y$ has a representative $g'$ with $[g']$ in the image.
        The selected map meets these conditions.
        The Weil-to-multiplicative map is onto, has valuation $\exp(\deg w)$ in the multiplicative valuation group, and sends $w$ to an element whose local Artin image is $[w]^{-1}$.
        It respects norms for corresponding elements under pointed extensions and is unchanged by conjugate changes of prime.
        For an extension $k_x\subseteq k_y$, $P_x=P_y$, exactly one continuous embedding of completions agrees with the ground fields.
        The rank-one Weil characters are exactly the zero-extended pullbacks of continuous quasicharacters via this map.

        The chosen global map on idèles is the unique continuous map to $G_k^{\mathrm{ab}}$ inducing the finite local maps, trivial on the positive real and all complex idèle components and sending each negative real component to the class of the corresponding complex conjugations.
        It kills principal idèles.
        For $k\subseteq L\subseteq\overline{\mathbb Q}$ finite over $\mathbb Q$ with $[G_k,G_k]\subseteq G_L$, an idèle mapping to $[g]$ is a principal idèle times a member of the norm set exactly when $g\in G_L$.
        The norm set imposes a local norm at every finite prime and positivity at each real place with a conjugation outside $G_L$.
        Every coset modulo $G_L$ has a representative whose abelianization is attained.
        For every continuous $\chi:G_k\to A$ to a Hausdorff abelian topological group the associated continuous Hecke character kills principal idèles, has value $\chi(g)^{-1}$ on idèles with global Artin class $[g]$, and value $\chi(g)$ on a finite local idèle associated to the Weil element $g$.
        Conversely each idèle character with open finite-index kernel trivial on principal idèles comes from some $\chi$ killing $G_k\cap G_N$ for a field $N$ finite over $\mathbb Q$.

        Membership in $W_x$ is existence of a degree, this degree is the selected one and is additive under multiplication.
        Inertia is its kernel, degree one characterizes arithmetic Frobenius, and $\Phi_x$ has degree $-1$ with $q_x=|\mathcal O_k/v|>1$.
        One has $I_x\subseteq W_x\subseteq D_x$ and $W_x$ meets every $D_x$-coset modulo each $G_N$ for $N$ finite over $\mathbb Q$.
        Conjugating $P_x$ by $s\in G_{k_x}$ transports both Weil membership and degree by $g\mapsto s^{-1}gs$.
        For $k_x\subseteq k_y$, $P_x=P_y$, $W_y=W_x\cap G_{k_y}$, and there is $f>0$ with $q_y=q_x^f$, $\deg_x w=f\deg_y w$ on $W_y$, and $[W_x:W_y]=[I_x:I_y]f<\infty$.
        At the chosen points of an extension of totally real subfields the inertia and Weil indices equal the prescribed ramification index and local degree.
        If $k_x\subseteq k_y$ and $P_y$ lies over $v_x$, the selected moving element belongs to $G_{k_x}$ and carries $P_x$ to $P_y$.

        The chosen additive character $\psi_x$ is the unique standard character.
        It is continuous, nontrivial and trivial on $\mathcal O_x$ and equals $\exp(-2\pi i\operatorname{Tr}_{k_x/\mathbb Q} a)$ on elements of $k_x$ integral away from $v_x$.
        It pulls back by field trace on a pointed extension.
        For each continuous nontrivial $\psi$, the selected additive Haar measure gives $\mathcal O_x$ mass $q_x^{-n(\psi)/2}$, where $\psi$ is trivial on the valuation ball $v(y)\le\exp(m)$ exactly when $m\le n(\psi)$.
        The chosen standard character has level zero cofinitely.
        Every point has a uniformizer.

        The pointed Deligne epsilon function evaluated on a smooth Weil trace $\theta$ of rank $d$, a continuous nontrivial $\psi$ and additive Haar measure $dx$ is nonzero, invariant under simultaneous conjugation of the prime and trace, multiplicative for addition of traces, and scales by $c^d$ upon replacing $dx$ by $c\,dx$ for $c>0$.
        For two equal-rank traces upstairs and the trace-pulled-back character, the ratio of their epsilon values agrees with the ratio after induction, for any two additive Haar measures.
        For a continuous $\chi$ of conductor exponent $a$ its rank-one value is $(\chi(\varpi)q_x)^{n(\psi)}dx(\mathcal O_x)$ when $a=0$, and the integral of $\chi(y)^{-1}\psi(y)$ on $v(y)=\exp(a+n(\psi))$ otherwise.
        The conductor is the smallest nonnegative $a$ for which $\chi$ is trivial on valuation-one units $u$ satisfying $v(u-1)\le\exp(-a)$.
        These axioms give equal values for any two such functions on the stated tests.
        Each trace admits an $A>0$ making its epsilon value after twisting by $q_x^{s\deg}$ equal to its original value times $A^s$ for every $s$.
        For unramified parameters and level-zero $\psi$ the parameter epsilon is one at every $s$.

        \par\smallskip\noindent\phantomsection\label{law:22745}\emph{Weil decompositions, direct sums, duals and monodromy.} For each point $x$, the character of any smooth complex Weil matrix representation has a unique multiset decomposition into bounded irreducible characters $a$ times real powers $q_x^{t\deg}$.
        Every such multiset gives a character, and a bounded smooth action has the indicated sum of bounded constituents.
        These trace functions are invariant under conjugation by $D_x$.
        Each bounded irreducible $a$ is the restriction of the extended trace of a decomposition-group matrix action trivial on $D_x\cap G_N$ for some field $N$ finite over $\mathbb Q$, times $q_x^{it\deg}$ for some real $t$.
        Taking bounded constituents of the sum of a multiset of bounded irreducibles recovers that multiset.
        The constituents of a product $ab$ sum to $ab$.
        The same reconstruction holds on restricting $a$ by conjugation when $s^{-1}W_ys\subseteq W_x$ and $s^{-1}I_ys\subseteq I_x$, and on inducing from $W_y$ to the Weil group of $k_x$ at $P_y$ and transporting back when $k_x\subseteq k_y$, $s\in G_{k_x}$, $P_y=sP_x$.
        The inverse-character selector applied to $g\mapsto a(g^{-1})$ returns this function.

        The parameter of a rank-$n$ matrix datum has dimension $n$, reproduces its Weil trace, inverse Euler factor and epsilon value for every good character.
        Each datum has a Frobenius semisimplification and each such semisimplification has the original parameter.
        Isomorphic data have equal parameters, equal parameters give isomorphic data when both are Frobenius-semisimple, and every parameter has such a realization.
        In rank $n+1$ a Frobenius semisimplification that is a special unramified twist exists exactly when the parameter is $\{((a,n),t)\}$ for an unramified irreducible $a$ and some $t$.
        Tensor products with Weil action $u\otimes u'$ and monodromy $N\otimes1+1\otimes N'$ give the parameter tensor product.
        At the level of two segments $((a,j),t),((b,k),t')$ this uses the bounded constituents $c$ of $ab$ and the segments $((c,j+k-2h),t+t')$ for $0\le h\le\min(j,k)$.
        If $U$ has rank $\sum d_i$ and matrices $j_i$ with spanning images satisfy $N_Uj_i=j_iN_i$, $U(w)j_i=j_iV_i(w)$, then $\operatorname{par}(U)=\sum_i\operatorname{par}(V_i)$.
        The dual has action $w\mapsto V(w^{-1})^T$ and monodromy $-N^T$.

        At every point away from the prime $\ell$, every matrix map on the absolute group restricting to a continuous multiplicative map on $D_x$ and taking the identity to the identity has a selected attached datum $V$, and every attached datum is isomorphic to it.
        Attachment means that for some geometric Frobenius $F$ and a continuous additive homomorphism $t$ on inertia nonzero at some inertia element, $r(w)=V(w)\exp(t(\sigma)N_V)$ whenever $w=F^a\sigma$ with $a\in\mathbb Z$ and $\sigma\in I_x$.

        \par\smallskip\noindent\phantomsection\label{law:22764}\emph{Cuspidal components and Satake equality.} For every rank, cusp space and finite place, its chosen local component is attached, admissible and unique up to intertwining isomorphism.
        Hecke twists, complex norm twists and central characters localize via their determinant twists and local characters.
        Pulling the component back by inverse transpose gives a component of the dual.
        For a unitary cusp form, the component of a cusp space spanned by its complex-conjugate functions is dual to its component.
        At every real and complex place the archimedean parameter condition characterizes the chosen parameter by equality.
        Real duals give the parameter dual, complex duals negate both indices.
        At real places complex conjugation of the cusp space dualizes each first parameter coordinate while retaining the second.
        Real characters $\operatorname{sgn}^e|\cdot|^{x+it}$ twist by the singleton with parity $e$, frequency $t$, real shift $x$.
        The central character at $-1$ is $(-1)^{\det\mathrm{Sign}(\phi)}$.
        At complex places a character $(z/|z|)^k|z|^{2u}$ shifts every $(h,v)$ to $(h+k,v+u)$, and the central character has the sums of those two coordinates.

        At every pointed finite place $x$ over $v$ the parameter $\phi$ of a cusp form of rank $n$ has dimension $n$ and is unramified exactly when its local component is spherical.
        The dual, quasicharacter twists and real norm twists give respectively $\phi^\vee$, tensoring with the local character parameter, and the shift of every real exponent.
        In particular the selected correspondence on the component twisted by $|\det|^{(1-n)/2}$ gives $\phi$ shifted by $(1-n)/2$.
        Transport of conjugate cusp forms at points related by $P_y=sP_x$, for a ground-field isomorphism coinciding with $s$, gives the character restriction/transport at that $s$.

        Twisting the cusp space by $\chi$ multiplies its functions by $g\mapsto\chi(\det g)$, and $\chi_v(y)=\chi(\iota_v(y))$ on local idèles.
        The local component is spherical at cofinitely many $v$.
        At every $v$, sphericity is equivalent to existence of a realized spherical Hecke multiset, and each realization agrees with both the selected spherical multiset and the Satake multiset of the associated pointed parameter.
        For every embedding of number-field models, contraction of a place ideal is computed by the map of rings of integers.

        \par\smallskip\noindent\phantomsection\label{law:22775}\emph{Composition factors and the parity of Tate weights.} For each action $r:G\to\mathrm{GL}_d(E)$ with $E$ a field there is a series from $W_0=0$ to $W_h=E^d$ with $W_{i+1}$ minimal among invariant subspaces strictly containing $W_i$.
        If $E$ has characteristic zero, for every multiplicative monoid homomorphism $\chi:G\to E$ there is one integer multiplicity $m\ge0$ common to all such series.
        It counts the indices at which $r(g)v-\chi(g)v\in W_i$ for every $g\in G$ and $v\in W_{i+1}$.
        For a Galois action over $\overline{\mathbb Q}_\ell$, and every integer weight $w$, there is a unique Tate multiplicity.
        It is zero at odd $w$, and for $w=2j$ it is the above multiplicity of $\chi_\ell^{-j}$.
        For natural $w,m$ it agrees with the Fontaine--Mazur multiplicity at the same weight $w$.
        The degree argument in that comparison is the weight $w$.

        \phantomsection\label{detail:2356}\emph{Local fields and sphericity.} The Weil subgroup is dense in the decomposition group: every coset cut out there by a finite number field contains a Weil element.
        Under local extension $y/x$, $W_y=W_x\cap G_{k_y}$, $q_y=q_x^f$ for some positive $f$, degrees upstairs multiply by $f$ downstairs, and $[W_x:W_y]=[I_x:I_y]f$.
        Conjugating the prime conjugates the Weil subgroup and preserves the degree.
        In a realized local component sphericity is equivalent to existence of a Hecke multiset and the prescribed identification holds for every such multiset.
  \item[(2)] \phantomsection\label{clause:01.02}There are three functions $(a,\varepsilon,\mathrm{rec})$ on the entire class of local-field models. The requirements for these functions and for any other triple obeying them are as follows.
        \par\smallskip\noindent\phantomsection\label{law:8289}\emph{Existence, uniqueness and local models.} A local model $x=(F,v)$ consists of a number field with a finite place, completion $K_x$ and chosen algebraic closure $\overline K_x$.
        An extension $x\to y$ is a continuous embedding $f:K_x\hookrightarrow K_y$ together with an isomorphism $b:\overline K_x\simeq\overline K_y$ extending $f$.
        Its degree is $[K_y:K_x]$.
        Every $\mathbb Q_p$ is continuously isomorphic to such a completion.
        For every finite intermediate $L/K_x$ in $\overline K_x$ there is an extension as above with $L=b^{-1}(K_y)$.
        For every finite place $w$ of an extension of number fields $E/F$ there is such an extension from $w|_F$ to $w$ with $f$ agreeing with $F\hookrightarrow E$.

        At every $x$ one can choose a Weil element $\Phi$ of degree $-1$ and measure data $D=(\psi,dx,\varpi,(dk_m)_m)$.
        Every continuous nontrivial additive circle character of $K_x$ occurs as $\psi$ in such data.
        The measure $dx$ is additive Haar, with $dx(\mathcal O)dx(\{b:\psi(ab)=1\text{ for all }a\in\mathcal O\})=1$, $\varpi$ is a uniformizer, and $dk_m$ is a Haar measure on the integral invertible matrices.
        For every extension and $w'\in W_y$ there is exactly one $w\in W_x$ satisfying $b\circ w=w'\circ b$ on $\overline K_x$, using the automorphism coordinates.

        There exists a single triple $(a,\varepsilon,r)$ for all models and ranks satisfying the three laws below.
        Any two Artin families satisfying the first law are equal.
        For fixed such $a$, any two epsilon functions satisfying the second law agree at every $(x,\psi_D,\operatorname{tr}V)$ for all measure data $D$ and all Weil--Deligne matrices $V$.
        For any two valid triples the two outputs at each $(x,n,\pi)$ are isomorphic as Weil--Deligne data.
        Every valid triple also satisfies the supercuspidal uniqueness and extension laws below.

        \par\smallskip\noindent\phantomsection\label{law:8124}\emph{Norms and fixed fields.} For each $x$, the homomorphism $a_x:W_x\to K_x^\times$ is onto and $|a_x(w)|=q_x^{\deg w}$.
        For every finite abelian Galois intermediate field $L$ of $\overline K_x/K_x$, $w$ fixes $L$ pointwise if and only if $a_x(w)=N_{L/K_x}(u)$ for some $u\in L$.
        Here $q_x$ is the residue cardinality, and the local norm character of a Weil element at $s$ is $q_x^{s\deg w}$.

        \par\smallskip\noindent\phantomsection\label{law:8232}\emph{Epsilon functions on traces.} Write $E_x(V,\psi)=\varepsilon_x(\psi,\operatorname{tr}V)$ for any matrix Weil--Deligne datum $V$ and character $\psi$ occurring in a measurement datum $D$.
        This number is nonzero.
        Whenever $\operatorname{tr}U=\operatorname{tr}V+\operatorname{tr}V'$, it satisfies $E_x(U,\psi)=E_x(V,\psi)E_x(V',\psi)$.
        For an extension $x\to y$, take any equal-rank $V,V'$ upstairs, their respective induced data $U,U'$ downstairs, and measurement data with $\psi'=\psi\circ\operatorname{Tr}_{K_y/K_x}$.
        Then

        \begin{gather*}
          E_x(U,\psi)E_y(V',\psi')=E_x(U',\psi)E_y(V,\psi).
        \end{gather*}
        For each rank-one pair $\pi,\tau$ with central characters $\chi,1$, a rank-one $V$ with $\det V(w)=\chi(a_x(w))$, any dual $V'$ and any $\Phi$ of degree $-1$, the Rankin--Selberg tests with $D$ hold for the two inverse factors of $V,V'$ and scalar function $s\mapsto\varepsilon_x(\psi,w\mapsto\operatorname{tr}V(w)q_x^{s\deg w})$.

        \par\smallskip\noindent\phantomsection\label{law:8244}\emph{Matrix correspondence in all ranks.} For every local model $x$ and every natural rank $n$, $r_x$ takes smooth irreducible complex actions of $\mathrm{GL}_n(K_x)$ to rank-$n$ matrix data $(u,N)$.
        Here $u:W_x\to M_n(\mathbb C)$ is a monoid homomorphism with open kernel, every $u(w)$ acts semisimply, $N$ is nilpotent, and $u(w)N=q_x^{\deg w}Nu(w)$.
        Two such data are isomorphic when one invertible change of basis intertwines every $u(w)$ and $N$.
        Two irreducible actions are isomorphic exactly when their parameters are isomorphic, and every datum of rank $n$ is isomorphic to some $r_x(\pi)$.
        If $\omega$ is the central character of $\pi$, then $\det u(w)=\omega(a_x(w))$.
        If $\tau$ is isomorphic to the twist of $\pi$ by $\chi\circ\det$ for a continuous $\chi$, then $r_x(\tau)$ is isomorphic to $(w\mapsto\chi(a_x(w))u(w),N)$.
        A nonzero invariant bilinear pairing between $\pi,\tau$ gives a nondegenerate pairing on the parameters, invariant under $W_x$, for which their monodromies are negative adjoints.

        For all ranks $n,m$ with $m>0$, let $\pi,\tau$ be generic, meaning for each continuous nontrivial additive character there is a nonzero Whittaker coefficient.
        For all measure data $D$, every matrix tensor product $U$ of their parameters, every dual $U'$ of $U$ and every $\Phi$ of degree $-1$, the two inverse factors and epsilon factor of their Rankin--Selberg tests are

        \begin{gather*}
          P(s)=\det(1-q_x^{-s}U(\Phi)\mid (\ker N_U)^I),\quad P^\vee(s)=\det(1-q_x^{-s}U'(\Phi)\mid (\ker N_{U'})^I),
        \end{gather*}
        \begin{gather*}
          e(s)=\varepsilon_x(\psi_D,w\mapsto\operatorname{tr}U(w)q_x^{s\deg w})\,
          \frac{\det(-q_x^{-s}U(\Phi)\mid U^I)}{\det(-q_x^{-s}U(\Phi)\mid (\ker N_U)^I)}.
        \end{gather*}
        Inertia invariants here are the vectors fixed by all degree-zero elements.
        The tensor maps span the target and carry monodromy to $N\otimes1+1\otimes N'$.
        The matrix-model integral tests have a lower-rank branch $m<n$ and an equal positive-rank branch $m=n$, each for every central character $\omega$ of $\tau$, with functional-equation factor $\omega(-1)^{n-1}e(s)$.
        For $m>n$ both rank-conditional requirements are vacuous.
        In either active branch take $W$ Whittaker for $\psi_D$ and $W'$ for $\psi_D^{-1}$.
        For $m<n$ the pairs $(Z,Z')$ are the lower-rank integrals with unipotent-block sizes $0,n-m-1$, the second taken on the translated dual Whittaker functions.
        For $m=n>0$ they are the equal-rank integrals with a compactly supported locally constant test function and with its $\psi_D$-Fourier transform on the dual functions.
        In each coordinate a complex linear combination of the integrals, multiplied by $P$ or $P^\vee$, equals one in a sufficiently far right half-plane.
        For each pair, $PZ$ and $P^\vee Z'$ in a sufficiently far right half-plane extend to Laurent polynomials $d(s),d'(s)$ in $q_x^s$ as functions of $s$, with $d'(1-s)=\omega(-1)^{n-1}e(s)d(s)$ for all $s$.
        The integrals and transforms appear in 8198--8215.

        For $n>0$, supercuspidality of $\pi$ is equivalent to irreducibility of the Weil action $u$ on $\mathbb C^n$.
        For every positive-rank supercuspidal $\pi$ of rank $m$, a quotient $\tau$ of normalized induction of $k+1$ copies with exponents $i-k/2$ has rank $(k+1)m$.
        Writing $(u,N)=r_x(\tau)$ and $u_0$ for the Weil action of $r_x(\pi)$, there is a matrix $j$ with $\sum_{i\ge0}\operatorname{im}(N^i j)=\mathbb C^{(k+1)m}$ and $u(w)j=q_x^{-k\deg(w)/2}j u_0(w)$.
        Finally, given any ordered blocks and real numbers $t_1\ge\cdots\ge t_h$, suppose each $r_x(\pi_i)$ is a special twist of an irreducible Weil datum with $|\det u_i(w)|=|q_x^{d_i t_i\deg w}|$ in rank $d_i$.
        Then each quotient of their normalized induction with zero extra exponents has parameter their direct sum, by spanning intertwiners respecting $W_x$ and monodromy, with rank $\sum d_i$.

        \par\smallskip\noindent\phantomsection\label{law:8275}\emph{Supercuspidal uniqueness and its strict rank guard.} Fix a valid triple and a model $x$.
        Let $r'$ be any assignment there in every rank.
        Suppose it takes positive-rank supercuspidals to irreducible Weil actions, satisfies $\det r'(\pi)(w)=\omega(a_x(w))$ for every rank-one input $\pi$, every central character $\omega$ of $\pi$ and every $w$, and passes the displayed pair-factor tests for every pair of supercuspidals of ranks $0<m<n$, every $D$, every tensor and dual and every $\Phi$ of degree $-1$.
        Then $r'(\pi)\simeq r_x(\pi)$ for every positive-rank supercuspidal $\pi$ at $x$.

        \par\smallskip\noindent\phantomsection\label{law:8282}\emph{Extension law and degree-one guard.} For every extension $x\to y$ and all corresponding $w'\in W_y,w\in W_x$, one has $a_x(w)=N_{K_y/K_x}(a_y(w'))$.
        If $[K_y:K_x]=1$, take any two measure data with $\psi_x=\psi_y\circ f$ and any $V$ downstairs and $U$ upstairs realizing its restriction.
        Then $\varepsilon_x(\psi_x,\operatorname{tr}V)=\varepsilon_y(\psi_y,\operatorname{tr}U)$.
        Also in degree one, any linear equivalence intertwining the action of every $g$ downstairs with the action of $\mathrm{GL}_n(f)(g)$ upstairs gives restriction compatibility of their two parameters.
        Restriction uses one invertible intertwiner of both monodromies and of the two Weil actions on all corresponding pairs.
  \item[(3)] \phantomsection\label{clause:01.03}\phantomsection\label{data:9328}For each number field $F$ and each prescribed value $c$ of the auxiliary coordinate, there is an auxiliary datum over $F$ with that value.
        Every parameter family of every rank has a dual family.
        Given any two parameter families over $F$, there is a family realizing their tensor product.
        The dual and product witnesses depend on the input families. \textup{(\hyperref[data:8796]{C29}, \hyperref[data:8851]{C32})}
  \item[(4)] \phantomsection\label{clause:01.04}\phantomsection\label{data:23620}Archimedean field models exist.
        For every admissible extension model for $K/F$ and the two corresponding embeddings of the fields into the small-field model, take multisets $A$ downstairs and $B$ upstairs and a rank-$n$ family $\psi$ representing $B$.
        For each rank-$n$ family representing $A$, restriction to $\psi$ is equivalent to $B$ being the stated base change of $A$.
        For each downstairs family of rank $n[K:F]$ representing $A$, induction from $\psi$ is equivalent to $A$ being the stated induction of $B$. \textup{(\hyperref[data:6026]{C15}, \hyperref[data:8796]{C29}, \hyperref[data:22922]{C75}, \hyperref[data:22927]{C76}, \hyperref[data:23575]{C80})}

        \phantomsection\label{detail:9200}\emph{Small field models.} Each number field $F$ has a model $f\subset\overline{\mathbb Q}$ with an isomorphism $f\simeq F$.
        Each extension $K/F$ has a pair of models $f\subseteq k$ with isomorphisms $f\simeq F$, $k\simeq K$ commuting with the inclusions.
        Use their inverses to transport in the other direction.
  \item[(5)] \phantomsection\label{clause:01.05}For each valid triple $(a,\varepsilon,\mathrm{rec})$, use its epsilon and correspondence functions. \phantomsection\label{data:23653}For every field-model comparison $\sigma$, the cuspidal objects correspond uniquely in both directions in positive rank.
        Embedding change respects conjugation, sums correspond to multisets and each multiset has a family.
        A represented family determines its multiset, and that multiset determines the family up to isomorphism.
        The rank agrees and a singleton detects a cuspidal source.
        Continuous complex Galois representations are transported to Artin representations after a change of basis and conversely, respecting the matching predicate.
        On corresponding families and multisets the finite and archimedean inverse factors agree.
        For local epsilon factors the auxiliary scale is required to equal one.
        Duality and tensor parameters agree under the comparison.
        For a unitary multiset the global epsilon and conductor agree and, in positive rank, the completed-function pole data are precisely its pole multiset. \textup{(\hyperref[data:8117]{C21}, \hyperref[data:8242]{C23}, \hyperref[data:8796]{C29}, \hyperref[data:23575]{C80})}

        \phantomsection\label{detail:23579}\emph{Representations and factors.} A positive-rank cusp space determines a unique cuspidal representation.
        Every cuspidal representation has a corresponding cusp space.
        For each such match unitarity agrees on the two sides, infinitesimal exponents agree, and the specified local and Satake conditions characterize the components.
        For every permitted set of exponents, isobaricity of the family is equivalent to a presentation by matching constituents with exponents in that set.
        Inverse local factors agree everywhere.
        Individual epsilon factors agree under the auxiliary scalar condition $c=1$.
        Unitarity guards comparison of the global epsilon factor and conductor, and positive rank also guards the pole criterion.
        Galois transport admits a simultaneous basis change and the reverse assertion supplies a continuous representation and a closure identification.
  \item[(6)] \phantomsection\label{clause:01.06}Fix any valid triple $(a,\varepsilon,\mathrm{rec})$ as in \S\ref{ssec:local} and any number field~$F$.
        Both this condition and (7) hold for these inputs. \phantomsection\label{data:23634}For any rank $n$ over $F$, take two isobaric families with unrestricted exponents.
        If their finite components are isomorphic at cofinitely many places, the two families are isomorphic. \textup{(\hyperref[data:8242]{C23}, \hyperref[data:8796]{C29}, \hyperref[data:9167]{C33}, \hyperref[data:23577]{C81})}
  \item[(7)] \phantomsection\label{clause:01.07}\phantomsection\label{data:24303}There is a number subfield $k$ of $\overline{\bbQ}$ and an isomorphism $k\simeq F$ for this same $F$.
        For each such $k$ and each such isomorphism a compatible chart on the Galois data exists.
        For every rational prime $\ell$ the coefficient field $\overline{\bbQ}_{\ell}$ is isomorphic as a field to $\bbC$. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:24096]{C87})}
  \item[(8)] \phantomsection\label{clause:01.08}\phantomsection\label{data:30884}Let $e_i\in V_i$ be distinguished vectors in complex spaces and let $T$ be a map from $\prod_i V_i$ to a complex vector space. Suppose $T$ is linear in any one coordinate when the fixed tuple agrees with $(e_i)_i$ outside a finite set. There is a unique linear map on the restricted tensor product taking every such pure tensor to its value under $T$.
        Every rank-$n$ automorphic representation over a number field is admissible and has a system of local components.
        A product realization supplies such components.
        Conversely any spherical reference vectors for its local components give a product realization.
        Components and representations determine one another up to the stipulated isomorphisms.
        For each admissible local correspondence, every representation has a parameter family, unique up to family isomorphism, determining the local components and the global representation up to isomorphism.
        In the function-space model a good finite local action on $Y$ is attached to $\pi$ when some nonzero linear $T:Y\to\pi$ satisfies $T(\rho(g)y)=R(\iota_v g)T(y)$, with $\iota_v$ the inclusion of the $v$-factor and $R$ right translation.
        For the quotient model one uses the action induced on the global subquotient. Spherical reference vectors at the finite places enter the restricted product and are used on every pure tensor outside a finite set.

        \phantomsection\label{detail:30877}\emph{Reference vectors.} Every existing system of components admits some family of spherical reference vectors.
        Here, at all but finitely many places, the chosen vector is nonzero and spans the integral fixed space.
        For every such family the required restricted product map exists.
        The finite-place intertwiner runs from the local space to the global cusp space or its prescribed subquotient.
  \item[(9)] \phantomsection\label{clause:01.09}\phantomsection\label{data:19589}The chosen Deligne epsilon function satisfies the local epsilon axioms.
        At each pointed local field the specified map from the multiplicative group satisfies local reciprocity.
        For a Weil element represented by a decomposition-group element $g$, composing the Weil-to-multiplicative map with the local Artin map gives the inverse of the class of $g$ in the abelianization.
        The selected additive character satisfies the standard and good-character tests.
        Its selected measure is additive Haar with mass $q^{-n(\psi)/2}$ on the integers.
        The inverse of the selected $\Phi$ is arithmetic Frobenius, and each Weil element has its assigned degree. \textup{(\hyperref[data:1129]{C6})}
        More explicitly, take a continuous nontrivial additive character $\psi$ and an additive Haar measure $dx$.
        Write $d=n(\psi)$ for its conductor integer, $f$ for the conductor exponent of a continuous multiplicative character $\chi$, and $\varpi$ for a uniformizer.
        For the rank-one trace attached to $\chi$ the value is $(q\chi(\varpi))^d\,dx(\mathcal O)$ if $f=0$.
        If $f>0$, it is the integral of $\chi(y)^{-1}\psi(y)$ over the shell $v(y)=\exp(f+d)$ in the multiplicative value group.
        For a trace of rank $n$ the epsilon value is nonzero, respects transport of the point by Galois conjugation, and scales by $c^n$ when $dx$ is scaled by $c>0$. Addition of traces multiplies epsilon values.
        For a local extension $L/K$ use $\psi\circ\operatorname{Tr}_{L/K}$ upstairs.
        For two traces $u,u'$ of equal rank upstairs, induction requires
        $\varepsilon_K(\operatorname{Ind}u)\varepsilon_L(u')=\varepsilon_K(\operatorname{Ind}u')\varepsilon_L(u)$ for all additive Haar measures in the two fields.
  \item[(10)] \phantomsection\label{clause:01.10}\phantomsection\label{data:22177}The selected reciprocity map satisfies its axioms.
        For every number field $k$ the two descriptions of isobaric objects are related constituent by constituent.
        Each object of the first description has a unique multiset in the second, and every unitary multiset in the second has a unique preimage.
        A singleton match identifies a unitary cuspidal input of the prescribed rank.
        Matched sums have the stated common local invariants, with the fieldwise correspondences for characters, products, lifts and for base change and induction over extensions, in addition to the eigenform, measure and prime assertions. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:1590]{C8}, \hyperref[data:1597]{C9})}

        \phantomsection\label{condition:22154}\emph{Characters of induction and prime sums.} For each embedding $t:K\hookrightarrow\overline k$ over $k$, choose a lift $\tilde t$ to its absolute Galois group.
        The finite character of the induced multiset at $(\mathfrak P,\sigma,c)$ is the sum of the characters upstairs at $(\tilde t^{-1}\mathfrak P,\tilde t^{-1}\sigma\tilde t,c)$ over these embeddings.
        The characters on complex units and on the nontrivial coset are each the corresponding sums over $t$ at the transported embeddings.
        For each unitary multiset $A$ and every complex-valued function $a_v$ equal to its Satake trace at all but finitely many places, the weighted prime sum satisfies
        \begin{gather*}
          \sum_{q_v\le x} a_v\log q_v
          = \sum_{u\in\mathrm{poles}(A)}\frac{x e^{iu\log x}}{1+iu}
          + O\bigl(\sqrt{x}(\log x)^2\bigr)
        \end{gather*}
        as $x\to\infty$, with multiplicities.

        \phantomsection\label{test:19842}\emph{Invariant measure, generated eigenforms and primes.} For each $n>0$ there is exactly one $G$-invariant probability measure $\mu$ on $G/(G(k)Z)$.
        For every form $f$, its vector belongs to the set generated by itself, and that set contains a vector having Satake data at cofinitely many places.
        If $f$ is such an eigenform, every member of its generated set generates that same set.
        Here generation requires the same scalar transformation laws and, for every invariant probability measure and every $\delta>0$, approximation by a finite complex linear combination of right translates with squared $L^2$ error $<\delta$ on inverse coset representatives.
        For every cuspidal class $\pi$, invariant $\mu$ and $\phi$ in its vector set, there exist a complete Hilbert space, a strongly continuous isometric representation with only trivial closed invariant subspaces, and $\xi$ such that

        \begin{gather*}
          \langle\xi,U_g\xi\rangle=\int\phi(y^{-1}g)\overline{\phi(y^{-1})}\,d\mu(y).
        \end{gather*}

        Cofinite equality of root multisets identifies any two isobaric objects.
        Finite-place components exist and are equivalent, smooth, admissible and unitarizable.
        The roots and conjugated roots characterize the two inverse factors.
        Epsilon data characterize the conductor and root number, which equal zero and one cofinitely.
        Existence of a Satake vector of value $a$ is equivalent to zero conductor and roots $a$.
        Occurring infinitesimal characters are precisely the recorded exponents.
        There is a form of its prescribed conductor at every place.
        For a conductor-level form, oldforms at local excess level $j$ in its translate span have dimension $\binom{n-1+j}{n-1}$.

        \phantomsection\label{test:22154}\emph{Induction of characters.} For each $K/k$ in the given inclusion chart, whenever the upstairs $P$ matches $B$ and its induction matches $A$, at a pointed ideal $\mathfrak P$, for every $c\in\mathrm{SU}_2$ and $\gamma\in W_{k,\mathfrak P}$ the finite character of $A$ equals $\sum_t\chi_B(t^{-1}\mathfrak P,t^{-1}\gamma t,c)$ over $k$-embeddings of $K$ in the fixed closure with their chosen representatives.
        For each complex embedding $e$ of the closure and each $u$, the complex-unit character downstairs is $\sum_t\chi_B(e\circ t|_K,u)$ in the source's transported charts; the same sum holds for the nontrivial-coset character.
        Under base change the finite characters are instead restricted, complex-unit characters agree, and the additional nontrivial-coset equality is required for real upstairs embeddings.
  \item[(11)] \phantomsection\label{clause:01.11}For each prime $\ell$ the chosen Gaussian period-ring construction has the laws of \S\ref{ssec:periods}.
        There exist simultaneously an isomorphism of pretilts $v$, an isomorphism $f$ between the two de Rham rings, an embedding $j$ of the polynomial semistable ring into the first de Rham ring, and two comparison maps.
        The Witt map induced by $v$ identifies the theta kernels, $v$ commutes with Galois action and $f$ extends the resulting Witt map and identifies the nonnegative filtration steps.
        A lift of a Galois action in the second ring is characterized by transport through $f$.
        The maps agree on constants, and the variable of the semistable ring goes to a logarithm of the specified compatible prime-power system.
        With these same maps the crystalline and semistable images, the two inclusions and their Frobenius operations, and the images of invariant period spaces agree.

        \phantomsection\label{condition:27339}\emph{The Gauss ring.} For each coefficient prime the Gauss period ring itself must satisfy its invariant and ring laws, in addition to existence of the five maps and parameters in this comparison.

        \phantomsection\label{test:27293}\emph{Gaussian norm before the five choices.} For every prime $\ell$, independently of the five compatible comparison maps, the Gaussian $B_{\max}$ is complete, has multiplicative norm and $\ell$ is a unit.
        Writing $i_b$ for the map out of $A_{\inf}$ and $[s]$ for a Teichmüller lift, $\|i_b([s]+\ell a)\|=\max(\|s^\sharp\|,\|\ell\|^{3/2}\|i_b(a)\|)$, $\|i_b(a)\|\le1$, and those $y$ with $\ell^ky=i_b(a)$ for some $k\in\mathbb N,a\in A_{\inf}$ are dense.
  \item[(12)] \phantomsection\label{clause:01.12}\phantomsection\label{data:27344}For a continuous rank-$r$ representation over the fixed algebraic closure of a number field $F$, transport along any identification with the model closure is globally de Rham exactly when localization at every embedding in $\overline{\bbQ}_{\ell}$ is de Rham.
        For each embedding $e$, the fixing group of the completion is the inverse image of the global fixing group, the localized matrices define a representation and agree with global matrices on every pair of elements intertwined by $e$.
        The two notions of crystalline and semistable agree.
        In the de Rham case the multiplicities of the Hodge weight multiset are exactly the dimensions of the graded pieces of the identity-embedding component.
        At every $v$ inducing the chosen prime, the original Fontaine condition is equivalent to the local period-pair condition on the Weil action extended by zero and the same monodromy matrix. \textup{(\hyperref[data:1002]{C3}, \hyperref[data:1008]{C4}, \hyperref[data:1010]{C5}, \hyperref[data:1516]{C7}, \hyperref[data:1840]{D1}, \hyperref[data:2192]{D2}, \hyperref[data:2645]{D3}, \hyperref[data:2775]{D4}, \hyperref[data:3837]{D5}, \hyperref[data:27053]{D14}, \hyperref[data:27070]{D15}, \hyperref[data:27079]{D16}, \hyperref[data:27084]{D17})}
  \item[(13)] \phantomsection\label{clause:01.13}\phantomsection\label{data:27383}For every continuous $\ell$-adic representation of the Galois group of a number field, embeddings into $\overline{\bbQ}_{\ell}$ exist and each embedding admits local data ($K$,$\rho$).
        Every such localization meets the representation predicate.
        The global de Rham condition is equivalent to all localizations being de Rham.
        Nonnegative weights are equivalent to all localizations being de Rham with their de Rham period space contained in filtration degree zero.
        Given any de Rham localization, the signed weight multiset is characterized by the dimensions of the graded pieces of its distinguished embedding part.
        The corresponding Tate-weight equality uses the natural-number multiset viewed in $\bbZ$. \textup{(\hyperref[data:2775]{D4}, \hyperref[data:27053]{D14}, \hyperref[data:27070]{D15}, \hyperref[data:27079]{D16}, \hyperref[data:27084]{D17})}
  \item[(14)] \phantomsection\label{clause:01.14}\phantomsection\label{data:27467}Over finite extensions of $\bbQ_{p}$ every prescribed variety has a cohomology realization with a local action in each degree, and each realizes purity of that degree.
        Over number fields there is a common Weil system and projective embedding.
        Every realization has pure local period data, with graded dimensions given by the Hodge multiplicities for each projective embedding.
        At each good place over $\ell$ it is crystalline and its Frobenius polynomial under the stated period test is the local Weil polynomial with $q_{v}=\ell ^{f}$.
        Alongside reciprocity away from $\ell$, every positive-rank irreducible geometric matching pair satisfies a common weight formula at all coefficient embeddings.
        There, sphericity is equivalent to crystallinity and the Iwahori condition to semistability.
        At each induced prime the Fontaine parameter exists, is Frobenius semisimple, and recovers the automorphic parameter. \textup{(\hyperref[data:8502]{C24})}

        \phantomsection\label{detail:4389}\emph{Reciprocity and local tests.} Fix a closure model and coefficient identification in positive rank.
        Every irreducible geometric representation has a matching algebraic cusp form.
        Two matching forms of that representation satisfy the prescribed isomorphism test.
        Given its matching form, a second continuous representation matches the form exactly when it is isomorphic to the first.
        For each irreducible geometric matching pair, after the coefficient identification is fixed, one integer $w$ works for all inducing embeddings $e$.
        Its archimedean pairs are $(w-2a,-w/2)$ with the multiplicity of the $a$th graded piece.
        The local-type equivalences require $e$ to induce the place $v$.
        The existence and comparison of every Fontaine pair concern the specified prime in the algebraic closure.
  \item[(15)] \phantomsection\label{clause:01.15}\phantomsection\label{data:27499}For a continuous representation $R$ on the fixed algebraic closure, every predicate $C(\Phi,N,q)$ preserved under simultaneous conjugation passes from the every-prime formulation to the formulation along embeddings.
        Both a closure identification and a coefficient-field isomorphism exist.
        For every closure identification, geometricity and a global weight $w$ at $\sigma$ give the weight-monodromy test at $w$ along embeddings.
        Geometric semisimple input gives semisimple Frobenius there.
        Arithmetic input of natural weight $w$ together with semisimplicity gives the weight-monodromy test at $w$ there as well. \textup{(\hyperref[data:1002]{C3}, \hyperref[data:1008]{C4}, \hyperref[data:19484]{C44}, \hyperref[data:19490]{C45}, \hyperref[data:8368]{D6}, \hyperref[data:22315]{D11}, \hyperref[data:25611]{D12})}
  \item[(16)] \phantomsection\label{clause:01.16}For every number field~$F$ the following conditions hold. \phantomsection\label{data:32011}Each finite place has a Weil element of degree $-1$.
        For every real embedding a complex extension, an associated conjugation and the specified quaternionic Weil element exist.
        Each archimedean embedding comes from a coefficient embedding for each $\ell$ and coefficient isomorphism.
        A continuous $\ell$-adic representation has continuous local restrictions unique up to conjugacy, with attached Grothendieck parameters away from $\ell$.
        Above $\ell$ it admits the prescribed local period realizations.
        Global de Rhamness is equivalent to existence of a Weil--Deligne pair at every finite place, with any two local pairs isomorphic.
        Semistability is detected by triviality on degree zero, unramifiedness or crystallinity by further vanishing of $N$.
        De Rham weights are read from the graded dimensions.
        Transport to a field model preserves existence and intertwines both the Weil action and monodromy.

        \phantomsection\label{detail:31982}\emph{Finite-place scope.} The global comparison uses precisely \hyperref[condition:31978]{the de Rham criterion} at finite places, including the separate existence of a local reading above $\ell$, the comparison in every reading and the semistable, zero-monodromy criterion.
  \item[(17)] \phantomsection\label{clause:01.17}\phantomsection\label{data:9572}Fix a number-field model $F$, an identification of algebraic closures, a prime $\ell$ and a continuous de Rham rank-$r$ representation.
        Transport the representation to the fixed closure.
        For every finite $v$, every embedding into $\overline{\bbQ}_{\ell}$ inducing the prescribed prime above $v$ and every Weil--Deligne pair $V$ at that prime, the Fontaine condition on its matrices holds exactly when $V$ satisfies the embedding-based Fontaine Weil--Deligne condition on the transported representation. \textup{(\hyperref[data:1002]{C3}, \hyperref[data:1008]{C4}, \hyperref[data:1516]{C7}, \hyperref[data:2192]{D2}, \hyperref[data:2645]{D3}, \hyperref[data:2775]{D4}, \hyperref[data:3837]{D5})}
  \item[(18)] \phantomsection\label{clause:01.18}Let $F$ be any number field, $\ell$ a prime and $\rho$ any continuous rank-$r$ representation of $G_F$ over $\overline{\bbQ}_\ell$.
        For each embedding $e:\overline F\hookrightarrow\overline{\bbQ}_\ell$ there exist a subgroup $H$ and a local matrix action $L$ with $H$ precisely the group fixing $e(F)$ and $L(g)=\rho(s)$ whenever $e\circ s=g\circ e$.
        The global de Rham condition is equivalent to the local fixed-vector condition on every such $(e,H,L)$, with both tests described in \S\ref{ssec:periods}.
  \item[(19)] \phantomsection\label{clause:01.19}\phantomsection\label{data:9600}For each $\ell$ there is a ring isomorphism between the two specified de Rham period rings.
        It carries each integral $\ell$-adic scalar to its usual image.
        For each absolute Galois element $g$ a candidate endomorphism is a lift of its integral action exactly when it intertwines the selected actions at every element through this isomorphism.
        The isomorphism sends the entire image of the first positive subring onto the indicated subring of the second model. \textup{(\hyperref[data:1840]{D1})}
  \item[(20)] \phantomsection\label{clause:01.20}\phantomsection\label{data:27568}The specified pair-factor axioms hold and central characters are supplied, including continuous characters of the local multiplicative group for irreducible local data.
        Every admissible local correspondence gives the Artin functional equation over every number field.
        The two shift conventions obey their dictionary and quadratic extensions in the field model have cyclic data.
        For a matching pair whose multiset is the $-w/2$ norm twist of a unitary multiset, the exact local comparison has constant weight $w$.
        Every $v$ above $\ell$ has an embedding inducing the prescribed prime.
        Over every finite $p$-adic coefficient subfield there is a Weil element of some positive degree.
        For smooth proper inputs over that field every realized cohomology action extending the Galois representation of degree $i$ is pure of weight $i$. \textup{(\hyperref[data:1002]{C3}, \hyperref[data:1008]{C4}, \hyperref[data:1516]{C7}, \hyperref[data:6030]{C17}, \hyperref[data:21805]{C63}, \hyperref[data:1840]{D1}, \hyperref[data:2192]{D2}, \hyperref[data:9685]{D8}, \hyperref[data:19504]{D10}, \hyperref[data:26086]{D13})}

        \phantomsection\label{detail:9405}\emph{Artin representations.} The global central character in positive rank is unique.
        For the epsilon function from every valid local triple, each continuous complex Galois representation has an attached family.
        For every such family, every dual family and auxiliary datum, one root number of absolute value one works for all $s$, almost all local epsilon factors equal one, and the inverse local polynomial at every finite place is the determinant for arithmetic Frobenius on the inertia invariants of the contragredient.
        The meromorphic completions have their Euler products for $\Re s>1$ and satisfy the functional equation off a discrete exceptional set in the codiscrete-filter sense.
        Their orders vanish for $\Re s\ge1$, $s\ne1$.
        The proper-purity clause requires one degree-$i$ cohomology realization whose action agrees with the ambient one on every restricted Galois element.
  \item[(21)] \phantomsection\label{clause:01.21}\phantomsection\label{data:4316}For every number field $F$, every Galois field extension $L/F$, and every height-one prime of the integers of $F$, there is a datum of Frobenius above that prime.
        The extension is quantified without a finite-degree hypothesis.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Eigenforms and covers}\label{stmt:02}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.cusp_forms_are_covers} (source lines 37627--37628). See \zcref{ssec:cover}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:02.01}For each number field $K$, rank $n\ge1$ and eigenform $f$ of rank $n$ over $K$, require the following assertion about $f$. \phantomsection\label{data:15347}
        The \hyperref[data:14087]{label map} and each prime class in the Frobenius cycle test take values in $C_K/U_K(1)$, the quotient by finite integral units with infinite component one.
        For every large world, theta, flow and cover $N$, assume the world is equipped and the cover is absolute.
        A labeling by $K$ then exists.
        For every such labeling there is one continuous homomorphism from its group to $\operatorname{U} (n)$.
        At cofinitely many places there is a labeled Frobenius, and every labeled Frobenius there has characteristic-root multiset equal to the parameters of $f$.
        The same homomorphism is irreducible on complex $n$-space, in the sense that every invariant subspace is zero or the whole space. \textup{(\hyperref[data:10215]{E1}, \hyperref[data:10655]{E3}, \hyperref[data:10684]{E4}, \hyperref[data:11768]{E8}, \hyperref[data:11873]{E9}, \hyperref[data:13707]{E10}, \hyperref[data:14087]{E11}, \hyperref[data:15257]{E13})}

        \phantomsection\label{test:15257}\emph{Entropy and separation.} For every alphabet $A$ of size $\ell>1$ of the specified form $\mathrm{Fin}(\ell)$ and countably infinite index type $I$, there is a sited chart $R$ with the following law.
        Under the uniform product probability $\mu$ on $A^I$, say that $k$ reads $n$ if it depends on finitely many coordinates and each fibre $[k]_x$ has measure $\ell^{-n}$.
        Set

        \begin{gather*}
          H(k\mid k')=\int\log_\ell\!\left(\frac{\mu([k']_x)}{\mu([k]_x\cap[k']_x)}\right)\,d\mu(x).
        \end{gather*}

        For all such $k,k'$ reading any $n,n'$, $d_2(R_k,R_{k'})\le\sqrt{H(k\mid k')}+\sqrt{H(k'\mid k)}$.
        The chart assigns $R_k$ by transporting a finite-coordinate indicator flag through a gate identifying the fibres of $k$ with equality on those coordinates.

        Independently there is a constant $c>0$ such that for every finite test count $J$ and $\epsilon>0$, arbitrarily large $n$ have the following property.
        For every $J$-tuple of integers $k_j\ge0$ and arbitrary matrices $g_j$ on $\{0,1\}^{k_j}\times\{0,1\}^n$, there is a single neutral subspace $X$ on $\{0,1\}^n$ for which $c\le m_X(\mathrm{swap})$ and $c\,m_X(g_j)\le\epsilon+(k_j/n)^c$ for every $j$.
        For a matrix $g$ on $K\times I$ and a subspace $X$ on $I$, put $Y=X.\mathrm{right}(K)$, the independent right-coordinate copies. Here $m_X(g)=(\mathrm{rk}(gY\vee Y)-\mathrm{rk}(Y))/(|K||I|)$.
        The swap test uses two copies of the $n$-bit index set.
        The third equipped-world field chooses one scale and wide matrices for all embeddings, with unit $[K:\mathbb Q]^{-1}$ and compatibility under restriction.

        \phantomsection\label{test:23353}\emph{Common coefficient embeddings and duality.} In 02.01 the form retains its original base field throughout.
        Every large equipped absolute cover has a real Weil homomorphism satisfying both the infinite-place and carrying tests.
        For every label of a cover, positive rank and specified form with a restricting unitary representation, one real isobaric singleton realizes the attached dual and satisfies its Satake and unramifiedness tests at every place off the form's exceptional set.
        Each number field has a model, eigenforms at each positive rank, for each field-model chart a unique cuspidal preimage of every such form, and a form for every unitary cuspidal input.
        For each $D$ satisfying the Langlands condition and each group identification $f$ satisfying the everywhere condition, one chooses embeddings $i_p:\overline{\mathbb Q}\to\overline{\mathbb Q}_p$ before any field, label or chart, with $a\in D.P_p\iff|i_p(a)|<1$ for integral $a$.
        For each such field, label and chart some $y$ then realizes the comparison.
        Duality of $A$ with $\rho$ means precisely that $A$ is unitary and, cofinitely in $v$, every labeled Frobenius has the Satake eigenvalues of $A$ in the transported chart.
        This last implication needs no local existence assumption.
        The same $y$ and $i_p$ govern all constituents and representations in the comparison.
  \item[(2)] \phantomsection\label{clause:02.02}\phantomsection\label{data:23353}There jointly exist a large equipped world, a theta datum, a flow $Z$, an absolute cover $N$ of this theta and flow, and a continuous real Weil homomorphism into $Z$ realizing the infinite place. These same data can be used for all number fields and forms in \hyperref[clause:02.01]{(1)}. Each eligible real-place realization carries a compact Langlands datum, its local parameter comparison and an isomorphism of its group with $Z$ satisfying the group and all-place comparison. Independently there exists a local correspondence and for each field a function of every complex embedding, parameter system and real Weil element satisfying the archimedean character test. The field models must realize positive-rank eigenforms in both directions.
        Fix a cover $N$, Langlands datum $D$ and topological group identification $f$ satisfying compatibility at every place.
        There is one choice of coefficient embedding for every prime $p$ detecting membership in $D$'s distinguished prime by norm less than one.
        For each number field $K$, labeling of $N$ over $K$ and model $k\simeq K$, an element $y$ identifies the labeled subgroup with the conjugated subgroup over $k$.
        Under that identification the unitary representations have unique dual isobaric multisets, and every unitary multiset has a representation determined up to common conjugacy.
        Rank agrees, a singleton corresponds to positive-rank irreducibility, and equality of the specified cofinite Frobenius data characterizes the dual relation.
        The same choices give the stated restrictions and match each eigenform over $K$. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:9793]{C34}, \hyperref[data:9804]{C35}, \hyperref[data:9890]{C37}, \hyperref[data:10215]{E1}, \hyperref[data:10655]{E3}, \hyperref[data:10684]{E4}, \hyperref[data:11768]{E8}, \hyperref[data:14087]{E11})}

        \phantomsection\label{condition:15238}\emph{Separation and readings.} The equipment must satisfy the \hyperref[test:15257]{separation and entropy bounds}. The dual relation requires both unitarity of the multiset and the cofinite comparison with every labelled Frobenius.
        For every large equipped world, every absolute cover has a real-place witness and a witness that it carries the required data.
        Under the restriction hypothesis a singleton real isobaric multiset is unramified and has the prescribed Satake value at every place outside the supplied exceptional set.
        One family of coefficient embeddings is chosen before all labels and charts.
        Each chart may use its own conjugator.
  \item[(3)] \phantomsection\label{clause:02.03}\phantomsection\label{data:32677}For every number field, positive rank and real central exponent, a cuspidal representation with that exponent exists.
        Fix any cover and labeling over $F$.
        If the world is large and equipped and the cover absolute, labeled Frobenius exists cofinitely often in every rank comparison.
        Each cuspidal representation matches an irreducible continuous representation of the cover group, unique up to conjugacy among semisimple matches.
        Unitary central action is equivalent here to conjugacy into a unitary group.
        Each irreducible cover representation has exactly one cuspidal match.
        For compact Langlands data identified with the flow at all places, each previously specified unitary dual comparison induces the analogous comparison for semisimple complex representations, with rank and cofinite characteristic-root matching. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:8638]{C25}, \hyperref[data:8648]{C26}, \hyperref[data:8652]{C28}, \hyperref[data:9804]{C35}, \hyperref[data:9890]{C37}, \hyperref[data:21741]{C62}, \hyperref[data:10215]{E1}, \hyperref[data:10655]{E3}, \hyperref[data:10684]{E4}, \hyperref[data:11768]{E8}, \hyperref[data:11873]{E9}, \hyperref[data:13707]{E10}, \hyperref[data:14087]{E11}, \hyperref[data:15257]{E13})}
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Ramanujan and Selberg bounds}\label{stmt:03}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.ramanujan_selberg} (source lines 37630--37632). See \zcref{ssec:ram}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:03.01}Fix any valid triple $(a,\varepsilon,\mathrm{rec})$ as in \S\ref{ssec:local} and any number field~$F$. \phantomsection\label{data:23632}Take any rank $n$ and any cuspidal representation with unitary central action.
        At each finite or infinite place choose a nonzero vector and an invariant probability on the adelic quotient such that its Petersson self-coefficient on the local special linear group belongs to $L^p$ for every Haar measure and every real $p>2$. Every corresponding parameter family satisfies the finite special-block and archimedean radial tests of \S\ref{ssec:ram}. Every entry of every realized spherical Satake multiset at a finite place has absolute value one.
        The Satake clause applies where a multiset is realized. \textup{(\hyperref[data:8242]{C23}, \hyperref[data:8638]{C25}, \hyperref[data:8648]{C26}, \hyperref[data:8650]{C27}, \hyperref[data:8813]{C30})}
  \item[(2)] \phantomsection\label{clause:03.02}Independently take any intermediate field $k\subset\overline{\bbQ}$ of finite degree and any positive rank~$n$. \phantomsection\label{data:22882}The declared form dictionary identifies cusp eigenfunctions with their generating cuspidal representation and realizes a unitary cuspidal input by an eigenvector.
        For every such representation its finite components are admissible, generic and have invariant inner products, their coefficients satisfy almost-square-integrability and the stated exponent bound, and realized spherical entries have modulus one.
        The finite inverse factors have entries of absolute value $q_{v}^{-j/2}$ for natural $j$.
        At every archimedean embedding twice the real part of each exponent is integral, with stronger vanishing on the prescribed invariant vectors.
        Global coefficients formed from cusp vectors and an invariant measure satisfy the indicated tests at every place.
        The remaining clauses relate these conclusions to the Laplace spectrum, Hecke operators, local definitions and Artin matching in every positive rank. \textup{(\hyperref[data:682]{C2}, \hyperref[data:1008]{C4})}
        For the ramified bound, $0<i<n$ and $y$ is a nonzero vector of the local component fixed by $u(X)$ for every integral upper-right $i$ by $n-i$ block $X$.
        For some uniformizer $\varpi$ the sum of $\rho(u(\widetilde X)\operatorname{diag}(\varpi I_i,I_{n-i}))y$ over all such blocks $X$ over the residue field, using the chosen integral lifts $\widetilde X$, equals $cy$.
        The assertion is $|c|\le q_v^{i(n-i)/2}$ for every eigenvalue realized in this manner.

        \phantomsection\label{condition:22864}\emph{Spherical and ramified bounds.} For an invariant measure $\mu$ on the quotient by the rational points and centre, a unitary central character and two square-integrable cusp forms $f,f'$ of that character, $y\mapsto f(y^{-1}g)\overline{f'(y^{-1})}$, evaluated on quotient representatives, is absolutely integrable for each $g$.

        \phantomsection\label{test:22882}\emph{Seven positive-rank assertions.} For every field model $k$ and $n>0$, the following conditions hold.
        The form comparison gives the adelic chart and unique quotient probability, unique realization for an eigenform, characteristic-root agreement iff belonging to that realization, agreement for every cusp form with some unitary representation, a converse eigenform matching every spherical and infinite place, and finite-model vectors giving cusp eigenforms in each chart.
        Under an invariant measure every bounded vector in a unitary realization is a square-integrable cusp form for a single unitary central character attached to that realization.

        For each unitary cuspidal realization its finite components are admissible, have invariant inner product and are generic.
        All local coefficients satisfy the $L^p$ test for each $p>2$ and every Haar measure on $\mathrm{PGL}$, with $|c|$ descending to the quotient and a Haar measure there existing.
        Every two realizing cusp vectors have a global quotient coefficient satisfying this test at all places.
        Spherical roots have modulus one.
        At an arbitrary finite place the inverse local factor is given by roots of moduli $q_v^{-j/2}$ with $j\in\mathbb N$.
        Its level eigenvalue at $0<i<n$ satisfies $|c|\le q_v^{i(n-i)/2}$.
        At infinity $2\Re z\in\mathbb Z$ for every exponent and the Casimir eigenvalue is $\sum z^2-(n^3-n)/12$.
        For a nonzero real special-orthogonal-fixed or complex unitary-fixed vector, all exponents are purely imaginary, with Laplace bound $(n^3-n)/24$ at a real place or negative Casimir magnitude at least $(n^3-n)/12$ at a complex place.

        Independently each pair of square-integrable cusp vectors of the same unitary central character gives an integrable coefficient kernel at every translate and the all-place $L^p$ bound.
        For a compact-fixed cusp eigenvector and a chosen uniformizer the spherical block operator has bound $\binom ni q_v^{i(n-i)/2}$ for $0\le i\le n$.
        Every spherical-at-$\tau$ form with infinitesimal character $l$ has $\Re z=0$ for all $z\in l$.
        For a good local representation with invariant inner product, the Casselman bound is equivalent to almost square integrability of all coefficients. Under genericity it is also equivalent to vanishing of all parameter exponents.
        Finally there is an algebraic-closure chart, and for each such chart every finite Artin matrix realization has a dual complex Galois representation and conversely, with a single change of basis intertwining $R(g)$ and the inverse transpose of the Galois matrices on corresponding elements.
        Each match gives a unique isobaric sum, distinguished among unitary sums by cofinite polynomials and giving the polynomial at every spherical place.
  \item[(3)] \phantomsection\label{clause:03.03}For each number field~$F$ one has the following archimedean statements. \phantomsection\label{data:31430}Fix $n>0$ and an embedding $\tau :F\to \bbC$.
        Some cuspidal representation with unitary central action exists in that rank.
        At a real $\tau$ the local real parameter predicate holds, a field isomorphism of the completion with $\bbR$ exists, and each such isomorphism and each unitary cuspidal representation admit an infinite component satisfying the indicated parameter condition.
        At a nonreal $\tau$ the complex local predicate holds and there is a continuous isomorphism of the completion with $\bbC$ extending $\tau$.
        The analogous component exists for each such continuous extending isomorphism and each unitary cuspidal representation. \textup{(\hyperref[data:8638]{C25}, \hyperref[data:8648]{C26}, \hyperref[data:8650]{C27})}

        \phantomsection\label{detail:31410}\emph{Archimedean classification.} Each unitary representation has a parameter determined up to equivalence: for every candidate, correspondence is equivalent to its equivalence to the chosen parameter.
        A parameter of one input corresponds to a second exactly when the two inputs are equivalent.
        When that parameter also corresponds to a specified module, the input is its Langlands quotient and an exponent-zero parameter makes it a model.
        The eight temperedness tests for the pair include real-part zero, uniform boundedness of the parameter, existence of a parameter of real-part zero on a model, almost square integrability for a nonzero diagonal coefficient on the determinant kernel, for some nonzero coefficient on the group, and for all coefficients, the Harish--Chandra bound and weak containment in the regular representation.
        A weakly regular example exists in every tested rank and a non-weakly-regular example in every rank at least two.
  \item[(4)] \phantomsection\label{clause:03.04}\phantomsection\label{data:4274}Fix positive integers $n,N$. Let $f$ be a nonzero bounded function on $\mathrm{GL}_n(\bbR)$, right invariant under orthogonal similitudes and left invariant under the principal congruence subgroup of level $N$ in $\mathrm{SL}_n(\bbZ)$.
        After every integral special-linear translate, its constant term obtained by integrating a proper upper unipotent block over the box $[0,N]^{i(n-i)}$ vanishes.
        If it has infinitesimal character $L$, every $z\in L$ has real part zero.
        Separately, if $f$ is smooth and $-\tfrac12\sum_{a,b}D_{ab}D_{ba}f=cf$, where $D_{ab}$ differentiates right translation by the elementary one-parameter subgroup, then $c$ is real and $c\ge(n^3-n)/24$.
  \item[(5)] \phantomsection\label{clause:03.05}\phantomsection\label{data:32048}For every rank $n$ there exists a Haar measure on the kernel of determinant in $\operatorname{GL} (n,k)$, for $k$ equal to any finite completion of any number field and separately for $k=\bbR$ and $k=\bbC$.
        The statement specifies existence without a choice of normalization.
  \item[(6)] \phantomsection\label{clause:03.06}\phantomsection\label{data:31131}Over each number field $F$ in every positive rank $n$ the archimedean cusp functions are the indicated central span of restrictions of unitary cuspidal vectors and are bounded.
        Every such representation has a nonzero restricted vector.
        Nonzero cusp functions have half-integral real parts of infinitesimal parameters.
        At the specified compact-invariant vectors the real-part condition strengthens to zero and the Laplace lower bounds are ($n^{3}-n$)/$24$ at real places and ($n^{3}-n$)/$6$ at complex places, with the corresponding summed bound for the total operator.
        The hyperbolic-space and Hecke comparisons hold, and every weight has some level, character, spectral parameters and nonzero eigenform.
        For every positive rational level, the classical and adelic tests for forms, nonvanishing and Hecke action agree with the stated translations.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Standard and pair functions}\label{stmt:04}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.riemann_hypothesis_standard_and_pairs} (source lines 37634--37637). See \zcref{ssec:rh}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:04.01}Fix any valid triple $(a,\varepsilon,\mathrm{rec})$ as in \S\ref{ssec:local} and any number field~$F$.
        Clauses (1)--(4) use these same inputs. \phantomsection\label{data:23636}Fix a nonempty finite list of representations over $F$ and a family $\psi$ realizing their isobaric sum with all exponents zero.
        There is a real multiset $T$ whose multiplicity at $t$ counts the constituents with Satake family \{ $q_v^{it}$ \}.
        The dual functional equation and root-number condition hold, and every entire function agreeing in $\operatorname{Re} (s)>1$ with the prescribed pole-cleared completed product has order at most one and all zeros on $\operatorname{Re} (s)=1/2$.
        For a second such nonempty list and every tensor family $\chi$ of the two sums, $\chi$ is isobaric with exponent zero and satisfies the same assertions with a new $T$.
        Its multiplicity at $t$ counts ordered pairs admitting Satake families related at $v$ by $z \mapsto q_v^{it} /z$. \textup{(\hyperref[data:8117]{C21}, \hyperref[data:8242]{C23}, \hyperref[data:8638]{C25}, \hyperref[data:8796]{C29}, \hyperref[data:8821]{C31}, \hyperref[data:8851]{C32}, \hyperref[data:23577]{C81})}
        For each closed strip $x\le\Re s\le y$ the numerator $E$ and reflected dual numerator $E^{\prime}$ are each bounded by a constant throughout the strip. The exponent in the growth condition is zero for both.
  \item[(2)] \phantomsection\label{clause:04.02}\phantomsection\label{data:32941}Fix an isobaric decomposition with constituent families $\phi _{i}$, exponents $x_{i}$ and sum $\psi$.
        For every real set $u$, $\psi$ is isobaric in $u$ exactly when all $x_{i}$ belong to $u$.
        There are pole multisets $P_{i}$, containing $z$ once or zero times according to the corresponding norm-power test.
        Each constituent completion has zeros at real part $1/2-x_{i}$, and the completion for the sum is their product with the sum of pole divisors.
        The local factors, epsilon factors and conductors multiply.
        For a second such decomposition and every tensor family $\chi$ with chosen constituent tensors $\tau _{ij}$, $\chi$ is isobaric in $u$ exactly when all $x_{i}+x'_{j}$ lie in $u$.
        Each $\tau _{ij}$ is isobaric at its individual sum, and the same factorization holds with a pole at $z$ precisely for pairs passing the twisted-duality test there. \textup{(\hyperref[data:8117]{C21}, \hyperref[data:8242]{C23}, \hyperref[data:8638]{C25}, \hyperref[data:8796]{C29}, \hyperref[data:8821]{C31}, \hyperref[data:8851]{C32}, \hyperref[data:23577]{C81})}
  \item[(3)] \phantomsection\label{clause:04.03}\phantomsection\label{data:32948}Every cuspidal representation has exactly one real central exponent in the stated convention.
        Any finite list of cuspidal representations has an isobaric sum family of the sum of their ranks, together with a list of central exponents and one corresponding family per constituent.
        For each complex $z$ there exists a rank-one cuspidal representation of exponent $-\operatorname{Re} (z)$ satisfying the norm-power test at $z$.
        For every cuspidal $\pi$ of exponent $x$ and every $z$ there exists a cuspidal representation of the same rank with exponent $-x-\operatorname{Re} (z)$ satisfying the twisted-duality test with $\pi$. \textup{(\hyperref[data:8242]{C23}, \hyperref[data:8638]{C25}, \hyperref[data:8648]{C26}, \hyperref[data:8652]{C28}, \hyperref[data:8796]{C29}, \hyperref[data:8821]{C31})}
  \item[(4)] \phantomsection\label{clause:04.04}\phantomsection\label{data:32955}Given a number-field model isomorphism $\sigma$ and a family $\psi$ corresponding to the multiset $A$, the global epsilon function for every auxiliary choice equals that of $A$, and the global conductor norm of $\psi$ is a conductor for $A$.
        For each real set $u$, $\psi$ is isobaric in $u$ exactly when the exponent set of $A$ lies in $u$.
        The pole-cleared completion obeys the functional equation and its zero-line conditions with exponent set and pole multiset from $A$ and root-number modulus |$\varepsilon (A,1/2)$|. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:8117]{C21}, \hyperref[data:8242]{C23}, \hyperref[data:8796]{C29}, \hyperref[data:23575]{C80}, \hyperref[data:23577]{C81}, \hyperref[data:24048]{C85}, \hyperref[data:24050]{C86})}
  \item[(5)] \phantomsection\label{clause:04.05}\phantomsection\label{data:22064}For each unitary isobaric multiset over a number field the asserted completion has the Riemann property with shift zero and its own pole multiset.
        Its dual remains unitary and has the negated pole multiset.
        Every common real norm twist by $x$ satisfies the Riemann property with shift $x$ and the original pole multiset. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6026]{C15}, \hyperref[data:6030]{C17}, \hyperref[data:6034]{C19}, \hyperref[data:21805]{C63}, \hyperref[data:21812]{C65}, \hyperref[data:22055]{C73})}
  \item[(6)] \phantomsection\label{clause:04.06}\phantomsection\label{data:22067}Each cuspidal constituent $\pi$ over a number field admits a real $x$ and a constituent $\pi _{0}$ with unitary action such that $\pi$ is its norm twist by $x$.
        The singleton $\{\pi\}$ has the asserted Riemann property at shift $x$ and with the pole multiset of \{$\pi _{0}$\}. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6018]{C12}, \hyperref[data:6022]{C14}, \hyperref[data:21805]{C63}, \hyperref[data:21812]{C65}, \hyperref[data:22055]{C73})}
  \item[(7)] \phantomsection\label{clause:04.07}\phantomsection\label{data:22069}For every pair of unitary isobaric multisets $A$,$B$ over $k$ there is one unitary $Y$ of product rank.
        At every finite, real and complex place its parameter is the tensor parameter of the pair, and the corresponding assertion holds for its dual and the two dual inputs.
        Its pole multiplicity at $t$ counts the ordered constituent pairs satisfying the source's twisted-duality relation at $t$.
        The completed function assertion for $Y$ uses shift zero and this very pole multiset. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:1516]{C7}, \hyperref[data:6026]{C15}, \hyperref[data:6028]{C16}, \hyperref[data:6030]{C17}, \hyperref[data:6034]{C19}, \hyperref[data:9917]{C38}, \hyperref[data:9926]{C39}, \hyperref[data:9928]{C40}, \hyperref[data:21812]{C65}, \hyperref[data:21871]{C66}, \hyperref[data:22055]{C73})}
  \item[(8)] \phantomsection\label{clause:04.08}\phantomsection\label{data:24063}For every allowed number field $k$ each singleton cusp form has a singleton set of exponents.
        For any isobaric multiset $A$ its exponent set is finite and equals, at every finite place, the set of second coordinates occurring in its finite parameter.
        The stated unitarity condition is equivalent to containment in \{$0$\}.
        Dualizing negates the set.
        The pole multiplicity at $z$ counts occurrences in $A$ of the norm-power character at $-z$, and dualizing negates the whole pole multiset. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:1516]{C7}, \hyperref[data:6018]{C12}, \hyperref[data:6026]{C15}, \hyperref[data:6030]{C17}, \hyperref[data:6034]{C19}, \hyperref[data:9917]{C38}, \hyperref[data:21810]{C64}, \hyperref[data:24048]{C85}, \hyperref[data:24050]{C86})}
  \item[(9)] \phantomsection\label{clause:04.09}\phantomsection\label{data:24067}For each isobaric multiset $A$ over $k$, continuations ($\Xi$,$f$) and ($\Xi '$,$f'$) of $A$ and its dual exist together with $\Xi (s)=\varepsilon (A,s)\Xi '(1-s)$ for every $s$.
        Local epsilon factors equal one at cofinitely many finite places.
        At every $s$ the global epsilon factor is the product of the singleton epsilon factors counted with multiplicity.
        Some conductor value $C$ and nonzero $\eta$ work simultaneously in $\varepsilon (A,s)=\eta C^{1/2-s}$ for all $s$. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6026]{C15}, \hyperref[data:6034]{C19})}
  \item[(10)] \phantomsection\label{clause:04.10}\phantomsection\label{data:24071}For each pair $A$,$B$ of isobaric multisets over $k$ there is a multiset $Y$ realizing their product at finite and infinite places, with its dual realizing the product of the duals.
        Every multiset whose finite parameters agree with the stated tensor parameters at cofinitely many places equals $Y$.
        Its rank is the product of the ranks, its exponent set is the set of pairwise sums, and its pole multiplicity at $z$ counts ordered constituent pairs for which twisting the second by $z$ gives the contragredient of the first. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:1516]{C7}, \hyperref[data:6026]{C15}, \hyperref[data:6028]{C16}, \hyperref[data:6034]{C19}, \hyperref[data:9917]{C38}, \hyperref[data:21805]{C63}, \hyperref[data:21871]{C66}, \hyperref[data:24048]{C85}, \hyperref[data:24050]{C86})}
  \item[(11)] \phantomsection\label{clause:04.11}\phantomsection\label{data:33594}For each $k$ there is a unique integer-valued order function on isobaric multisets and complex arguments satisfying the order conditions.
        For every continuation ($\Xi$,$f$) of $A$, dividing $\Xi (s)$ by the product of ($s-z$)($s-1-z$) over its pole multiset gives its completed function.
        If $A$ is nonzero, $\Xi$ fails the order-strictly-less-than-one predicate.
        Both functions in the continuation pair are unique, and for any continuation of $B$ their componentwise products form a continuation of $A+B$. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6026]{C15}, \hyperref[data:24050]{C86})}

        \phantomsection\label{detail:33584}\emph{Orders of the completion.} A real norm twist by $x$ changes $\mathrm{ord}_A(s)$ to $\mathrm{ord}_A(s+x)$.
        The order is additive in constituents and is invariant under duality with $s\mapsto1-s$.
        A real exponent $x$ occurs precisely when at least one positive-order point lies on $\Re s=1/2-x$, and equivalently when infinitely many do.
        If no exponent occurs together with its translate by $1/2$, each positive pole count gives order equal to the negative of that count.
        For each cusp $\pi$ there are infinitely many $s$ at which $\{\pi,|\cdot|^{1-s}\}$ has nonnegative order. Independently, for every $s\in\mathbb C$ the singleton $\{|\cdot|^{1-s}\}$ has order $-1$ at $s$.
  \item[(12)] \phantomsection\label{clause:04.12}\phantomsection\label{data:33538}For each admissible local correspondence and number field $F$, finite multisets of cuspidal representations have parameter families of total rank, unique up to the specified isomorphism.
        Each isobaric family determines a unique such sum.
        An integer order function exists for all sums and complex arguments simultaneously.
        Every completion realizes this order, which is additive over constituents and is preserved under duality and $s\mapsto 1-s$.
        Its value is the nonnegative order from constituents with exponent $1/2-\operatorname{Re} (s)$ less the two norm-power multiplicities at $s$ and $s-1$.
        A real exponent occurs exactly when the corresponding vertical line has infinitely many positive-order points.
        The function also satisfies the indicated cancellation, dual-product pairing and singleton cuspidality criteria.

        \phantomsection\label{test:33522}\emph{Orders and cancellation.} For every multiset $A$ there is a meromorphic completion with the indicated Euler product whenever $\operatorname{Re}s>1-x$ for every occurring central exponent $x$.
        All such completions have the same integer order $o(A,s)$, positive at zeros, additive over multiset entries.
        Each $A$ has one dual $A^\vee$ and each nonempty $A$ has one adjoint $X$ defined by realizing $A\otimes A^\vee$ as $X$ plus a rank-one constituent with Satake roots $\{1\}$.
        One has $o(A^\vee,1-s)=o(A,s)$.
        Let $P(A,z)$ count constituents with Satake family $\{q_v^z\}$ and $Z$ be the submultiset of central exponent $1/2-\operatorname{Re}s$.
        Then $o(Z,s)\ge0$ and $o(A,s)=o(Z,s)-P(A,s)-P(A,s-1)$.
        An exponent $x$ occurs exactly when infinitely many $s$ on $\operatorname{Re}s=1/2-x$ have $o(A,s)>0$.
        For each constituent $\pi$ there are infinitely many $s$ at which some $\nu$ with Satake family $\{q_v^{s-1}\}$ satisfies $o(\{\nu\},s)=-1$ and $o(\{\pi,\nu\},s)\ge0$.

        For any product $Y$ of $A,B$, its exponent set is the sum of their exponent sets, and $P(Y,z)$ counts ordered pairs of entries whose Satake root systems are $a_v$ and $\{q_v^z/\alpha:\alpha\in a_v\}$.
        Put $\langle A,B\rangle=\sum_\pi A(\pi)B(\pi)$, counting equal entries with multiplicity.
        If $B'$ is dual to $B$, then for every product $Z$ of $C,B'$ one has $\langle Y,C\rangle=\langle A,Z\rangle$, and if $Y$ is unitary $o(Y,1)=-\langle A,B'\rangle$.
        If $X,Z$ are the respective adjoints of $A,B$ and $W$ is a product of $X,Z$, then $|Y|=1$ exactly when $|A|=|B|=1$ and $X,Z$ are disjoint.
        For singleton $A,B$ this is equivalent also to $o(W,1)\ge0$, and $o(W,1)=1-\langle Y,Y\rangle$.
  \item[(13)] \phantomsection\label{clause:04.13}\phantomsection\label{data:21884}For every pair of cusp forms over $k$ and every finite $v$, the chosen additive character is good.
        For every good character $\psi$, a pair of local Euler polynomials $P$,$P^{d}$ and an epsilon function $\varepsilon$ realizing the pair factors exists.
        For every realization and every complex $s$, $P(q_{v}^{-s})$ and $P^{d}(q_{v}^{-s})$ equal the inverse factors of the tensor parameter and its dual, respectively, and $\varepsilon (s)$ equals the epsilon function of that tensor parameter with additive character $\psi$. \textup{(\hyperref[data:344]{C1}, \hyperref[data:1008]{C4}, \hyperref[data:1516]{C7}, \hyperref[data:6018]{C12}, \hyperref[data:6022]{C14}, \hyperref[data:21871]{C66})}
  \item[(14)] \phantomsection\label{clause:04.14}For every complex zero $s$ of Mathlib's Riemann zeta function, if $s\ne 1$ and $s\ne-2(n+1)$ for every $n\in\bbN$, then $\Re s=1/2$.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Base change, induction and strong Artin}\label{stmt:05}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.base_change_induction_strong_artin} (source lines 37639--37641). See \zcref{ssec:bc}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:05.01}Fix any valid triple $(a,\varepsilon,\mathrm{rec})$ as in \S\ref{ssec:local} and any number field~$F$.
        This clause and (2) use the same field and correspondence. \phantomsection\label{data:23641}Fix any extension $K/F$ of number fields, rank $n$ and set $u$ of real exponents.
        Each rank-$n$ family over $F$ isobaric with exponents in $u$ has a restriction to $K$, and every restriction is isobaric there with exponents in $u$.
        In the other direction each rank-$n$ family over $K$ isobaric with exponents in $u$ has an induced family over $F$ of rank $n[K:F]$, and every such induction is isobaric with exponents in $u$. \textup{(\hyperref[data:8242]{C23}, \hyperref[data:8796]{C29}, \hyperref[data:23577]{C81})}
  \item[(2)] \phantomsection\label{clause:05.02}\phantomsection\label{data:23645}Each continuous rank-$n$ complex representation $r$ of the absolute Galois group of $F$ has a matching parameter family.
        Every matching family $\psi$ is isobaric with exponent zero, and is cuspidal exactly when $r$ is irreducible.
        Among continuous rank-$n$ representations those matching $\psi$ are exactly those related to $r$ by a single $X\in\mathrm{GL}_n(\bbC)$ satisfying $Xr(g)=r'(g)X$ for all $g\in G_F$.
        For $n>0$ the completion has the Riemann property with zero repeated $\operatorname{dim} (r^{G})$ times in the edge-pole data.
        Conversely, for every isobaric family of exponent zero, a continuous matching complex representation exists exactly when each archimedean parameter is trivial on each Weil element whose quaternion coordinate is a complex scalar. \textup{(\hyperref[data:8117]{C21}, \hyperref[data:8242]{C23}, \hyperref[data:8796]{C29}, \hyperref[data:19494]{C46}, \hyperref[data:23577]{C81})}
  \item[(3)] \phantomsection\label{clause:05.03}\phantomsection\label{data:23021}The chosen local correspondence is required to satisfy its axioms.
        For the modeled extensions, base change and induction of isobaric multisets respect the embeddings and satisfy the stated local and completed-factor laws, reciprocity, cuspidality, tower and Galois-orbit comparisons.
        For a cyclic datum, invariant unitary cuspidals upstairs admit unitary cuspidal descent, with the dual statement for induction and character twists.
        Weak products of unitary sums exist, and each cyclic quotient presentation gives cyclic-extension data. A Langlands group exists.
        For every admissible global datum, restriction of a compatible parameter tests base change and the coset-sum formula for its trace tests induction.
        Unitary inputs admit global parameters unique up to dual-group conjugacy, and every continuous unitary representation of the $L$-group has a unique isobaric lift whose cusp status and pole counts are read from the composite parameter. \textup{(\hyperref[data:1590]{C8}, \hyperref[data:1597]{C9}, \hyperref[data:9804]{C35}, \hyperref[data:9890]{C37})}

        \phantomsection\label{detail:22938}\emph{Group tests.} The independently selected finite correspondence satisfies its local laws.
        In the group comparison the upstairs and downstairs multisets must both be unitary and both must match their respective parameters.
        Choose coset representatives lifting the specified embeddings.
        Induction is equivalent to the character identity on every downstairs element, with an upstairs character term for each representative taking its conjugate into the upstairs subgroup.
        The lift of each eligible unitary $L$-representation is tempered at finite and infinite places and has a contragredient lift.
  \item[(4)] \phantomsection\label{clause:05.04}\phantomsection\label{data:25276}For each field extension $k\subset K$ and fixed multiset $B$ over $K$, every base-change preimage $A$ inherits unitarity and $L$-algebraicity from $B$.
        For unitary $B$ represented by $r$ of a Langlands datum, $B$ descends precisely when $r$ extends to a representation for $k$ agreeing on the subgroup over $K$.
        If an $\ell$-adic $\tau$ corresponds to $B$ for a chosen closure and coefficient identification and restriction map, descent is equivalent to existence of $\rho$ over $k$ restricting exactly to $\tau$.
        Every such $\rho$ is geometric and semisimple. \textup{(\hyperref[data:6026]{C15}, \hyperref[data:6030]{C17}, \hyperref[data:9793]{C34}, \hyperref[data:9804]{C35}, \hyperref[data:9890]{C37}, \hyperref[data:9954]{C41}, \hyperref[data:19484]{C44}, \hyperref[data:19490]{C45}, \hyperref[data:19497]{C47}, \hyperref[data:22922]{C75}, \hyperref[data:22936]{C77}, \hyperref[data:24767]{C89}, \hyperref[data:24777]{C90})}
  \item[(5)] \phantomsection\label{clause:05.05}\phantomsection\label{data:25282}Fix a cyclic extension datum for $K/k$ with the stated generator $\sigma$ and character $\eta$.
        A multiset $B$ over $K$ comes by base change from $k$ if and only if conjugating it by $\sigma$ fixes it.
        A multiset $A$ over $k$ comes by induction from $K$ if and only if twisting it by $\eta$ fixes it.
        Each equivalence includes existence of the corresponding preimage. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6026]{C15}, \hyperref[data:6032]{C18}, \hyperref[data:22922]{C75}, \hyperref[data:22927]{C76})}

        \phantomsection\label{test:1775}\emph{Cyclic normalization and rank-one twists.} In the cyclic quotient model $k\subset K$, the chosen $s\in G_k$ restricts to $\sigma$ on $K$.
        A homomorphism $G_k\to\mathbb Z/d\mathbb Z$ has kernel $G_K$ and sends $s$ to the residue class of $1$.
        A complex multiplicative character $\chi$ with the same kernel gives $\eta$ by the idèle character equality at every idèle.
        Thus a separate numerical value of $\chi(s)$ is unnecessary to this definition.
        A sum upstairs lies in the base-change image iff fixed by $\sigma$, and a sum downstairs is induced iff fixed by twisting by $\eta$.
        The family model tests twist invariance against every rank-one cuspidal $\chi$ having an Artin realization trivial on a compatible restriction from $G_K$.
        Clause 05.08 instead quantifies every Galois extension and uses $H^2$ and the cardinality-divisibility law above.
  \item[(6)] \phantomsection\label{clause:05.06}\phantomsection\label{data:25285}For a Galois extension $K/k$ and a cuspidal $\pi$ upstairs, some cuspidal $\tau$ downstairs has base change containing $\pi$.
        Now take any downstairs cuspidal $\tau$. For every base change $B$ of $\{\tau\}$ and induction $A$ of $\{\pi\}$, the multiplicities of $\pi$ in $B$ and $\tau$ in $A$ agree.
        When that multiplicity $m$ is positive, $B$ consists of $m$ copies of the Galois orbit of $\pi$ and $m^{2}$ times the orbit size is at most $[K:k]$.
        If the base change of $\{\tau\}$ is exactly $\{\pi\}$, each cuspidal $\xi$ with trivial base change in its rank has a cuspidal product with $\tau$.
        For any $\tau '$ with base change $B$, occurrence of $\pi$ in $B$ is equivalent to a unique such $\xi$ with product \{$\tau '$\}.
        Equality $B=\{\pi\}$ is equivalent to $\tau '$ being a Hecke-character twist of $\tau$ by a character becoming trivial upstairs. \textup{(\hyperref[data:6018]{C12}, \hyperref[data:6020]{C13}, \hyperref[data:6022]{C14}, \hyperref[data:6032]{C18}, \hyperref[data:21810]{C64}, \hyperref[data:22922]{C75}, \hyperref[data:22927]{C76}, \hyperref[data:22936]{C77})}
  \item[(7)] \phantomsection\label{clause:05.07}\phantomsection\label{data:25325}For a Galois extension $K/k$ in the field model, suppose the cuspidal form $\pi$ over $K$ is fixed by all automorphisms over $k$.
        There are a finite-order Hecke character $\chi$ over $K$, itself fixed as a cusp form by those automorphisms, and a cuspidal form $\tau$ over $k$ of the same rank as $\pi$.
        The base change of $\{\tau\}$ is the twist of $\{\pi\}$ by $\chi$.
        If $\pi$ satisfies the unitarity condition then $\tau$ does also. \textup{(\hyperref[data:6018]{C12}, \hyperref[data:6020]{C13}, \hyperref[data:6022]{C14}, \hyperref[data:6032]{C18}, \hyperref[data:22922]{C75}, \hyperref[data:22936]{C77})}
  \item[(8)] \phantomsection\label{clause:05.08}\phantomsection\label{data:33536}For every compact Langlands datum a multiset $B$ upstairs with parameter $\tau$ descends exactly when the matrices of $\tau$ extend to a representation downstairs.
        Each such extension has a parameter multiset giving that base change.
        For every admissible local correspondence and every Galois extension of number fields there is a descent obstruction and a unique stabilizer field for each upstairs constituent, whose degree gives the orbit size.
        An invariant sum descends exactly when each constituent with its multiplicity descends to its stabilizer field.
        Inducing from that field identifies the corresponding preimages and preserves the number of constituents.
        The assertion also gives additivity, the product comparison for singletons, the divisibility $|B|\mid[K:F]$ for any base change $B$ of a singleton cuspidal multiset over $F$ and equivariant finite twisting that makes invariant sums descend.

        \phantomsection\label{test:33474}\emph{The obstruction class.} For a Galois extension $K/F$ let $G=\operatorname{Gal}(K/F)$.
        An obstruction map sends each upstairs cuspidal constituent to $H^2(G,\mathbb C^\times)$ for the trivial action, written additively.
        For a $G$-invariant finite Artin character $\chi$ represented by $r$, $o(\chi)$ is the transgression class.
        A section $s$ lifting $G$ to $\operatorname{Gal}(\overline K/F)$ gives $s_gs_h=n(g,h)s_{gh}$, and the cocycle is $(g,h)\mapsto\det r(n(g,h))$.
        This character test determines the class for every such $r$.
        Every class is attained by some invariant finite character.
        For invariant singleton inputs with singleton product $\rho$, that product is invariant and $o(\rho)=o(\pi)+o(\pi')$.
        An invariant singleton descends exactly when its obstruction vanishes.
        For every $m\ge0$, $m\{\pi\}$ descends exactly when a map $P:G\to\mathrm{GL}_m(\mathbb C)$ satisfies $P_gP_h=c(g,h)P_{gh}$ for a cocycle of class $o(\pi)$.
        It descends from a singleton precisely when the subgroup generated by $P(G)$ in one such witness acts irreducibly.
        For a multiset $B$ with no repetitions and all entries invariant, a twist by an invariant finite character admitting a descended product exists exactly when $o(\pi)=o(\pi')$ for every two entries.

        \phantomsection\label{test:33485}\emph{Stabilizers, singleton products and divisibility.} Each upstairs $\pi$ uniquely determines a field $M$ whose fixing subgroup stabilizes it, and $|G\pi|=[M:F]$.
        Base change is additive.
        A multiset $B$ descends exactly when it is invariant and each $B(\pi)\{\pi\}$ descends from the stabilizer field of $\pi$.
        For a multiset containing each member of one orbit exactly $m$ times and all others zero times, induction gives a cardinality-preserving bijection from descents of $m\{\pi\}$ to $M$ onto descents of $B$ to $F$.
        For any singleton base change $\{\tau\}\mapsto\{\pi_0\}$ and invariant $\chi$ with singleton product $\{\pi_0\}\otimes\{\chi\}=\{\pi\}$, for every $m$ there is a cardinality-preserving bijection from descents of $m\{\chi\}$ to descents of $m\{\pi\}$, taking a descent $A$ to a product of $\{\tau\}$ and $A$.
        Whenever $\{\tau\}\mapsto B$ under base change, $|B|\mid[K:F]$.
        There are equivariant choices of finite characters $\chi_\pi$ (conjugate constituents get conjugate characters) and products $t_\pi$ of $\pi$ with $\chi_\pi$ such that $\{t_\pi:\pi\in B\}$ descends for every invariant $B$, counting multiplicity.
        Conversely descent of a product of $B$ with an invariant rank-one constituent implies invariance of $B$.
  \item[(9)] \phantomsection\label{clause:05.09}Fix any valid triple $(a,\varepsilon,\mathrm{rec})$ as in \S\ref{ssec:local} and any number field~$F$. \phantomsection\label{data:31241}For the fixed correspondence and number field $F$, every cuspidal multiset has a parameter family, with its rank, exponent set, unitarity and isobaric decomposition recovered as stipulated.
        For every number-field extension $K/F$, descent of a unitary upstairs sum can be tested by extension of a compatible Langlands-group representation.
        For a geometric semisimple matching $\ell$-adic representation, descent is equivalent to extension across the restriction map, with every extension geometric, semisimple and compatible with base change of matching families.
        In the cyclic Galois case, base-change images are characterized by conjugation invariance and induction images by twist invariance, with unitary cuspidal preimages for the specified invariant singleton inputs. \textup{(\hyperref[data:8242]{C23})}
        In this model, over every extension each input has a unique base change and a unique induction. Conjugates are unique and the restriction homomorphism exists. Unitarity is tested in both directions. If $A$ is unitary downstairs, $B$ its base change and $X$ the induction of $B$, then $|B|=1$ precisely if $A=\{\pi\}$ and $X$ contains $\pi$ exactly once. If $B$ is unitary upstairs, $A$ its induction and $X$ the base change of $A$, then $|A|=1$ precisely if $B=\{\pi\}$ and $X$ contains $\pi$ exactly once. Over a Galois extension the multiplicity and fibre laws of \hyperref[clause:05.06]{(6)} hold in the new model and each invariant constituent descends up to the equal-rank twist by an Artin character. For two downstairs families matched to the indicated Galois inputs the adic comparison implies the base-change relation.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Purity and zeros}\label{stmt:06}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.purity_and_riemann_hypothesis} (source lines 37643--37645). See \zcref{ssec:purity}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:06.01}\phantomsection\label{data:18678}\phantomsection\label{law:18546}Fix a number field $K$ and a prime $\ell$. In the integral-trace model, a representation of rank $n\in\mathbb N$ is a continuous homomorphism $\rho:G_K\to\mathrm{GL}_n(\overline{\mathbb Q}_\ell)$ unramified at all but finitely many finite places.
        There exists a field embedding $\overline{\mathbb Q}_\ell\hookrightarrow\mathbb C$. At each finite place $v$ there exists an arithmetic Frobenius lift: an element of $G_K$ inducing $x\mapsto x^{q_v}$ modulo some prime of $\mathcal O_{\overline K}$ above $v$.
        For each $n$ and each $\rho$ of rank $n$, only finitely many places fail its \hyperref[law:18584]{good-place test}, and $\rho$ has a composition series from zero to the full space, with irreducible factors.
        For every such series $c$ and every representation $U$ of any rank, $U$ is an irreducible quotient of a stable subspace of $\rho$ if and only if $U$ is isomorphic to a factor of $c$.
        For any two series of $\rho$ and any $k\in\mathbb N$, the counts of factors on which every $g\in G_K$ acts by $\chi_\ell(g)^k I$ are equal.
        For every finite index set $I$, natural ranks $m_i$ and representations $U_i$ of ranks $m_i$, there exist a natural rank $n$ and a representation of rank $n$ whose matrices are the block diagonals of the $U_i(g)$ in a single reindexing of the coordinates, for every $g$.
        Every $\rho$ has at each $v$ a unique polynomial in $\overline{\mathbb Q}_\ell[X]$ that gives the characteristic polynomial on inertia coinvariants for every prime above $v$ and every arithmetic Frobenius lift there. If $\rho$ is unramified at $v$, this polynomial is the characteristic polynomial of $\rho(g)$ on the full space for every arithmetic Frobenius lift $g$ at $v$.
        For each $k\in\mathbb N$ there exists a rank-one representation acting by $\chi_\ell(g)^k$ for all $g$ and having trace exponent $k$.

        An input is integral if some real exponent satisfies the density-one integer-trace condition below. Each integral input has a weight decomposition, with series multiplicities for the designated character in its pieces. The prime sum assumes that $W/2$ is the least exponent.
        For a weight-$w$ piece of an integral input the corresponding multiplicity vanishes for odd $w$.
        Its finite-omission Euler product has the stated meromorphic continuation and completion, unique in the listed invariants and function, with a sign under integral-polynomial hypotheses.
        Any input of exponent $\theta$ has meromorphic continuation from $\operatorname{Re} (s)>\theta +1$ for an admissible omission.
        If traces for a family of coefficient embeddings arise on a set of natural density one from integers in one number field with a common growth bound at all complex embeddings, the direct sum satisfies that exponent bound and every constituent occurs in a weight piece.
        In the continuation assertion, fix a representation of exponent $\theta$, an embedding of its coefficient field in $\bbC$ and any admissible finite omission set $S$ for this representation.
        There exists a meromorphic function on $\bbC$ whose value is the limit of the partial Euler products outside $S$ at every $s$ with $\Re s>\theta+1$.
        \par\smallskip\noindent\phantomsection\label{law:18584}\emph{The cutoff, main term and error.} Fix any number field $K$, prime $\ell$, natural rank $n$ and continuous $\rho:G_K\to\mathrm{GL}_n(\overline{\mathbb Q}_\ell)$ unramified at cofinitely many finite places.
        Write $q_v=|\mathcal O_K/v|$.
        Suppose $W\in\mathbb N$ and the real number $W/2$ is the least exponent $\theta$ for which some $C\in\mathbb R$ works on a set of prime ideals of natural density one in norm order.
        At each such $v$, for every arithmetic Frobenius lift its trace is a rational integer $a$ with $|a|\le Cq_v^\theta$.
        For any composition series $c$ of $\rho$, put $h=\lfloor W/2\rfloor$ and let $m$ be the number of factors on which every $g$ acts by $\chi_\ell(g)^h I$.
        In this integral-trace model the cyclotomic exponent in this count is positive $h$ or zero.

        There exists one assignment $v\mapsto a_v\in\mathbb Z$ such that $\operatorname{tr}\rho(g)=a_v$ for every good $v$ and every arithmetic Frobenius lift $g$ at $v$.
        A place above the rational prime $p$ is good precisely when $p\ne\ell$, $p\nmid\operatorname{disc}(K)$, and $\rho$ is unramified at every place of $K$ above $p$.
        As $X\to\infty$ through real values,

        \begin{gather*}
          \sum_{\substack{v\ \mathrm{good}\\ q_v\le X}}a_v\log q_v
          =\frac{m}{h+1}X^{h+1}
          +O\!\left(X^{(W+1)/2}(\log X)^2\right).
        \end{gather*}
        The same $m$ occurs in the pole-cleared Euler product.
        For each finite $S$ with all $v\notin S$ good and $\rho$ unramified there, there exists one $F$ working for every embedding $\iota:\overline{\mathbb Q}_\ell\hookrightarrow\mathbb C$.
        On $\operatorname{Re}s>W/2+1$ the partial product has value $F(s)/(s-h-1)^m$.
        The function $F$ is holomorphic on $\operatorname{Re}s>W/2$, all its zeros there have real part $(W+1)/2$, and when $W$ is even $F(h+1)\ne0$.
        There is $C$ such that for all $t\in\mathbb R$ and finite $T\subseteq[t-1,t+1]$, the sum of the orders of $F$ at $(W+1)/2+i\gamma$, $\gamma\in T$, is at most $C\log(2+|t|)$.
        For any finite $S$ containing all places above $\ell$, each $\iota$ also admits a partial product meromorphic on $\operatorname{Re}s>W/2$, agreeing with the product in some right half-plane.
        Its positive meromorphic orders in $\operatorname{Re}s>W/2$ occur only on $\operatorname{Re}s=(W+1)/2$.

        \phantomsection\label{test:18539}\emph{Admissible omissions.} For a full representation $\rho$ and a weight piece $U$, the omission $S$ is finite.
        At every $v\notin S$, $\rho$ must be good and $U$ unramified.
        Goodness asks that the rational prime $p$ under $v$ differ from $\ell$, not divide the field discriminant, and that $\rho$ be unramified at every place over $p$.
        Use $U=\rho$ in the continuation from $\operatorname{Re}s>\theta+1$.
        For the assertion of meromorphy on $\operatorname{Re}s>w/2$ with agreement in some right half-plane, the separate omission condition is simply that $S$ be finite and contain every place over $\ell$.

        \phantomsection\label{test:18645}\emph{Exactly which invariants are unique.} Given an integral $\rho$, weight-$w$ piece $U$, a series $c$ of $U$, any coefficient embedding and admissible $S$, there are completion data $D=(a,b,H,Q,\eta,R)$ and an entire numerator $\xi$ with multiplicity $c.\mathrm{count}(\lfloor w/2\rfloor)$.
        Let $d$ be the rank of $U$ and let $m$ be this multiplicity. A correction $R$ is a quotient of two finite products of factors $1-zp^{-s}$ indexed by pairs $(p,z)$ with $p$ a rational prime. Put $t=s-w/2$.
        For a full completion, $a,b$ are natural numbers and $H$ is a multiset of natural numbers. Odd $w$ forces $a=b=0$ and every $h\in H$ satisfies $2h<w$. One requires $a+b+2|H|=d[K:\mathbb Q]$, $Q>0$, $|\eta|=1$ and $|z|\le p^{w/2}$ in both products of $R$.
        Set $G(s)=\Gamma_{\mathbb R}(t)^a\Gamma_{\mathbb R}(t+1)^b\prod_{h\in H}\Gamma_{\mathbb C}(s-h)$. For $\Re t>1$ the partial Euler product of $U$ through $\iota$ outside $S$ has a value $L(s)$ and
        \begin{gather*}
          \xi(s)=[t(t-1)]^m Q^sG(s)R(s)L(s)\tx{.}
        \end{gather*}
        The function $\xi$ is entire. For every $\delta>0$ there is a constant $C$ with $|\xi(s)|\le C\exp(|s|^{1+\delta})$ for every $s$. It satisfies $\xi(s)=\eta\overline{\xi(w+1-\bar s)}$ everywhere, and each zero has real part $(w+1)/2$.
        A weak completion has $Q'>0$, a multiset $\mu'$ of complex shifts with $\Re u>-1/2$ for every $u\in\mu'$, and a correction $R'$ with $|z|<p^{(w+1)/2}$ in its numerator and denominator. A meromorphic $\Lambda$ on $\mathbb C$ satisfies, on $\Re t>1$,
        \begin{gather*}
          \Lambda(s)=(Q')^s\prod_{u\in\mu'}\Gamma_{\mathbb R}(t+u) R'(s)L(s)\tx{.}
        \end{gather*}
        On a codiscrete set it satisfies $\Lambda(s)=\eta'\overline{\Lambda(w+1-\bar s)}$.
        All full completions have identical $a,b,H,Q,\eta,\xi$, and their finite correction functions $R(s)$ agree for $\operatorname{Re}s>w/2$.
        For every weak completion $(Q',\mu',\eta',R')$, one has $Q'=Q,\eta'=\eta$ and $\mu'=a\{0\}+b\{1\}+\sum_{h\in H}\{w/2-h,w/2-h+1\}$.
        Its $R'(s)$ equals $R(s)$ for $\operatorname{Re}s\ge(w+1)/2$.
        If every local polynomial outside $S$ comes from $\mathbb Z[X]$, then $\eta=\pm1$ and $\xi(s)=\eta\xi(w+1-s)$ for every $s$.

        \phantomsection\label{test:18663}\emph{Coefficient families and constituents.} For every coefficient number field $E$, let $r_\mu$ have arbitrary rank $m(\mu)$ for each $\mu:E\hookrightarrow\overline{\mathbb Q}_\ell$, and fix integers $a_v\in\mathcal O_E$ and two real bounds $\theta,C$.
        Suppose a set of places of natural density one satisfies: every $\mu$ and arithmetic Frobenius lift $g$ give $\operatorname{tr}r_\mu(g)=\mu(a_v)$, and every $\tau:E\hookrightarrow\mathbb C$ gives $|\tau(a_v)|\le Cq_v^\theta$.
        Then every representation $\rho$ realizing the direct sum has exponent $\theta$.
        For every $\mu$, every rank $d$ and each constituent $U$ of $r_\mu$, $U$ is a constituent of $\rho$ and there exists $w\in\mathbb N$ for which $U$ itself both has weight $w$ relative to $\rho$ and is a weight-$w$ piece of $\rho$.
        This gives the exponent $\theta$. The \hyperref[law:18584]{weighted Frobenius formula} applies if $W/2$ is the least exponent for some $W\in\mathbb N$, with multiplicity read from a composition series as above.

        \phantomsection\label{condition:18558}\emph{Weights of the factors.} For every composition series choose a natural weight $w_i$ for each factor.
        Every direct sum realizing the factors of any fixed weight $j$ is a piece of weight $j$, is unramified at every good place and has one integral characteristic polynomial there for all arithmetic Frobenius lifts.
        If the total rank is positive the least real trace exponent is $(\max_i w_i)/2$.
        There is one coefficient number field $E\subset\overline{\mathbb Q}_\ell$ and a polynomial over $\mathcal O_E$ for each factor and good place.
        Under the inclusion these give its characteristic polynomials.
        Under each other embedding of $E$, the polynomials of any one factor agree throughout the good set with the polynomials of some factor of the same series.

        \phantomsection\label{test:18558}\emph{Weight assignments for each series.} For every integral $\rho$ and every composition series there exists an assignment of natural weights $w_i$ to all its factors.
        At each good $v$ a single integral characteristic polynomial works for all arithmetic lifts; every factor has its assigned weight.
        Every direct sum of precisely the factors of weight $j$ is a weight-$j$ piece, unramified at each good place, with there a common integral polynomial for all lifts.
        If $\mathrm{rank}(\rho)>0$, the least real trace exponent is $\tfrac12\max_i w_i$.
        One number field $E\subset\overline{\mathbb Q}_\ell$ and polynomials $P_{iv}\in\mathcal O_E[X]$ give all factors' characteristic polynomials at all good places and Frobenius lifts.
        For every $i$ and embedding $\mu:E\hookrightarrow\overline{\mathbb Q}_\ell$ some index $j$ realizes $\mu(P_{iv})$ simultaneously at every good $v$ and lift.
  \item[(2)] \phantomsection\label{clause:06.02}\phantomsection\label{data:7688}Let $F$,$E$ be number fields, $\ell$ prime, $j:E\to \overline{\bbQ}_{\ell}$ and $\iota : \overline{\bbQ}_{\ell} \to \bbC$ embeddings, $w$,$r$ natural, and $\rho$ a continuous rank-$r$ Galois representation.
        Outside a finite $S$, at each prime above $v$ inertia acts trivially, every geometric Frobenius characteristic polynomial is $j(P_{v})$, every coefficient of $P_{v}$ is integral, and all its complex roots at every embedding have absolute value $q_{v}^{w/2}$.
        Then there are polynomials $Q_{v}$ at all places, multisets $\beta$ of complex and $\mu$ of natural shifts, a positive integer $N$, natural $m$, a unit phase $\varepsilon$ and an entire $\xi$. $Q_{v}$ is the characteristic polynomial of geometric Frobenius on inertia invariants for every prime above $v$ and every lift.
        With $D=r[F:\bbQ ]$, $\beta$ has at most $D$ entries of norm at most one, and $\mu$ has $D$ entries of parity $w$ and size at most $w+2$.
        On $\operatorname{Re} (s)>1$ the Euler product away from $\ell$ over roots $\alpha$ of $\iota Q_{v}$ uses $(1-\alpha q_v^{-w/2-s})^{-1}$.
        Multiplying by $(s(s-1))^m N^{s/2}$, the product of $\Gamma_{\bbR}$ ($s+k/2$) for $k\in \mu$ and the product of $(1-\beta_j\ell^{-s})^{-1}$ gives $\xi$.
        It satisfies $\xi (s)=\varepsilon$ times the complex conjugate of $\xi(1-\bar s)$, with all its zeros on $\operatorname{Re} (s)=1/2$.
        Odd $w$ forces $m=0$.
        For $w=2k$, in every exhaustive chain with successive minimal invariant extensions, $m$ counts the successive quotients on which each $g$ acts as $\chi_{\ell}$ ($g$)$^{-k}$.
  \item[(3)] \phantomsection\label{clause:06.03}Fix any valid triple $(a,\varepsilon,\mathrm{rec})$ as in \S\ref{ssec:local} and any number field~$F$. \phantomsection\label{data:24284}Choose a prime $\ell$, rank $r$, coefficient-field isomorphism $\iota$ to $\bbC$, representation $\rho$ of the absolute Galois group of $F$ in $\operatorname{GL} (r, \overline{\bbQ}_{\ell}$), and integer $w$.
        Assume $\rho$ is geometric and satisfies the weight-$w$ test at $\iota$ at infinitely many places.
        There is one family $\psi$, factor datum $D$ and integer $m$ satisfying both the weight-$w$ $L$-function requirements and the Galois-side requirements for ($\iota$,$\rho$).
        The dual is geometric and satisfies the same weight test at $\iota$ with weight $-w$. \textup{(\hyperref[data:8117]{C21}, \hyperref[data:8242]{C23}, \hyperref[data:22387]{C74}, \hyperref[data:23677]{C82})}

        \phantomsection\label{condition:24175}\emph{Selberg data and Serre factors.} The common pole multiplicity $m$ is a natural number.
        In weight-normalized coordinates the reciprocal Euler factors on $\Re s>1$ give the Dirichlet series of a Selberg datum of degree $r[F:\mathbb Q]$, pole parameter $m$ and critical-line zeros.
        Each completion has its conductor and gamma multiset $\{(1/2,\mu_j/2)\}_j$, where the $\mu_j$ are the shifts in that completion.
        A candidate system of Serre factors for $\rho$ at the chosen identification and weight satisfies the Serre-factor condition exactly when it equals $D$.
  \item[(4)] \phantomsection\label{clause:06.04}\phantomsection\label{data:22436}The chosen local correspondence and Deligne constants are normalized as stipulated, all selected finite and infinite components are realized, and norm powers satisfy their laws.
        For a geometric $\ell$-adic input pure of weight $w$ at the chosen coefficient embedding and infinitely many places, its dual is geometric and pure and automorphic of weight $-w$.
        One multiset and its dual match both inputs exactly, and the Tate multiplicity gives the pole-clearing parameter in the functional equation.
        For any geometric semisimple representation, there is a finite list of irreducible geometric pure inputs whose characteristic polynomials multiply to its characteristic polynomial at every $g$.
        Each has its own weight, Tate multiplicity and completion.
        The local factors for the representation and its dual are the products of the factors for these inputs, with the corresponding products and equations for the completed functions. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:1590]{C8}, \hyperref[data:1597]{C9}, \hyperref[data:6018]{C12}, \hyperref[data:6022]{C14})}
        For each candidate decomposition, the characteristic polynomial at every group element is the product of those of the constituents at that same element.
  \item[(5)] \phantomsection\label{clause:06.05}\phantomsection\label{data:31748}For every number field geometric representations can be realized in the integral-representation model.
        For an input $\operatorname{U}$, being an integral summand, its specified arithmeticity, and geometricity of every constituent are equivalent.
        The density-one integer trace condition or geometricity implies it is an integral summand, and semisimplicity of such a summand implies geometricity.
        For an integral input the unramified polynomials away from $\ell$ have common integer coefficients, its pieces have Weil-integer roots there, and at every coefficient prime it has a geometric semisimple companion with the stated trace-growth exponents and matching at the indicated unramified places.
        For each admissible local correspondence pure geometric inputs have pure systems, integral summands admit finite system decompositions, and each constituent of an integral representation has a weight.
        A semisimple or de Rham piece is geometric and its dual has a pure system with the stated Euler factors at unramified $v$ away from $\ell$. \textup{(\hyperref[data:8117]{C21}, \hyperref[data:8242]{C23})}
        The companion for each new coefficient prime is chosen before both coefficient identifications. The integral criterion and unramified comparison hold over the field. The pure systems and their pieces are required for every valid local correspondence.
  \item[(6)] \phantomsection\label{clause:06.06}For every number subfield $k$ of $\overline{\bbQ}$ require the following dictionary. \phantomsection\label{data:22607}Fix a prime $\ell$, a rank $d$ and a semisimple $\ell$-adic representation $r$ in the indicated field model.
        Its arithmetic predicate is equivalent to geometricity of the underlying homomorphism.
        Given a coefficient isomorphism $j$ to $\bbC$, a shifted system $P$ and an isobaric multiset $A$ with the same indicated Satake data, assume $P$ is $L$-algebraic in the shifted convention.
        Then $r$ matches $P$ precisely when the dual of $r$ matches $A$ through $j$.
        The dual enters the second matching relation. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6026]{C15}, \hyperref[data:19484]{C44}, \hyperref[data:19499]{C48}, \hyperref[data:22387]{C74})}
        For a rational $\ell$-adic representation $V$, integral traces with denominator exponent $m$ require characteristic polynomials at cofinitely many places and one natural $b$ such that, cofinitely in $v$, for every arithmetic Frobenius $g$ there is an integer $a$ with $q_v^m\operatorname{tr}V(g)=a$ and $|a|\le q_v^b$.
        For an algebraic $\ell$-adic representation $r$, the arithmetic predicate requires characteristic polynomials cofinitely often, such a $V$ for some $m$ and rank, and a complementary algebraic-coefficient matrix representation $r'$ with $\operatorname{tr}V(g)=\operatorname{tr}r(g)+\operatorname{tr}r'(g)$ after scalar extension for every $g$.
        Matching to a shifted multiset uses, cofinitely in $v$, the monic polynomial on its local roots transported entrywise through the inverse coefficient identification.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{The eigenvalue one quarter and Artin representations}\label{stmt:07}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.eigenvalue_one_quarter_implies_artin} (source lines 37647--37648). See \zcref{ssec:quarter}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:07.01}\phantomsection\label{data:24896}Take any positive level $N$, Dirichlet character $\chi$ modulo $N$, nonzero Maass function $f$ on the upper half-plane for these data, and sequence $a$ of complex numbers.
        If the $n$th Maass Hecke operator $T_n$ sends $f$ to $a(n)f$ for every positive $n$, every $a(n)$ with $n$ positive is algebraic over $\bbQ$.
  \item[(2)] \phantomsection\label{clause:07.02}\phantomsection\label{data:25007}The chosen family of pointed correspondences satisfies the \hyperref[clause:01.01]{pointed laws}. The remaining assertions compare Maass forms, Hecke operators and Artin representations.
        \textup{(\hyperref[data:1008]{C4}, \hyperref[data:1590]{C8}, \hyperref[data:1597]{C9})}
        \par\smallskip\noindent\phantomsection\label{law:24942}\emph{Definitions and Hecke operators.} For every $N>0$ and Dirichlet character $\chi$ modulo $N$, the two general weight-zero Maass form predicates agree at every $\mu$, and the bounded quarter-eigenvalue predicate agrees with the classical one at $\mu=1/4$.
        In the classical predicate $f$ is smooth, $-y^2\Delta f=\mu f$, $f(\gamma z)=\chi(d)f(z)$ for $\gamma\in\Gamma_0(N)$ with lower-right entry $d$, $f(\gamma z)$ has polynomial growth at infinity for every $\gamma\in\mathrm{SL}_2(\mathbb Z)$, and each $\int_0^N f(\gamma(z+x))\,dx$ vanishes.
        Write $\widetilde f(g)=f(g\cdot i)$.
        At $\mu=1/4+t^2$ each such form lifts into the specified rank-two determinant eigenspace.
        At every $\mu$ each member $\phi$ of that eigenspace is $\widetilde f$ for exactly one $f$, and every such $f$ is a Maass form.
        The zero-inclusive space of exponent multiset $\{0,0\}$ contains $\widetilde f$ exactly when $f$ is a Maass form at $1/4$.
        For any candidate multiset $l$, the cuspidal group-form and Laplace-$1/4$ tests on $\widetilde f$ hold together exactly when $l=\{0,0\}$ and $f$ is a nonzero such form.

        For each natural $n$, the upper-half-plane Hecke operator is

        \begin{gather*}
          T_nf(z)=\frac1{\sqrt n}\sum_{ad=n}\chi(a)\sum_{0\le j<d}f((az+j)/d).
        \end{gather*}
        The determinant-$n$ operator of the group model (named \leanname{Tm}) on the lift is $\widetilde{T_nf}$.
        For a prime $n$ this upper-half-plane operator is the classical prime operator of every Maass kind, and on lifts of Maass forms the Hecke determinant operator also equals $\widetilde{T_nf}$.
        The finite-cover eigenform condition at $\mu$ with coefficients $a$ is equivalent to the existence of $t\in\mathbb R$ with $\mu=1/4+t^2$ and the classical eigenform condition of kind $t$.
        The latter is equivalent to the group condition on $\widetilde f$ of exponents $\{it,-it\}$, Laplace value $1/4+t^2$ and prime-power eigenvalues given at $p\nmid N$ by the inverse Euler polynomial with roots of $X^2-a(p)X+\chi(p)$.
        A nonzero form at $1/4+t^2$ has unique Fourier coefficients.
        For every such Maass form (also the zero form), every prime $p$ and every natural $n$,

        \begin{gather*}
          T_pT_nf=T_{pn}f+\mathbf1_{p\mid n}\chi(p)T_{n/p}f.
        \end{gather*}
        \par\smallskip\noindent\phantomsection\label{law:24969}\emph{Cyclotomic eigenvalues at the bad primes.} For each nonzero Maass form $f$ of eigenvalue $1/4$ at level $N$ and character $\chi$, one $M>0$ works for all eigenvalues under consideration.
        Whenever $p$ is prime and $T_pf=cf$, one has $c\in\mathbb Z[e^{2\pi i/M}]$, and at $p\mid N$ also $c=0$ or $c^M=1$.
        For every sequence $a$ with $T_nf=a(n)f$ for all $n>0$, every positive-index $a(n)$ lies in this same ring.

        \par\smallskip\noindent\phantomsection\label{law:24960}\emph{Normalized Fourier and Hecke coefficients.} A normalized Maass tuple $(N,\chi,f,b,e,\eta)$ at real parameter $t$ consists of a nonzero new eigenform at level $N>0$ and eigenvalue $1/4+t^2$, whose prime eigenvalues are $b(p)$ at all primes, with $b(1)=1$.
        Newness means orthogonality to all old dilates of lower levels $M<N$ with $Md\mid N$.
        For nonnegative indices $b(n)=\sqrt n\,c_n$ for some Fourier expansion.
        One has $e\in\{0,1\}$, $f(Jz)=(-1)^e f(z)$ for the reflection $J$, $|\eta|=1$, and $f(-1/(Nz))=\eta\overline{f(Jz)}$.
        Then for \emph{all} natural $m,n$,

        \begin{gather*}
          T_nf=b(n)f,\quad b(m)b(n)=\sum_{d\mid\gcd(m,n)}\chi(d)b(mn/d^2),\\ |b(n)|\le\#\{d:d\mid n\}.
        \end{gather*}
        The divisor sets are the finite natural-number divisor sets of this convention, empty at zero.
        With $z=x+iy$, the bounded coefficients obey $c_0=0$ and, for $n>0$, $c_n=b(n)/\sqrt n$, $c_{-n}=(-1)^e b(n)/\sqrt n$.
        The expansion sums over all integers to $f(z)$ with summand $c_nW_t(|n|y)e^{2\pi inx}$, where $W_t(y)=\sqrt y\int_{\mathbb R}e^{-2\pi y\cosh u}\cos(tu)\,du$.
        For every $s$ with $\operatorname{Re}s>1$ the Dirichlet series is summable and

        \begin{gather*}
          \sum_{n\ge1}\frac{b(n)}{n^s}=\prod_p(1-b(p)p^{-s}+\chi(p)p^{-2s})^{-1}.
        \end{gather*}
        At $t=0$ a single $M>0$ has $b(n)\in\mathbb Z[e^{2\pi i/M}]$ for every natural $n$.

        \par\smallskip\noindent\phantomsection\label{law:24957}\emph{Spectral systems and the level.} Fix $t\in\mathbb R$ and data consisting of a positive conductor $M$, parity $e\le1$, and multisets $\beta_p$ (empty at nonprimes).
        The rank-two system of exponents $\{it,-it\}$ is equivalent to the existence of a character $\chi$ modulo $M$ and a normalized form $(f,b,e,\eta)$ of this kind at level $M$, such that at every prime $\beta_p$ is the nonzero-root multiset of $X^2-b(p)X+\chi(p)$ and $\widetilde f$ belongs to the corresponding Hecke subspace.
        This subspace consists of group forms (including zero) whose determinant-$p^j$ eigenvalues for every $j$ are the coefficients of $\prod_{z\in\beta_p}(1-zX)^{-1}$ at all sufficiently large primes $p$.

        In the system test (20650--20663) $\beta_p$ contains no zero, has at most two entries and has two precisely for $p\nmid M$.
        Some character modulo $M$ has $\prod\beta_p=\chi(p)$ for all sufficiently large primes.
        For every $N>0$ and character $\chi$ modulo $N$, the dimension of the specified Hecke subspace is $d_2(N/M)$ when $M\mid N$ and this same eventual determinant condition holds for $\chi$, and is zero otherwise.
        Here $d_2$ is the convolution square of the arithmetic zeta function.
        Every vector in this subspace transforms by $(-1)^e$ on left multiplication by the matrix $\operatorname{diag}(-1,1)$.
        At every prime $p\nmid N/M$, its prime-power determinant eigenvalues have series $\prod_{z\in\beta_p}(1-zX)^{-1}$ and its prime eigenvalue for the group operator \leanname{Tm} is $\sum\beta_p$.
        The quotient $N/M$ in this test is natural-number division.

        \par\smallskip\noindent\phantomsection\label{law:24986}\emph{Oldforms, their source and the two levels.} For either a holomorphic kind $\kappa$ of weight $w+1$ or a Maass kind of weight zero and parameter $t$, let $f$ be a nonzero eigenform at $N>0$ with nebentypus $\chi$ and eigenvalues $a(p)$ at $p\nmid N$.
        There are $M\mid N$, a character $\psi$ modulo $M$ inducing $\chi$ at $N$, and a normalized source $(g,b,e,\eta)$ of the same kind and level $M$.
        Then $a(p)=b(p)$ for every prime $p\nmid N$, and for Maass kind $T_nf=b(n)f$ whenever $(n,N)=1$.
        In either kind $f\in\operatorname{span}\{g(dz):Md\mid N\}$ and the kind's reflection acts on $f$ by $(-1)^e$ (identity reflection in holomorphic kind).
        Any normalized tuple of any kind whose prime eigenvalues and character agree with $a(p),\chi(p)$ at every sufficiently large prime has the same source level $M$ and form $g$.

        There exists an adelization of $f$ at level $N$ and a cuspidal representation $\pi$ uniquely characterized by attachment to the normalized source at $M$.
        For Maass kind it is also characterized by the group-form data of $\widetilde f$ at $N$ and exponents $\{\kappa.s,-\kappa.s\}$.
        Every level-$N$ adelization of $f$ is a vector of $\pi$.
        An adelization has archimedean infinitesimal character with exponents $\{\kappa.s,-\kappa.s\}$, prescribed finite Satake roots at $p\nmid N$, the positive-determinant real-component transformation in 20553--20559, and finite level with the following invariance at every finite place.
        Right translating by any integral $k$ with $|(k-I)_{2j}|\le p^{-v_p(N)}$ for both entries of its last row fixes the function.
        This is a level-invariance condition at $N$.
        Attachment at $M$ gives rank two, finite roots equal to the nonzero roots of $X^2-b(p)X+\psi(p)$, conductor exponent $v_p(M)$, global finite root-number product $\eta$, the completed-function law with sign $i^{\kappa.k}(-1)^e\eta$, and the following symmetric-power conditions.
        For each $m\ge1$ the local conductor exponents of $\operatorname{Sym}^m\pi$ are at most $m v_p(M)$.
        If $M$ is squarefree and $\psi=1$, each such symmetric power is a singleton, its roots are the symmetric powers of the local root lists, and its conductor exponents are $m v_p(M)$.
        Its local root number is $(-\sqrt p\,b(p))^m$ at $p\mid M$, and one elsewhere.
        It admits a completion of conductor $M^m$ with shifts $\kappa.\mathrm{shifts}(e,m)$ and phase $i^{\lfloor\operatorname{Re}\sum\kappa.\mathrm{shifts}(e,m)\rfloor}\eta^m$.
        In Maass kind the shifts are $(em\bmod 2)+(m-2j)it$, $0\le j\le m$.
        For every $\sigma:k\simeq\mathbb Q$ there are a rank-two cusp space $P$ over $k$ and compatible topological group isomorphisms $i:G(\mathbb Q)\simeq G_K(\mathbb Q)$, $c:G_K(k)\simeq G_K(\mathbb Q)$.
        The singleton of $P$ is the unique multiset having the $N,\chi,a$ eigenvalue data, and $P$ has the local and global conditions of the normalized source $(M,\psi,b,e,\eta)$.
        Every level-$N$ adelization $\phi$ of $f$ satisfies $\phi\circ i^{-1}\circ c\in P$.
        For Maass kind $t=0$ an Artin representation with the following properties exists.

        \par\smallskip\noindent\phantomsection\label{law:24977}\emph{Frobenius, determinant and complex conjugation.} The representation $r:G_\mathbb Q\to\mathrm{GL}_2(\mathbb C)$ is continuous, irreducible and has finite image.
        It is inflated from some $R:\operatorname{Gal}(E/\mathbb Q)\to\mathrm{GL}_2(\mathbb C)$ for a Galois number field $E$ embedded in $\overline{\mathbb Q}$.
        For every prime $p$ and prime ideal above $p$, the Artin exponent is $v_p(M)$ at the normalized source level $M$.
        With $G_j$ the inertia group of $P^{j+1}$ and $V_j$ the vectors fixed by every member of $G_j$, the exponent is the source’s finite-support sum $\sum_{j\ge0} (|G_j|/|G_0|)(2-\dim V_j)$.
        The arithmetic Frobenius characteristic roots on inertia invariants are precisely the nonzero roots of $X^2-b(p)X+\psi(p)$, and each complex conjugation on $E$ has trace $2(-1)^e$.
        For $p\nmid N$ the full $r$ is unramified and the characteristic polynomial of every arithmetic Frobenius lift is $X^2-a(p)X+\chi(p)$.
        For every $\sigma\in G_\mathbb Q$, primitive $N$th root $\zeta$ and natural $c$ with $\sigma\zeta=\zeta^c$, $\det r(\sigma)=\chi(c)$.
        Complex conjugation in the absolute group means any $\sigma$ for which some embedding $j:\overline{\mathbb Q}\hookrightarrow\mathbb C$ satisfies $j(\sigma x)=\overline{j(x)}$ for all $x$.
        Every such element has $r(\sigma)=(-1)^e I_2$.
        A continuous rank-two $r'$ has these unramified polynomials at cofinitely many primes if and only if one invertible matrix conjugates $r$ to $r'$ on all of $G_\mathbb Q$.

        \par\smallskip\noindent\phantomsection\label{law:25003}\emph{Converse and independent existence statements.} For every irreducible continuous $r:G_\mathbb Q\to\mathrm{GL}_2(\mathbb C)$ satisfying $\det r(c)=1$ for every complex conjugation $c$, there exist $N,\chi,f,b,e,\eta$ forming a normalized Maass tuple at $t=0$ and giving the preceding Artin conditions with both tuples equal to $(N,\chi,b)$.
        Any normalized tuple of any kind whose unramified quadratic polynomials coincide with those of $r$ at cofinitely many primes has level $N$ and form $f$.
        Separately, the result asserts existence of some normalized tuple at $t=0$, of a small-field number-field model isomorphic to $\mathbb Q$, and of some complex conjugation in the absolute group.
  \item[(3)] \phantomsection\label{clause:07.03}\phantomsection\label{data:24360}There exists a small-field model of $\bbQ$.
        Every new eigenform may be multiplied by a complex scalar to give a normalized tuple with eigenvalues, local exponents and signs.
        For each model $k$ of $\bbQ$ and every normalized tuple there is a cuspidal $\pi$ over $k$ whose singleton is exactly the isobaric multiset with the stipulated eigenvalues.
        This same $\pi$ satisfies the local and global conditions at the indicated weight, character, exponents and signs. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6018]{C12}, \hyperref[data:6026]{C15})}

        \phantomsection\label{detail:24344}\emph{Factors of the normalized form.} The same singleton has finite and infinite temperedness, rank two and infinitesimal multiset $\{\kappa.s,-\kappa.s\}$ at each embedding.
        At every $v$, putting $T=q_v^{-s}$, its inverse factor is $1-b(q_v)T+\chi(q_v)T^2$.
        Its completion with the indicated sign, shifts, level $N$ and pole multiplicity zero has every zero on $\Re s=1/2$.
        In the holomorphic zero and Maass zero cases one positive power kills all the roots at all primes and $b(p)$ is integral.
        A finite irreducible faithful Galois realization belongs to the form in those cases, and every qualifying realization satisfies the contragredient comparison.
  \item[(4)] \phantomsection\label{clause:07.04}\phantomsection\label{data:18033}For every number field $F$ and eigenform $f$ satisfying the source's algebraicity predicate at parameter zero, there is one irreducible continuous representation of its absolute Galois group in $\operatorname{GL} (2,\bbC)$ with finite image.
        At each height-one prime $v$ whose ideal does not divide the level, the representation has the polynomial formed from the Satake data of $f$ at $v$ with shift zero.
        The place quantifier in the conclusion is restricted by the level.

        \phantomsection\label{detail:15842}\emph{Good-prime matching.} Away from the level the product of the two parameters is the central-character value, and their sum times $\sqrt{q_v}$ is the Hecke eigenvalue.
        At each prime above such a $v$ inertia is trivial and the characteristic polynomial of every arithmetic Frobenius lift is the monic quadratic with those two roots.
  \item[(5)] \phantomsection\label{clause:07.05}\phantomsection\label{data:30765}For every number-field model $k$ the rank-two assertion is accompanied by a converse.
        Any two rank-two Galois representations realizing the specified polynomials of an eigenform are simultaneously conjugate.
        In a matching representation's fibre the eigenforms are exactly the vectors of the same cusp representation as the given form.
        Every irreducible rank-two complex Galois input admits a parameter-zero algebraic eigenform with its polynomials and a cuspidal representation containing that form.
        A finite prime is spherical for this representation precisely when its ideal does not divide the level of that eigenform. \textup{(\hyperref[data:1008]{C4})}

        \phantomsection\label{detail:23158}\emph{The forward direction.} Every cusp function of the indicated finite level and finite exceptional set has a form with precisely those level divisors.
        The exponent comparison holds at every embedding.
        Galois and Artin matrices in the two models are related by inverse transpose.
        The converse gives conjugacy of matches, characterizes the whole fibre and produces a form for every irreducible rank-two input.
  \item[(6)] \phantomsection\label{clause:07.06}\phantomsection\label{data:30767}For each number field $k$ in the indicated field model there is an eigenform over $k$ satisfying the given algebraicity predicate at parameter zero.
        The form may depend on $k$. \textup{(\hyperref[data:1008]{C4})}
  \item[(7)] \phantomsection\label{clause:07.07}\phantomsection\label{data:31134}At each infinite place $w$ the designated eigenvalue is $\operatorname{mult}(w)^2/4$.
        Each eigenform at these values has a rank-two Artin match.
        For any nonzero form at these values, at primes not dividing its level all its individually realized Hecke eigenvalues lie in one ring of cyclotomic integers.
        Conversely every irreducible rank-two representation whose conjugation determinants match the weight has such a form, with the polynomial tests at precisely the places away from the level.
        Cofinite polynomial matching forces the stated archimedean eigenvalues.
        There are examples at every weight.
        These assertions are accompanied by the eigenform and representation comparison, hyperbolic-function and Hecke formulas, and the rational interpretation at every positive level.

        \phantomsection\label{detail:31055}\emph{Every attached representation.} One finite-image irreducible rank-two representation $r$ works for the given eigenform.
        All good-prime Frobenius characteristic polynomials agree, and cofinite polynomial agreement of a candidate with $r$ is equivalent to conjugacy by one matrix.
        For every attached automorphic representation $\pi$ and every valid local triple, there are a family realized by $\pi$ and a Galois witness $r'$ for that family with $r'(g)=r(g^{-1})^{\mathsf T}$ for every $g$.
        At each real place $w$ and complex conjugation $c$, $\det r(c)=(-1)^{k(w)}$.
        At weight zero $r(c)$ is scalar and that scalar gives the slash character on units negative precisely at $w$.
        The same matching condition is used in the next clause.
  \item[(8)] \phantomsection\label{clause:07.08}\phantomsection\label{data:31462}For every irreducible complex rank-two Galois representation over a number field $F$ there is one system of conductor exponents $a_v$ and local multisets $\beta$ satisfying the factor conditions.
        For every weight $k$, every corresponding quarter-eigenform has level multiplicity at $v$ at least $a_{v}$, with Hecke action by the sum of $\beta _{v}$ wherever equality holds.
        If every complex conjugation at each real place has determinant ($-1$) raised to its weight, a corresponding quarter-eigenform exists with equality at all finite places.
        At its level and weight any other corresponding eigenform, even with a separately quantified character, is a scalar multiple of this one.
        The common Artin match includes the \hyperref[detail:31055]{comparison for every attached representation and each valid triple}.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Isobaric sums and irreducible parameters}\label{stmt:08}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.cusp_forms_equiv_irreducible_representations} (source lines 37650--37656). See \zcref{ssec:lg}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:08.01}\phantomsection\label{data:23218}The global correspondence and the following local characterization are joint requirements.
        Given any Langlands datum, number field $k$, rank $n$, isobaric multiset $A$ and parameter $\rho$ of $A$, and any permitted choice of prime and point, there exists a Weil--Deligne pair $V$ obtained from the restriction to the product of the Weil group with $\mathrm{SU}(2)$.
        The conversion decomposes it into Weil summands tensored with symmetric powers, replaces the $\mathrm{SU}(2)$ part by diagonal half-norm powers on Weil elements and takes the nilpotent raising operator for monodromy.
        Among all rank-$n$ pairs at the point, being such a conversion is equivalent to Frobenius semisimplicity and having exactly the finite parameter of $A$.

        \phantomsection\label{detail:23206}\emph{Unitary parameters.} In the global datum with its local maps, the correspondence identifies unitary isobaric classes with the specified unitary parameters up to equivalence.
        It includes the local decomposition, Galois and Artin-type comparisons and a comparison with each second datum satisfying the same Langlands laws.
        The compact datum and complex correspondence of the next clause are quantified separately.
  \item[(2)] \phantomsection\label{clause:08.02}\phantomsection\label{data:32671}There exists a datum satisfying both the Langlands laws and the compactness predicate.
        Every embedding of a number field $F$ in the fixed algebraic closure comes from a field model $k$ and isomorphism $k\simeq F$ recovering the prescribed embedding.
        Every compact Langlands datum has the stated group laws over every such $k$.
        For every admissible local correspondence, every transport to $F$ and every rank, the family assertions are required for this same global datum. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:9793]{C34}, \hyperref[data:9804]{C35}, \hyperref[data:9890]{C37}, \hyperref[data:9954]{C41}, \hyperref[data:21741]{C62})}
  \item[(3)] \phantomsection\label{clause:08.03}\phantomsection\label{data:33113}For every number field $F$, in each positive rank every eigenform has a unique cuspidal representation with the stipulated unitarity and Satake system.
        Every cuspidal representation with unitary central action has the Satake family of some eigenform.
        Independently, a system of finite-place multisets is weakly automorphic exactly when, at cofinitely many places, it is the multiset sum of the systems of a finite list of such unitary cuspidal representations.
        The list length is allowed to be zero. \textup{(\hyperref[data:8638]{C25}, \hyperref[data:8648]{C26}, \hyperref[data:8650]{C27}, \hyperref[data:15589]{C43})}
  \item[(4)] \phantomsection\label{clause:08.04}\phantomsection\label{data:23516}The local normalization and automorphic dictionary clauses hold.
        For every model $L$ some $D$ and identification $\theta$ with $L$ exist.
        If $L$ satisfies its laws over every number field, character agreement at the indicated finite and infinite inputs follows, and every such $D$ is a Langlands datum whose parameters are dual under $\theta$.
        Existence of a splitting of $L$ then implies compactness of $D$.
        A single triple $L$,$D$,$\theta$ is also required to realize all these identifications together over every number field, with compact $D$, the additional laws for $L$ and a Weil candidate.
  \item[(5)] \phantomsection\label{clause:08.05}\phantomsection\label{data:21547}Each embedding of number fields induces exactly one adelic map in the stated sense, and the modulus of an idèle agrees with that of its chosen class representative.
        Circle-valued continuous idèle-class characters correspond uniquely in both directions to rank-one cusp representations.
        At least one Weil candidate exists.
        Any two admissible candidates are isomorphic as topological groups compatibly with the data.
        Every $p$-adic embedding yields a local homomorphism, and every complex embedding admits a map from the real Weil group carrying height to logarithmic norm and acting on embedded scalars by conjugation or identity according to the indicated phase.
        For a finite Galois extension with commutative Galois group, the Artin law holds for each permitted embedding and $Q$. \textup{(\hyperref[data:19719]{C50}, \hyperref[data:20101]{C55}, \hyperref[data:20133]{C56}, \hyperref[data:21396]{C60}, \hyperref[data:21432]{C61})}
  \item[(6)] \phantomsection\label{clause:08.06}\phantomsection\label{data:33415}For each Langlands datum $D$, compactness is equivalent to the existence of a splitting.
        For every two Langlands data and every choice of their splittings, both the comparison of Frobenius classes and the specified isogeny of quotient groups hold.
        Given an admissible Weil candidate and number field $k$, a homomorphism tying the group of $D$ over $k$ to its Weil group exists exactly when the source has the specified norm character of exponent one.
        If $D$ is compact a tied surjective homomorphism exists. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:9804]{C35}, \hyperref[data:9890]{C37}, \hyperref[data:21396]{C60}, \hyperref[data:21432]{C61}, \hyperref[data:21741]{C62})}
  \item[(7)] \phantomsection\label{clause:08.07}Take any two models over $\bbQ$ with their respective splittings.
        The group-model hypothesis on each is given in \hyperref[data:21351]{the model definition}.
        For these two splittings require the following and (8). \phantomsection\label{data:21307}The two Frobenius relations must match conjugacy classes through the relation tested by powers of unitary characters, with the indicated conjugacy preservation in quotients into groups without small subgroups.
        There is a closed two-sided total relation over the common quotient, stable under corresponding conjugations and powers and transporting local characters.
        It contains a graph of an isomorphism of the connected kernels, extendable over each source element by an aligned subgroup.
        For equal-rank unitary representations whose traces match on all powers of the indicated cofinite Frobenii, their images of the preimages of each cyclic subgroup are conjugate.
        Quotienting by the centres of the kernels gives a compatible isomorphism, and every other one differs by conjugation by an element of the first kernel. \textup{(\hyperref[data:19676]{C49})}

        \phantomsection\label{detail:21341}\emph{The class relation.} For functions paired by the class relation, continuous class functions have equal Haar integrals.
        Representations whose traces agree on the relation have the same dimension and are irreducible simultaneously.
        The comparison also identifies the topological abelianizations.
  \item[(8)] \phantomsection\label{clause:08.08}\phantomsection\label{data:21329}The flat subgroups of the two groups are trivial simultaneously.
        Both are normal and there is a topological group isomorphism of the quotients compatible with the Frobenius and projection data in the specified sense.
        If $e$ is the isomorphism furnished here, every other compatible $e'$ agrees with $e$ after precomposing on quotient classes by conjugation by a single element in the kernel of the first projection.
  \item[(9)] \phantomsection\label{clause:08.09}In clauses (9)--(17) the number field $K$ is arbitrary and fixed.
        Take every large equipped world $L$, every theta datum on it, and every unrestricted system of finite multisets $\alpha_v$ for $K$.
        The system is representable by that theta datum exactly when it is weakly automorphic.
        Representability chooses a flow, a cover and a label with a finite-dimensional continuous unitary representation of its subgroup whose eigenvalues at every labeled Frobenius agree with $\alpha_v$ cofinitely.
        Weak automorphy requires agreement outside a single finite exceptional set with a finite sum of eigenform systems, with every constituent root there of absolute value one.
        The rank in the first existential and the exceptional sets are part of these respective tests.
        See \zcref{ssec:cover} for what can be concluded about Frobenius existence.
  \item[(10)] \phantomsection\label{clause:08.10}\phantomsection\label{data:17957}Each normalized cusp form has a Sato--Tate group.
        For finite lists of forms and continuous group homomorphisms from the product of their complex general linear groups to $\operatorname{GL} (N)$, the output parameters are realized cofinitely by a multiset of cusp forms of total rank $N$.
        Given an exceptional set containing all input exceptions and realized Satake matrices elsewhere, an incomplete $L$-function with the stated Riemann property exists.
        In any equipped large world with an absolute cover, labels over $K$ exist.
        For each labeling and positive rank there is a bijection of the specified cuspidal and irreducible classes by Frobenius matching.
        For such an irreducible match, normalization is equivalent to triviality on the designated real flow.
        For each Galois extension and list of forms a global parameter exists and every such parameter satisfies the three further analytic and lifting assertions. \textup{(\hyperref[data:10215]{E1}, \hyperref[data:10655]{E3}, \hyperref[data:10684]{E4}, \hyperref[data:11768]{E8}, \hyperref[data:11873]{E9}, \hyperref[data:13707]{E10}, \hyperref[data:14087]{E11}, \hyperref[data:15257]{E13})}

        \phantomsection\label{test:17953}\emph{Lifts of simultaneous classes.} For each finite tuple of cusp forms over $K$ and every Galois number-field extension $M/K$, choose a continuous parameter $\phi$ into $G=(\prod_i\mathrm{GL}_{n_i}(\mathbb C))\times\mathrm{Gal}(M/K)$.
        Its first components are unitary.
        Cofinitely there exists a labeled Frobenius and every such Frobenius maps to a simultaneous Satake--Artin class.
        For every such $\phi$ the three conclusions are as follows.

        \par For every continuous group homomorphism $r:G\to\mathrm{GL}_N(\mathbb C)$ there is a multiset $Y$ of cusp forms of total rank $N$.
        Cofinitely, every simultaneous class $c_v$ has $\operatorname{roots}(r(c_v))=\bigsqcup_{y\in Y}\alpha_y(v)$.
        Every such $Y$ is a singleton exactly when $r\phi$ is irreducible.
        \par For every finite $S$ containing all the forms' bad places and every assignment of simultaneous classes $c_v$ outside $S$, there is a meromorphic $f$ with Euler product $\prod_{v\notin S}\det(1-q_v^{-s}r(c_v))^{-1}$ for $\Re s>1$.
        It is analytic for $\Re s>0$, $\Re s\ne1$.
        Every positive order in $\Re s>0$ lies on $\Re s=1/2$, and $\operatorname{ord}_1f=-\dim\mathrm{Fix}(r\phi)$.
        There are $N$ roots $\beta_v$ at each $v$, equal to the roots of $r(c_v)$ cofinitely, $[K:\mathbb Q]N$ gamma shifts $\mu$, a positive integer $q$ and a meromorphic $\xi$.
        For $\Re s>2$, $\xi(s)=q^{s/2}\prod_{m\in\mu}\Gamma_\mathbb R(s+m)\prod_v\prod_{z\in\beta_v}(1-zq_v^{-s})^{-1}$, where the second product runs over every place and its multiset.
        Some $\varepsilon\in\mathbb C$ gives $\xi(s)=\varepsilon\overline{\xi(1-\bar s)}$ off a discrete exceptional set in the codiscrete-filter sense.
        Every positive order of $\xi$ lies on $\Re s=1/2$.
        \par If every form is normalized, $H=\phi(\Lambda.\mathrm{group})$ is compact.
        Every $g_v\in H$ represented cofinitely by some labeled Frobenius has natural prime means equal to the Haar probability integral for every continuous class function.
        Every continuous representation $R$ of $H$ has $\sum_{q_v\le X}\mathrm{tr}R(g_v)\log q_v=X\dim\mathrm{Fix}(R)+O(\sqrt X\log^2 X)$.

        The other two equipped-cover clauses give, at every positive rank, a bijection from eigenforms modulo cofinite Satake equality to irreducibles modulo a single simultaneous conjugation, characterized by cofinite existence and universal matching of labeled Frobenii.
        For every irreducible match, normalization of the cusp form is equivalent to triviality of the representation on the real flow.
  \item[(11)] \phantomsection\label{clause:08.11}\phantomsection\label{data:17847}For every cusp form of arbitrary rank and every place outside its finite exceptional set, some Satake multiset is realized.
        There are a normalized form and a single real $t$ for which, at every place $v$, the parameters of that form are obtained by multiplying every parameter of the original form by $q_v^{it}$.
  \item[(12)] \phantomsection\label{clause:08.12}\phantomsection\label{data:19842}In each positive rank the quotient by the rational points and centre admits a unique invariant probability measure.
        A form belongs to the space it generates, this space contains an eigenform, and when the original form is an eigenform every member of that generated collection generates the same collection.
        For a cuspidal representation, an invariant measure and any of its vectors $\phi$, there is a strongly continuous irreducible unitary representation on a complex Hilbert space with a vector whose diagonal coefficient equals the integral of $\phi (y^{-1}g)$ times the complex conjugate of $\phi (y^{-1})$ on quotient representatives.
        The cuspidal invariants satisfy the named conditions, and cofinite equality of root multisets determines an isobaric object. \textup{(\hyperref[data:19719]{C50}, \hyperref[data:19819]{C51}, \hyperref[data:19827]{C53})}

        \phantomsection\label{detail:19842}\emph{Shared foundations.} The measure is the unique invariant probability.
        Each cusp space, invariant measure and given vector have their own Hilbert realization and vector.
        The remaining conclusions include the \hyperref[test:19842]{component, factor, newform and oldform laws}, in particular the oldform dimension at excess level $j$.
  \item[(13)] \phantomsection\label{clause:08.13}\phantomsection\label{data:19880}For a finite list of cuspidal representations over $K$ and every rank-$m$ unitary representation of its associated compact group, exactly one isobaric lift exists.
        The unit has Satake multiset \{$1$\} at every place.
        Given realized Satake multisets, duality conjugates each entry, and tensor product gives the pairwise-product multiset. For a single cuspidal representation and a Satake multiset realized by its singleton, symmetric and exterior powers give their respective monomials with multiplicities. \textup{(\hyperref[data:19676]{C49}, \hyperref[data:19719]{C50}, \hyperref[data:19819]{C51}, \hyperref[data:19839]{C54})}
  \item[(14)] \phantomsection\label{clause:08.14}For every number field extension $E/K$ require the following. \phantomsection\label{data:19904}For an extension $E/K$, base change raises a realized Satake multiset to entrywise residue-degree powers.
        For induction and tensor induction at $v$ require, for every $w\mid v$, both $e(w/v)=1$ and conductor exponent zero for $P$ at $w$. At every such $v$ the Satake multiset of the induction consists of the induced roots.
        Tensor induction has rank $d^{[E:K]}$ for a rank-$d$ input, conductor zero there, and $j$th power sum equal to the product over $w$ above $v$ of the power sums upstairs of order $j/\gcd(j,f_w)$ raised to $\gcd(j,f_w)$.
        For quadratic $E/K$ and sign $\pm 1$ there is a rank-$d^{2}$ Asai multiset with the stated split tensor roots, inert signed roots and square roots of exterior-square entries, and ramified roots given by exterior pairs together with squares for the positive sign.
        Base change of a singleton is cuspidal exactly when the only member of the induction of the unit that also occurs in its tensor-dual object is the unit. \textup{(\hyperref[data:3939]{C10}, \hyperref[data:19719]{C50}, \hyperref[data:19819]{C51}, \hyperref[data:19825]{C52}, \hyperref[data:19827]{C53}, \hyperref[data:19839]{C54})}

        \phantomsection\label{test:19902}\emph{Two different finite-place guards.} For an upstairs $P$ over $E$ and downstairs $v$ of $K$, every $w\mid v$ must have $e(w/v)=1$ and zero conductor for $P$.
        Then induction has the specified induced Satake roots.
        Tensor induction has rank $\mathrm{rank}(P)^{[E:K]}$ and at every such $v$ has zero conductor; for all natural $j$ its $j$th power sum equals $\prod_{w\mid v}(\sum_{b\in\alpha_w} b^{j/d_w})^{d_w}$ with $d_w=\gcd(j,f(w/v))$.
        Separately in 08.16, for every prescribed finite $S$ and assignment $c_v$ for which at every $v\notin S$ each conductor is zero and $c_v$ is a simultaneous class, there exists the meromorphic incomplete function with Euler product for $\Re s>1$, analytic at positive real part off $\Re s=1$ and positive orders in the positive half-plane only on $\Re s=1/2$.
  \item[(15)] \phantomsection\label{clause:08.15}For each continuous finite-extension Artin datum $r$ over $K$ there is a unique isobaric $P$ with the following properties. \phantomsection\label{data:19960}For the given Galois datum $r$, the rank of $P$ equals the dimension of $r$.
        At every prime $Q$ upstairs, a downstairs Satake multiset is realized exactly when all degree-zero elements act trivially and every degree-one element has that eigenvalue multiset.
        For each positive integer $j$, the size of the degree-$j$ Frobenius set times the $j$th power sum of the roots of $P$ equals the sum of traces over that set.
        Every archimedean exponent is zero. $P$ has one constituent exactly when the representation is simple.
        At real pole parameter zero the specified order is the dimension of invariants and at every other real parameter it is zero. \textup{(\hyperref[data:3939]{C10}, \hyperref[data:19819]{C51}, \hyperref[data:19825]{C52}, \hyperref[data:19827]{C53}, \hyperref[data:19839]{C54})}
  \item[(16)] \phantomsection\label{clause:08.16}Apply the next assertion to the class of all number fields. \phantomsection\label{data:21154}For a Galois extension $N/K$ and datum $D$ with each input satisfying the specified field-class condition, the class comparison holds.
        Every continuous unitary representation of $D$'s group has a unique lift, satisfying the further lifted-factor assertions, and some pole data exist.
        For each finite family of cusp representations of $K$ and each continuous complex representation of its indicated group over $N$, the transfer is unique and exists.
        Fix one finite $S$ and one choice $c_v$ of group elements. Suppose that for every $v\notin S$ all input conductors vanish at $v$ and $c_v$ represents the specified class there. There exists an incomplete $L$-function with the Riemann property for these $r(c_v)$ outside this same $S$.
        Induction of every rank-one isobaric object from a number-field extension has the specified induced roots. \textup{(\hyperref[data:3939]{C10}, \hyperref[data:19719]{C50}, \hyperref[data:19819]{C51}, \hyperref[data:19825]{C52}, \hyperref[data:20230]{C58})}

        \phantomsection\label{test:21011}\emph{The ramified average and the infinite-place law.} Fix a Galois $N/K$, a datum with allowed entries, and a continuous unitary $r:D.L\to U(m)$.
        There is one lift $Y$.
        It has rank $m$.
        For every $Q\mid v$, unramified tuple $a$, integer $j>0$, and the full set $A$ of automorphisms inducing the $q_v^j$ action on the residue field at $Q$, choose any class $G_\sigma$ over each $\sigma\in A$.
        Then

        \begin{gather*}
          |A|\sum_{b\in\mathrm{roots}_v(Y)}b^j=\sum_{\sigma\in A}\mathrm{tr}\,r(G_\sigma).
        \end{gather*}
        A class must have the required residue action and, for every coordinate fixed by $\sigma^k$ and all $k,e\ge0$ with $q_v^{jk}=q_{v_{ix}}^e$, its cycle trace equals the $e$th power sum of $a_{ix}$.
        Such lifts of a fixed automorphism exist, are mutually conjugate, and taking a $k$th power multiplies $j$ by $k$.
        At $j=1$, a multiset is a Satake value of $Y$ exactly when it gives the eigenvalues of $r(G)$ and $r$ kills the embedded automorphisms inducing the identity on the residue field.
        Cofinitely every $Q$ has the unramified tuple and trivial such inertia.

        For each embedding $\tau:N\hookrightarrow\mathbb C$ and each $\zeta\in\mathbb C$, there is a tuple $U$ in the unitary dual matrix factors whose $(i,x)$ eigenvalues are $t_\zeta$ of the input exponents at $\tau e_{ix}$ and whose image $r(U,1)$ has eigenvalues $t_\zeta$ of the exponents of $Y$ at $\tau|_K$, with $t_\zeta(z)=\exp(\bar z\zeta-z\bar\zeta)$.
        There also exist a subgroup $\Gamma$, a continuous one-parameter subgroup $z(y)$ centralizing it, and $g_v\in\Gamma$, with $\Gamma$ compact in product coordinates.
        For every continuous unitary $r$ the logarithmically weighted prime trace sum of $r(g_v)$ has main term $X\dim(\mathbb C^m)^\Gamma$ and error $O(\sqrt X\log^2 X)$.
        For each corresponding lift $Y$, cofinitely $\mathrm{roots}_v(Y)=\mathrm{Eig}\,r(z(\log q_v)g_v)$, and for each real $u$ its pole multiplicity is the dimension of the $\Gamma$-fixed vectors satisfying $r(z(y))x=e^{iuy}x$ for every $y$.
  \item[(17)] \phantomsection\label{clause:08.17}Use the class of all number fields also in the following Weil-group model. \phantomsection\label{data:21558}For a corresponding rank-one cusp representation and circle-valued idèle-class character $\chi$, and any uniformizer at $v$, a Satake multiset a is realized precisely when $\chi$ is trivial on the local units of norm one and a is the singleton $\chi (\varpi)$.
        For every Weil candidate and field embedding any unitary representation of the subgroup over $k$ has a unique isobaric object with its Frobenius data, and it is a singleton exactly when the representation is simple.
        For each Galois extension datum with all its fields in the given field class and chosen embedding, the stipulated lifts to the Weil group exist as specified. \textup{(\hyperref[data:19676]{C49}, \hyperref[data:19719]{C50}, \hyperref[data:19839]{C54}, \hyperref[data:20133]{C56}, \hyperref[data:20230]{C58}, \hyperref[data:21396]{C60}, \hyperref[data:21432]{C61})}

        \phantomsection\label{detail:21516}\emph{Lifts on the Weil subgroup.} Satake representatives exist and every unitary representation has a unique lift.
        One subgroup projecting onto the field Weil subgroup tests all singleton lifts.
        An unbounded complex representation has the indicated decomposition and its lift is the sum of the shifted lifts of its pieces.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Functorial lifts and transfers}\label{stmt:09}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.functoriality_all_representations} (source lines 37658--37659). See \zcref{ssec:funct}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:09.01}\phantomsection\label{data:34579}For the specified global $L$-groups, transfers compose in stages and respect block sums, branching, tensor products, powers and character twists through the stated degree and branching formulas.
        The families for matching Galois and automorphic inputs satisfy the direct-sum, tensor-induction and local-factor comparisons.
        For an attached $\ell$-adic representation, any permitted $L$-homomorphism gives an admissible target representation intertwining it after coefficient transport and characterizing the transferred automorphic families.
        For every real place the designated complex conjugation is conjugate to the combination of the compact real parameter and its central exponent correction.
        The additional clauses give the homomorphism and tensor-induction comparisons and the stated subquotient and induction rules for Weil--Deligne data at places away from $\ell$.

        \phantomsection\label{test:34500}\emph{Block branching, degrees, and sum formulas.} Every algebraic $r:\mathrm{GL}_{n+n'}\to\mathrm{GL}_m$ has a finite list of algebraic pairs $a_j:\mathrm{GL}_n\to\mathrm{GL}_{p_j}$, $b_j:\mathrm{GL}_{n'}\to\mathrm{GL}_{q_j}$ with $\chi_{r(\mathrm{diag}(g,g'))}=\prod_j\chi_{a_j(g)\otimes b_j(g')}$ for all $g,g'$.
        Here $\chi$ is the characteristic polynomial.
        For each such list, if $A,A'$ have ranks $n,n'$ and $X_j,X'_j$ are the two lifts with product $Z_j$, then $\sum_j Z_j$ is the $r$-lift of $A+A'$.
        For $P=\mathrm{Sym}$ and $P=\bigwedge$, every $A$ has one degree-$d$ lift.
        If for every natural $j$ one has degree-$j$ lifts $X_j,X'_j$ of $A,A'$ and a product $Z_j$ of $X_j,X'_{d-j}$ (natural subtraction), then the degree-$d$ lift of $A+A'$ is $\sum_{j=0}^d Z_j$.
        Every $A$ has a unique adjoint lift.
        For nonzero $A,A'$, if their adjoint lifts are $X,X'$ and $Z$ is a product of $A,(A')^\vee$, the adjoint lift of $A+A'$ is $\mathbf 1+X+X'+Z+Z^\vee$.

        Every algebraic $r$ admits summands with characteristic-polynomial product and integral scalar degrees $d_j$, meaning $a_j(zI)=z^{d_j}I$ for $z\ne0$.
        Given lifts $X_j$, its lift on $\eta A$ is $\sum_j\eta^{d_j}X_j$, and on $A|\cdot|^z$ it is $\sum_j X_j|\cdot|^{d_jz}$.
        For field-indexed families the corresponding multidegrees give characters $\prod_i\xi_i^{d_{ji}}$ and exponents $\sum_i d_{ji}z_i$.
        For every tuple of downstairs characters choose upstairs base changes, and for every tuple of characters and integral exponents a downstairs character with exactly the indicated product exists.
        The transfer rule applies to every such collection of choices.

        \phantomsection\label{test:34554}\emph{Tensor induction, restriction and subquotients.} Write $d=[F:k]$.
        A signed tensor induction has the usual tensor-induced matrix action multiplied by $1$ on the image of restriction and $\varepsilon\in\{1,-1\}$ elsewhere.
        For a matched pair of rank $n$ over $F$, each compatible restriction map and $\varepsilon=1$ or $d=2$, there is such a Galois induction $T$.
        Every witness has rank $n^d$, corresponds to $Y$ exactly when $Y$ is the corresponding automorphic induction in the tensor sense, and then has the finite and completed factors.
        Pure weight $w$ becomes $dw$.
        If the input weights at the embeddings $t:F\hookrightarrow\overline k$ over $k$ are $a_{t,1},\dots,a_{t,n}$, the output is the multiset of $\sum_t a_{t,p(t)}$ for every independent choice of a coordinate $p(t)$.
        The indices $t$ here are precisely the $k$-embeddings of $F$ in the fixed closure.
        For the general Asai character its trace at $a$ is the product, over cycles $C$ of the Galois component, of traces of the matrix components of $a^{|C|}$ at a representative of $C$, times $1$ when that Galois component fixes the input field and $\varepsilon$ otherwise.
        A twist by real $x$ induces a twist by $dx$.
        Products commute with signed tensor induction when the product sign is $1$ or $d=2$.
        After base change to a Galois field containing $F$, the induction is the iterated product of the conjugates of the upstairs base change, one for every embedding.

        For an ordinary direct sum choose one Galois sum realizing the isobaric sum.
        At each place every supplied local realization is isomorphic to the block sum, with both Weil matrices and monodromies in blocks.
        The weight multisets add.
        At $v\nmid\ell$ for a geometric $\rho$, every Galois subquotient gives, for every pair of local realizations $U,V$, a subquotient $U$ of $V$.
        This means a subspace stable under all Weil operators and $N$, and a linear map onto $U$ from it that commutes with all these actions.
        At each downstairs $v\nmid\ell$, every induced $T$ has the sum of induced local parameters, rank $\sum_{w\mid v}n[W_v:W_w]$ in the chosen local charts, and matrices $j_w$ intertwining the restricted Weil actions and monodromies whose downstairs Weil translates span the target.
        Both above and away from $\ell$ the isomorphism class is independent of isomorphic geometric inputs and commutes with sums, tensors, duals and restriction.
        The additional isomorphism comparison for algebraic compositions is asserted away from $\ell$.

        For an algebraic $r$ and an exact coefficient-transported composite $\tau=r\rho$, a lift $Y$ has the finite and completed factors, with the inverse local $L$ polynomial and epsilon factor of each local composite.
        With some common weight $w$, the Tate multiplicity is the number of norm constituents of exponent $-w/2$.
        In a family of multidegree $d_i$ the composite weight is $\sum_i d_iw_i$.
        For the L-homomorphism transfer there exists an admissible target $\rho'$ with matrix equality after transport on every Galois element, and for every $B$ its attachment is equivalent to transfer of the source family.
        At each real place and each choice of local parameters the conjugator is required to have trivial Galois component in the comparison with the compact real parameter times the central correction at $\pi i$.

        \phantomsection\label{test:34164}\emph{The tests for an L-homomorphism and its transfer.} For all two field-indexed families over $k$ a homomorphism $u$ is an L-homomorphism exactly when it lies over the Galois projection and is polynomial, equivalently when it lies over that projection and is analytic, equivalently when it lies over the projection and composing with every induced standard representation at every target entry is algebraic.
        These maps compose.
        For two transfers with unitary source lists and norm shifts, equality of outputs implies dual conjugacy of the finite parameters at every place and of archimedean parameters in matching charts.
        Conversely cofinite finite-place dual conjugacy implies equality.
        At zero shifts and for any Langlands global parameters, equality is equivalent to dual conjugacy of the compact composites.
        Equal outputs have the same subsequent transfers and complex lifts.
        When the common intermediate output has specified unitary summands and shifts, transfer in stages agrees with the composite.
        A local characteristic trace on each cofinite finite-place parameter characterizes the lift along a representation, using every Weil--compact element.
        For each target entry, induction to $k$ is the lift by its induced standard representation; the entry itself is determined by its transported traces over the subgroup for that field.
        Its central trace decomposes as $\sum_c\mathrm{rank}(Y_c)e^{zy_c}$ with $Y_c$ unitary and $A_j=\sum_c Y_c|\cdot|^{y_c}$; each shifted summand has the corresponding Riemann assertion.
        The entry and its dual have continuations obeying $\Xi(s)=\varepsilon_{A_j}(s)\Xi'(1-s)$.
        If $u$ sends the input central line to the output line of shifts $y$, the unitary transfer at shift zero has those same ranks, and twisting it by $y$ recovers the output.
  \item[(2)] \phantomsection\label{clause:09.02}\phantomsection\label{data:34893}Fix a geometric rank-$n$ $\ell$-adic representation over a number field $F$, a model of its algebraic closure, and a coefficient identification with $\bbC$.
        At every place above $\ell$, the Weil--Deligne parameters of every global subquotient and of the original representation, whenever supplied, are related by the corresponding local subquotient relation.
        For each subfield $k$ and $v$ above $\ell$ in $k$, take an induced representation downstairs, a restriction map and closure model, and any comparison parameters upstairs and at $v$.
        The downstairs parameter is the indicated sum of induced local parameters.
        The rank is the sum over $w$ above $v$ of $n$ times the local Weil-group index.
        There are intertwining matrices from the summands whose translates by the downstairs Weil action span the whole target. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:9793]{C34}, \hyperref[data:19484]{C44}, \hyperref[data:24767]{C89})}

        \phantomsection\label{detail:34382}\emph{Induced parameters.} The finite test equates the parameter multiset to that of finite induction.
        The family $V_w$ realizes the upstairs representation at every upstairs place. For the downstairs test at $v$, its induced parameter multiset is formed from the places over $v$ and the target has rank $\sum_{w\mid v} n[W_v:W_w]$ with the relative Weil subgroup index in the chosen charts.
        There exists one family of linear intertwiners respecting the Weil action on the indicated subgroups and commuting with monodromy, whose translates span the target.
  \item[(3)] \phantomsection\label{clause:09.03}\phantomsection\label{data:25248}For the prescribed $L$-groups over finite lists of extensions, the transfer, operation and functional-equation clauses are required jointly.
        In the $\ell$-adic model a tuple is geometric exactly when its entries are geometric semisimple representations.
        Each tuple of $L$-algebraic multisets of the prescribed ranks admits an attached representation.
        Every geometric admissible representation has exactly one attached tuple, and each attached tuple determines the representation up to conjugacy.
        For every algebraic test representation the composite corresponds to a unique isobaric output.
        After splitting into unitary pieces with real twists, the Satake parameters at cofinitely many places agree up to dual-group conjugacy, and inertia has trivial dual-group component there.
        For an algebraic representation $r$ the automorphic lifts correspond to the Galois composites. Whenever $w\in\bbZ$ satisfies $r(c_x(z))=\exp(-zw/2)I$ for every $z\in\bbC$, each lift has exact constant weight $w$. Here $c_x(z)$ is the central tuple for the specified input exponents.
        This comparison includes the finite and completed factors and the stipulated induction, Asai and signed square specializations.

        \phantomsection\label{detail:25180}\emph{Shapiro comparison.} The adic parameters admit unique tuples of entries, every tuple occurs and conjugacy is equivalent to entrywise isomorphism.
        Attachment gives continuity of the dual component and geometricity.
        For fixed unitary pieces, twists and attachment, one cofinite set works for every parameter at each place, allowing its conjugator to depend on the parameter.
        Irreducibility supplies at least one integral central weight and each qualifying weight gives the exact comparison.
  \item[(4)] \phantomsection\label{clause:09.04}\phantomsection\label{data:32881}For every admissible local correspondence and every number field $F$, the tensor, dual and other parameter operations, lifts through algebraic representations, the two signed squares, tensor induction and Asai lifts satisfy the indicated local and analytic conditions.
        For each finite tuple of number-field extensions of $F$ and component ranks the algebraic and holomorphic $L$-representation predicates coincide.
        A holomorphic representation can be conjugated to be unitary on the indicated compact subgroup.
        If it is irreducible, its action on each specified central one-parameter subgroup is $\exp(zy)$ times the identity for a real $y$.
        The same data give the Galois and field-model comparisons in the conjuncts. \textup{(\hyperref[data:8117]{C21}, \hyperref[data:8242]{C23})}

        \phantomsection\label{detail:32822}\emph{Unitary and complex tests.} For each central line $x$ there is a real $y$ working for every scalar parameter $z$.
        Each continuous unitary compact-form representation extends uniquely to a holomorphic representation.
        For an input of rank $n_i$ over $E_i$, induced standard and admissible Asai tests have ranks $n_i[E_i:F]$ and $n_i^{[E_i:F]}$ respectively.
        At finite places one conjugator compares simultaneously the Weil actions and the monodromy operators.
  \item[(5)] \phantomsection\label{clause:09.05}\phantomsection\label{data:34871}Fix an admissible local correspondence and number field $F$.
        A finite tuple of rank-one isobaric families twisting an isobaric family gives an isobaric twist unique up to isomorphism.
        A homogeneous lift twists by the output degree.
        For any pair of isobaric families with direct-sum family $S$, restricting an algebraic representation to the blocks describes its lift of $S$ by a sum of tensor lifts.
        Symmetric and exterior powers use the complementary degrees $j$,$d-j$.
        The adjoint rule uses both off-diagonal dual tensor products.
        For Asai lifts with positive sign or quadratic input, duals and tensor products lift accordingly, with the signs multiplying and twists transferred through the positive-sign character lift.
        The signed square, Galois, field-model and $L$-group clauses also apply over $F$. \textup{(\hyperref[data:8117]{C21}, \hyperref[data:8242]{C23}, \hyperref[data:8796]{C29}, \hyperref[data:23577]{C81})}

        \phantomsection\label{detail:34713}\emph{Twists and adjoints.} Each rank-one input supplies an integer twist degree and uniqueness up to family isomorphism.
        For each branching family and every output candidate the sum formula is a biconditional.
        For positive-rank inputs the adjoint of their sum is the trivial line plus the two adjoints and the crossed tensor product with its dual.
        In the tensor induction of a product, each input sign separately must be $+1$ or the extension must be quadratic.
  \item[(6)] \phantomsection\label{clause:09.06}\phantomsection\label{data:34948}For every admissible local correspondence, field $F$, finite family of extensions and input ranks, take isobaric input families and an $L$-homomorphism to any target tuple.
        Carrying the indicated scalars to scalars is equivalent to existence of an $L$-homomorphism on the centres.
        For every such central map, transferring the rank-one twists describes the twists of the transferred output.
        On the $\ell$-adic side, an admissible tuple has geometric composites with every holomorphic test representation precisely when it has a paired automorphic tuple.
        The paired tuple is unique up to componentwise isomorphism and has an attached Galois parameter. Its semisimplification test is imposed after each holomorphic representation as specified below.
        At cofinitely many places its degree-zero and degree-minus-one data give trivial inertia component and the indicated Satake element respectively.
        Lifts and transfers are characterized by pairing with the corresponding Galois composites. \textup{(\hyperref[data:8796]{C29}, \hyperref[data:23577]{C81})}

        \phantomsection\label{detail:34921}\emph{Semisimplification after a test.} A scalar-preserving map admits a compatible central $L$-map and every such central map satisfies the twist equivalence.
        For a paired input some attached $\rho'$ exists.
        For every such $\rho'$ and every holomorphic test representation, its composite is the semisimplification of the corresponding composite.
        The final existence of the transferred representation precedes all target charts and families.
  \item[(7)] \phantomsection\label{clause:09.07}\phantomsection\label{data:35002}For each admissible local correspondence, compact Langlands datum, field model and compatible closure identification, every tuple of isobaric families over a finite list of extensions admits a global parameter.
        A parameter with every matrix coordinate unitary at every group element exists exactly when every input is isobaric of exponent zero.
        Transferring along an $L$-homomorphism is equivalent to having its composite as global parameter.
        For any auxiliary group mapping to the Galois group, each representation of the compact form satisfying the specified continuity has a unique extension satisfying the unitary representation predicate on the full form.
        Given a compatible continuous map into the auxiliary group, such a representation of rank $m$ has an isobaric output family.
        For zero-exponent inputs it has zero exponent and the pole assertion.
        For every input global parameter the composite characterizes that output up to isomorphism, with irreducibility equivalent to coming from a cusp representation. \textup{(\hyperref[data:1002]{C3}, \hyperref[data:1008]{C4}, \hyperref[data:8117]{C21}, \hyperref[data:8242]{C23}, \hyperref[data:8796]{C29}, \hyperref[data:9804]{C35}, \hyperref[data:9890]{C37}, \hyperref[data:21741]{C62}, \hyperref[data:23577]{C81})}
  \item[(8)] \phantomsection\label{clause:09.08}\phantomsection\label{data:25292}Given a Langlands datum, unitary isobaric forms over a finite list of extensions of $k$, and a continuous map from the group over $k$ to a topological group $\Gamma$ compatible with its projection to $\operatorname{Gal} (k)$, consider a unitary rank-$m$ representation of the resulting semidirect product, continuous in both variables.
        There exists one rank-$m$ multiset $Y$ over $k$ with the shift-zero Riemann property.
        For every compatible choice of global parameter and resulting matrix map, that map is a representation, its irreducibility is equivalent to $Y$ being a singleton, and a multiset $Y'$ is unitary and compatible with it exactly when $Y'=Y$. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:1010]{C5}, \hyperref[data:6026]{C15}, \hyperref[data:6028]{C16}, \hyperref[data:6030]{C17}, \hyperref[data:9804]{C35}, \hyperref[data:9890]{C37}, \hyperref[data:9954]{C41}, \hyperref[data:9976]{C42}, \hyperref[data:21812]{C65}, \hyperref[data:21914]{C67}, \hyperref[data:22055]{C73})}
  \item[(9)] \phantomsection\label{clause:09.09}\phantomsection\label{data:32246}An admissible Weil candidate exists, all such candidates are compatibly topologically isomorphic, and their maps onto the Galois group are surjective.
        The logarithmic norm is continuous and additive, with the specified finite and infinite local maps.
        Every candidate occurs as a quotient of a global Langlands model, and each such identification yields a tied surjection over every number field.
        For unitary inputs over extensions of $k$, continuous unitary representations of the Weil-form $L$-group have lifts unique among unitary multisets by cofinite parameters.
        The completions have critical-line zeros and the stipulated local factors and conductor.
        The complex-lift and global-parameter clauses include the required comparisons after passage between the Weil and Galois forms.

        \phantomsection\label{detail:32203}\emph{Weil-valued comparison.} Unitary lifts are unique up to cofinite matching and satisfy the finite, real and complex parameter conditions everywhere.
        Complex compact-form tests extend holomorphically in exactly one way, commute with the given twists and have the shifted zero assertion for irreducible output.
        Uniqueness of Weil-valued parameters up to conjugacy fixes their projection pointwise.
        The pole multiplicity is tested by the dimension of the fixed vectors in the corresponding norm-character component.
  \item[(10)] \phantomsection\label{clause:09.10}\phantomsection\label{data:33099}For every admissible local correspondence over every number field, a Weil candidate and an isomorphism of algebraic closures exist.
        Each admissible candidate admits some compact Langlands datum with a tied map over every small-field model.
        For every closure identification there are compatible place maps and a field model inducing it.
        For every finite list of extensions and ranks the representation, lift and chart clauses hold.
        For every compatible compact datum, isobaric input admits a global parameter unique up to the indicated conjugacy.
        Composition with a holomorphic representation characterizes its functorial lift.
        The comparison with the Weil form has the following order of choices.
        The associated pole comparison is subject to the same datum and chart hypotheses. \textup{(\hyperref[data:8117]{C21}, \hyperref[data:8122]{C22}, \hyperref[data:8242]{C23})}
        In the last comparison fix the global parameter first. For each output rank $m$, each tested family $\chi$ and each tied map, there is a Weil parameter whose composite with every rank-$m$ test representation is compared with $\chi$.
  \item[(11)] \phantomsection\label{clause:09.11}\phantomsection\label{data:33312}For each admissible local correspondence and number field $F$ take any Weil candidate, closure model, list of number-field extensions with ranks, prime $\ell$ and coefficient identification.
        A representation of the resulting Weil-form group satisfying the specified representation and type-$A_{0}$ conditions has a semisimple $\ell$-adic realization, continuous on the Galois part, matching characteristic polynomials at cofinitely many places for every permitted local embedding, Weil element and dual-group tuple.
        For any one realization $R$, a candidate $R^{\prime}$ is a realization exactly when one matrix conjugates $R$ to $R^{\prime}$ on every group element.
        Composing one with an attached Galois parameter corresponds to a family exactly when that family is the specified Weil lift.
        Each holomorphic representation of the Galois-form $L$-group has the realization given by transport of coefficients. \textup{(\hyperref[data:8122]{C22}, \hyperref[data:8242]{C23})}
  \item[(12)] \phantomsection\label{clause:09.12}\phantomsection\label{data:31842}For a fixed list of number-field extensions and block multiplicities, an $L$-group block embedding exists exactly when block ranks sum to the required rank in each fibre.
        Every such embedding is injective and preserves algebraicity under restriction.
        A splitting of isobaric input into unitary pieces with twists exists in precisely its true ranks, and all splittings give conjugate normalized finite parameters.
        For any holomorphic representation of rank $m$ there is one rank-$m$ output multiset common to all splitting choices.
        Attached $\ell$-adic data are compatible with those splittings.
        At cofinitely many finite places the dual-group inertia component is trivial and normalized local parameters agree up to dual-group conjugacy.
        Composition with any algebraic representation gives exactly the specified complex lift.
        For scalar central character $\exp(-zw/2)$ the comparison is exact of weight $w$.

        \phantomsection\label{detail:31840}\emph{Adic converse.} After choosing the splitting and attaching its block pieces there exists one representation $\rho_0$ such that the comparison for each candidate $\rho$ is conjugacy to $\rho_0$.
        If the restriction to the indicated blocks is irreducible an integer central weight exists.
        For each qualifying integer, the matching output has exactly that weight.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{From Galois representations to automorphic families}\label{stmt:10}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.galois_to_automorphic} (source lines 37661--37662). See \zcref{ssec:rec}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:10.01}Fix any valid triple $(a,\varepsilon,\mathrm{rec})$ as in \S\ref{ssec:local} and any number field~$F$.
        All five clauses lie under this premise. \phantomsection\label{data:24287}Fix $\ell$, rank $r$, an isomorphism $\iota$ from the algebraic closure of $\bbQ_{\ell}$ to $\bbC$ and a geometric representation $\rho$ of the absolute Galois group of $F$ in that rank.
        There is an algebraic isobaric family $\psi$ over $F$ such that, among all isobaric families of that rank with unrestricted exponents, $\psi '$ matches $\rho$ through $\iota$ exactly when $\psi$ and $\psi '$ are isomorphic.
        If $\rho$ is irreducible, some integral weight passes the test at $\iota$ at infinitely many places. \textup{(\hyperref[data:8242]{C23}, \hyperref[data:8796]{C29}, \hyperref[data:9167]{C33}, \hyperref[data:19494]{C46}, \hyperref[data:23577]{C81}, \hyperref[data:23677]{C82}, \hyperref[data:23711]{C83}, \hyperref[data:23713]{C84})}
  \item[(2)] \phantomsection\label{clause:10.02}\phantomsection\label{data:32017}For a geometric representation matching an isobaric family $\psi$, all exponents lie among the set of numbers $-w/2$ with integral $w$.
        At each finite place a Weil--Deligne realization exists and every such realization has the transported Weil character of $\psi$ there.
        If $\rho$ is semisimple the local realization is isomorphic after transport.
        At any global pure weight it has the stated local semisimplification and weight-monodromy law, and each Hodge pair sums to that weight.
        Semistability of a localization is equivalent to full inertia invariants in the parameter.
        Under semisimplicity or a global weight, unramifiedness or crystallinity of the localization is equivalent to the unramified parameter condition.
        Hodge bases at each archimedean embedding exist and both weights at conjugate embeddings are read from them.
        The specified complex conjugation and Weil element satisfy the stated sign comparison after a single change of basis. \textup{(\hyperref[data:8242]{C23}, \hyperref[data:8796]{C29}, \hyperref[data:23577]{C81}, \hyperref[data:23677]{C82}, \hyperref[data:23713]{C84})}
  \item[(3)] \phantomsection\label{clause:10.03}\phantomsection\label{data:33803}Given a geometric $\rho$ matching an isobaric $\psi$, both the representation's own family and the designated isobaric family are realized by automorphic representations, characterized up to isomorphism by the specified parameter relations.
        For every representation $P$ realizing a parameter family $\phi$, if $\phi$ matches $\rho$ then its Weil trace agrees with that of $\psi$ at every finite place. For this same realized pair, matching is equivalent to a constituent expression for $P$ with respect to an isobaric decomposition of $\psi$ of the same total rank.
        There is a presentation of $\rho$ with irreducible semisimple pieces, each pure of some weight for the fixed embedding and compatibly matched by a family realized by a cuspidal representation.
        For every presentation of $\rho$ by successive pieces, each piece is geometric. Every attached Weil--Deligne datum admits a corresponding filtration by data attached to those pieces. For every choice of unrestricted isobaric families matching the pieces, their local parameters sum at each finite place to the local parameter of $\psi$.
        Let $P$ realize $\phi$, let $\phi$ match $\rho$, let $R$ be a local restriction of $\rho$ at $v$, and let $\pi$ be a local component of $P$ at $v$. Then $\pi$ has a nonzero Iwahori-fixed vector exactly when $R$ is semistable. If $\phi$ is a family of $\rho$ relative to $\psi$, then $\pi$ has a nonzero integral-group-fixed vector exactly when $R$ is unramified or crystalline. For an isobaric $\phi$ with unrestricted exponents the assertion gives the implication from unramified or crystalline to an integral-group-fixed vector. For every multiset $a$, every Weil--Deligne realization $V$ of $R$ and every $\Phi$ of degree $-1$, $\pi$ is spherical with multiset $a$ precisely when it has a nonzero integral-group-fixed vector and $a$ is the multiset of roots of the characteristic polynomial of $V(\Phi)$ transported by $\iota$. \textup{(\hyperref[data:8242]{C23}, \hyperref[data:8796]{C29}, \hyperref[data:23577]{C81}, \hyperref[data:23677]{C82}, \hyperref[data:23713]{C84})}

        \phantomsection\label{test:33769}\emph{Adjacent half-weights and generic local input.} For geometric $\rho$ matching an isobaric $\psi$ with unrestricted exponents, take any finite place $v$ and each $V$ realizing the Weil--Deligne data of $\rho$ there.
        For every $j\ge0$, $\operatorname{rank}(N_{\psi_v}^{j})\le\operatorname{rank}(N_V^{j})$, and all of these are equal precisely when $V$ Frobenius-semisimplifies to $\psi_v$ after coefficient transport.
        For every irreducible local action $\pi$ with $\mathrm{rec}(\pi)\simeq\psi_v$, genericity of $\pi$ implies that semisimplification conclusion for this $V$.
        Globally, if $\rho$ is semisimple, or some $w\in\mathbb Z$ makes $\psi$ isobaric with exponents in $\{-w/2,-(w+1)/2\}$, then $\psi$ is itself a family of $\rho$.
        Thus every local $V$ semisimplifies to its indicated $\psi_v$, and each archimedean parameter is equivalent to its prescribed one.
  \item[(4)] \phantomsection\label{clause:10.04}Apply the full condition in \hyperref[clause:06.03]{clause (3)} of \S\ref{stmt:06} with the present inputs.
  \item[(5)] \phantomsection\label{clause:10.05}\phantomsection\label{data:24293}For a scheme over $F$ satisfying the stated dimension-$d$ variety hypothesis, fix a prime $\ell$, degree $i$, and rank-$r$ representation realizing degree-$i$ cohomology.
        For every integer $m$ a twist by $\chi_{\ell} ^{-m}$ exists.
        Every subquotient $\tau$ of every such twist, in any rank, is geometric and satisfies the weight $i+2m$ test at each coefficient-field isomorphism $\iota$ to $\bbC$.
        The infinitely many places used by the test can depend on $\iota$. \textup{(\hyperref[data:23677]{C82}, \hyperref[data:9620]{D7}, \hyperref[data:9685]{D8})}
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Automorphic functions and Sato--Tate}\label{stmt:11}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.riemann_hypothesis_automorphic_and_sato_tate} (source lines 37664--37670). See \zcref{ssec:satotate}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:11.01}Fix any valid triple $(a,\varepsilon,\mathrm{rec})$ as in \S\ref{ssec:local} and any number field~$F$. \phantomsection\label{data:32998}Each isobaric rank-$n$ family admits a list of $n$ exponents in which a summand's exponent occurs with its rank.
        For a finite list of isobaric families over number-field extensions of $F$, every finite $v$ has an embedding above it, and every such embedding admits a Weil homomorphism and monodromy matrices recovering all local entries by intertwining.
        Every archimedean embedding has a compatible homomorphism.
        For every holomorphic rank-$m$ representation $r$ of the $L$-group its dual is holomorphic.
        If irreducible it acts on each specified central one-parameter group by $\exp(zy)$ for a real $y$.
        The lift exists and is unique up to family isomorphism.
        Every lift has the mixed completed-function and pole statements and its exponents give the trace of $r$ on diagonal exponent data.
        A common central exponent gives the corresponding single shifted zero line, unitary inputs give exponent zero and pole data, and the dual family is exactly a lift through the dual representation. \textup{(\hyperref[data:3939]{C10}, \hyperref[data:8117]{C21}, \hyperref[data:8242]{C23}, \hyperref[data:8796]{C29}, \hyperref[data:19494]{C46}, \hyperref[data:22387]{C74}, \hyperref[data:23577]{C81})}
        For clarity, suppose the $i$th input is isobaric in the singleton $\{x_i\}$ and the representation of the central tuple acts at every $z\in\bbC$ by $e^{zy}$ times the identity.
        The output is isobaric in $\{y\}$ and has the corresponding Riemann assertion with conductor normalization $N(\chi)^{-y}$.
        For any exponent lists $\xi_i$ of the inputs and $\eta$ of the output, and any $z$, take a dual-group element whose components at each embedding are diagonal with entries $e^{z\xi_{ib}}$.
        Its trace under the lift equals $\sum_b e^{z\eta_b}$.
  \item[(2)] \phantomsection\label{clause:11.02}\phantomsection\label{data:22006}The selected local correspondence satisfies its defining laws.
        For each finite list of unitary isobaric inputs over number-field extensions of $k$, local parameters and a collection of them exist.
        A continuous unitary representation $r$ of the associated $L$-group admits one list $F$ of constituents common to every parameter choice and a unitary multiset $Y$ of rank $\operatorname{dim} (r)$ realizing its parameters at every finite, real and complex place.
        Finite Artin Euler factors equal the inverse factors of $F$, a multiset of shifts describes its infinite inverse gamma factor, and there are a conductor, root number and completion with the prescribed pole data of $Y$ and zeros on $\operatorname{Re} (s)=1/2$.
        Local epsilon factors equal one cofinitely, and their product with the infinite factor is $\eta C^{1/2-s}$.
        Among unitary multisets, matching $F$ at cofinitely many finite places determines $Y$ uniquely. \textup{(\hyperref[data:344]{C1}, \hyperref[data:1008]{C4}, \hyperref[data:1010]{C5}, \hyperref[data:1516]{C7}, \hyperref[data:1590]{C8}, \hyperref[data:1597]{C9}, \hyperref[data:3961]{C11}, \hyperref[data:6026]{C15}, \hyperref[data:6028]{C16}, \hyperref[data:6030]{C17}, \hyperref[data:9838]{C36}, \hyperref[data:9917]{C38}, \hyperref[data:9926]{C39}, \hyperref[data:9928]{C40}, \hyperref[data:9976]{C42}, \hyperref[data:21812]{C65}, \hyperref[data:21914]{C67}, \hyperref[data:21936]{C68}, \hyperref[data:21954]{C69}, \hyperref[data:21964]{C70}, \hyperref[data:21974]{C71}, \hyperref[data:21978]{C72})}
  \item[(3)] \phantomsection\label{clause:11.03}\phantomsection\label{data:22075}Take finitely many number-field extensions of $k$ in the small-field model and one unitary isobaric multiset over each.
        The local parameters required for this input and a global collection of them exist.
        For every unitary rank-$m$ representation of the associated $L$-group continuous in the indicated dual-group and Galois variables, there are a single list of constituents $F$ and a unitary isobaric multiset $Y$ of rank $m$.
        For every parameter choice exactly $F$ lists the constituents.
        At every finite, real and complex place the parameters of $Y$ are those of $F$.
        Its completion satisfies the Riemann assertion with shift zero and its own pole multiset. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:1010]{C5}, \hyperref[data:1516]{C7}, \hyperref[data:6026]{C15}, \hyperref[data:6028]{C16}, \hyperref[data:6030]{C17}, \hyperref[data:9917]{C38}, \hyperref[data:9926]{C39}, \hyperref[data:9928]{C40}, \hyperref[data:9976]{C42}, \hyperref[data:21812]{C65}, \hyperref[data:21914]{C67}, \hyperref[data:21936]{C68}, \hyperref[data:21954]{C69}, \hyperref[data:21964]{C70}, \hyperref[data:21974]{C71}, \hyperref[data:22055]{C73})}
  \item[(4)] \phantomsection\label{clause:11.04}\phantomsection\label{data:32217}For each permitted family of unitary inputs there exist local parameters and a collection of them on the given Weil-form group.
        Each continuous unitary rank-$m$ representation gives one constituent system independent of all local parameter choices, a unitary rank-$m$ multiset $Y$ realizing it at finite and infinite places, a conductor and root number, gamma shifts and a completion with critical-line zeros.
        Its finite inverse factors are the Artin Euler polynomials, the local epsilon factors are trivial cofinitely and their product times the infinite epsilon gives the conductor formula.
        The cofinite finite parameters characterize $Y$ among unitary sums, and the full lift relation characterizes $Y$ by equality.
        For representations on the other $L$-group, composing with the specified Galois map preserves continuity and the two resulting lift relations are equivalent. \textup{(\hyperref[data:344]{C1}, \hyperref[data:1516]{C7}, \hyperref[data:3961]{C11}, \hyperref[data:6026]{C15}, \hyperref[data:6028]{C16}, \hyperref[data:6030]{C17}, \hyperref[data:9838]{C36}, \hyperref[data:9917]{C38}, \hyperref[data:9926]{C39}, \hyperref[data:9928]{C40}, \hyperref[data:21812]{C65}, \hyperref[data:21914]{C67}, \hyperref[data:21936]{C68}, \hyperref[data:21964]{C70}, \hyperref[data:21978]{C72}, \hyperref[data:22055]{C73})}
  \item[(5)] \phantomsection\label{clause:11.05}Apply the full condition in \hyperref[clause:09.10]{clause (10)} of \S\ref{stmt:09} with the present inputs.
  \item[(6)] \phantomsection\label{clause:11.06}\phantomsection\label{data:33602}For each permitted global parameter $\phi$, continuous unitary $r$ of rank $m$ and compatible local constituents, there is one real multiset $T$.
        At $\tau$ it counts the multiplicity of the norm character of exponent $-i\tau$ in $r\circ \phi$, with the count at zero expressly the multiplicity of the trivial character.
        If $m>1$ and the indicated representation is irreducible, $T$ is empty.
        A continuation exists.
        Every continuation has poles of order $T(\tau)$ at $i\tau$ and $1+i\tau$, poles only on the two boundary lines and zeros only on $\operatorname{Re} (s)=1/2$.
        Positive rank gives infinitely many distinct zeros.
        \textup{(\hyperref[data:1008]{C4}, \hyperref[data:1010]{C5}, \hyperref[data:1129]{C6}, \hyperref[data:1516]{C7}, \hyperref[data:3961]{C11}, \hyperref[data:6028]{C16}, \hyperref[data:9838]{C36}, \hyperref[data:9976]{C42}, \hyperref[data:21914]{C67}, \hyperref[data:21936]{C68}, \hyperref[data:21954]{C69}, \hyperref[data:21964]{C70}, \hyperref[data:21974]{C71}, \hyperref[data:21978]{C72})}

        \phantomsection\label{test:33602}\emph{The lifted prime-sum main term.} Fix the datum, field model, unitary inputs, global parameter $\phi$, rank-$m$ unitary representation $r$ continuous on the dual-group and Galois coordinates, and local parameters $l$ and factors listing its constituents.
        The one multiset $T\subset\mathbb R$ is selected before all Frobenius choices.
        For any family $\Phi_v$ of degree $-1$ at every $v$, let $a_v=\operatorname{tr}r(l_v(\Phi_v,1))$.
        Then, for real $X\to\infty$,

        \begin{gather*}
          \sum_{q_v\le X}a_v\log q_v=\sum_{u\in T}\frac{Xe^{iu\log X}}{1+iu}+O(\sqrt X(\log X)^2), \\
          \lim_{X\to\infty}\frac1{\log X}\sum_{q_v\le X}\frac{a_v\log q_v}{q_v}=T(0).
        \end{gather*}

        The sum counts repetitions.
        For each real $u$ and each character $\nu$ realizing the norm of exponent $-iu$, $T(u)$ is the multiplicity of $\nu$ in $r\circ\phi$; $T(0)$ is the multiplicity of the trivial character.
        Rank $m>1$ and irreducibility of the composite force $T=\varnothing$.
  \item[(7)] \phantomsection\label{clause:11.07}\phantomsection\label{data:33613}For the prescribed parameter data, exponent vector $x$, holomorphic representation $r$ of rank $m$, complex lift $Y$ and real $y$, take the common eigenspace $V$ on which all central elements at $z$ act by $\exp(zy)$.
        Its complex dimension equals the rank of the exponent-$y$ part of $Y$.
        For every real $\tau$ and norm character $\nu$ of exponent $-i\tau$, the multiplicity of the norm power at $y-i\tau$ in $Y$ equals the dimension of the intersection of $V$ with the common $\nu$-eigenspace of the compact parameter image. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6028]{C16}, \hyperref[data:21810]{C64})}
  \item[(8)] \phantomsection\label{clause:11.08}In (8)--(13) fix any number subfield $k$ of $\overline{\bbQ}$.
        The twist assertion (8) holds already over $k$. \phantomsection\label{data:25430}For each cusp form $\pi$, normalization of its singleton implies unitarity.
        If $\pi$ is unitary there is a unique real $t$ for which twisting by the norm power of exponent $it$ makes the singleton normalized.
        For each $t$ the Satake systems of the twist and the twisted parameters agree at cofinitely many places.
        If the system has the stated finite-determinant property or its Satake entries are algebraic over $\bbQ$ at cofinitely many places, the original unitary form is normalized. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6018]{C12}, \hyperref[data:6022]{C14}, \hyperref[data:6040]{C20}, \hyperref[data:21805]{C63})}
  \item[(9)] \phantomsection\label{clause:11.09}For every global datum $D$ satisfying \hyperref[data:9890]{the Langlands conditions}, require (9)--(13) for that same $(D,k)$. \phantomsection\label{data:25541}For this field the specified closure isomorphism exists and the sum and algebraic-parameter clauses hold.
        Every geometric $\ell$-adic representation in rank $n$ obeys the Sato--Tate law and has a matching $L$-algebraic multiset $A$ whose Satake system has a unitary part $B$ with Langlands-group parameter $\rho$.
        Conversely each $\rho$ admits one common field $L$ and quotient $q$.
        For every geometric match to such $A$, every compatible $B$, closure and coefficient identification and every maximal compact $K$ of the algebraic group attached to the Galois representation, there is a map $K\to \operatorname{Gal} (L/k)$ and an aligned agreement between the two descriptions. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6026]{C15}, \hyperref[data:6040]{C20}, \hyperref[data:9793]{C34}, \hyperref[data:9804]{C35}, \hyperref[data:19484]{C44}, \hyperref[data:19497]{C47}, \hyperref[data:19499]{C48}, \hyperref[data:23055]{C78}, \hyperref[data:23065]{C79}, \hyperref[data:25439]{C92})}
  \item[(10)] \phantomsection\label{clause:11.10}\phantomsection\label{data:25457}For an untwisted parameter of a singleton cuspidal input, its image satisfies the stated classification from Satake data.
        For a finite jointly untwisted family each singleton factor satisfies the specified projection condition.
        In rank two a nonscalar infinitesimal character gives a full image in the indicated sense for a nondihedral form and a monomial image for a dihedral form.
        In the scalar case the quotient by the centre satisfies the indicated Klein-group classification.
        For any jointly untwisted family of nondihedral rank-two forms with nonscalar infinitesimal character, no two related by a character twist, the joint image contains every tuple of determinant-one unitary matrices. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6018]{C12}, \hyperref[data:6026]{C15}, \hyperref[data:6040]{C20}, \hyperref[data:9804]{C35}, \hyperref[data:21914]{C67}, \hyperref[data:23055]{C78}, \hyperref[data:23065]{C79}, \hyperref[data:25411]{C91})}
  \item[(11)] \phantomsection\label{clause:11.11}\phantomsection\label{data:25471}For each dimension-$d$ variety over $k$ within the prescribed projectively embedded class, choose one Weil system of ranks $b$ and integral polynomials $P$ for all degrees. A $k$-isomorphism between the algebraic-closure models exists.
        In each degree $i$ a normalized isobaric multiset $B$ of rank $b(i)$ realizes the unitary part of the complex roots of $P_{i}$.
        For every Langlands-group parameter of $B$, every prime $\ell$, every chosen closure and coefficient isomorphisms, and every representation realizing that degree of cohomology, the parameter governs the transported representation. $B$ is chosen before these comparison data. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6028]{C16}, \hyperref[data:9793]{C34}, \hyperref[data:9804]{C35}, \hyperref[data:23055]{C78}, \hyperref[data:23065]{C79}, \hyperref[data:25439]{C92}, \hyperref[data:9620]{D7}, \hyperref[data:9685]{D8})}
  \item[(12)] \phantomsection\label{clause:11.12}\phantomsection\label{data:25577}The following tests concern the image of a parameter for an isobaric multiset.
        \textup{(\hyperref[data:1008]{C4}, \hyperref[data:9804]{C35}, \hyperref[data:23055]{C78}, \hyperref[data:23065]{C79}, \hyperref[data:25411]{C91}, \hyperref[data:25573]{C93})}
        \par\smallskip\noindent\phantomsection\label{law:25577}\emph{Rigidity alternatives.} Fix a number-field model $k$, a Langlands datum $D$ satisfying its laws, a multiset $B$ of cuspidal constituents, and a parameter $\rho$ of rank $n$ for $B$.
        Its image group $H$ is the topological closure of the image of the continuous homomorphism into $U(n)$.
        The image is rigid if every member of $B$ has squarefree rank, if $B$ is a singleton and $n<2p^3$ for every prime $p$ with $p^2\mid n$, or if $H^\circ$ is abelian.
        The strict inequality is required for each such prime separately.

        \par\smallskip\noindent\phantomsection\label{law:25573}\emph{What rigidity asserts.} For a closed subgroup $H\subseteq U(n)$ let $D_0=\overline{[H^\circ,H^\circ]}$.
        Let $M$ run through maximal members of the collection of closed subgroups $M<D_0$ with $[D_0,M]\subseteq M$.
        The specified central isogeny kernel is $Z(H^\circ)\cap D_0\cap\bigcap_M\overline{[D_0,M]}$.
        Rigidity says either this kernel is trivial or the standard action has positive rank and scalar commutant and, in addition, is primitive or satisfies the divisibility bound.
        The bound is $n<2p^3$ for every prime $p$ with $p^2\mid n$.
        Here primitive means that every finite independent family of subspaces spanning $\mathbb C^n$ and permuted by $H$ contains $\mathbb C^n$ itself.
  \item[(13)] \phantomsection\label{clause:11.13}\phantomsection\label{data:25580}For the given component field and quotient map, each maximal compact subgroup of the specified matrix locus has an invertible complex conjugator $b\in\mathrm{GL}_n(\mathbb C)$ over the full component group under the compatibility and rigidity hypotheses below.
        \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6040]{C20}, \hyperref[data:9804]{C35}, \hyperref[data:19484]{C44}, \hyperref[data:19499]{C48}, \hyperref[data:23055]{C78}, \hyperref[data:23065]{C79}, \hyperref[data:25411]{C91}, \hyperref[data:25439]{C92}, \hyperref[data:25573]{C93})}
        \par\smallskip\noindent\phantomsection\label{law:25526}\emph{Component fields.} Write $H=\overline{\rho(\operatorname{Grp}(D,k))}$.
        A field identification $(L,q)$ consists of a finite Galois intermediate extension $k\subseteq L\subseteq\overline{\mathbb Q}$ and a surjection $q:H\to\operatorname{Gal}(L/k)$ with kernel $H^\circ$.
        For each $z$ in the parameter group, $q(\rho z)$ acts on $L$ by the restriction of $D.\mathrm{gal}(z)$.
        For $y\in H$ one has $q(y)=1$ precisely when $y$ belongs to the closed subgroup generated by the matrices $\mathrm{mat}(\rho)(x^{-1}D.\iota(t)x)$ that lie in $U(n)$, for $x\in D.Z$ and $t\in\mathbb C^\times$.
        Here $\mathrm{mat}(\rho)$ is extended by zero outside the subgroup defining $\rho$.

        \par\smallskip\noindent\phantomsection\label{law:25580}\emph{A single conjugation over every component.} For every rank, parameter $\rho$, component field $(L,q)$ and rigid $H$ as above, take any prime $\ell$, isomorphism $\iota:\overline{\mathbb Q}_\ell\simeq\mathbb C$, geometric $R:G_k\to\mathrm{GL}_n(\overline{\mathbb Q}_\ell)$, and isobaric multisets $A,B$ with $R$ matching $A$, $B$ a unitary part of its Satake system and $\rho$ a parameter for $B$.
        Here geometric includes continuity, finite ramification and the stated de Rham condition.
        At cofinitely many $v$ all constituents of $A$ have realized spherical data and, for every prime above $v$ and arithmetic Frobenius lift $g$, the roots of $\iota\operatorname{charpoly}(R(g^{-1}))$ give the multiset of $A$ at $v$.
        The unitary $B$ has the roots $\alpha/|\alpha|$ cofinitely.

        For every $k$-isomorphism $c:\overline{\mathbb Q}\simeq\overline k$ and every maximal compact subgroup $K$ of the matrix locus defined below, there exist a group homomorphism $p:K\to\operatorname{Gal}(L/k)$, a bijection $e$ of the conjugacy classes of $K$ with those of $H$, and one matrix $b\in\mathrm{GL}_n(\mathbb C)$ identifying the entire groups.
        Precisely, $bKb^{-1}=H$ on the underlying matrices, $q(bxb^{-1})=p(x)$ and $e([x])=[bxb^{-1}]$ for every $x\in K$.
        These same $p,e$ satisfy the polynomial, character, measure and Frobenius conditions below.
        In the version with cyclic-subgroup alignment, one $b_0$ works over the identity of the component quotient, and each $s$ has a possibly different $b_s$ over $\langle s\rangle$, agreeing with conjugation by $b_0$ elementwise on $\ker p$.

        \par\smallskip\noindent\phantomsection\label{law:25534}\emph{The polynomial, character and Frobenius conditions.} The matrix locus consists of all $x\in\mathrm{GL}_n(\mathbb C)$ for which every polynomial $P$ in the matrix coordinates and one scalar coordinate vanishing on $(\iota R(g),\iota\chi_\ell(g))$ for all $g\in G_k$ vanishes also on $(x,1)$.
        For $s\in\operatorname{Gal}(L/k)$ use the same vanishing test with $g$ restricted to $g(ca)=c(sa)$ for every $a\in L$.
        Then $p(x)=s$ exactly when $x$ passes this restricted test.
        The map $p$ is onto with kernel $K^\circ$.
        For every complex class function $f$ on $H$, $f\circ e$ is continuous exactly when $f$ is, and is the trace of a continuous finite-dimensional unitary representation exactly when $f$ is.
        For every continuous such $f$ and every Borel Haar probability on each group, $\int_K f(e([x]))\,dx=\int_H f([y])\,dy$.

        At cofinitely many finite $v$, take any geometric Frobenius lift $\phi$ for $G_k$, any $x\in K$ representing it, and any Langlands Frobenius $z$ of degree $-1$ over $v$.
        Then $e([x])=[\rho(z)]$.
        Representation here means that some element of the full matrix locus conjugates $x$ to the matrix acting by $\alpha/|\alpha|$ on each generalized $\alpha$-eigenspace of $\iota R(\phi)$.
        Geometric Frobenius means that $\phi^{-1}$ induces the residue $q_v$-power map at some maximal prime above $v$.
  \item[(14)] \phantomsection\label{clause:11.14}Fix any valid triple $(a,\varepsilon,\mathrm{rec})$ as in \S\ref{ssec:local} and any number field~$F$.
        This premise governs all of (14)--(16). \phantomsection\label{data:24297}For any prime $\ell$, rank $r$, embedding of coefficients in $\bbC$ and geometric representation, the specified Sato--Tate law holds.
        If the representation realizes degree-$i$ cohomology of one of the stipulated varieties, it has weight $i$ and satisfies that law.
        Separately, for every algebraic isobaric family $\psi$ there are a closed subgroup $K$ of $\operatorname{U} (r)$, an equidistributed sequence $x_{v}$ in $K$ indexed by the finite places, and a system of Frobenius eigenvalue multisets $b$ for $\psi$, such that cofinitely often the roots of the characteristic polynomial of $x_{v}$ are the entries $\alpha/|\alpha|$ for $\alpha$ in $b_{v}$. \textup{(\hyperref[data:8242]{C23}, \hyperref[data:8796]{C29}, \hyperref[data:23577]{C81}, \hyperref[data:23677]{C82}, \hyperref[data:23711]{C83}, \hyperref[data:9620]{D7}, \hyperref[data:9685]{D8})}
  \item[(15)] \phantomsection\label{clause:11.15}\phantomsection\label{data:33271}Keep the field and triple fixed in (14). The following group, parameter and equidistribution conditions must all hold.
        \textup{(\hyperref[data:1008]{C4}, \hyperref[data:8117]{C21}, \hyperref[data:8242]{C23}, \hyperref[data:9804]{C35}, \hyperref[data:9890]{C37})}
        \par\smallskip\noindent\phantomsection\label{law:33271}\emph{Order of choices.} For every valid matrix triple $(a,\varepsilon,r)$ and every number field $F$, at least one Langlands datum exists.
        The assertion also requires a small-field model $k\simeq F$, a compatible Galois chart for \emph{each} such isomorphism, and a field isomorphism $\overline{\mathbb Q}_\ell\simeq\mathbb C$ for each prime $\ell$.
        A chart on $\sigma:k\simeq F$ comes from an isomorphism $J:\overline{\mathbb Q}\simeq\overline F$ extending $\sigma$ and transports Galois actions by $Jg=\theta(g)J$.
        The twist laws hold over $F$.
        The ensuing six assertions range over every Langlands datum $D$ satisfying its laws and every model $\sigma:k\simeq F$.
        They concern the subgroup of $D.Z$ on which $D.\mathrm{gal}$ fixes $k$, and homomorphisms from this group to $U(n)$ that are continuous.

        \par\smallskip\noindent\phantomsection\label{law:33160}\emph{Normalization and twists.} A rank-$n$ matrix parameter family $\psi$ is normalized if it is a sum of constituent actions $\pi_i$ and for every constituent $i$ and every $t\in\mathbb R$ the embedded archimedean scalar $e^t I$ fixes every $\phi\in\pi_i.V$ by right translation.
        Every normalized family is isobaric with central exponents zero.
        Every isobaric family with unrestricted exponents admits a family of Frobenius eigenvalue multisets.
        For each cuspidal $\psi$ with such eigenvalues $a_v$ and every real $t$ there exists a cuspidal family with eigenvalues $q_v^{-it}a_v$.
        There is a unique $t$ for which a normalized family with those eigenvalues exists.
        If $(\prod a_v)^m=1$ cofinitely for one $m>0$, or if every entry of $a_v$ is algebraic over $\mathbb Q$ cofinitely, then $\psi$ itself is normalized.
        The unitary part of a system $a$ means a zero-exponent isobaric family with Frobenius eigenvalues $\{\alpha/|\alpha|:\alpha\in a_v\}$ counted with multiplicity.

        \par\smallskip\noindent\phantomsection\label{law:33171}\emph{Existence, uniqueness and change of model.} Precisely the isobaric families with central exponents zero have a parameter.
        Every continuous rank-$n$ unitary parameter $\rho$ represents a family.
        Given a matched pair $(\psi,\rho)$, the other families having $\rho$ as parameter are exactly those isomorphic to $\psi$.
        The other parameters of $\psi$ are exactly the conjugates of $\rho$ by a single unitary matrix.
        Cuspidality of $\psi$ is equivalent to irreducibility of this matrix action (positive rank, no proper nonzero common invariant subspace).
        Equivalently, $\rho$ represents $\psi$ precisely when $\psi$ is zero-exponent isobaric and admits Frobenius eigenvalues $a_v$ satisfying the following formula cofinitely.
        For every natural $m$, all local Weil data $(p,x,g)$ at $v$ of degree $-m$, and all $u\in\mathrm{SU}(2)$,

        \begin{gather*}
          \operatorname{tr}\bigl(\mathrm{mat}(\rho)(D.\mathrm{loc}(p,x,g,u))\bigr)=\sum_{\alpha\in a_v}\alpha^m.
        \end{gather*}
        Here $D.\mathrm{loc}(p,x,g,u)=x^{-1}\{D.w_p((D.\mathrm{gal}\,x)g(D.\mathrm{gal}\,x)^{-1})D.s_p(u)\}x$ and the embedding $F\to\overline{\mathbb Q}$ is inclusion composed with $\sigma^{-1}$.

        For each second model $\sigma':k'\simeq F$ there is an $x\in D.Z$ carrying the first embedding to the second under $D.\mathrm{gal}$.
        For \emph{every} such $x$, if $\rho$ represents $\psi$ in the first model, $\rho'$ does so in the second precisely when $\mathrm{mat}(\rho')$ is isomorphic to $z\mapsto\mathrm{mat}(\rho)(x^{-1}zx)$.
        For any indexed collection, with no finiteness restriction in this model comparison, if both sets of parameters realize the same families one coordinatewise conjugation identifies their closed joint images.

        \par\smallskip\noindent\phantomsection\label{law:33234}\emph{Local eigenvalues and all finite joint families.} At each $v$ at least one Langlands Frobenius $z_v$ exists.
        It is a localized element of the form above with Weil degree $-1$.
        For every family $\psi$ with parameter $\rho$ and every system $a$ of its Frobenius eigenvalues, cofinitely in $v$ each such $z_v$ gives $\operatorname{roots}\operatorname{charpoly}(\rho(z_v))=a_v$.
        Moreover at every individual $v$, whenever $\psi$ is a sum of finitely many $\pi_i$ all having realized Satake data $a_{i,v}$ there, the roots are $\sum_i a_{i,v}$ for each such $z_v$.

        The Chebotarev assertions below apply to every single $\rho$ and every family $(\rho_i)_{i\in J}$ indexed by a finite set, with arbitrary ranks $n_i$.
        Put $H=\overline{\{(\rho_i(z))_i:z\in\operatorname{Grp}(D,k)\}}$.
        Its projection to coordinate $i$ is exactly $\overline{\rho_i(\operatorname{Grp}(D,k))}$.
        If each $\rho_i$ represents a normalized $\psi_i$ then the joint parameter is untwisted.
        A single parameter of a normalized input is likewise untwisted.

        \par\smallskip\noindent\phantomsection\label{law:33189}\emph{Chebotarev for every choice of Frobenius.} For every choice of $z_v$ as above, let $g_v$ be its image in the closed single or joint image $H$.
        Then $H$ is compact and for every Borel Haar probability $\mu$ and continuous complex class function $f$ one has

        \begin{gather*}
          \lim_{X\to\infty}\frac1{\log X}\sum_{q_v\le X}\frac{\log q_v}{q_v}\,f(g_v)=\int_H f\,d\mu.
        \end{gather*}
        For every continuous $u:H\to U(d)$, there exist a parameter family $\beta$ for the composite $z\mapsto u(g(z))$ (where $g$ is the homomorphism into $H$) and a finite real multiset $T$ such that

        \begin{gather*}
          \sum_{q_v\le X}\operatorname{tr}(u(g_v))\log q_v
          =\sum_{t\in T}\frac{Xe^{it\log X}}{1+it}
          +O(\sqrt X(\log X)^2), \\
          \operatorname{mult}_T(0)=\dim(\mathbb C^d)^H.
        \end{gather*}

        When $d>0$, the same $\beta,T$ obey the completed functional-equation and root-number conditions.
        Every entire realization of the Euler product completed and cleared of the indicated poles has order at most one and all its zeros on $\operatorname{Re}s=1/2$.

        The ordinary prime averages of continuous class functions, omitting the logarithmic weights and dividing by the number of $v$ with $q_v\le X$, converge to Haar integrals exactly when the parameter is untwisted.
        Untwistedness is also equivalent to the conjunction of two requirements.
        For every Borel Haar probability the ordinary prime averages have these limits and for every continuous $h:H\to\mathrm{GL}_d(\mathbb C)$ the log-weighted trace sum has main term $X\dim(\mathbb C^d)^H$ and the same error term.
        The first natural-average test uses existence of a Borel Haar probability, the second quantifies over all of them.
        Untwistedness means that for every continuous character $\xi:H\to U(1)$, every real $t$ and every family $\eta$ with parameter $\xi\circ g$ and Frobenius eigenvalues $\{q_v^{it}\}$, one has $t=0$.
        The logarithmic mean and the multiset-$T$ prime sum hold without this hypothesis.

        \par\smallskip\noindent\phantomsection\label{law:33242}\emph{Single and joint group conditions.} Suppose $\psi$ is cuspidal, has Frobenius eigenvalues $a$ and has an untwisted parameter $\rho$.
        Its image satisfies the image classification below.
        For a finite family with $\rho_i$ representing $\psi_i$ and eigenvalues $a_i$, joint untwistedness and cuspidality of the selected $\psi_i$ suffice for the entire projection statement below.
        For rank two, nonscalar infinitesimal character means that at one embedding two occurring weights $(l,u),(l',u')$ have $u+l/2\ne u'+l'/2$.
        Dihedral means $\psi$ is its own tensor twist by a cuspidal rank-one family $\eta$ for which the constant singleton $\{1\}$ is \emph{not} a family of Frobenius eigenvalues.
        For a cuspidal rank-two input with untwisted parameter and nonscalar infinitesimal character, the nondihedral case gives $\mathrm{SU}(2)\subseteq H$, and the dihedral case gives a unitary basis in which every member is monomial and the determinant-one diagonal torus belongs to $H$.
        In the remaining, scalar-infinitesimal-character case $H/Z(H)$ is dihedral $D_r$ for some $r\ge2$, or $A_4,S_4,A_5$.

        For a finite family of rank-two cuspidal inputs as above, assume every infinitesimal character is nonscalar, each input is nondihedral, the joint parameter is untwisted, and for every $i\ne j$ there exists no cuspidal rank-one $\eta$ for which $\psi_j\otimes\eta$ represents $\psi_i$ in the tensor-family relation.
        Then $\prod_{i\in J}\mathrm{SU}(2)\subseteq H$ in the given coordinates, meaning every tuple with each determinant equal to one belongs to the joint image.

        \par\smallskip\noindent\phantomsection\label{law:20824}\emph{Image classification by roots.} For roots $a_v$ put $s_v=\sum_{\alpha\in a_v}\alpha$.
        A system is spread if the $|s_v|$ take infinitely many values, and lacunary if the set $s_v=0$ fails to have natural density zero.
        The distinct-ratio condition on a multiset $b$ is the implication $i\ne j,\ il=kj\Rightarrow (i,j)=(k,l)$ for entries $i,j,k,l\in b$ viewed as values.
        Every classified $H\subseteq U(d)$ acts irreducibly, and $H/Z(H)$ is finite exactly when the system fails to be spread.
        One has $\mathrm{SU}(d)\subseteq H$ exactly when the system is nonlacunary and infinitely many $a_v$ have the distinct-ratio condition.
        In a nonlacunary system it suffices that one member of $H$ have such an eigenvalue multiset.
        If $d$ is prime and the system is lacunary and spread, in one unitary basis $H$ is monomial and contains all determinant-one diagonals.
        When $d=3$ and the system is nonlacunary, either $\mathrm{SU}(3)\subseteq H$ or there is a symmetric unitary $B$ such that $H$ contains every determinant-one unitary $s$ with $s^TBs=B$ and every member of $H$ preserves $B$ up to scalar.

        In rank two nonlacunarity implies $\mathrm{SU}(2)\subseteq H$.
        For continuous $h:\mathbb R\to\mathbb C$, set $A_e(h)=e^{-1}\sum_{j=0}^{e-1}h(|1+e^{2\pi ij/e}|)$ for a positive integer $e$ and $A_0(h)=\int_0^1h(|1+e^{2\pi it}|)\,dt$.
        In the lacunary spread case the prime mean of $h(|s_v|)$ is $(2A_2(h)+A_0(h)-h(2))/2$.
        If the system fails to be spread, there are $(p,r)$ such that the mean is $(A_2(h)+A_p(h)+A_r(h)-h(2))/2$ for every such $h$.
        The pairs and central quotients are $(2,r),D_r$ for $r\ge2$, $,A_4$, $,S_4$, or $,A_5$.

        \par\smallskip\noindent\phantomsection\label{law:20835}\emph{Projection and bilinear forms.} Let $H_i$ be the projection of the joint group $H$ at $i$.
        It satisfies the preceding classification for $a_i$.
        For every integer tuple $k=(k_j)$ write $D_v=\prod_j(\prod a_{j,v})^{k_j}$ and $D(x)=\prod_j\det(x_j)^{k_j}$.
        If $\sum a_{i,v}=\overline{\sum a_{i,v}}D_v$ cofinitely, then for some unitary matrix $B$ and $\delta\in\{1,-1\}$ one has

        \begin{gather*}
          B^T=\delta B, \\
          x_i^TBx_i=D(x)B\quad (x\in H), \\
          \operatorname{mean}_v\frac{\sum_{z\in a_{i,v}}z^2}{D_v}=\delta.
        \end{gather*}

        If also $n_i\ge3$, $a_i$ is spread, and $\operatorname{mean}_v|\sum a_{i,v}|^4=3$, then $H_i$ contains every unitary isometry of $B$ having determinant one when $\delta=1$ (all unitary isometries when $\delta=-1$).
        There is a second sufficient condition for this same containment for each given $B,\delta$ with $B^T=\delta B$.
        Assume nonlacunarity of $a_i$ and that every $x_i$ acts by a similitude of $B$.
        If some $x\in H$ with multiplier $c$ has eigenvalue multiset $b$ with no repeated entries and for all $i'\ne j'$ and $i',j',k',l'\in b$ equality $i'l'=k'j'$ forces $(i',j')=(k',l')$ or $i'l'=c$, then the containment holds.

        \par\smallskip\noindent\phantomsection\label{law:33251}\emph{Algebraic inputs and governing parameters.} For every rank $n$, let $\psi$ be an isobaric family with unrestricted exponents such that every occurring archimedean weight $(l,u)$ satisfies $u+l/2\in\mathbb Z$.
        For any Frobenius multiset system $a$ of $\psi$, there exists a normalized $\beta$ such that every candidate $\beta'$ is a unitary part of $a$ precisely when $\beta'\simeq\beta$.
        For every $\ell$ and coefficient isomorphism $\iota$ there is a representation $R$ matching $\psi$ such that, for every $\rho$, $\rho$ is part of $R$ exactly when $\rho$ represents $\beta$.
        To be part of $R$ means that $R$ is geometric and some isobaric $\psi$, corresponding Frobenius eigenvalues $a$, and unitary part $\beta$ give a matching $R,\psi$ and a matched $\beta,\rho$.
        For every geometric $R$ there is at least one such $\rho$.
        Each such $\rho$ is untwisted and governs $R$.
        The Galois Sato--Tate law asserts existence of a maximal compact, conjugacy of any two by an element of the matrix locus, and for each maximal compact a naturally equidistributed choice of classes representing the geometric Frobenius at its unramified places away from $\ell$.
        For every maximal compact $K$ of its matrix locus the characteristic-polynomial ranges on $K$ and $H=\overline{\mathrm{im}(\rho)}$ coincide, as do the pushforwards of any Borel Haar probabilities by their characteristic-coefficient maps.

        \par\smallskip\noindent\phantomsection\label{law:33256}\emph{Cohomology in every degree.} For every smooth $F$-scheme of relative dimension $d$ with a closed immersion into projective space over $F$ compatible with its structure map, there are common ranks $b_i$ and integral polynomials $P_{i,v}$ forming a Weil system.
        In each degree $i$ there exists a normalized family $\beta$ of rank $b_i$ that is a unitary part of the system of complex roots of $P_{i,v}$.
        For every parameter $\rho$ of this $\beta$, every prime $\ell$, every coefficient isomorphism $\iota$ and every $R$ realizing cohomology in that degree, $\rho$ is part of $R$ and governs $R$ in the preceding sense.

        \par\smallskip\noindent\phantomsection\label{law:33260}\emph{Component fields across charts.} For every chart $\theta:G_{\overline{\mathbb Q}/k}\simeq G_F$ for $\sigma$ and every parameter $\rho$ there exist a finite Galois $L/F$ in $\overline F$ and a component quotient $q:H\to\operatorname{Gal}(L/F)$.
        It has kernel $H^\circ$, gives on $\rho(z)$ the restriction to $L$ of $\theta(D.\mathrm{gal}(z))$, with the fixing-subgroup identification understood, and has the closed-subgroup generation formula with the archimedean conjugates used in \hyperref[clause:11.13]{clause (13)}.
        For arbitrary choices of two charts for models of $F$, parameters representing the same family give equal component fields as subfields of $\overline F$.
        For every such field and chart, if $\rho$ is part of $R$, each maximal compact $K$ of the matrix locus for $R$ has some $p,e$ agreeing and aligned over cyclic subgroups as in \hyperref[clause:11.13]{clause (13)}.
        Here the restricted polynomial test uses $g|_L=s$ in $\overline F$.
        If $H$ is rigid, some $p,e,b$ give agreement and one conjugator over the whole group.
        Finally $H$ is rigid if the represented family is a sum with squarefree constituent ranks, or if it is cuspidal and $n<2p^3$ for every prime $p$ with $p^2\mid n$, or if its identity component is abelian.
  \item[(16)] \phantomsection\label{clause:11.16}\phantomsection\label{data:33372}For any two Langlands data and field-model charts over the same number field $F$, choose parameters of a common family.
        There is one component field $L$, maps to its Galois group, and a bijection of conjugacy classes identifying the laws and cofinitely many Frobenius classes.
        Untwistedness agrees.
        The identifications over cyclic subgroups can be made compatible on the kernel.
        If the first image is rigid, a single conjugation works on the whole group.
        For a finite family the analogous comparison holds jointly, with the stronger global conclusion guarded by triviality of the central isogeny kernel of the first joint image. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:8796]{C29}, \hyperref[data:9793]{C34}, \hyperref[data:9804]{C35}, \hyperref[data:9890]{C37}, \hyperref[data:23055]{C78}, \hyperref[data:24096]{C87}, \hyperref[data:25411]{C91}, \hyperref[data:25573]{C93})}
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{From automorphic families to Galois representations}\label{stmt:12}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.automorphic_to_galois} (source lines 37672--37675). See \zcref{ssec:rec}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:12.01}Fix any valid triple $(a,\varepsilon,\mathrm{rec})$ as in \S\ref{ssec:local} and any number field~$F$.
        Choose any prime $\ell$, rank $r$ and field isomorphism $\iota:\overline{\bbQ}_\ell\simeq\bbC$. \phantomsection\label{data:23721}Fix the field, rank, prime $\ell$, local correspondence and coefficient identification $\iota$.
        Algebraic isobaric families have matching geometric semisimple Galois representations, and every geometric semisimple representation has a matching isobaric family.
        Once one isobaric $\psi$ matches $\rho$, another isobaric family matches it precisely up to isomorphism to $\psi$.
        Two continuous semisimple representations matching the same isobaric family are related by simultaneous conjugacy, with the converse for every such conjugate.
        For matching geometric semisimple pairs, $\psi$ is algebraic and $\rho$ is irreducible exactly when $\psi$ comes from a cuspidal representation.
        For each field-model isomorphism, transports and closure identifications exist.
        Every allowed transport carrying $\psi$ to the multiset $A$ identifies geometricity, algebraicity and the matching predicates.
        For a geometric semisimple matching pair the stated compatibility holds along every closure identification. \textup{(\hyperref[data:1002]{C3}, \hyperref[data:1008]{C4}, \hyperref[data:8242]{C23}, \hyperref[data:8638]{C25}, \hyperref[data:8648]{C26}, \hyperref[data:8796]{C29}, \hyperref[data:8813]{C30}, \hyperref[data:9167]{C33}, \hyperref[data:19484]{C44}, \hyperref[data:19490]{C45}, \hyperref[data:19494]{C46}, \hyperref[data:19497]{C47}, \hyperref[data:19499]{C48}, \hyperref[data:23575]{C80}, \hyperref[data:23577]{C81}, \hyperref[data:23677]{C82}, \hyperref[data:23711]{C83}, \hyperref[data:23713]{C84})}
  \item[(2)] \phantomsection\label{clause:12.02}\phantomsection\label{data:22475}The chosen reciprocity correspondence satisfies its axioms.
        For every number-field model, closure, prime $\ell$ and coefficient identification, finite and infinite local components are realized.
        Every $L$-algebraic multiset matches a geometric semisimple $\ell$-adic representation of its rank, and conversely every geometric semisimple representation matches an $L$-algebraic multiset.
        A matching representation determines its multiset uniquely, and continuous semisimple representations with a common match are isomorphic.
        In the geometric semisimple case irreducibility is equivalent to a singleton and there is an exact comparison with a weight assignment.
        Every associated Weil--Deligne pair at each finite $v$ is Frobenius semisimple. \textup{(\hyperref[data:1002]{C3}, \hyperref[data:1008]{C4}, \hyperref[data:1590]{C8}, \hyperref[data:1597]{C9})}
  \item[(3)] \phantomsection\label{clause:12.03}\phantomsection\label{data:22479}Fix a number field, a closure identification and two primes with possibly different coefficient isomorphisms to $\bbC$.
        Suppose two geometric semisimple rank-$r$ representations match the same isobaric multiset under those isomorphisms.
        At each finite place, for every associated Weil--Deligne representation on either side, their coefficient transports to $\bbC$ are isomorphic.
        The matching multiset is common, while the two primes may coincide. \textup{(\hyperref[data:1002]{C3}, \hyperref[data:1008]{C4}, \hyperref[data:6026]{C15}, \hyperref[data:19484]{C44}, \hyperref[data:19490]{C45}, \hyperref[data:19499]{C48})}
  \item[(4)] \phantomsection\label{clause:12.04}\phantomsection\label{data:32025}Over every number field the local Frobenii, embeddings, restrictions and de Rham parameter comparisons required by the local dictionary exist.
        For every admissible local correspondence, a geometric Galois representation and a matching isobaric family satisfy the local character, Hodge, inertia and sign comparisons.
        When two geometric semisimple representations match the same isobaric family through possibly different coefficient primes and isomorphisms, any Weil--Deligne pairs attached to them at the very same finite $v$ become isomorphic over $\bbC$. \textup{(\hyperref[data:8242]{C23})}

        \phantomsection\label{condition:31978}\emph{Restrictions and global de Rhamness.} For every continuous $\rho$ and each finite $v$ a restriction $R$ exists, is continuous, and any other restriction is its conjugate by one matrix on the whole local group.
        Away from $\ell$ each restriction admits a Grothendieck pair.
        Above $\ell$ it has a local Galois presentation.
        In every such presentation the local input is a representation and is de Rham exactly when $R$ admits a Fontaine pair, with agreement of the two definitions for every candidate pair.
        Globally $\rho$ satisfies the Fontaine--Mazur de Rham condition if and only if at each finite $v$ at least one attached Weil--Deligne pair exists.
        At any one $v$ every two attached pairs are isomorphic.
        For a restriction and an attached pair $(r,N)$, semistability is equivalent to $r(s)=1$ on every degree-zero element.
        The unramified-or-crystalline test is equivalent to semistability together with $N=0$.
  \item[(5)] \phantomsection\label{clause:12.05}\phantomsection\label{data:33809}For every admissible local correspondence and every number field, a geometric representation and a matching isobaric family satisfy the specified automorphy and rationality requirements.
        The field generated by traces of the family's finite Weil actions is a finite totally real or CM extension of $\bbQ$.
        Omitting any finite set of places leaves that field unchanged.
        A field-model multiset gives the same Hecke field, and fixing the trace field is equivalent to preserving the finite parameters and the matching after transport of coefficients.
        Every matched representation family has local models over some common number field, and unramified parameters have models over the trace field. \textup{(\hyperref[data:8242]{C23})}
  \item[(6)] \phantomsection\label{clause:12.06}For every eligible matching pair in \hyperref[data:8502]{the matching-pair test}, require both (6) and (7). \phantomsection\label{data:10101}At every $v$ away from $\ell$ and each maximal prime above $v$, the Iwahori-spherical predicate for the cusp form is equivalent to nilpotence of $R(g)-1$ for every inertia element $g$.
        If that predicate holds, there is a local exponent multiset $\alpha$ such that at every arithmetic Frobenius lift $g$ above the chosen prime, the full characteristic polynomial of $R(g^{-1})$ transported through $\sigma$ has roots $\alpha$. \textup{(\hyperref[data:682]{C2}, \hyperref[data:1002]{C3}, \hyperref[data:1008]{C4})}

        \phantomsection\label{condition:10101}\emph{Order of local choices.} At $v\nmid\ell$ the exponent multiset is chosen for each prime upstairs when the Iwahori-fixed condition holds, and works for every arithmetic lift at that prime, via $R(g^{-1})$.
        At $v\mid\ell$ the fixed-vector equivalence is tested at every inducing embedding.
        Under the Iwahori-fixed condition at this $v$ a single multiset then works independently of those embeddings, of the Fontaine pair $V$, and of every degree-$-1$ element $\Phi$ tested in $V$.
  \item[(7)] \phantomsection\label{clause:12.07}\phantomsection\label{data:10107}For every $v$ above $\ell$ and every embedding over $v$, the Iwahori-spherical predicate for the form at $v$ is equivalent to semistability of its matching representation at that embedding.
        If it holds, there exists one local exponent multiset realized by the form such that for every associated Fontaine pair and every Weil element of degree $-1$, the roots of its transported full characteristic polynomial equal that multiset. \textup{(\hyperref[data:682]{C2}, \hyperref[data:1002]{C3}, \hyperref[data:1008]{C4}, \hyperref[data:1129]{C6}, \hyperref[data:1516]{C7}, \hyperref[data:2645]{D3}, \hyperref[data:3837]{D5})}
  \item[(8)] \phantomsection\label{clause:12.08}\phantomsection\label{data:8429}For every positive-rank $L$-algebraic cusp form $P$, each automorphism of $\bbC$ has a unique conjugate with the specified local data at every place.
        The Hecke field is finite over $\bbQ$, totally real or CM, and its pointwise stabilizer is the stabilizer of $P$.
        There is an integer $w$ giving second archimedean coordinate $-w/2$ at every embedding and absolute value $q_{v}^{w/2}$ for every conjugate of every realized finite Satake entry.
        Some common $m$ makes $q_{v}^{m}$ times the entries integral at cofinitely many places with realized parameters.
        Archimedean parameters coincide on embeddings agreeing on the specified totally real or CM part of the base. \textup{(\hyperref[data:682]{C2}, \hyperref[data:1008]{C4})}
  \item[(9)] \phantomsection\label{clause:12.09}\phantomsection\label{data:22261}The selected local correspondence satisfies its axioms.
        At each local point and every good positive-rank representation, twisting by ($1-n$)/$2$ shifts the parameter by the same amount, a Weil--Deligne realization exists, and transport by every complex automorphism preserves goodness and agrees with transport of its matrix parameter.
        A generic representation is defined over its rationality field.
        For each positive-rank cusp form its selected finite and infinite components and finite part are realized, and the global twist identifies $C$-algebraicity with $L$-algebraicity.
        For $C$-algebraic input its conjugates exist uniquely under cofinite local matching.
        Its finite part is defined over its rationality field, equal to the finite Hecke field of the twist.
        The local rationality fields generate it.
        One weight $w$ controls all archimedean shifts and the degree $-1$ weight-monodromy tests at every finite place. \textup{(\hyperref[data:1590]{C8}, \hyperref[data:1597]{C9})}
  \item[(10)] \phantomsection\label{clause:12.10}\phantomsection\label{data:33717}Besides the chosen reciprocity axioms, each nonempty isobaric multiset has the stipulated choices and $C$-algebraicity implies rationality of the sum.
        For every $\ell$ a coefficient isomorphism exists.
        Fixing any such isomorphism and $w$, $L$-algebraicity with common archimedean second coordinate $-w/2$ is equivalent to weight-$w$ Weil numbers together with a matching Galois representation.
        For singletons, one may quantify over $w$.
        For unitary multisets Artin type implies $L$-algebraicity and is equivalent to each of three cofinite trace conditions.
        The first requires integral traces in one number field with bounded conjugates.
        The others require membership in one finite set or in one countable closed subset of $\bbC$, respectively. \textup{(\hyperref[data:1590]{C8}, \hyperref[data:1597]{C9})}
  \item[(11)] \phantomsection\label{clause:12.11}\phantomsection\label{data:35141}Every good local representation in every rank at every finite place, and every good finite-adelic representation with no places removed, satisfies the specified uniqueness-of-models predicate.
        For each $F$ and each $\ell$, a multiset $A$ is $L$-algebraic exactly when there is a finite intermediate number field $E$ and natural $m$,$b$ with the following properties.
        At cofinitely many $v$ the Satake trace is in $E$, $q_{v}^{m}$ times it is integral, and each complex conjugate is bounded by $q_{v}^{b}$.
        For every embedding $j:E\to \overline{\bbQ}_{\ell}$ some coefficient isomorphism extending its inverse gives $A$ a matching Galois representation.
        For every intermediate field $E$ of $\bbC/\bbQ$ and every pair of complex bases $b,b^{\prime}$ in which all action matrices have entries in $E$, there exists one scalar $c\ne0$ such that for every vector $y$, its $b^{\prime}$-coordinates lie in $E$ exactly when the $b$-coordinates of $cy$ lie in $E$. This scalar is common to all vectors for the chosen field and pair of bases.

        \phantomsection\label{test:35127}\emph{Homothety of rational coordinate spaces.} For every number-field model $F$, rank $n$, every good smooth representation of $\mathrm{GL}_n(F_v)$ at every $v$, and every good representation of the full finite adelic group away from $\varnothing$, take any intermediate field $\mathbb Q\subseteq E\subseteq\mathbb C$.
        Let $b,b'$ be any two complex bases, with arbitrary index types, in which every action matrix has all entries in $E$.
        Then there is one scalar $c\in\mathbb C^\times$ such that for every vector $y$, all $b'$-coordinates of $y$ lie in $E$ exactly when all $b$-coordinates of $cy$ lie in $E$.

        \phantomsection\label{test:35135}\emph{Converse trace field.} Fix a number-field model $F$, prime $\ell$ and isobaric $A$; write $t_v$ for its Satake sum.
        Algebraicity in the L-normalization is equivalent to existence of one finite extension $E/\mathbb Q$ in $\mathbb C$ and $m,b\in\mathbb N$ such that cofinitely $t_v\in E$, $q_v^m t_v$ is integral, and $|\gamma(t_v)|\le q_v^b$ for every automorphism of $\mathbb C$.
        Every $j:E\hookrightarrow\overline{\mathbb Q}_\ell$ must admit a coefficient isomorphism $\sigma:\overline{\mathbb Q}_\ell\simeq\mathbb C$ with $\sigma j$ the inclusion and with $A$ admitting the associated Galois representation.
        In the model homothety statement the intermediate field $E$ has no finite-degree guard.
  \item[(12)] \phantomsection\label{clause:12.12}For every eligible pair in \hyperref[data:8502]{the matching-pair test}, require both (12) and (13). \phantomsection\label{data:8489}For every finite $v$ away from $\ell$ and every maximal prime of the fixed algebraic closure above $v$, the local component of $P$ is spherical exactly when $R$ is trivial on its inertia group.
        Under sphericity there is a Hecke parameter whose multiset is the multiset of characteristic roots of $R(g^{-1})$ transported through $\sigma$, for every lift $g$ of arithmetic Frobenius at that prime.
        The parameter is selected inside the quantifier over primes above $v$. \textup{(\hyperref[data:682]{C2}, \hyperref[data:1002]{C3}, \hyperref[data:1008]{C4})}

        \phantomsection\label{condition:8489}\emph{Order of local choices.} At $v\nmid\ell$ the Hecke multiset is chosen for each prime upstairs when the spherical condition holds, and works for every arithmetic lift at that prime, via $R(g^{-1})$.
        At $v\mid\ell$ the fixed-vector equivalence is tested at every inducing embedding.
        Under the spherical condition at this $v$ a single multiset then works independently of those embeddings, of the Fontaine pair $V$, and of every degree-$-1$ element $\Phi$ tested in $V$.
  \item[(13)] \phantomsection\label{clause:12.13}\phantomsection\label{data:8494}For every $v$ above $\ell$ and every embedding into the $\ell$-adic coefficient field detecting $v$ by norm less than one on its integral elements, sphericity of $P$ at $v$ is equivalent to crystallinity of $R$ at that embedding.
        If $P$ is spherical there is a Hecke parameter $\alpha$.
        For every Fontaine parameter $V$ of the matrix representation at $v$ and every Weil element $\Phi$ of degree $-1$, the roots of the full characteristic polynomial of $V(\Phi)$, transported by $\sigma$, form the multiset of $\alpha$. \textup{(\hyperref[data:682]{C2}, \hyperref[data:1002]{C3}, \hyperref[data:1008]{C4}, \hyperref[data:1129]{C6}, \hyperref[data:1516]{C7}, \hyperref[data:2645]{D3}, \hyperref[data:3837]{D5})}
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Arithmetic representations and de Rham periods}\label{stmt:13}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.arithmetic_representations_de_rham} (source lines 37677--37679). See \zcref{ssec:periods}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:13.01}\phantomsection\label{data:8549}Fix number fields $F$ and $E$, a prime $\ell$, an embedding of $E$ in $\overline{\bbQ}_{\ell}$, natural numbers $w$ and $r$, a continuous rank-$r$ representation $\rho$, a finite exceptional set $S$ and polynomials $P_{v}$ over $E$.
        Outside $S$, for every maximal prime over $v$ inertia acts trivially, and every arithmetic Frobenius lift $g$ has geometric inverse with characteristic polynomial $P_{v}$ under the chosen embedding.
        Every coefficient of $P_{v}$ is integral over $\bbZ$, and all its roots under every complex embedding have absolute value $q_{v}^{w/2}$.
        If every $\rho$-invariant subspace has a $\rho$-invariant complement, then $\rho$ satisfies the source's de Rham predicate. \textup{(\hyperref[data:2775]{D4})}
  \item[(2)] \phantomsection\label{clause:13.02}\phantomsection\label{data:25646}For a continuous semisimple representation $\rho$ over a number field with fixed closure and coefficient identifications, six conditions are equivalent.
        The six conditions are as follows. (i) The representation is geometric. (ii) It matches an $L$-algebraic multiset. (iii) It matches exactly after transport with some multiset and constituent weights. (iv) It belongs to a compatible system with a member for every coefficient prime and identification. (v) Its full geometric Frobenius polynomial agrees cofinitely at all primes and lifts above the selected $v$ with that of a geometric representation at some coefficient prime. (vi) There are finitely many continuous irreducibles, each admitting an arithmetic twist, whose characteristic polynomials multiply to that of $\rho$ at every $g$.
        For every integer $w$, geometricity together with the weight-$w$ test at the fixed embedding is equivalent to existence of an arithmetic twist of the indicated weight. \textup{(\hyperref[data:1002]{C3}, \hyperref[data:1008]{C4}, \hyperref[data:19484]{C44}, \hyperref[data:19490]{C45}, \hyperref[data:19494]{C46}, \hyperref[data:19497]{C47}, \hyperref[data:19499]{C48}, \hyperref[data:19504]{D10}, \hyperref[data:22315]{D11})}

        \phantomsection\label{condition:22505}\phantomsection\label{test:22527}\emph{Compatibility at all components.} A rank-$r$ system over $F$ uses a single totally real or CM coefficient number field $E\subset\mathbb C$, finite $S$, polynomials $P_v$, rank-$r$ Frobenius-semisimple complex Weil--Deligne data $W_v$, integer weight multisets $H_\tau$ and complex real-place traces $t_v$.
        Off $S$, $P_v\in E[X]$ and for every degree $-1$ Weil element $\Phi$, $\chi_{W_v(\Phi)}=P_v$.
        At every $v$, $v\notin S$ iff $W_v$ is unramified.
        Fixing a closure chart and $\sigma:\overline{\mathbb Q}_\ell\simeq\mathbb C$, a member $\rho$ must be geometric and semisimple.
        Cofinitely at each place, for every maximal prime above it and every arithmetic lift $g$, $\sigma(\chi_{\rho(g^{-1})})=P_v$.
        At every $v\nmid\ell$ and each maximal prime above it, $v\notin S$ iff inertia is trivial, and outside $S$ the same polynomial equality applies to every arithmetic lift.
        At every $v\mid\ell$ and every embedding inducing $v$, $v\notin S$ iff $\rho$ is crystalline.
        At every finite place a Weil--Deligne realization exists and every realization transported by $\sigma$ is isomorphic to $W_v$.
        At every coefficient embedding $e$, the weight test for $h$ holds iff $h=H_{\sigma e|_F}$.
        For every real place and complex embedding giving it, the transported trace of each associated complex conjugation equals $t_v$.

        In 13.02 one system contains the input and admits a member for every prime and every coefficient identification.
        In 13.03 the same assertion is required after every suitable field presentation, Galois transport and algebraic-closure chart, using the one chosen system for all primes and coefficients for that presentation.
  \item[(3)] \phantomsection\label{clause:13.03}Fix any valid triple $(a,\varepsilon,\mathrm{rec})$ as in \S\ref{ssec:local} and any number field~$F$. \phantomsection\label{data:31282}For a continuous semisimple $\ell$-adic representation the eight conditions compare two field models.
        The following conditions are equivalent. (i) The input is geometric. (ii) It matches an algebraic isobaric family. (iii) It matches exactly for some small-field chart and weighted multiset. (iv) One family is compatible with some multiset in every chart. (v) After every transport it belongs to a \hyperref[test:22527]{system with members at every coefficient prime and identification}. (vi) Its full geometric Frobenius polynomials agree cofinitely with those of some geometric representation. (vii) There are finitely many continuous irreducibles, each admitting an arithmetic twist, such that at every group element the characteristic polynomial of the input is the product of theirs. (viii) The original continuous representation satisfies the separate arithmetic predicate.
        On the cofinite set the polynomial equality holds for every prime upstairs and every lift.
        For each $w$ the geometric weight-$w$ condition at $\iota$ is equivalent to an arithmetic twist witness. \textup{(\hyperref[data:1002]{C3}, \hyperref[data:1008]{C4}, \hyperref[data:8242]{C23}, \hyperref[data:8796]{C29}, \hyperref[data:19490]{C45}, \hyperref[data:19494]{C46}, \hyperref[data:23575]{C80}, \hyperref[data:23577]{C81}, \hyperref[data:23677]{C82}, \hyperref[data:23711]{C83}, \hyperref[data:23713]{C84}, \hyperref[data:24096]{C87}, \hyperref[data:19504]{D10}, \hyperref[data:31161]{D18}, \hyperref[data:31247]{D19})}
  \item[(4)] \phantomsection\label{clause:13.04}For every number subfield $k$ of $\overline{\bbQ}$, apply the full condition in \hyperref[clause:06.06]{clause (6)} of \S\ref{stmt:06} with the present inputs.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Weight--monodromy}\label{stmt:14}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.weight_monodromy_theorem} (source lines 37681--37682). See \zcref{ssec:wm}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:14.01}\phantomsection\label{data:26110}For every finite extension of $\bbQ_{p}$ in the indicated algebraic closure and every smooth proper scheme of relative dimension $d$, each degree $i$ admits an $\ell$-adic realization for every $\ell \ne p$ and every such realization is locally pure of weight $i$.
        For $\ell =p$ a cohomology realization with an extending local action exists, and every such extension is pure at $p$ and semistable on some subgroup of the fixing group.
        Over each number field in the fixed model, every smooth proper input has a cohomology representation in each degree and at each $\ell$.
        All realizations satisfy purity away from and above $\ell$, de Rhamness along every closure identification, and the weight-$i$ local test at every coefficient embedding.
        Over any field the projectively embedded variety predicate implies smoothness of the stated relative dimension and properness. \textup{(\hyperref[data:9620]{D7}, \hyperref[data:26086]{D13})}

        \phantomsection\label{condition:9665}\emph{Choice of local monodromy.} For every positive residue degree $j$ and lift $\Phi$ with the prescribed residue action, choose a nilpotent $N$.
        Some degree-zero element acts by $\exp N$ and every degree-zero element sufficiently near the identity acts by $\exp(cN)$ for some coefficient $c$.
        Then $N\rho(\Phi)=p^j\rho(\Phi)N$ and each $N^a$ identifies the full opposite weight spaces of weights $i+a$ and $i-a$ in degree $i$.
        In the arbitrary-field away-from-$\ell$ test one $N$ is chosen per prime upstairs before all arithmetic lifts are tested.
        For the equal-prime local cohomology test there exists $H$ inside the field's fixing subgroup such that the extended matrix function satisfies semistability on $H$.
        The local representation predicate inside semistability requires $H$ open, continuity on $H$ and multiplicativity there.
  \item[(2)] \phantomsection\label{clause:14.02}\phantomsection\label{data:25628}Fix a positive-rank $\ell$-adic representation $R$ on the fixed closure.
        Suppose its transport is geometric.
        Additionally require irreducibility or one coefficient embedding in $\bbC$ such that at infinitely many finite places, for every prime above and every arithmetic Frobenius lift $g$, all characteristic roots of $R(g^{-1})$ have the same absolute value.
        Then there is one integral $w$ and one natural $m$.
        The every-prime monodromy purity test singles out $w$, and the global weight test singles out $w$ at every coefficient identification.
        At every prime $q^{m}$ times each Frobenius eigenvalue is integral.
        The indicated arithmetic twist exists, the automorphy predicate holds for every coefficient identification, and semisimplicity of $R$ implies semisimplicity of the Frobenius endomorphism in the every-prime test. \textup{(\hyperref[data:1002]{C3}, \hyperref[data:1008]{C4}, \hyperref[data:19484]{C44}, \hyperref[data:19490]{C45}, \hyperref[data:19494]{C46}, \hyperref[data:8368]{D6}, \hyperref[data:22315]{D11}, \hyperref[data:25611]{D12})}
  \item[(3)] \phantomsection\label{clause:14.03}\phantomsection\label{data:25639}Take a continuous $\ell$-adic representation over a number field with the arithmeticity predicate at a natural weight $w$ and a chosen identification of algebraic closures.
        Assume also that it is de Rham or semisimple.
        At every prime, for the transported representation and the stipulated Frobenius and monodromy data ($\Phi$,$N$), the generalized weight spaces of $\Phi$ at weights $w+i$, $i$ integral, span the whole space.
        For every natural $i$, $N^{i}$ maps the space of weight $w+i$ bijectively onto that of weight $w-i$. \textup{(\hyperref[data:1002]{C3}, \hyperref[data:1008]{C4}, \hyperref[data:19490]{C45}, \hyperref[data:2775]{D4}, \hyperref[data:25611]{D12})}
  \item[(4)] \phantomsection\label{clause:14.04}For every number field $F$, use the test at \hyperref[data:31274]{every place} in these assertions. \phantomsection\label{data:31297}Fix the place predicate At for the field.
        A positive-rank geometric representation which is irreducible, or whose geometric Frobenius roots have equal modulus at one coefficient embedding at infinitely many places for all lifts and primes above them, has a single weight $w$ at every coefficient identification.
        Some $m$ gives an arithmetic twist of weight $w+2m$ and integrality of $q^{m}$ times the roots in the At test.
        For every geometric representation, each global weight at an embedding implies At-purity at that weight, and semisimplicity implies At-semisimple Frobenius.
        For a continuous arithmetic representation of weight $w$ which is de Rham or semisimple, all weight spaces span, and $N^{i}$ bijects weight $w+i$ with weight $w-i$ for each $i\ge 0$.
        For each smooth proper input in the specified sense and each $\ell$ and degree $i$ a cohomology representation exists, and every such representation is geometric and At-pure of weight $i$. \textup{(\hyperref[data:19490]{C45}, \hyperref[data:19494]{C46}, \hyperref[data:23677]{C82}, \hyperref[data:2775]{D4}, \hyperref[data:8368]{D6}, \hyperref[data:9685]{D8}, \hyperref[data:26086]{D13}, \hyperref[data:31161]{D18}, \hyperref[data:31247]{D19})}
        For the away-from-$\ell$ assertion choose one nilpotent $N$ at each prime upstairs before testing every arithmetic Frobenius lift. In the \hyperref[condition:9665]{local smooth proper assertion} $N$ is chosen after the lift and its positive degree.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Artin-type families and finite image}\label{stmt:15}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.artin_type_implies_artin} (source line 37684). See \zcref{ssec:artin}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:15.01}\phantomsection\label{data:22724}The reciprocity and Deligne-constant axioms and local component identifications hold.
        Each unitary Artin-type multiset over a number field has a corresponding Artin representation.
        Each Artin representation has exactly one matching multiset of its rank and type, singleton exactly in the irreducible case, with uniqueness up to conjugacy on the representation side.
        Cofinite matching determines a unitary multiset.
        Finite factors and spherical Satake roots agree at the stated places, with sphericity precisely trivial inertia.
        The local factors yield a completion with critical-line zeros, conductor from discriminant and Artin exponents, pole count given by invariant dimension and epsilon assembled from local factors.
        For each unitary Artin-type input one common positive $M$ bounds the orders of all its spherical entries and the roots giving its inverse factors.
        Separately, for each unitary rank-two cusp form whose infinitesimal multiset is $\{0,0\}$ at every embedding, its singleton has an irreducible Artin match with the real-place sign alternatives below. \textup{(\hyperref[data:1590]{C8}, \hyperref[data:1597]{C9})}

        \phantomsection\label{test:22720}\emph{The real sign alternatives.} For each unitary rank-two cusp form with exponent multiset $\{0,0\}$ at every embedding there is an irreducible Artin representation $r$ corresponding to its singleton.
        At every real place $w$ and every conjugation $c$ there, either $\det r(c)=+1$ and the real parameter is two copies of the \emph{same} sign character (both trivial or both sign), or $\det r(c)=-1$ and it consists of one trivial and one sign character.
        All characters in this table have frequency and real twist zero.
  \item[(2)] \phantomsection\label{clause:15.02}Fix any valid triple $(a,\varepsilon,\mathrm{rec})$ as in \S\ref{ssec:local} and any number field~$F$. \phantomsection\label{data:31312}For an Artin match, all members of the sum have Satake parameters at $v$ exactly when inertia acts trivially above $v$.
        When realized, their union with multiplicities equals the roots of $r(g^{-1})$ for each arithmetic lift $g$.
        For a unitary sum with Artin-type family a single positive $M$ makes all these Satake entries Mth roots of unity.
        At each place some multiset of such roots gives the inverse Euler factor for every auxiliary choice.
        Transporting any continuous complex Galois representation into $\overline{\bbQ}_{\ell}$ gives a geometric semisimple representation and preserves matching with isobaric families.
        For any geometric semisimple $\ell$-adic match, being isobaric of exponent zero and Artin type is equivalent to each of the following conditions, namely matching a continuous complex representation giving the same $\ell$-adic matrices by transport, finite image, and a multiset of $n$ zero weights at every embedding. \textup{(\hyperref[data:8242]{C23}, \hyperref[data:8796]{C29}, \hyperref[data:19490]{C45}, \hyperref[data:23577]{C81}, \hyperref[data:23677]{C82}, \hyperref[data:23713]{C84}, \hyperref[data:31161]{D18}, \hyperref[data:31247]{D19})}
  \item[(3)] \phantomsection\label{clause:15.03}\phantomsection\label{data:24864}For every number field $k$, closure model, prime $\ell$, coefficient identification $\sigma$, rank $n$ and multiset $A$, a continuous complex representation corresponds to $A$ exactly when its coefficient transport to $\overline{\bbQ}_{\ell}$ corresponds to $A$.
        For every $\ell$-adic representation $\tau$ already corresponding to $A$ unitarity and Artin type of $A$ are equivalent to each of three conditions on $\tau$.
        It comes by transport from a complex representation corresponding to $A$, it has finite image, or its weights at every embedding form the rank-$n$ multiset of zeros, respectively. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6026]{C15}, \hyperref[data:6030]{C17}, \hyperref[data:9793]{C34}, \hyperref[data:24767]{C89}, \hyperref[data:24777]{C90})}
        In this clause an adic representation corresponds to $A$ only if it is geometric and semisimple, $A$ is $L$-algebraic, their weak matching holds and some weight assignment gives exact matching after transport. At each finite place a complex Weil--Deligne reading must exist and every such reading must satisfy finite local reciprocity for $A$. These conditions guard the four-way equivalence.
  \item[(4)] \phantomsection\label{clause:15.04}\phantomsection\label{data:31872}For every continuous rank-$n$ $\ell$-adic representation over a number field, an embedding of the algebraic closure into $\overline{\bbQ}_{\ell}$ exists, as does a local realization at each such embedding.
        The finite-inertia condition is equivalent to signed weights all zero at every embedding, and also to zero Hodge--Tate weights for every local realization at every indicated embedding.
        Another equivalent condition is de Rhamness together with the graded dimensions of the distinguished embedding component equal to $n$ in degree zero and zero elsewhere.
        Finite image is equivalent to finite ramification together with the signed-zero-weight condition.
        Finite image implies semisimplicity. \textup{(\hyperref[data:19490]{C45}, \hyperref[data:2775]{D4}, \hyperref[data:27070]{D15}, \hyperref[data:27084]{D17})}
  \item[(5)] \phantomsection\label{clause:15.05}\phantomsection\label{data:31881}For number field $k$, prime $\ell$ and rank $n$, the two algebraic-closure and coefficient identifications and an embedding of the fixed closure into $\overline{\bbQ}_{\ell}$ exist.
        For each choice of identifications and continuous $\ell$-adic representation $\tau$, four conditions are equivalent.
        A corresponding unitary isobaric multiset of Artin type exists.
        A complex representation and corresponding multiset exist with $\tau$ obtained by coefficient transport.
        The image of $\tau$ is finite.
        Finally, $\tau$ is finitely ramified and has $n$ zero weights at every embedding. \textup{(\hyperref[data:1002]{C3}, \hyperref[data:1008]{C4}, \hyperref[data:6030]{C17}, \hyperref[data:24767]{C89}, \hyperref[data:24777]{C90})}
        The first existence condition requires the full \hyperref[clause:15.03]{geometric, semisimple correspondence} at the chosen identifications. In particular equality of the polynomials of a nonsplit unipotent extension with those of its semisimplification alone does not supply this hypothesis.
  \item[(6)] \phantomsection\label{clause:15.06}\phantomsection\label{data:6536}For every number field $K$, prime $\ell$ and rank $r$, take a continuous representation of its absolute Galois group in $\operatorname{GL} (r, \overline{\bbQ}_{\ell}$).
        Assume that only finitely many ideals downstairs admit a maximal prime above them with an inertia element acting nontrivially, and that the inertia image at each maximal prime above $\ell$ is finite.
        The entire image is finite.
        The displayed hypotheses contain no separately quantified weight or characteristic polynomial.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Weights and abelian varieties}\label{stmt:16}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.weights_zero_one_iff_abelian_varieties} (source lines 37686--37690). See \zcref{ssec:artin}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:16.01}\phantomsection\label{data:19341}Over every number field $K$ and prime $\ell$, semisimplicity together with the existence of cofinite integral Frobenius polynomials of absolute weight one at every coefficient embedding is equivalent to decomposition as a finite sum of constituents of abelian-variety pairs.
        A pair consists of an abelian variety with the specified action of its centre, as in \hyperref[data:19116]{the abelian-variety data}.
        Two such presentations agree up to reindexing and isogeny of the pairs.
        Each pair has a constituent.
        Over every $K$, isogeny is an equivalence relation, and complex pairs up to isogeny are in bijection, by the specified matching relation, with weight forms up to cofinite equality of their Satake multisets.
        The matching clauses further give a common index and compatible finite polynomials, characterize the coefficient field by normalized traces, require it to be totally real or CM, and express twice the dimension as rank times index times coefficient degree.
        Conjugating the pair inverts the good Satake multisets.
        At real places twice the index divides the rank and the relevant conjugation has trace zero on each constituent.
        The Lie dimension is the index times the multiplicity of $-1/2$ in the infinitesimal character.
        In a sum, choose ranks and multiplicities for all pairs, one constituent action per pair, and one linear isomorphism from the original space to their product intertwining the action on each coordinate for every Galois element.
        Every pair admits a constituent.
        For two descriptions of one sum there is a bijection of their finite index sets pairing isogenous data.
        For each abelian variety of dimension $g$ one integral $2g$ by $2g$ matrix assignment for its endomorphisms works at every prime $\ell$ through some continuous Tate-module realization.
        Each Tate module is semisimple.
        Every endomorphism commuting with Galois lies in the $\bbQ_\ell$-span of the maps induced by group endomorphisms.
  \item[(2)] \phantomsection\label{clause:16.02}Fix any valid triple $(a,\varepsilon,\mathrm{rec})$ as in \S\ref{ssec:local} and any number field~$F$.
        Use it throughout (2)--(5). \phantomsection\label{data:33885}At each prime there are simultaneous bases for first cohomology of all the given Tate realizations with Galois action the inverse transpose, and matrix transpose for pullback of a group morphism.
        Every abelian variety has the stated étale modular data.
        A belonging pair and family satisfy the reduction test, and the dual of each specified Tate constituent is a subquotient of every degree-one cohomology realization.
        For an irreducible $\ell$-adic representation, geometricity with the weight-one test at $\iota$ and all Hodge weights zero or one is equivalent both to being a subquotient of first cohomology of a simple abelian variety and to being such a subquotient of a variety in the specified class.
        Weight forms correspond to families up to isomorphism and cofinite equality of finite parameters, with matching pairs and archimedean weight multiplicities preserved. \textup{(\hyperref[data:8117]{C21}, \hyperref[data:8242]{C23})}

        \phantomsection\label{test:33842}\emph{Reduction, local places and étale modularity.} For every abelian variety $A/F$ there are $g$, a rank-$2g$ family $\psi$, and factors $D$ with the modularity laws and with $A$ a variety of dimension $g$.
        For every prime $\ell$ and every Tate realization $\rho$ of $A$, $\rho^\vee$ realizes $H^1$ and is a semisimplification of itself.
        Some $P$ gives the degree-one cohomological $L$-function with $\psi,D$ and twist zero.
        At every finite $v$, $A$ has good reduction exactly when $N_v=0$ and all degree-zero Weil operators act as the identity.
        It has potentially good reduction exactly when $N_v=0$.
        Good reduction means that $A$ is the base change of an abelian scheme over the valuation ring.
        Potentially good means that there are a number field $L/F$, a base change $B/L$ of $A$, and $w\mid v$ at which $B$ has good reduction.
        Scheme-theoretic good reduction in dimension $g$ is equivalent to the abelian good-reduction test at each $v$.

        For every prime $\ell$, every degree-one cohomology action $H$, every field presentation $\sigma:k\simeq F$ and compatible Galois chart $\theta$, each coefficient identification $\iota$ admits a model $B$ of $\psi$ compatible along $\iota$ with $H\theta$.
        At every $v\nmid\ell$ and every maximal prime of the algebraic closure over the transported $v$, good reduction is equivalent to triviality of $H\theta$ on that inertia group.
        For each coefficient-place embedding over the transported $v$, good reduction is equivalent to crystallinity there.
        The same reduction equivalences hold for every matched pair $(P,\psi)$.
        For any constituent $t$ of its abelian variety and any $H^1$ realization $H$, $t^\vee$ is a subquotient of $H$.
  \item[(3)] \phantomsection\label{clause:16.03}\phantomsection\label{data:24562}There is some rank $n$ with a cuspidal representation and an associated parameter family $\psi$ over $F$ for which the central exponent is $-1/2$ and the specified weights-zero-and-one condition holds. \textup{(\hyperref[data:8242]{C23}, \hyperref[data:8638]{C25}, \hyperref[data:8648]{C26}, \hyperref[data:8652]{C28}, \hyperref[data:8796]{C29}, \hyperref[data:8813]{C30}, \hyperref[data:24555]{C88})}
  \item[(4)] \phantomsection\label{clause:16.04}\phantomsection\label{data:24559}For every complex abelian-variety pair $P$ over $F$ its coefficient field is a number field, and there is a rank $n$ and a family $\psi$ of the specified zero-one weights belonging to $P$.
        In this rank another family belongs to $P$ precisely when it is isomorphic to $\psi$.
        Among all pairs, those to which $\psi$ belongs are precisely those isogenous to $P$. \textup{(\hyperref[data:8117]{C21}, \hyperref[data:8242]{C23}, \hyperref[data:8796]{C29}, \hyperref[data:9167]{C33}, \hyperref[data:24555]{C88}, \hyperref[data:19116]{D9})}
  \item[(5)] \phantomsection\label{clause:16.05}\phantomsection\label{data:24564}Given a cuspidal representation with central exponent $-1/2$ and a corresponding local family $\psi$ with weights zero and one, there is a pair $P$ belonging to $\psi$.
        In the other clause fix a prime $\ell$, rank $n$, coefficient isomorphism $\iota$ and irreducible representation $t$.
        Existence of an abelian-variety pair and a degree giving $t$ as a constituent is equivalent to three joint requirements on the dual of $t$.
        It must be geometric, pass the weight-one test at $\iota$ at infinitely many places, and have only entries zero and one in every multiset satisfying the Hodge weight predicate at every allowed embedding. \textup{(\hyperref[data:8117]{C21}, \hyperref[data:8242]{C23}, \hyperref[data:8638]{C25}, \hyperref[data:8648]{C26}, \hyperref[data:8652]{C28}, \hyperref[data:8796]{C29}, \hyperref[data:8813]{C30}, \hyperref[data:22387]{C74}, \hyperref[data:23677]{C82}, \hyperref[data:24555]{C88}, \hyperref[data:19116]{D9})}
  \item[(6)] \phantomsection\label{clause:16.06}\phantomsection\label{data:24504}For each number field $k$ every weight form $f$ corresponds under the stated sameness relation to exactly one cusp form $\pi$.
        Conversely, a cusp form is of the stipulated weight-one type exactly when it is related to some $f$.
        For related $f$ and $\pi$ the ranks agree, their infinitesimal-character multisets agree at each embedding, and for every pair $P$ matching $P$ to $f$ is equivalent to $P$ belonging to $\pi$. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6018]{C12}, \hyperref[data:6020]{C13}, \hyperref[data:6022]{C14})}
  \item[(7)] \phantomsection\label{clause:16.07}\phantomsection\label{data:29384}For each number-field model, the field and coefficient identifications, Frobenius lifts, Tate realizations and constituents at each specified embedding exist.
        Every pair $P$ has its index and a unique belonging cusp form $\pi$.
        At each finite $v$ one integral-coefficient polynomial over the field of $P$ describes the motivically shifted inverse factor and the constituent Euler factors away from $\ell$.
        Its sphericity, Iwahori and Weil--Deligne comparisons are imposed at every place with the indicated good and semistable predicates.
        The conductor exponent on the variety side is the form exponent times the index and coefficient degree.
        At each coefficient embedding the de Rham multiset has ones counted by occurrences of $-1/2$ in the corresponding infinitesimal character and zeros elsewhere.
        Every abelian variety of dimension $g$ has a rank-$2g$ isobaric factorization and a completion satisfying reflection at $2-s$ and zeros on $\operatorname{Re} (s)=1$.
        For each pair and every place, its Euler polynomial factors as the product over coefficient embeddings of the matched inverse factors each raised to the index. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:19116]{D9})}
  \item[(8)] \phantomsection\label{clause:16.08}\phantomsection\label{data:19263}For each abelian variety $A$ over a number field there are a dimension $g$ and one assignment of integral $2g$-square matrices to endomorphisms.
        At every $\ell$ there is a continuous Tate-module realization of rank $2g$ inducing those matrices after coefficient extension for each group endomorphism.
        Every Tate-module realization is semisimple.
        Every endomorphism commuting with its Galois action belongs to the $\bbQ_{\ell}$\nbd span of maps induced by group endomorphisms of $A$.
  \item[(9)] \phantomsection\label{clause:16.09}For each number subfield $k$ of $\overline{\bbQ}$, \phantomsection\label{data:29367}for each irreducible geometric rank-$n$ $\ell$-adic representation $r$ and each chosen closure model, assume that every entry of every realized Hodge weight multiset belongs to \{$0$,$1$\}.
        Then at least one of three conclusions holds.
        The image of $r$ is finite, the image after multiplying the matrices of $r$ by the cyclotomic character is finite, or $r$ is the dual of a constituent attached to an abelian-variety pair and some degree.
        The hypothesis on weights is universal over the realizations. \textup{(\hyperref[data:1002]{C3}, \hyperref[data:1008]{C4}, \hyperref[data:19484]{C44}, \hyperref[data:19494]{C46}, \hyperref[data:22387]{C74}, \hyperref[data:19116]{D9})}
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Hasse--Weil for schemes and projectors}\label{stmt:17}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.hasse_weil_smooth_proper} (source lines 37692--37697). See \zcref{ssec:hw}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:17.01}Fix any valid triple $(a,\varepsilon,\mathrm{rec})$ as in \S\ref{ssec:local} and any number field~$F$. \phantomsection\label{data:24290}For every dimension-$d$ variety in the specified smooth projectively embedded class over $F$, a single collection of ranks $b$ and integral polynomials $P$ forms its Weil system.
        In each degree $i$ one may choose a rank-$b(i)$ parameter family, factors $D$ and a natural pole count $m$.
        These satisfy the weight-$i$ $L$-function and Galois requirements for every coefficient prime and every representation realizing the cohomology.
        At every finite $v$ the inverse local factor comes from a monic integer polynomial all of whose roots have squared absolute value $q_{v}^{j}$ for some $j\le i$.
        At good reduction that polynomial is $P_{i}(v)$, the parameter is unramified and every degree $-1$ Frobenius gives its roots.
        The completion has sign $\pm 1$ and reflection $s\mapsto i+1-s$.
        Every permitted projective embedding gives the required Hodge decomposition, Betti rank and Hodge types.
        Each transport to the other field model realizes the corresponding cohomological $L$-function there. \textup{(\hyperref[data:8117]{C21}, \hyperref[data:8242]{C23}, \hyperref[data:8796]{C29}, \hyperref[data:9620]{D7})}
  \item[(2)] \phantomsection\label{clause:17.02}\phantomsection\label{data:24450}The local reciprocity axioms, Deligne normalizations and realization of finite and infinite components are required.
        The cohomology construction meets the Weil-cohomology conditions at every $\ell$.
        For every variety of the specified type, an idempotent in the number-field algebra of its endomorphisms acts idempotently in every realization, and its degree-$i$ image with any twist $m$ has common automorphic-motive data.
        For a finite combination of correspondences it suffices that its action be idempotent in degree $i$ at one prime and one coefficient embedding.
        For each individual correspondence and $i$ its action on finite-dimensional cohomology commutes with Galois and has a single rational trace independent of $\ell$. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:1590]{C8}, \hyperref[data:1597]{C9}, \hyperref[data:6018]{C12}, \hyperref[data:6022]{C14})}
  \item[(3)] \phantomsection\label{clause:17.03}\phantomsection\label{data:26068}The cohomological rings and cup products satisfy the stated unit, associativity, graded commutativity and pullback laws.
        The specified integral closed subschemes in fibre products have pure dimension, with the asserted pushforwards and roof correspondences.
        For each field model and characteristic-zero coefficient field, the homological motives admit an idempotent-complete linear category.
        Identities realize the projectors, composition and linear operations realize their counterparts place by place, pullback along maps of varieties is algebraic, and the indicated cohomology realizations exist.
        Over number fields, for each motive and each cohomological degree one projector family restricts its total projector at every coefficient place, and the twisted image has a common rank and automorphic data.

        \phantomsection\label{condition:26034}\phantomsection\label{test:25994}\emph{Equality of roofs and projectors.} A degree-$r$ roof is $X\xleftarrow aZ\xrightarrow bY$ over $k$ with $Z$ pure of dimension $e$ and $e+r=\dim Y$.
        Its action is base-changed pullback by $a$ followed by pushforward by $b$.
        A family is algebraic of degree $r$ if there is one finite $E$-linear combination of such roofs realizing it at every $v=(\ell,j:E\hookrightarrow\overline{\mathbb Q}_\ell,h)$ for every allowed hyperplane datum $h$.
        Two combinations give the same family exactly when their $j$-weighted sums of realization maps agree at every such $v$.
        This is equality of the families defining a morphism.
        For motives $(X,p,m)$ and $(Y,q,n)$ the morphisms are the degree-$m-n$ families $u$ with $q_vu_vp_v=u_v$ for every $v$.
        Each degree-$r$ roof action intertwines Galois up to the scalar $\chi_{\ell}(g)^{-r}$.
        For each pair of composable roofs of degrees $r,s$, one finite rational combination of degree-$r+s$ roofs realizes the composite for every prime and hyperplane datum.
        Identities realize the projectors, composition realizes composition, and scalars act via $j$.
        At each coefficient place an equivariant realization functor gives finite-dimensional spaces injected onto the projector images and intertwines every morphism.
  \item[(4)] \phantomsection\label{clause:17.04}\phantomsection\label{data:26430}Require the cup-product and integration laws for products given below.
        For every small field $k$ and characteristic-zero field $E$ there are category, additive, $E$-linear, monoidal, binary biproduct and symmetric structures on the specified motives, with data $\phi$,$Q$ satisfying the tensor-category conditions.
        If $k$ is a number field these same structures admit the indicated motivic realization data $h$,$c$.
        If $E$ also is a number field, for each complex embedding of $E$ there is exactly one assignment satisfying the reciprocity predicate. \textup{(\hyperref[data:1008]{C4})}
        For every pullback $W=X\times Y$ over $\overline{\bbQ}$, with projections $a,b$ and factors in the variety class of dimensions $d,e$, the map on total cohomology induced by $x\otimes y\mapsto a^*x\smile b^*y$ is bijective.
        For pure inputs the product is pure of dimension $d+e$ and the integral of this cup of top classes is the product of their integrals, for every hyperplane datum.
        Given an embedding of the coefficient number field in $\bbC$, one automorphic assignment $A(M,w)$ works for all motives, weights and coefficient places.
        It has finite weight support, is invariant under isomorphisms and additive on biproducts.
        For $M,N$ there is one family of pair products $Y_{a,b}$ with $A(M\otimes N,w)=\sum_a Y_{a,w-a}$. Exact duality takes weight $w$ to the dual at $-w$.
        A twist by $n$ takes weight $w$ to $w+2n$ and twists the automorphic data by $|\det|^{-n}$.

        \phantomsection\label{condition:26380}\phantomsection\label{test:26380}\emph{Tensor and realization identities.} In the idempotent-complete rigid symmetric $E$-linear category, finite biproducts exist and tensoring is additive and $E$-linear in both variables.
        The identity of $M$ realizes $p_M$, composition and linear combinations act on each realization as compositions and the corresponding $j$-linear combinations.
        The unit is the motive of a dimension-zero variety isomorphic to the base, and when a coefficient place exists $a\mapsto a\,1_{\mathbf{1}}$ bijects $E$ with its endomorphisms.
        Tensor twists add.
        On cross products $(u\otimes w)(x\times y)=u(x)\times w(y)$.
        For classes of degrees $i,j$ the symmetry gives $(-1)^{ij}p_N(y)\times p_M(x)$.
        The dual is carried by the same variety with twist $-m-\dim X$ and projector $q$ adjoint to $p$ under $\int xy$. Its evaluation on $x\times y$ is $\int x p(y)$ times the unit class.
        Tensoring with the $n$-twisted unit gives $M(n)$, with $x\times1\mapsto p_M(x)$.

        Variety pullback is contravariant, preserves identities and composes.
        Tensor products of variety motives are themselves full variety motives.
        Two same-dimensional varieties admit a union, and every such union realizes the biproduct.
        The projective line has motive $\mathbf{1}\oplus\mathbf{1}(1)$.
        For each $v$ an additive monoidal Galois realization injects each finite-dimensional space onto its projector image, intertwines the action on every morphism, takes the unit constraint to the unit class, and the tensor constraint to the cross product.
        Proper varieties additionally have equivariant realized inclusions, each chart gives a split retraction acting by its pull and push, and the maps to the $(-r)$-twist are exactly families given simultaneously by a finite $E$-combination of degree-$r$ roofs.
        Pullbacks act as their cohomological pullbacks.
        Products give the tensor isomorphism via cup of pullbacks and $h(X)$ pairs exactly with $h(X)(-\dim X)$.
        Under reciprocity, the finitely supported weights add on biproducts.
        Tensor weights convolve, $A(M^\vee,w)=A(M,-w)^\vee$, and $A(M(n),w+2n)=A(M,w)|\cdot|^{-n}$.
        The category and evaluation data are chosen before the number-field conditions. For number fields $k,E$ a unique reciprocity assignment exists for each coefficient embedding $E\to\mathbb C$.
  \item[(5)] \phantomsection\label{clause:17.05}\phantomsection\label{data:26765}For every smooth proper dimension-$d$ object in the specified field model and every cohomological degree $i$, one can choose a Betti number $b$, which is zero when $i>2d$, and an isobaric multiset $A$, a family $\operatorname{U}$ of local Weil--Deligne pairs of rank $b$, factors $D$ and pole parameter $m$.
        There are a finite set $S$ consisting only of places of bad reduction and polynomials $P$ giving their $L$-function comparison.
        Every realization of the degree-$i$ cohomology at every $\ell$ satisfies the Galois-side requirements for those same data.
        At each $\ell$ such a realization of rank $b$ exists and all realizations have rank $b$. \textup{(\hyperref[data:1002]{C3}, \hyperref[data:1008]{C4}, \hyperref[data:26086]{D13})}
  \item[(6)] \phantomsection\label{clause:17.06}\phantomsection\label{data:26884}Endomorphism projector and trace assertions hold in both field models, with duality over every number field.
        For an admissible local correspondence, a finite combination of correspondences on a variety giving an idempotent at one coefficient prime and embedding yields automorphic data for its twisted projected image.
        For every smooth proper cohomological degree $i$ and twist $m$ one family, factor datum and pole multiplicity serve every coefficient realization with weight $i+2m$.
        Its completion has sign $\pm 1$ and reflection at $i+2m+1-s$.
        Each subquotient has such data, and an irreducible one has an irreducible counterpart at each other coefficient prime and realization.
        Good reduction commutes with the stated changes of model.
        A single finite exceptional set contained in the bad places works for all degrees, with Betti numbers zero above $2d$ and local factors realized in either model. \textup{(\hyperref[data:8117]{C21}, \hyperref[data:8242]{C23})}
        The exceptional set in the arbitrary-field clause precedes every cohomological degree. Its projector, twist and subquotient consequences apply to each admissible correspondence.
  \item[(7)] \phantomsection\label{clause:17.07}\phantomsection\label{data:26957}For smooth proper inputs, the duality, examples, motive and roof conditions and the rational trace assertions are combined with the following projector statements.
        An endomorphism-algebra idempotent acts idempotently in every degree and realization and has common automorphic data after twisting.
        For finite combinations of correspondences, idempotence in one degree at one prime and coefficient embedding suffices for the stated automorphic image in that degree.
        Every number field has the prescribed trace and duality comparisons.
        Under every admissible local correspondence these projector, cohomology-twist, subquotient and good-reduction results also hold over that field, with weight $i+2m$, compatible constituents and a finite exception set avoiding good reduction.
  \item[(8)] \phantomsection\label{clause:17.08}\phantomsection\label{data:35320}In addition to the initial compact-support comparison, each number field must satisfy the specified geometric, compactification and equivariant compactification conditions.
        For a proper ambient scheme and an open of dimension at most $d$, an endomorphism preserving the open induces compatible maps on the cohomology tower commuting with Galois.
        At cofinitely many $v$, for every prime above $v$, every arithmetic Frobenius lift and every power, its alternating trace with geometric Frobenius over degrees $0$ through $2d$ is one rational number for all coefficient primes away from $v$.
        Under an admissible local correspondence an idempotent linear combination of open-preserving endomorphisms has finitely many common motivic cuspidal constituents.
        Each $\ell$ and coefficient embedding realizes them as distinct irreducibles, and the degreewise image polynomials factor with multiplicities whose alternating sums are the integers prescribed at the corresponding complex embedding. \textup{(\hyperref[data:8117]{C21}, \hyperref[data:8242]{C23})}
  \item[(9)] \phantomsection\label{clause:17.09}Let $k$ range over all intermediate fields of $\overline{\bbQ}/\bbQ$.
        For every scheme $X$ over $k$ and every natural $d$, if the structure morphism satisfies the dimension-$d$ variety condition in \hyperref[data:9620]{the scheme definition}, its base change along $k\hookrightarrow\overline{\bbQ}$ satisfies that same condition in dimension $d$.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Sections of curves and towers}\label{stmt:18}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.section_conjecture_theorem} (source lines 37699--37723). See \zcref{ssec:sections}.
The \hyperref[clause:18.01]{curve and group comparisons} lead to the \hyperref[clause:18.17]{weighted products}, the \hyperref[clause:18.22]{spectral decomposition}, and the \hyperref[clause:18.25]{pro-$p$ examples}. The \hyperref[clause:18.35]{towers and lifts} culminate in the \hyperref[clause:18.62]{isomorphism test with prescribed identifications}.
\begin{description}[leftmargin=4.7em,labelwidth=4.2em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:18.01}\phantomsection\label{data:29499}Over every number field $K$ take a smooth, proper, geometrically connected curve of relative dimension one and genus at least two.
        A geometric base point exists.
        For each such base point there is a continuous surjection from its étale fundamental group to $\operatorname{Gal} (\overline K /K)$, whose graph is the specified action on the base.
        Geometric conjugacy of sections is an equivalence relation.
        Rational points are in bijection with its quotient, and a section represents the image of a point exactly when a fibre-functor isomorphism above the identity intertwines their actions on every fibre of every cover.
  \item[(2--5)] \phantomsection\label{clause:18.02}\phantomsection\label{clause:18.03}\phantomsection\label{clause:18.04}\phantomsection\label{clause:18.05}For each number field $K$ there exists one $K$-scheme smooth of relative dimension one, proper, geometrically connected, and of genus at least two.
  \item[(6)] \phantomsection\label{clause:18.06}\phantomsection\label{data:35081}Over each number field take an integral open $U$ in a smooth proper geometrically connected curve $X$ with $2g(X)$ plus the cardinal of the omitted geometric points greater than two.
        A geometric point of $\operatorname{U}$ exists.
        At every base point the continuous projection onto the absolute Galois group realizes the prescribed action, and geometric conjugacy of sections is an equivalence relation.
        Every section lies over a unique closed centre on $X$ and in a unique specified decomposition subgroup there, with rational centre.
        It either comes from a unique point of $\operatorname{U}$ or belongs to the decomposition group at a unique rational cusp.
        The map from $\operatorname{U} (K)$ to section classes is injective, with image exactly the noncuspidal classes.
        Each rational cusp has at least one section.
  \item[(7)] \phantomsection\label{clause:18.07}\phantomsection\label{data:35102}Let $X$ be a smooth proper geometrically connected integral curve over a number field $K$.
        For each chosen embedding of $\overline K$ in an algebraic closure of $K(X)$, restriction gives a continuous surjection onto $\operatorname{Gal} (\overline K /K)$ with the prescribed action on embedded constants.
        Each continuous splitting determines a rational point and a valuation ring above it.
        Among all closed centres and valuation rings over them, this pair alone has its decomposition group containing the image of the splitting.
        Every rational point admits such a valuation ring and a splitting in its decomposition group.
        There is no genus bound in this clause.
  \item[(8)] \phantomsection\label{clause:18.08}\phantomsection\label{data:29796}For a hyperbolic extension $X$ over a number field, five conditions are equivalent.
        They are realization by a curve, realization over the completions at a set of places of natural density one with finite ramification at some coefficient prime, the source's curve-weight condition, Weil numbers for every layer of every level at every prime, and automorphy for all those layers.
        The curve-weight condition asks for weights at Dirichlet density one and at every place above one odd $p$, finite ramification at $p$ and no finite constituent in any $p$-layer.
        Every open subgroup is realized by a level having layers at every prime. A Dirichlet-density-one supply of rational primes at which suitable Weil or automorphic layers occur inside every prescribed open subgroup suffices for curve realization.
        A curve gives local curves and weights everywhere, finite ramification and absence of finite constituents for every prime, compatibility, and, for each level, one finite family of weight forms matching all of its layers through all coefficient identifications. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:29608]{E22})}
  \item[(9)] \phantomsection\label{clause:18.09}\phantomsection\label{data:31565}Here a smooth curve over $K$ is a scheme over $\operatorname{Spec}K$ whose structure map is smooth of relative dimension one, separated, quasi-compact and geometrically connected. Over each number field $K$, a curve realization of $X$ is equivalent to an identification with such a curve.
        Smooth curves admit base points and typed completions, each base point gives an extension, and the types and hyperbolicity criteria agree.
        Hyperbolic identified curves are unique up to $K$-isomorphism.
        Every level gives a covering curve, each proper curve has a Jacobian with Tate modules at every prime, and the layers of the cover identify with those Tate modules via equivariant linear isomorphisms.
        Each hyperbolic level has a layer at every prime.
        For each finite place an embedding detecting its prime exists and in the hyperbolic case some nonzero layer occurs with an embedding above it.
  \item[(10)] \phantomsection\label{clause:18.10}\phantomsection\label{data:35431}For every finite extension $K$ of $\bbQ_{p}$ with $p$ odd and every $g\ge 2$, consider an extension of type $(g,0)$ and any allowed embedding into the completed algebraic closure of $\bbQ_{p}$.
        Curve realization or realization by a stable graph of curves is equivalent to weights confined to zero and one with both present at each level.
        It is also equivalent to weights confined to zero and one everywhere with weight one present at some level.
        Independently of the embedding, every extension of this type fails to have both realizations simultaneously. At least one extension of this type realizes a graph of curves.

        \phantomsection\label{test:35593}\emph{Scope of cusp markings and levels.} In 18.10 fix odd $p$, finite $K/\mathbb Q_p$ and $g\ge2$.
        For each type-$(g,0)$ extension and each closure embedding, three alternatives are equivalent: realization by a curve or graph of curves, layers at every level having weights in $\{0,1\}$ and both weights occurring, and all levels having weights in $\{0,1\}$ with weight $1$ at some level.
        Separately, no such extension realizes both a curve and a graph, and some such extension realizes a graph.
        In 18.12 for the specified surface presentation and $2g+n>2$, the exact statement is

        \begin{gather*}
          (\exists C,\ X_C\text{ is a curve})\quad\Longleftrightarrow\quad X\text{ is Hodge--Tate and }(\exists C',\ X_{C'}\text{ is a curve at one place}).
        \end{gather*}

        The two markings are independent.
        In 18.14 every open subgroup $R$ has a level $Y$ of the cusp-erased extension with $Y.R=R$ and a layer at every prime for that $Y$.
        For a curve realization, at every odd prime the Hodge--Tate and weight-one tests also hold.
  \item[(11)] \phantomsection\label{clause:18.11}\phantomsection\label{data:35587}For each hyperbolic extension over a number field, the following are equivalent.
        It is a curve, it is a curve over the completions at cofinitely many places, and it has the specified weights at cofinitely many places together with one prime $\ell$ for which no layer of any level has the specified coinvariants.
        A single $\ell$ works for every level in the last condition. \textup{(\hyperref[data:29527]{E18}, \hyperref[data:29580]{E19}, \hyperref[data:29608]{E22}, \hyperref[data:29715]{E23})}
  \item[(12)] \phantomsection\label{clause:18.12}\phantomsection\label{data:35593}Take a surface presentation of the geometric kernel of an extension of profinite groups $X$ over a number field of type $(g,n)$ with $2g+n>2$.
        The following conditions are equivalent. There are cusp subgroups $C$ for which $(X,C)$ is realized by a curve. The extension $X$ satisfies the Hodge--Tate condition and there are cusp subgroups $C^{\prime}$ for which $(X,C^{\prime})$ is realized by a curve after a finite extension of one completion.
        \textup{(\hyperref[data:29580]{E19}, \hyperref[data:29599]{E20})}
  \item[(13)] \phantomsection\label{clause:18.13}\phantomsection\label{data:35598}For each hyperbolic Hodge--Tate extension over a number field, suppose $p$ is odd and both the Hodge--Tate and weight-one tests at $p$ hold.
        Then curve realization is equivalent to exclusion of nodal-curve realization and also equivalent to absence of a finite orbit in the stated action. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:29608]{E22}, \hyperref[data:29715]{E23})}
  \item[(14)] \phantomsection\label{clause:18.14}\phantomsection\label{data:35603}For an extension $X$ of type $(g,n)$ with $2g+n>2$ over a number field, for every open subgroup $R$ of its total group there exists a level of the cusp-erased extension with underlying subgroup $R$ and a layer at each prime.
        If $X$ is a curve, its Hodge--Tate and weight-one tests hold at each odd prime. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:29601]{E21}, \hyperref[data:29715]{E23})}

        \phantomsection\label{test:35603}\emph{One all-prime witness over each subgroup.} For each hyperbolic type $(g,n)$ extension with $2g+n>2$ and each open $R\le X.E$, choose $Y$ of the extension with cusp marks erased, with $Y.R=R$, such that for each prime $p$ there exists a layer of $Y$ at $p$.
        The level may depend on $R$ and is shared across all primes for that $R$.
        If the extension is a curve it is Hodge--Tate and has weight one at every odd prime.
  \item[(15)] \phantomsection\label{clause:18.15}\phantomsection\label{data:29799}For every nonnegative $g$,$n$ with $2g+n>2$, there is a single number field $K$ carrying two hyperbolic extensions of this same type $(g,n)$.
        The first is realizable by a curve and the second fails curve realization. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:29601]{E21}, \hyperref[data:29608]{E22}, \hyperref[data:29715]{E23})}
  \item[(16)] \phantomsection\label{clause:18.16}\phantomsection\label{data:29930}For a hyperbolic extension $X$ over a number field, curve realization is equivalent to the existence of one admissible $p$ and embedding of the $p$-adic coefficient field in $\bbC$ for which every layer at every level has an entire $L$-function.
        Moreover, for every admissible $p$ and chosen coefficient identification, realization, entireness of all full $L$-functions, entireness of all partial $L$-functions, and absence of a pole at two for all such layers are equivalent.
        If $X$ is a curve the Hasse--Weil predicate holds for every coefficient prime, identification, level and layer. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:29608]{E22})}
  \item[(17)] \phantomsection\label{clause:18.17}\phantomsection\label{data:30131}For a hyperbolic extension of profinite groups $X$ over a number field and every prime $\ell$, there is a continuous $\ell$-adic unit character $\varepsilon$.
        Frobenius elements exist at every finite place.
        For every ordering of the places and every family $\phi$ the formal $L$-object is unique and exists.
        For a family $\phi$ of Frobenius elements use the increasing lists for the given place order in defining its $L$-object. For every level $Y$ and each $\ell$-layer $V$ there exists a value $Z$ that gives the layer zeta function with character $\varepsilon$. A determinant-compatible multiplicative map for the permutation representation on the cosets of $Y$ exists and takes the $L$-object to this same $Z$.
        If $X$ comes from a curve, $\varepsilon$ is the cyclotomic character. \textup{(\hyperref[data:29525]{E17}, \hyperref[data:29580]{E19}, \hyperref[data:29608]{E22})}

        \phantomsection\label{test:30121}\emph{Ordered input and existential values.} Fix the hyperbolic extension and prime $\ell$.
        There is a continuous $\varepsilon:G_K\to\mathbb Z_\ell^\times$.
        Every place has a Frobenius.
        For each linear ordering of places and arbitrary $\phi:v\mapsto G_K$ there is a unique $K_1$ class $x$ transferring the multivariate series whose coefficient at monomial $m$ is $\prod_{v\in\mathrm{supp}(m)}[\phi(v)]^{m(v)}$ in increasing order.
        Transfer uses a length-two finite-free resolution of the target and invertible lifts $g_0,g_1,g_2$ intertwining its two differentials and lifting multiplication by that series on the augmentation.
        The class is $[g_0][g_1]^{-1}[g_2]$.
        When every $\phi(v)$ is a Frobenius, for each level $Y$ and each layer $V$ some $Z$ is both its layer zeta function and the permutation value of $x$.
        The value condition requires a multiplicative $D$ with $D(x)=Z$ that sends every invertible matrix class to the determinant after applying the chosen permutation representation coefficientwise to all matrix blocks.
        For a curve $\varepsilon$ equals the cyclotomic character.
  \item[(18)] \phantomsection\label{clause:18.18}\phantomsection\label{data:30184}Given a hyperbolic extension, a prime $\ell$, an order of the finite places, lifts $e_{v}$ to its total group and an $L$-object $x$ for their projected family, take any finite-dimensional normed coefficient extension of $\bbQ_{\ell}$ with the stated compatible integral scalars.
        For every open normal subgroup $N$ of the total group and every rank-$d$ matrix homomorphism of its finite quotient, there are cohomology polynomials $Q_{v,i}$ for degrees $0,1,2$ and each $e_{v}$.
        Evaluation of $x$ by the induced group-ring map has the indicated Euler product with local term $Q_{v,1}/(Q_{v,0}Q_{v,2})$ in formal power series.
        The polynomials may depend on the quotient and its representation. \textup{(\hyperref[data:29527]{E18}, \hyperref[data:29580]{E19}, \hyperref[data:29608]{E22})}
  \item[(19)] \phantomsection\label{clause:18.19}\phantomsection\label{data:31624}Choose a hyperbolic extension, prime $p$, and continuous $p$-adic unit character $\varepsilon$ with the requisite $L$-object property.
        For any ordering of places, any family of Frobenius elements and any associated object $x$, an unramified-cofinitely layer yields local numerators at cofinitely many $v$.
        They are exactly the products of its Euler polynomials at primes above $v$ with variable replaced by $X$ to the residue degree.
        For odd $p$ and any coefficient identification, curve realization is equivalent both to admissibility with entire $L$-functions at every level and to admissibility with such functions analytic near \{$\operatorname{Re} (s)>2$\} together with $2$.
        These equivalences hold using $\varepsilon$ and using the cyclotomic character. \textup{(\hyperref[data:29525]{E17}, \hyperref[data:29527]{E18}, \hyperref[data:29580]{E19}, \hyperref[data:29608]{E22})}
  \item[(20)] \phantomsection\label{clause:18.20}\phantomsection\label{data:30455}Two Drinfeld pairs giving the same outer class have equal scalar and word parameters.
        At type ($0$,$3$) the admissible subgroup equals the specified Grothendieck--Teichmüller group and the tripod evaluation fixes each member.
        At every hyperbolic type the outer group is compact and totally disconnected, the surface fibre embeds with trivial centralizer and the configuration-group fibration is exact.
        The closed admissible subgroup maps to the tripod group with a section, with the stipulated compatibility on forgetting one puncture.
        The closure of mapping classes lies in the dual group, with equality at genus zero.
        Over any characteristic-zero field, an embedding of the algebraic numbers in its closure exists.
        Every such embedding gives an Ihara homomorphism to the tripod group, trivial precisely on automorphisms fixing the embedded algebraic numbers, a closed $L$-subgroup with the prescribed dual kernel and a splitting parameter.
        Curve extensions of hyperbolic type with rational cusps realize compatible outer parameters.
  \item[(21)] \phantomsection\label{clause:18.21}\phantomsection\label{data:35706}For every \hyperref[clause:18.09]{smooth curve in this sense} over a characteristic-zero field there exists a geometric base point and a completion of some type $(g,n)$.
        Every base point yields an identifying extension, and its type agrees with that of each completion.
        Hyperbolicity is equivalent to $2g+n>2$ under these identifications.
        A completion adding rational points gives rational cusps, and in hyperbolic type it gives the stipulated parameter.
        For a proper curve the genus is a natural $g$ and $g\ge 2$ gives the parameter of type $(g,0)$.
        For each typed completion there is a finite base extension with that same type and rational added points, yielding the parameter in hyperbolic type.
  \item[(22)] \phantomsection\label{clause:18.22}\phantomsection\label{data:30738}For each $g\ge 2$ and prime $p$ there exist a curve of genus $g$ in the indicated model and a pro-surface group of that type.
        For every such group $P$ the spectral decomposition holds for all sufficiently large $k$, with the threshold allowed to depend on $P$.
        The curve-indexed summands are nonzero, intertwining between distinct classes vanishes, and evaluations at pairwise nonisomorphic marked curves are linearly independent.
        The space attached to a curve action is a line over its number field and for a noncurve action it is zero.
        Every cusp function satisfies the specified cusp condition and, for every rational prime $\ell$ and every field embedding $\iota:\overline{\bbQ}\hookrightarrow\bbC_\ell$, its $\iota$-adic supremum norm is finite. This prime is independent of the surface prime $p$. Each specified translate exists uniquely.

        \phantomsection\label{test:30717}\emph{Bounds, height and decomposition.} For each $g\ge2$ and prime $p$ there is both a genus-$g$ curve and a pro-$p$ surface group.
        For each such group $P$ the following hold for all sufficiently large $k$.
        Write $V_C$ for the span of evaluations in the curve class $C$.
        A functional is bounded iff it belongs to $\sum_C V_C$, and bounded iff it has finite height.
        The sum is direct and every $V_C\ne0$.
        Equivariant linear maps between distinct summands vanish.
        Isomorphic marked curves give proportional evaluations for all frames.
        Each evaluation admits every specified translate on a transported curve, and evaluations chosen on a finite list of pairwise nonisomorphic marked curves are linearly independent.
        Each field isomorphism between two marked curves is the unique isomorphism induced between them by some pair of automorphisms $(\alpha,\sigma)$.
        For every outer action of a number field $K$, the fixed form space is $K\Lambda$ for some nonzero $\Lambda$ in the curve case, and $\{0\}$ otherwise.
        Each element of the span of cusp forms is a cusp form and has finite $\sup$-norm for every independent prime $\ell$ and every $\iota:\overline{\mathbb Q}\to\mathbb C_\ell$.
        For every pair $(\alpha,\sigma)$ each cusp form has a unique translate.

        Specifically $\|f\|_\iota=\sup_X\inf_{q\text{ in the }\iota\text{-unit ball of frames on }X}|\iota(f(X,q))|$.
        A cusp form has weight $k$, is regular at some open normal level, and has finite norm at each complex embedding.
        A functional has bound $c$ at $\iota$ if $|\iota(\Lambda f)|\le\max(c,0)\|f\|_\iota$ for every cusp form.
        Global boundedness requires one real $c$ and one finite set of primes $S$, bound $c$ at every complex embedding and at all embeddings above $S$, and bound $1$ at all other finite embeddings.
        A local height bound $h$ requires a left-invariant probability $\mu$ on $G_\mathbb Q$ and integrable $b\ge0$ with $\int b\,d\mu\le h$ such that the bound at $\iota\tau$ is $e^{b(\tau)}$ almost everywhere.
        Finite height requires some complex embedding and bound, and a summable real sequence $h_\ell$ with some embedding into $\mathbb C_\ell$ realizing the bound $h_\ell$ for each prime.

        \phantomsection\label{test:30565}\emph{Markings, curves and descended actions.} A curve here has $F/\overline{\mathbb Q}$ finite over $\overline{\mathbb Q}(x)$ for some transcendental $x$, and its holomorphic one-forms have rank $g$.
        A marking gives $E/F$ with Galois group $P$, open point stabilizers, and trivial stabilizer in $P$ for each proper valuation ring of $E$ containing the constants.
        A frame consists of $x$ and $3g-3$ coefficients giving a basis $u_i(dx)^2$ of holomorphic quadratic differentials in the source's differential construction.
        A frame belongs to the $\iota$-unit ball if on every permitted disc arc the constant coefficient of every such differential has norm at most one.
        A marked isomorphism $e:F\simeq F'$ extends to an equivariant isomorphism of the covering fields and fixes the prescribed constant field and $P$ actions; more generally, inducing $(\alpha,\sigma)$ means $e|_{\overline{\mathbb Q}}=\sigma$ and $e'(\gamma y)=\alpha(\gamma)e'(y)$.
        In contrast, the index $C$ of the curve-class summand uses existence of a ring isomorphism of the underlying fields.
        Its field of moduli is the intersection of the fixed fields of all automorphisms of the constants extending to its function field.

        For an outer action over $K$, the curve criterion asks for some such marking and subfield $F_0\subset F$ intersecting the constants in $K$, such that $F_0$ and the constants generate $F$ as a field.
        For every $\sigma\in G_K$ some automorphism of $F$ fixes $F_0$ pointwise and induces the given action on $P$ together with $\sigma$ on constants.
        The associated space consists precisely of bounded functionals fixed under every such simultaneous translate.
  \item[(23)] \phantomsection\label{clause:18.23}\phantomsection\label{data:35655}For each genus $g\ge 2$ and prime $p$, every pro-surface group $P$ of this type satisfies the following for all sufficiently large $k$.
        Every curve can be marked and framed and has number field of moduli.
        Each functional has a unique translate for each specified action.
        The summand indexed by a curve class is stable, with the equivariant endomorphisms on a marked summand exactly the embedded field of moduli acting as scalars on its evaluations.
        Its equivariant images in a bounded subspace remain in that summand.
        A decomposition of it as a direct sum of disjoint stable subspaces has one summand zero.

        \phantomsection\label{test:35641}\emph{Multiplicity one and the coefficient field.} Again fix $g\ge2$, prime $p$ and a pro-$p$ surface group.
        Eventually in $k$ every curve has a marking and frame, and its field of moduli is a number field.
        Every functional admits one translate for each $(\alpha,\sigma)$.
        Each curve-class summand $V_C$ is stable.
        For every marked representative $X$ there is an injective ring map from its field of moduli into $\mathrm{End}_{\overline{\mathbb Q}}(V_C)$ whose image is exactly the equivariant endomorphisms.
        On every evaluation at $X$, the image of $c$ acts by multiplication by $c$.
        For every bounded subspace $W$ (every member is bounded), an equivariant $T:V_C\to W$ has image in $V_C$.
        If $V_C=W+W'$ with $W,W'$ stable and disjoint, then $W=0$ or $W'=0$.
  \item[(24)] \phantomsection\label{clause:18.24}\phantomsection\label{data:30478}There is an embedding of the algebraic numbers in $\bbC$ into the chosen algebraic closure of $\bbQ$.
        For every such embedding the Ihara relation is the graph of a topological isomorphism from $\operatorname{Gal} (\overline{\bbQ} /\bbQ)$ to the specified Grothendieck--Teichmüller subgroup of the outer automorphism group of the tripod.
        For each hyperbolic $(g,n)$, first projection gives a topological isomorphism from the indicated $L$-subgroup in the product with $\operatorname{Gal} (\overline{\bbQ} /\bbQ)$ onto the admissible outer automorphisms of the pro-surface group. \textup{(\hyperref[data:29525]{E17})}
  \item[(25)] \phantomsection\label{clause:18.25}\phantomsection\label{data:37110}For every prime $p$ and every $g\ge 2$, a marked profinite extension $X$ of the absolute Galois group whose geometric kernel has the specified pro-$p$ surface presentation is realized by a smooth proper geometrically connected curve over the number field if it is unramified in the outer-action sense at cofinitely many places and admits the required curve realization over each completion above $p$. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:29599]{E20}, \hyperref[data:36080]{E24}, \hyperref[data:36097]{E25}, \hyperref[data:36104]{E27})}
  \item[(26)] \phantomsection\label{clause:18.26}\phantomsection\label{data:36108}For every prime $p$, genus $g\ge 2$ and marked profinite extension of the absolute Galois group with pro-$p$ surface kernel, global realization by a smooth proper geometrically connected curve implies outer unramifiedness at cofinitely many places and local curve realization after an appropriate closure embedding at each place above $p$. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:29599]{E20}, \hyperref[data:36080]{E24}, \hyperref[data:36097]{E25}, \hyperref[data:36104]{E27})}
  \item[(27--28)] \phantomsection\label{clause:18.27}\phantomsection\label{clause:18.28}Fix any prime $p$, natural number $g\ge2$ and number field $K$ for (27)--(31).
        There exists a marked profinite extension of $G_K$ whose kernel is a pro-$p$ surface group of genus $g$ and which is geometric in the closed pro-$p$ sense.
        The \hyperref[data:36080]{surface-group condition} and the \hyperref[data:36104]{geometric condition} apply to both examples.
  \item[(29--31)] \phantomsection\label{clause:18.29}\phantomsection\label{clause:18.30}\phantomsection\label{clause:18.31}There also exists a marked extension over the same $K$ with pro-$p$ surface kernel of the same genus $g$, unramified at every finite place in the outer-action sense, which fails the geometric test.
        The first existential supplies its own extension. \hyperref[data:36080]{E24}, \hyperref[data:36101]{E26}, \hyperref[data:36104]{E27}.
  \item[(32)] \phantomsection\label{clause:18.32}\phantomsection\label{data:37205}Over any number field and for every prime $p$, suppose the geometric group has a hyperbolic pro-$p$ surface presentation with the prescribed conjugacy classes of cusp subgroups, and the cuspidal elements are stable under conjugation in the total group.
        Outer unramifiedness at cofinitely many places and a cusp-compatible curve at each completion above $p$ imply existence of a global smooth separated quasi-compact geometrically connected curve inducing the specified geometric quotient and cusp-inertia images. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:36425]{E39}, \hyperref[data:36438]{E40})}
  \item[(33)] \phantomsection\label{clause:18.33}\phantomsection\label{data:36446}For a prime $p$ and a pro-hyperbolic extension over $K$, a global smooth separated quasi-compact geometrically connected curve realizing the extension and its cusp-inertia images gives outer unramifiedness at cofinitely many places and the same cusp-sensitive curve realization over each completion above $p$ for some closure embedding. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:36425]{E39}, \hyperref[data:36438]{E40})}
  \item[(34)] \phantomsection\label{clause:18.34}\phantomsection\label{data:36450}For each prime $p$ and each pro-hyperbolic extension over a number field $K$, any two curves over $K$ realizing the extension with its cusp-inertia data along the identity embedding are isomorphic over $K$.
        This clause asserts existence of an isomorphism for every such pair. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:36425]{E39})}
  \item[(35)] \phantomsection\label{clause:18.35}\phantomsection\label{data:36454}For every prime $p$ and $g$,$n$ with $2g+n>2$ there is one number field carrying two pro-hyperbolic extensions of the same pro-type $(g,n)$.
        One is realized by a punctured curve.
        The other is unramified in the specified outer-action sense at every finite place and admits no such curve. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:36101]{E26}, \hyperref[data:36425]{E39}, \hyperref[data:36438]{E40})}
  \item[(36)] \phantomsection\label{clause:18.36}\phantomsection\label{data:36304}Fix $g\ge 2$, prime $p\ge 4g-1$, a profinite $G$, a full symplectic-similitude representation $\rho$ and a level-one extension $X$ lying over it.
        Every lift has an integral family.
        Each integral unimodular family $V$ agrees at every allowed normal subgroup with the family of some lift, and every lift realizing this agreement is isomorphic to that lift over $X$.
        For each nontrivial kernel character with open kernel, its member in $V$ is an irreducible character of its stabilizer of degree $2g-2$. \textup{(\hyperref[data:36189]{E31}, \hyperref[data:36194]{E32}, \hyperref[data:36198]{E33}, \hyperref[data:36204]{E34}, \hyperref[data:36265]{E35}, \hyperref[data:36281]{E36})}
  \item[(37)] \phantomsection\label{clause:18.37}\phantomsection\label{data:36313}At level $k\ge 2$ and $g\ge 2$ for prime $p\ge 4g-1$, take any profinite $G$, full representation $\rho$ and $X$ over it.
        Each lift gives an integral family.
        For every integral $V$ there is a lift unique up to isomorphism among lifts whose families are generic twists of $V$.
        For each allowed cover the generic stabilizer characters of $V$ are irreducible of degree ($2g-2$) times the subgroup index of the cover in the kernel. \textup{(\hyperref[data:36189]{E31}, \hyperref[data:36194]{E32}, \hyperref[data:36198]{E33}, \hyperref[data:36204]{E34}, \hyperref[data:36265]{E35}, \hyperref[data:36281]{E36}, \hyperref[data:36292]{E37})}
  \item[(38)] \phantomsection\label{clause:18.38}\phantomsection\label{data:36332}For every prime $p$, genus index $g$ and profinite $G$, every extension of $G$ by the pro-$p$ surface group admits a cone on some chain of levels.
        Conversely, every such chain has a cone from an extension.
        For any other cone over that same chain there is a topological group isomorphism of the two source groups commuting with their maps at every level.
        The statement provides an isomorphism without asserting uniqueness of the map. \textup{(\hyperref[data:36150]{E28}, \hyperref[data:36169]{E30}, \hyperref[data:36324]{E38})}
  \item[(39)] \phantomsection\label{clause:18.39}\phantomsection\label{data:36529}Fix a prime $p$, genus $g\ge 2$ and a profinite group $G$.
        For kernel the pro-$p$ surface group, and separately for its quotient by each kth derived subgroup with $k\ge 2$, every extension of $G$ induces a continuous outer action, and every continuous outer action is induced by some extension.
        Two extensions inducing specified actions are isomorphic over $G$ exactly when the actions are conjugate by one fixed outer automorphism. \textup{(\hyperref[data:36150]{E28})}
  \item[(40)] \phantomsection\label{clause:18.40}\phantomsection\label{data:36534}For each $p$ and $g\ge 2$ there exist a profinite group $G$ and a full rank-$2g$ symplectic-similitude representation $\rho$ over $\bbZ_{p}$.
        An extension by the pro-$p$ surface group lies over this representation, and for every $k\ge 1$ there is a level-$k$ object lying over the same $\rho$ with a lift.
        Each level is existentially quantified after $k$. \textup{(\hyperref[data:36150]{E28}, \hyperref[data:36169]{E30}, \hyperref[data:36189]{E31}, \hyperref[data:36194]{E32}, \hyperref[data:36204]{E34})}
  \item[(41)] \phantomsection\label{clause:18.41}\phantomsection\label{data:36776}Over a number field fix a coefficient identification, $g\ge 2$, prime $p\ge 4g-1$ and level $k\ge 1$.
        Suppose $\rho$ is a full cyclotomic similitude representation, $X$ lies over it and $\pi$ satisfies the eigenform predicate for these data.
        There is one lift up to isomorphism among those matching $\pi$ up to twist.
        For each cover, generically in its subgroup characters each component whose type contains that character has length one.
        At level one every component whose type acts nontrivially on the kernel has length one. \textup{(\hyperref[data:36189]{E31}, \hyperref[data:36194]{E32}, \hyperref[data:36198]{E33}, \hyperref[data:36204]{E34}, \hyperref[data:36281]{E36}, \hyperref[data:36659]{E41}, \hyperref[data:36668]{E42})}
  \item[(42)] \phantomsection\label{clause:18.42}\phantomsection\label{data:36786}Over a number field with coefficient identification, $g\ge 2$ and $p\ge 4g-1$, take a full cyclotomic $\rho$ and a lift of a level lying over it.
        At level one an eigenform matching the lift exists exactly when its family is unimodular and it has Weil layers.
        At every level $k\ge 2$ existence of a matching eigenform is equivalent to its having Weil layers alone. \textup{(\hyperref[data:36189]{E31}, \hyperref[data:36194]{E32}, \hyperref[data:36204]{E34}, \hyperref[data:36281]{E36}, \hyperref[data:36659]{E41}, \hyperref[data:36668]{E42})}
  \item[(43)] \phantomsection\label{clause:18.43}\phantomsection\label{data:36795}For two form towers over the same cyclotomic full representation, coefficient identification, genus $g\ge 2$ and $p\ge 4g-1$, a bijective group homomorphism of the prescribed surjection type exists from level zero of the second tower to level zero of the first.
        At each $k$ every such identification for which the second form extends the first lifts to an identification at $k+1$ commuting with the downward maps. \textup{(\hyperref[data:36204]{E34}, \hyperref[data:36659]{E41}, \hyperref[data:36668]{E42}, \hyperref[data:36723]{E43})}
  \item[(44)] \phantomsection\label{clause:18.44}\phantomsection\label{data:36805}For fixed cyclotomic full representation over a number field, coefficient identification, $g\ge 2$ and $p\ge 4g-1$, every form tower has a cone from a Galois action lying over $\rho$, matching at all levels up to twist. A Galois action is a limit of a normalized form tower precisely when it lies over $\rho$, has a unimodular family and has Weil layers.
        For any pair of normalized towers and their respective limits, tower isomorphism is equivalent to isomorphism of the two actions. \textup{(\hyperref[data:36204]{E34}, \hyperref[data:36659]{E41}, \hyperref[data:36668]{E42}, \hyperref[data:36723]{E43}, \hyperref[data:36733]{E44}, \hyperref[data:36736]{E45}, \hyperref[data:36754]{E46}, \hyperref[data:36766]{E47})}
  \item[(45)] \phantomsection\label{clause:18.45}\phantomsection\label{data:36815}For $g\ge 2$ and $p\ge 4g-1$, every marked profinite extension of the absolute Galois group of type $(g,0)$ realized by a curve has a quotient Galois action by the pro-$p$ surface group over the same absolute Galois group.
        For every such quotient, every coefficient identification and every full cyclotomic representation over which it lies, there is a normalized form tower having that action as limit. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:29601]{E21}, \hyperref[data:29715]{E23}, \hyperref[data:36204]{E34}, \hyperref[data:36659]{E41}, \hyperref[data:36668]{E42}, \hyperref[data:36723]{E43}, \hyperref[data:36733]{E44}, \hyperref[data:36754]{E46}, \hyperref[data:36766]{E47}, \hyperref[data:36771]{E48})}
  \item[(46)] \phantomsection\label{clause:18.46}\phantomsection\label{data:36563}For every continuous rank-$n$ representation over $\bbQ_p$ of a number-field Galois group and every coefficient identification $\iota$, the Weil-number condition is equivalent to existence of a finite collection of irreducible $\overline{\bbQ}_p$ representations satisfying the given de Rham weight-one predicate such that the characteristic polynomial of each $g$ is the product of their characteristic polynomials there.
        This is an elementwise polynomial condition on the original representation. \textup{(\hyperref[data:29525]{E17})}
  \item[(47)] \phantomsection\label{clause:18.47}\phantomsection\label{data:36839}For each number field, $g\ge 2$ and prime $p\ge 5$, there exist a curve extension of type $(g,0)$, a quotient Galois action and a full symplectic-similitude representation over which that quotient lies.
        All three data are chosen together over the original field. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:29601]{E21}, \hyperref[data:29715]{E23}, \hyperref[data:36204]{E34}, \hyperref[data:36659]{E41}, \hyperref[data:36754]{E46}, \hyperref[data:36771]{E48})}
  \item[(48)] \phantomsection\label{clause:18.48}\phantomsection\label{data:36844}For any number field, prime $p$ and $g\ge 2$, let a type $(g,0)$ curve extension admit a quotient Galois action lying over a full representation $\rho$.
        The multiplier of $\rho$ is cyclotomic. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:29601]{E21}, \hyperref[data:29715]{E23}, \hyperref[data:36204]{E34}, \hyperref[data:36659]{E41}, \hyperref[data:36668]{E42}, \hyperref[data:36754]{E46}, \hyperref[data:36771]{E48})}
  \item[(49)] \phantomsection\label{clause:18.49}\phantomsection\label{data:36849}For every number field and $g\ge 2$ with $p\ge 4g-1$ prime, an isomorphism $\overline{\bbQ}_p \simeq \bbC$ exists.
        There is one full cyclotomic representation such that every choice of this isomorphism admits a normalized form tower over that representation. \textup{(\hyperref[data:36204]{E34}, \hyperref[data:36659]{E41}, \hyperref[data:36668]{E42}, \hyperref[data:36723]{E43}, \hyperref[data:36733]{E44})}
  \item[(50)] \phantomsection\label{clause:18.50}\phantomsection\label{data:36885}For $g\ge 3$, $p\ge 4g-1$, a profinite group and a full representation whose multiplier takes a value of infinite order, suppose level zero lies over the representation and level one is asymmetric.
        Given one integral family of nonzero weights on every level, assume each is generically a twist of the downward family and they agree through pullback on all normal subgroups open in the kernel.
        At each level the given family then agrees with the downward family at every such subgroup. \textup{(\hyperref[data:36163]{E29}, \hyperref[data:36204]{E34}, \hyperref[data:36265]{E35}, \hyperref[data:36292]{E37}, \hyperref[data:36324]{E38})}
  \item[(51)] \phantomsection\label{clause:18.51}\phantomsection\label{data:36954}For every $g\ge 3$ and prime $p\ge 4g-1$ there exist a profinite $G$ and full representation with some multiplier of infinite order.
        There is an asymmetric surface-group extension lying over it with nonzero weights for the homology trace.
        There is also a chain with level zero over the representation and level one asymmetric, with integral nonzero-weight families at all levels, generically twisted from the downward families and compatible on all pullbacks of normal subgroups open in the kernel. \textup{(\hyperref[data:36150]{E28}, \hyperref[data:36163]{E29}, \hyperref[data:36169]{E30}, \hyperref[data:36204]{E34}, \hyperref[data:36265]{E35}, \hyperref[data:36292]{E37}, \hyperref[data:36324]{E38})}
  \item[(52)] \phantomsection\label{clause:18.52}\phantomsection\label{data:36915}Over a number field with $g\ge 3$, $p\ge 4g-1$ and a full cyclotomic representation, every asymmetric form tower is normalized.
        For any Galois action and cone over its chain, all forms match the corresponding cone families exactly.
        Every normal subgroup of the action open in its kernel is the full preimage of a normal subgroup at some finite level open in that level's kernel. \textup{(\hyperref[data:36163]{E29}, \hyperref[data:36204]{E34}, \hyperref[data:36659]{E41}, \hyperref[data:36668]{E42}, \hyperref[data:36723]{E43}, \hyperref[data:36733]{E44}, \hyperref[data:36754]{E46}, \hyperref[data:36911]{E49})}
  \item[(53)] \phantomsection\label{clause:18.53}\phantomsection\label{data:36925}For fixed cyclotomic full representation, $g\ge 3$ and $p\ge 4g-1$, every form tower has a limit action and each such limit is asymmetric exactly when the tower is. A Galois action is the limit of some asymmetric tower exactly when it is asymmetric, lies over the representation, has a unimodular family and has Weil layers.
        For asymmetric towers with chosen limits, isomorphism of towers is equivalent to isomorphism of limits. \textup{(\hyperref[data:36204]{E34}, \hyperref[data:36659]{E41}, \hyperref[data:36668]{E42}, \hyperref[data:36723]{E43}, \hyperref[data:36736]{E45}, \hyperref[data:36754]{E46}, \hyperref[data:36766]{E47}, \hyperref[data:36911]{E49})}
  \item[(54)] \phantomsection\label{clause:18.54}\phantomsection\label{data:36935}Under $g\ge 3$, $p\ge 4g-1$ and fixed full cyclotomic representation, suppose a type $(g,0)$ curve extension has an asymmetric quotient Galois action lying over that representation.
        There exists a form tower with this limit, and every other tower for the same input whose limit is any quotient of that same curve extension is isomorphic to it. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:29601]{E21}, \hyperref[data:29715]{E23}, \hyperref[data:36204]{E34}, \hyperref[data:36659]{E41}, \hyperref[data:36668]{E42}, \hyperref[data:36723]{E43}, \hyperref[data:36736]{E45}, \hyperref[data:36754]{E46}, \hyperref[data:36766]{E47}, \hyperref[data:36771]{E48})}
  \item[(55)] \phantomsection\label{clause:18.55}\phantomsection\label{data:36981}For every number field $K$ and $g\ge 3$ with $p\ge 4g-1$ prime, some number-field extension $L/K$ carries a marked profinite extension of $G_L$ of type $(g,0)$ realized by a curve, and an asymmetric quotient Galois action lying over a full cyclotomic representation.
        All the data after $L$ are over $L$. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:29601]{E21}, \hyperref[data:29715]{E23}, \hyperref[data:36204]{E34}, \hyperref[data:36659]{E41}, \hyperref[data:36668]{E42}, \hyperref[data:36754]{E46}, \hyperref[data:36771]{E48})}
  \item[(56)] \phantomsection\label{clause:18.56}\phantomsection\label{data:36987}For each number field $K$ and $g\ge 3$ with $p\ge 4g-1$ prime, a coefficient identification exists.
        There are a number-field extension $L/K$ and a single full cyclotomic representation over $L$ for which every coefficient identification admits an asymmetric form tower. \textup{(\hyperref[data:36204]{E34}, \hyperref[data:36659]{E41}, \hyperref[data:36668]{E42}, \hyperref[data:36723]{E43}, \hyperref[data:36911]{E49})}
  \item[(57)] \phantomsection\label{clause:18.57}\phantomsection\label{data:37132}For every prime $p$ and $g\ge 2$, assume the extension over a number field has pro-$p$ surface kernel and empty cusp set.
        Realization by a proper curve is equivalent both to the Weil-layer condition and to the automorphic-layer condition.
        Any two curves realizing the extension in the prescribed sense are isomorphic over the number field. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:29599]{E20}, \hyperref[data:36080]{E24}, \hyperref[data:36097]{E25})}
  \item[(58)] \phantomsection\label{clause:18.58}\phantomsection\label{data:37026}For an odd prime $p$ and $g\ge 2$, take an extension over a number field with the specified pro-$p$ surface kernel.
        Any two curves realizing it by the stated group identifications admit an isomorphism over the base field. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:29599]{E20}, \hyperref[data:36080]{E24})}
  \item[(59)] \phantomsection\label{clause:18.59}\phantomsection\label{data:37059}Over a number field, fix $g\ge 2$, prime $p\ge 4g-1$, coefficient identification and full cyclotomic $\rho$.
        Every normalized form tower produces a curve having the Tate-module predicate for $\rho$, and every curve with that predicate is produced by some normalized tower.
        Production means an action both realizes the curve and is a limit of the tower.
        For any two such normalized towers and curves they produce, the towers are isomorphic exactly when the curves are isomorphic over the base. \textup{(\hyperref[data:36204]{E34}, \hyperref[data:36659]{E41}, \hyperref[data:36668]{E42}, \hyperref[data:36723]{E43}, \hyperref[data:36733]{E44}, \hyperref[data:36736]{E45})}
  \item[(60)] \phantomsection\label{clause:18.60}\phantomsection\label{data:37089}With $g\ge 3$ and prime $p\ge 4g-1$, fix a number field, coefficient identification and full cyclotomic $\rho$.
        Each asymmetric tower produces an asymmetric curve in the stated sense for $\rho$, and each such curve is produced by an asymmetric tower.
        For two asymmetric towers and curves produced by them, isomorphism of towers is equivalent to isomorphism of curves over the number field. \textup{(\hyperref[data:36204]{E34}, \hyperref[data:36659]{E41}, \hyperref[data:36668]{E42}, \hyperref[data:36723]{E43}, \hyperref[data:36736]{E45}, \hyperref[data:36911]{E49})}
  \item[(61)] \phantomsection\label{clause:18.61}\phantomsection\label{data:37127}For every prime $p$, a pro-hyperbolic extension over a number field is realized by a punctured curve exactly when it has Weil layers, and exactly when it has automorphic layers.
        Every two curves realizing the group and its cusp data along the identity are isomorphic over the base. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:36425]{E39}, \hyperref[data:36438]{E40})}
  \item[(62)] \phantomsection\label{clause:18.62}\phantomsection\label{data:37186}For a pro-hyperbolic extension over a number field, fix a prime $p$ and two curves over that field, geometric base points, and continuous maps of their étale fundamental groups to the extension's total group.
        If both maps meet the pro-$p$ identification conditions, there is exactly one isomorphism of the curves over the base respecting the given identifications.
        Uniqueness concerns isomorphisms with this compatibility. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:36425]{E39})}
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Curvature of connections}\label{stmt:19}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.p_curvature_theorem} (source lines 37725--37728). See \zcref{ssec:pcurv}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:19.01}\phantomsection\label{data:35887}Let $X$ be integral and smooth over a characteristic-zero field $k$, $E$ a locally free finite-type module on $X$, and $C$ a bundle connection.
        Consider two existence statements. The first asks for a nonempty affine open $U\subset X$ and a finite basis of its module of sections on which the indicated reduction test puts every $p$-curvature in $\{0\}$. The second asks for a scheme $Y$ and a finite étale surjection $\pi:Y\to X$ trivializing $C$. These existence statements are equivalent.
        Trivialization consists of a module isomorphism of the pullback with finitely many copies of the structure module.
        In these coordinates covariant differentiation agrees with each integral derivation upstairs lifting the given $k$-derivation downstairs, on sections over every affine open.

        \phantomsection\label{test:35887}\emph{Two independent existentials for the geometric curvature test.} For each smooth integral scheme over a characteristic-zero field, a finite locally free sheaf and the given integrable connection, existence of a nonempty affine open with a basis passing the zero-curvature reduction test is equivalent to existence of a finite étale surjection with horizontal trivialization.
        For the first side a single smooth model over a finitely generated integral coefficient subalgebra has injective scalar extension and gives the indicated localization of the affine algebra.
        Derivations preserving the model have connection matrices in it.
        One prime threshold works for all such derivations $D,D'$ that satisfy $D^p=D'$ modulo $p$ on its elements, and the tested matrix $\nabla_D^p-\nabla_{D'}$ is zero modulo $p$ entrywise.
        On the second side one trivialization of the pullback intertwines the connection on every affine open with every integral derivation upstairs lifting the given base-field derivation.
        For the scalar variant 19.09 use a common $r$-tuple $y_j\in\mathbb F_p[X]$ of polynomial solutions, either independent over $\mathbb F_p[X^p]$ or of nonzero Wronskian.
        The tuple may depend on $p$ and has to exist for every prime past one threshold.
        The conclusion concerns every characteristic-zero field, every center and every actual formal solution there.
  \item[(2)] \phantomsection\label{clause:19.02}\phantomsection\label{data:35962}For a characteristic-zero field $k$, essentially finite-type extension field $L$, finite-dimensional $L$-space with basis $e$ and a connection $C$, there exists a matrix algebraic group $G$ over $L$.
        On every $L$-algebra its points are precisely the invertible maps preserving the scalar-extended span of each horizontal subspace in every permitted tensor construction.
        Its Lie algebra consists of matrices $N$ with $1+\varepsilon N$ a dual-number point of $G$.
        The model $p$-curvatures lie in this set, and it is contained in the Lie algebra of every matrix algebraic group containing those $p$-curvatures.

        \phantomsection\label{condition:35894}\phantomsection\label{test:35894}\emph{All tensor constructions and their actions.} Start with $\mathbf{1},V$ and close under dual, binary direct sum and tensor product, allowing arbitrary finite iteration.
        For $g\in\mathrm{GL}_n(S)$ the actions are respectively $1,g$, inverse transpose, block sum, and Kronecker product.
        The induced Lie actions on a matrix $N$ are $0,N$, negative transpose, block sum, and $N_1\otimes1+1\otimes N_2$.
        For each construction $c$ and subspace $W$ of its realization, horizontality means $D(w)+dc(A_D)w\in W$ for every $k$-derivation $D$ and every $w\in W$, where $A_D$ is the connection matrix in the given basis.
        For every commutative $L$-algebra $S$, a $g\in\mathrm{GL}_n(S)$ belongs to the group exactly when $c(g)w_S$ is in the $S$-span of $W_S$ for every construction, every horizontal $W$, every $w\in W$.
        The Lie algebra tests $1+\varepsilon N$ over dual numbers.
        For a field of characteristic zero, an essentially finite-type extension and a finite basis, the demanded algebraic group satisfies this test, contains the reduced $p$-curvatures in its Lie algebra and has Lie algebra contained in every alternative algebraic group's Lie algebra with that property.
  \item[(3)] \phantomsection\label{clause:19.03}\phantomsection\label{data:36015}For any characteristic-zero $k$ and essentially finite-type extension field $L$, fix finitely many rank-$n$ matrices $F_{j}$ and elements $g_{j}$ of $L$.
        The covariant derivative is $\nabla_D v=Dv+\sum_j D(g_j) F_jv$, where $D$ acts componentwise and the matrices act on the left.
        Assume its commutator realizes the Lie bracket for every pair of $k$-derivations.
        Vanishing means that for each $D$, vector and coordinate, the $p$-fold iterate of the covariant derivative for $D$ minus the operator for the $p$-fold iterate of $D$ has coordinate divisible by $p$ in some finitely generated $\bbZ$-subalgebra for all sufficiently large $p$.
        This is equivalent to existence of a finite field extension of $L$ on which the horizontal vectors for $d+\sum F_{j} \,dg_j$ span the full space.
        The integral subalgebra and threshold can depend on the test.
  \item[(4)] \phantomsection\label{clause:19.04}\phantomsection\label{data:36020}For a transcendence basis $x_{i}$ of the essentially finite-type characteristic-zero field extension and $k$-derivations $D_{i}$ with $D_{i}x_{j}=\delta _{ij}$, assume the matrices $A_{i}$ satisfy $D_{i}A_{j}+A_{i}A_{j}=D_{j}A_{i}+A_{j}A_{i}$.
        For every $i$ and pair of coordinate indices a,$b$ the a-coordinate of ($D_{i}+A_{i}$) iterated $p$ times on the bth standard vector must be divisible by $p$ in a finitely generated $\bbZ$-subalgebra for every sufficiently large prime $p$, with the witnesses inside that index triple.
        Then the connection with differential form $\sum A_{i} \,dx_i$ has a spanning set of horizontal vectors over a finite extension.
  \item[(5)] \phantomsection\label{clause:19.05}\phantomsection\label{data:36051}Over any characteristic-zero field $k$ take a nonzero polynomial $q$ and a polynomial matrix $A$ of rank size $n$.
        Assume that there exist one finitely generated $\bbZ$-subalgebra $R$ of $k$ and a bound $p_0$ such that every coefficient of every entry of the specified $p$th higher matrix is divisible by $p$ in $R$ for every prime $p\ge p_0$.
        For every extension field $K$, centre $a\in K$ and formal solution of $q(a+X)y'=A(a+X)y$, each component of $y$ is algebraic over $K[X]$.
        The centre is arbitrary.
  \item[(6)] \phantomsection\label{clause:19.06}\phantomsection\label{data:35742}Given a number field $K$, a nonzero polynomial $q$ and an $r$-square polynomial matrix $A$ over its integers, assume that for all sufficiently large rational primes $p$ every coefficient of the $p$th higher matrix is divisible by $p$.
        For every extension field $L/K$, every $a\in L$ and every power-series vector solving $q(a+X)y'=A(a+X)y$, every component is algebraic over $L[X]$.
        There is no requirement $q(a)\ne 0$.
  \item[(7)] \phantomsection\label{clause:19.07}\phantomsection\label{data:35767}For a nonzero $q$ and square matrix $A$ with polynomial entries over the integers of a number field $K$, assume entrywise coefficient divisibility by $p$ in the $p$th higher matrix for all sufficiently large rational primes.
        There is a finite extension $F$ of $K(x)$, a $K$-derivation $D$ on $F$ with $D(x)=1$ and an invertible matrix $Y$ over $F$ satisfying $q(x)D(Y)=A(x)Y$.
  \item[(8)] \phantomsection\label{clause:19.08}\phantomsection\label{data:35775}Take the same polynomial system $qY'=AY$ over the integers of a number field with $q\ne 0$.
        Suppose that for cofinitely many ideals, if the ideal is maximal the reduced system admits a square polynomial solution matrix of nonzero determinant over the residue field.
        Then some finite extension of $K(x)$ has a $K$-derivation $D$ with $D(x)=1$ and an invertible fundamental solution matrix for the system.
  \item[(9)] \phantomsection\label{clause:19.09}\phantomsection\label{data:35784}For a scalar differential equation of order $r$ with polynomial coefficients $a_{i}$ in $\bbZ [X]$ and $a_{r}\ne 0$, assume that every sufficiently large prime admits $r$ polynomial solutions after reduction.
        They must be independent over the subalgebra generated by $X^{p}$ or have nonzero Wronskian.
        For every characteristic-zero field $L$, every expansion centre in $L$ and every formal solution of the translated scalar equation, that solution is algebraic over $L[X]$.
        The scalar reduction hypothesis requires one family of $r$ polynomial solutions modulo $p$ for every prime beyond a single threshold. This same family is independent over the generated algebra or has nonzero Wronskian, according to the alternative tested.
  \item[(10)] \phantomsection\label{clause:19.10}\phantomsection\label{data:36372}For a locally free finite-type sheaf with connection on a smooth integral scheme over a characteristic-zero field, fix any nonempty affine open and a finite basis for the sections.
        At least one model of that based connection exists.
        For every defining model on this open, zero $p$-curvatures for the global connection are equivalent to the model $p$-curvatures lying in \{$0$\} in the chosen basis.
  \item[(11)] \phantomsection\label{clause:19.11}\phantomsection\label{data:36380}Given a connection on a finite-dimensional space over an essentially finite-type extension field, two bases and a matrix subspace in the first basis, some defining model exists in the second basis.
        For every such model, containment of $p$-curvatures in the original subspace is equivalent to model containment in that subspace conjugated by the change-of-basis matrix from the first coordinates to the second.
  \item[(12)] \phantomsection\label{clause:19.12}\phantomsection\label{data:36388}For every field $L$, rank size $n$ and matrix algebraic group $G$ in the specified sense, the set of matrices $N$ for which $1+\varepsilon N$ belongs to $G$ over the dual numbers is the underlying set of an $L$-linear subspace of $n$-square matrices.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{The repeated Ramanujan assertion}\label{stmt:20}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.ramanujan} (source line 37730). See \zcref{ssec:aliases}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:20.01}The entire assertion in \S\ref{stmt:03}, including all its ancillary clauses and their respective hypotheses.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Purity, reciprocity and Hasse--Weil}\label{stmt:21}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.riemannForMotives} (source line 37732). See \zcref{ssec:aliases}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:21.01}The entire assertion in \S\ref{stmt:06}, including all its ancillary clauses and their respective hypotheses.
  \item[(2)] \phantomsection\label{clause:21.02}The entire assertion in \S\ref{stmt:10}, including all its ancillary clauses and their respective hypotheses.
  \item[(3)] \phantomsection\label{clause:21.03}The entire assertion in \S\ref{stmt:17}, including all its ancillary clauses and their respective hypotheses.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Reciprocity and Hasse--Weil}\label{stmt:22}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.automorphyOfMotives} (source line 37734). See \zcref{ssec:aliases}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:22.01}The entire assertion in \S\ref{stmt:10}, including all its ancillary clauses and their respective hypotheses.
  \item[(2)] \phantomsection\label{clause:22.02}The entire assertion in \S\ref{stmt:17}, including all its ancillary clauses and their respective hypotheses.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{The two assertions on zeros}\label{stmt:23}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.grandRiemann} (source line 37736).\par See \zcref{ssec:aliases}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:23.01}The entire assertion in \S\ref{stmt:04}, including all its ancillary clauses and their respective hypotheses.
  \item[(2)] \phantomsection\label{clause:23.02}The entire assertion in \S\ref{stmt:11}, including all its ancillary clauses and their respective hypotheses.
        In particular \hyperref[clause:11.06]{the pole multiset assertion} retains both its oscillatory prime sum and its separate logarithmic mean.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{The two assertions on the eigenvalue one quarter}\label{stmt:24}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.eigenvalueOneQuarter} (source line 37738). See \zcref{ssec:aliases}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:24.01}The entire assertion in \S\ref{stmt:07}, including all its ancillary clauses and their respective hypotheses.
  \item[(2)] \phantomsection\label{clause:24.02}The entire assertion in \S\ref{stmt:15}, including all its ancillary clauses and their respective hypotheses.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Internal points and spectral zeros}\label{stmt:25}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.points_are_zeros_definition} (source line 37753). See \zcref{ssec:points}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:25.01}\phantomsection\label{data:19018}A large world admitting a theta and an element with nonzero double has some ground-field scalar structure.
        For any specified scalar structure, sheaves and places, and every cover of a Lie flow, all internal points are determined by their values on the line.
        Commuting endomorphisms satisfying $y^{2}=x^{3}-x$ with admissible bundle graphs give rational points.
        Independent rational pairs have a unique rational sum, and turns and the specified translates of rational points exist, the Tate-height quotient converges to the canonical height, and some $H^{1}$-datum exists.
        For every such $h$, the indicated commuting curve pairs span densely.
        The irreducible parts of this Hilbert realization span densely. The multiplicity of each part is bounded by its uniquely defined order, and the spectral counts of the realization are bounded by the analytic orders of the completed $\zeta$.
        There is a curve and a sharp approximation to every vector.
        A cup product exists, unique up to unit phase, with the stated translation covariance.
        It is represented by a conjugate-linear contraction commuting with the flow, isometric and squaring to $-1$ on the indicated saturated conjugate components. \textup{(\hyperref[data:10215]{E1}, \hyperref[data:10655]{E3}, \hyperref[data:10684]{E4}, \hyperref[data:10730]{E5}, \hyperref[data:10918]{E6}, \hyperref[data:11103]{E7}, \hyperref[data:11768]{E8}, \hyperref[data:11873]{E9}, \hyperref[data:18719]{E14}, \hyperref[data:18726]{E15}, \hyperref[data:18879]{E16})}

        \phantomsection\label{test:18979}\emph{Determination by the line and cup-product rank formula.} All internal points are determined by their line.
        For commuting endomorphisms $x,y$ solving $y^2=x^3-x$, their two graph witnesses must lie in the cover field and both be bundles for existence of a rational point with coordinates $x,y$.
        Rational independent point-lines have a unique rational sum.
        For an alternating complex bilinear form $\omega$ and $\varepsilon\in\{-1,1\}$, each curve, presentation and pair of sharp families for tuples $u,v$ supported outside the curve on the prescribed countable $S$ disjoint from $gS$ gives some $w_0$.
        At every $w,w'\ge w_0$ the hyperfilter limit of the ranks of its section spaces is

        \begin{gather*}
          (w-2\sum_j\|u_j\|^2)(w'-2\sum_j\|v_j\|^2)-4\sum_{j,l}\Re\!\left(\langle u_j,u_l\rangle\langle v_l,v_j\rangle+\varepsilon\overline{\omega(u_j,u_l)}\omega(v_j,v_l)\right).
        \end{gather*}

        For every pair $(\omega,\varepsilon)$ satisfying this test one obtains a conjugate-linear contraction $J$ with $\omega(u,v)=\langle Ju,v\rangle$ and $JU_z=U_zJ$.
        On the sum of the two conjugate components whose multiplicities both attain the common order $m$, $J$ is isometric and squares to $-1$.
        Under these same hypotheses $m>0$ forces $\varepsilon=1$.
  \item[(2)] \phantomsection\label{clause:25.02}\phantomsection\label{data:19023}Fix a characteristic-zero ground field, a large world with sheaves, places and the indicated scalar action, and a cover of a Lie flow.
        If the world satisfies the hardness condition, then for every inner-product space and $H^{1}$-datum $h$, the multiplicity of each irreducible with assigned order $m$ equals $m$ and the spectral multiplicity at $s$ equals the analytic order of completed $\zeta$ there.
        Each pair ($\omega$,$\varepsilon$) satisfying the cup-product conditions admits a conjugate-linear isometric equivalence $J$ with $\omega(u,v)=\langle Ju,v\rangle$ and $J^{2}u=-u$. \textup{(\hyperref[data:10215]{E1}, \hyperref[data:10655]{E3}, \hyperref[data:10684]{E4}, \hyperref[data:10730]{E5}, \hyperref[data:10918]{E6}, \hyperref[data:11103]{E7}, \hyperref[data:11768]{E8}, \hyperref[data:11873]{E9}, \hyperref[data:18719]{E14}, \hyperref[data:18726]{E15}, \hyperref[data:18879]{E16})}

        \phantomsection\label{test:18831}\emph{Flags, distortion and the Gaussian lower bound.} Hardness of $L$ means that a single $C>0$ works for every sufficiently large $n$.
        Choose $R\ge n$, neutral subspaces $H_\pi$ indexed by $\pi\in S_R$ with $\sum_\pi\mathrm{rk}(H_\pi)=1$, and additive $p_\pi$ taking values in $H_\pi$ with $\sum_\pi p_\pi(x)=x$ for all $x$.
        There is a finite flag $F$ with neutral levels and level law supported in $[0,1]$.
        For every pair of flags $A,B$ on the bit cube satisfying $A_u=F_u^{\{0,1\}^R}$ and $x\in A_u\iff (b\mapsto\sum_\pi p_\pi(x(b\circ\pi)))\in B_u$ at all levels, $d_2(A,B)/\sqrt{2^R}\le C/\sqrt n$.
        For every $i,j,u$ and $x\in F_u$, $\sum_{\pi(i)=j}p_\pi(x)\in F_{u-C/\sqrt R}$.

        Consider any assignment of flags with $\Phi(f)_u=\bigvee_{\pi:f(\pi)\ge u}H_\pi$. For two independent standard real Gaussian arrays put
        \begin{gather*}
          f_\xi(\pi)=R^{-1/2}\sum_{i=1}^R\sum_{a=1}^n \xi_{0ia}\xi_{1,\pi(i),a}\tx{.}
        \end{gather*}
        The required direction is $\mathbb E[-\mathrm{pair}(F,\Phi(f_\xi))-\mathrm{pair}(F,\Phi(-f_\xi))]\ge\sqrt n/C$.
        In 25.02 these data are a hypothesis on the world.
        In 25.03 one world supplies these data and sheaves, places, largeness, a characteristic-zero ground field with scalar action, theta, Lie flow and a cover whose field is the theta field.
  \item[(3)] \phantomsection\label{clause:25.03}\phantomsection\label{data:19042}One world $L$ is required to satisfy both hardness and the example condition.
        In this same world there are sheaves, places, largeness, a characteristic-zero ground field with its module and scalar structures, a theta, a flow and a cover.
        The flow is Lie and the field of the cover equals the theta field. \textup{(\hyperref[data:10215]{E1}, \hyperref[data:10655]{E3})}
        The single world satisfies both the example requirements and all the \hyperref[test:18831]{distortion and Gaussian inequalities}.
  \item[(4)] \phantomsection\label{clause:25.04}\phantomsection\label{data:37238}For every ground field $k$ in the source's sense, every bundle of subspaces in a finite coordinate space has a presentation, as does the distinguished line.
        Now take a large world with its sheaves, places and scalar action, a cover of a Lie flow, an inner-product space $H$ with $H^{1}$-data $h$, and a curve $C$ of that cover.
        There are a countable set $S$ of sites containing the sites of $C$ and a permutation moving $S$ disjointly off itself.
        For every $n$ and $u_1,\ldots,u_n\in H$ there is a sequence of tuples of rational points $(P_{r,1},\ldots,P_{r,n})$ indexed by $r\in\bbN$. For each $j$ their classes converge to $u_j$ and their naive heights converge to $\|u_j\|^2$ along the specified filter on $\bbN$. For every $r,j$ the point line is supported on $S$ with the curve's sites removed. At each stage $r$ the lines for distinct $j$ are pairwise independent. $S$ and the permutation are common to all tuples. \textup{(\hyperref[data:10215]{E1}, \hyperref[data:10655]{E3}, \hyperref[data:10684]{E4}, \hyperref[data:10730]{E5}, \hyperref[data:10918]{E6}, \hyperref[data:11103]{E7}, \hyperref[data:11768]{E8}, \hyperref[data:18719]{E14}, \hyperref[data:18726]{E15}, \hyperref[data:18879]{E16})}

        \phantomsection\label{test:18974}\emph{Simultaneous sharp approximants.} After fixing the world with its listed structures, the Lie cover, $H,h$ and curve $C$, there is a countable $S$ containing the sites of $C$ and one site permutation $g$ with $S\cap gS=\varnothing$.
        For every $n$ and tuple $u_j\in H$, there exist rational $P_{rj}$ such that along the distinguished hyperfilter in $r$, $\operatorname{cls}P_{rj}\to u_j$ and $\mathrm{naive}(P_{rj})\to\|u_j\|^2$ for each $j$.
        At each $r$ every point-line is supported on $S\setminus\mathrm{sites}(C)$, and each pair with distinct indices is independent.
        Support on $A$ means stabilization by every permutation fixing a countable subset $T\subseteq A$ pointwise for some $T$.
        Two lines are independent if some set supports one and its complement supports the other.
        The earlier presentation of the elliptic curve and the sequence of point tuples serve different assertions.

        \phantomsection\label{test:37238}\emph{Type of the simultaneous witness.} The first conjunct requires bundle and line presentations.
        The final existential instead has type $P:\mathbb N\to\{1,\ldots,n\}\to\mathrm{Point}(k,L)$, after the common countable $S$ and permutation $g$ and after the tuple $u$.
        Each coordinate is rational at every index, its classes and naive heights converge along the fixed hyperfilter to $u_j$ and $\|u_j\|^2$, and its point-line has the stagewise support and pairwise independence required at 18969--18977.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Shtukas and Frobenius scaling}\label{stmt:26}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.shtukas_definition} (source line 37755). See \zcref{ssec:shtuka}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:26.01}The indexed noise realizations exist.
        There are one base $B$, a measurable conull system of sites $S$ for its zones, and a heighted place system $W$ with a realization in $S$.
        For this same $W$ the reductions obey Frobenius scaling, every eligible representation has the trace and lattice-box realization, the integral Lang assertion holds, and every input motive in the positivity clause has its required nonnegative values.
        The data, finite free factorization, range of the scaling law, quantified indices and prime restrictions in these assertions are given in \S\ref{ssec:shtuka}.
        In the scaling law take a nonempty finite set of indices, a level with exceptional primes $S_0$ and open normal subgroup $H$ containing inertia at every prime outside $S_0$, a nonnegative weight $d$ locally constant under an open subgroup, supported over finitely many primes and of integral one and a family of flags $C$.
        Both $d$ and $C$ are $H$-invariant and every $C_v$ has height zero.
        A good prime is prime, at least five, and outside $S_0$.
        Take a good $p$ distinct from each prime supporting $d$, with every such prime also good.
        For $s>0$ and $\sigma\in G_{\bbQ}$ put
        \begin{gather*}
          h_s(\sigma)=s^{-1}\operatorname{HN}\!\bigl(v\mapsto s\,d(\sigma^{-1}v)\,C_{\sigma^{-1}v}\bigr).
        \end{gather*}
        At each $\omega$ of characteristic $p$, reduction at height zero gives the same flag for $h_{ps}(\operatorname{Frob}_\omega^{-1}\sigma)$ and $h_s(\sigma)$.
        For the trace assertion, use a nonzero finite-dimensional rational $\ell$-adic space with its compatible integral scalar action and a semisimple number-field Galois representation with the bound $|a|\le Cq_v^\theta$ on an integer $a$ equal to the whole-space trace of every arithmetic Frobenius at $v$, for cofinitely many $v$, $\theta\ge0$.
        One $\bbZ_\ell$-linear trace on the span of the image, equal there to matrix trace, and one system of boxes $Z(s)$ work for every ultrafilter index and every family of scales $s_i>0$ for all $i$.
        The boxes form a low lattice, agree modulo each indexed modulus after scale change of size zero, and give lattices in the fibres at Frobenius. Conjugation by $F_i^{j_i}$ carries the boxes at $p_i^{j_i}s_i$ to those at $s_i$ with bound zero, and its inverse carries them back with the same bound.
        At primes of size at most $a$, Frobenius has bound $\theta a$. Any other low lattice satisfying this short-vector test agrees at every indexed modulus.
        The identity has bound zero. Product bounds add.
        A family $x$ has bound $a$ exactly when $y\mapsto\operatorname{tr}(yx)$ has bound $a$.
        In the positivity assertion the traced $\bbZ_2$-algebra has a trace-preserving linear anti-involution $d$, an action with scalar products $\rho(g)d(\rho(g))$, the scalar $p^2$ at the designated good Frobenii, and integral Frobenius traces bounded by $Cp$ for large eligible $p$.
        Fix a good spot whose Frobenius belongs to the group.
        Take $x_i$ eventually commuting with it and satisfying the weight-zero bound after transport at almost every anchored place, and negligible integers $q_i$ with $\operatorname{tr}(d(x_i)x_i)-q_i$ in the indexed multiple ideal for every modulus.
        Then $q_i\ge0$ eventually.

        \phantomsection\label{test:28344}\emph{Indexed noise, finite-prime guards and scale bounds.} For every index with its filter, family of systems and fibre $\phi$, there is an additive functor $E$ on indexed abelian groups, written $f\mapsto E(f)$ on maps, and a subgroup $N(Y)\subseteq E(X)$ for each family of flags $Y$ on $X$.
        Maps equal eventually induce equal maps.
        If eventually $\ker g_i\subseteq\operatorname{im}f_i$ then $\ker E(g)\subseteq\operatorname{im}E(f)$.
        Each $E(X)$ has designated subgroups and a real dimension, with zero designated of dimension zero, finite joins and meets designated, the modular dimension identity, and strict increase under proper inclusion of designated subgroups.
        Images of designated groups are designated, as are $A\cap E(f)^{-1}(B)$ for designated $A,B$.
        One has

        \begin{gather*}
          \dim E(f)(A)+\dim(A\cap\ker E(f))=\dim A.
        \end{gather*}

        For every state $Y$, $N(Y)$ is designated and $\dim E(f)(N(Y))=\phi.\mathrm{rk}(Y,f)$.
        For two states $f$ is a morphism exactly when it sends $N(Y)$ into $N(Y')$.
        For direct sums, membership in $N(Y\oplus Y')$ is equivalent to membership of both projections in the two corresponding groups.

        The scaling weight is nonnegative, locally constant under some open Galois subgroup, supported above finitely many rational primes, and has integral one.
        The level $(H,S_0)$ has $H$ open normal containing all inertia outside $S_0$.
        The trace and short-vector tests range over all sequences of primes of the specified size bound which are eventually $>3$, do not divide the discriminant, and have trivial representation inertia at every place above them.
        For almost every sequence of places in the designated nearly filter and all moderate matched Frobenius families, the Frobenius short-vector bound is $\theta a$.
        Competing low lattices satisfying this test must agree in the generic fibre for all indexed moduli $n$, and all $t\le n$.
        The scale family in the representation law is positive at every index, and the trace and box family precede all scales.
        In the Lang test, for every $T>0$ a $\nu_0$ precedes moduli $t\le n$ of power sizes $T,\nu$ with $\nu\ge\nu_0$.
        Every scale $s_i\ge1$ at all indices with $s_i\le\mathrm{char}(\omega_i)$ eventually must give the same partial kernel at $(n,t)$ as scale one.
        Under this and the smallness, good-place, eventual surjectivity, commutation and closedness hypotheses, one finite list of generators and height offsets works for every final threshold.
        In the partial-reduction premise of the integral Lang assertion every $s_i$ is at least one, while the upper bound $s_i\le\mathrm{char}(\omega_i)$ holds on a set in the ultrafilter.
  \item[(2)] \phantomsection\label{clause:26.02}Independently of the system in (1), take every base $\mathcal B$.
        Clauses (2) and (3) concern this same base.
        The chosen crossing-measure family $v\mapsto\kappa_v$ of the base curve is measurable.
        Each measure is Radon away from the identity, in the specified sense of zero atom there, s-finiteness and finiteness on compact sets disjoint from it.
        At almost every site the local convolution and thin-profile limits hold as in \S\ref{ssec:shtuka}.
        Write $Z$ for the flow group and $e(z)$ for the exponential of its real coordinate.
        For a test profile $P$ supported away from $1$, the crossing length of a thin profile $\alpha$ against $P$, divided by the mass of $\alpha$, tends to $\int_Z P\,d\kappa_v$.
        For disjointly supported $B,C$ the crossing tail vanishes above some bound and the crossing length equals
        \begin{gather*}
          \int_Z\!\left(\int_Z e(\sigma)B(\sigma)C(\sigma z)\,d\sigma\right)d\kappa_v(z).
        \end{gather*}
        Away from $1$ its support is the stabilizer of $v$. Inversion sends $\kappa_v$ to the measure with density $e(z)^{-1}$ against $\kappa_v$.
        For an open profile $C$, suppose at every $x$ in the support of $B$ and $y$ in that of $P$ there is $\epsilon>0$ such that the graph length at $(C(xy)-\epsilon,B(x)+\epsilon,P(y)/e(x)+\epsilon)$ vanishes.
        Then the crossing tail of $B,C$ equals the mass of $B$ at every $0\le b<\int P\,d\kappa_v$.

        \phantomsection\label{test:13472}\emph{Three-variable graph length.} The graph-box datum supplies $L(m,a,b)$, continuous and nonnegative, symmetric in $a,b$, unchanged when the three arguments are replaced by their positive parts, decreasing in $m$, increasing in $a,b$ and homogeneous of degree two for positive dilations.
        For $a,b\ge0$, $L(0,a,b)=ab$.
        In the nonnegative octant $ab-L(m,a,b)$ increases with $a,b$, and $L(m,a,b)\le L(m',a,b)+2a|m-m'|$.
        For all profiles $\psi,\phi',\phi$, the generic graph value equals

        \begin{gather*}
          \int_{Z^2}e(x)L(\psi(x),e(x)^{-1}\phi'(y),\phi(xy))\,d(x,y).
        \end{gather*}

        Some $C>0$ satisfies $L(m,a,b)\le Cab\,\mathrm{modulus}_c(B,1,Cb/a)$ whenever $0<a\le m$, $b\ge0$.
        If the curve is Lipschitz, some $C$ satisfies $L(m,a,b)\le b\max(a-m,0)+Cb^2$ for nonnegative arguments.
        For a permutation moving the curve sites disjointly and an eligible regular $Y$ supported off their image with $Y\le K_k(\psi)$, the excess of the copied section space over the sum of the moved $K_{k'}(\phi')$ and original $K_k(\phi)$ coordinate spaces is bounded by the same integral, for every $k'$.
        In 26.02 take $B,P$ continuous compactly supported and nonnegative, $P$ supported off $1$, and $C$ a nonnegative bounded lower-semicontinuous compactly supported profile.
        For every $x\in\mathrm{tsupp}B$ and $y\in\mathrm{tsupp}P$ the required margin is some $\epsilon>0$ with $L(C(xy)-\epsilon,B(x)+\epsilon,P(y)/e(x)+\epsilon)=0$.

        \phantomsection\label{test:16285}\emph{Generators of the filter of profiles.} For every $\delta>0$ take precisely those continuous profiles $\alpha\ge0$ with integral finite, compact support, $\alpha(z)\le\delta$ for all $z$, $\alpha(z)\ne0\Rightarrow d(z,1)\le\delta$, $\alpha(1)>0$, $\alpha(z)=e(z)^{-1}\alpha(z^{-1})$, and with the following defect bounds.
        The profile is open in the sense of being nonnegative, bounded and lower semicontinuous with compact support.
        Write $m=\int\alpha$, $m'=\int e\alpha$ and $D(a,b)=ab-V_\alpha(m+a,m'+b)$ for $a,b\ge0$.
        This defect must be bounded above and $\sup_{a,b\ge0}D(a,b)\le\delta m$.
        To form $V_\alpha(w,w')$ the square uses an eligible factor of width at least $w$, taking its width times $h^0(0,K(\alpha)\cap T_w,w')$, and uses zero if none exists.
        The thin filter is generated by the full sets of profiles passing each such $\delta$ test.
        Properness says every finite intersection of those sets is inhabited.
  \item[(3)] \phantomsection\label{clause:26.03}The thin filter of the square of the base curve is proper.
        Equivalently, every finite intersection of its generating positive-thickness tests is nonempty.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Period-ring laws}\label{stmt:27}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.periodRings} (source line 37757). See \zcref{ssec:periods}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:27.01}\phantomsection\label{data:27256}For every prime $p$ the uncompleted crystalline ring has divided powers universal for maps from $A_{\mathrm{inf}}$ carrying $\ker\theta$ into a divided-power ideal.
        Its completion is $p$-adically complete, $\theta$ has image the integral elements of $\bbC_p$, and the corresponding complete divided-power lifting problem has a unique solution.
        The chosen $t$ has Frobenius $pt$ and cyclotomic Galois action.
        In the semistable ring $N\phi =p\phi N$, $N$ is onto, its kernel is the crystalline image, and Galois commutes with both.
        The positive de Rham ring is a complete discrete valuation ring, with fraction field the de Rham ring and principal residue kernel generated by the image of $t$.
        The specified comparison embeddings are injective.
        The Frobenius-fixed crystalline classes modulo filtration zero surject onto the de Rham quotient, and the classes in the intersection give $\bbQ_{p}$.
        Over a finite coefficient subfield the de Rham invariants are its scalars and semistable invariants map to its unramified part.
        Invariant ratios in the semistable ring come from invariant scalars, and nonzero elements transforming by rational $p$-adic scalars as specified are units.

        \phantomsection\label{condition:27143}\emph{Complete lifting and comparison.} The completed crystalline ring is $p$-adically complete and the image of $\theta_{\mathrm{cris}}$ is $\mathcal O_{\mathbb C_p}$.
        For every $p$-adically complete commutative ring $R$, surjection $\pi:R\to\mathcal O_{\mathbb C_p}$ and divided powers on $\ker\pi$, there is a unique divided-power map $F:A_{\mathrm{cris}}\to R$ with $\pi F=\theta_{\mathrm{cris}}$.
        The comparison $j:A_{\mathrm{cris}}\to A_{\max}$ with integral coefficients is injective and there is $u:A_{\max}\to A_{\mathrm{cris}}$ with $uj=\varphi_{\mathrm{cris}}$ and $ju=\varphi_{\max}$.
        For finite $K/\mathbb Q_p$ with unramified part $K_0$, any elements $a_i\in K$ linearly independent over $K_0$ remain independent in the following sense.
        If $x_i\in B_{\mathrm{st}}$ and $\sum_i a_i x_i=0$ after both embeddings into $B_{\mathrm{dR}}$, then every $x_i=0$.

        \phantomsection\label{test:27143}\emph{Completed envelope and period dimensions.} There are divided powers $\gamma$ on the kernel of $\theta_{\mathrm{cris}}$.
        For each $p$-adically complete commutative $R$, each surjection $\pi:R\to\mathcal O_{\mathbb C_p}$ and each divided power structure on $\ker\pi$, there is a unique divided-power map $F:A_{\mathrm{cris}}\to R$ with $\pi F=\theta_{\mathrm{cris}}$.
        The ring $A_{\mathrm{cris}}$ is $p$-adically complete and the image of its theta map is exactly the unit ball.
        In the uncompleted envelope, an arbitrary map from $A_{\inf}$ taking $\ker\theta$ into the given divided-power ideal factors uniquely through the envelope as a divided-power map.
        The specified $c_M:A_{\mathrm{cris}}\to A_{\max,\mathbb Z_p}$ is injective and there is a reverse $\psi$ with $\psi c_M=\varphi_{\mathrm{cris}}$ and $c_M\psi=\varphi_{\max}$.
        The coefficient base map $i_R$ for $\mathbb Z_p$ is bijective.
        For each allowed subobject $M$ of the semistable invariants, the semistable-to-de Rham comparison is injective, its extension lies in the de Rham invariants and

        \begin{gather*}
          \dim_{\overline{\mathbb Q}_p}(M_{\mathrm{dR}})[K_0:\mathbb Q_p]=\dim_{\overline{\mathbb Q}_p}(M)[K:\mathbb Q_p],
        \end{gather*}

        where $M_{\mathrm{dR}}$ denotes its scalar extension in the comparison and $K_0$ the unramified part.
  \item[(2)] \phantomsection\label{clause:27.02}\phantomsection\label{data:27258}For each prime $p$, rank $n$, coefficient subfield $K$ and matrix action satisfying the representation conditions on its fixing subgroup, the crystalline, semistable and de Rham period spaces are finite dimensional.
        Their comparison maps obey the dimension bounds, spanning criteria, Frobenius and nilpotent-monodromy relations.
        Extending a coefficient field through an embedding that identifies the matrices on this subgroup preserves all three admissibility predicates.
        A Fontaine Weil--Deligne pair exists exactly in the de Rham case, is unique up to the stated intertwining on elements of specified degree, and detects semistability by inertia and crystallinity by the additional vanishing of $N$.
        De Rham representations have rank-$n$ Hodge weight multisets for each embedding, with multiplicities the dimensions of the graded pieces, and satisfy filtration strictness.
        Semistable representations satisfy the displayed Newton--Hodge inequality for each subobject with equality on the whole object.
        A compatible pair of filtered period maps commuting with Frobenius and monodromy yields a unique intertwining matrix inducing the semistable map. \textup{(\hyperref[data:1840]{D1}, \hyperref[data:27053]{D14}, \hyperref[data:27079]{D16})}
        Explicitly, if $K_0$ is the unramified part of $K$ and $M$ is a subobject of $D_{\mathrm{st}}$, write $h(M_K)$ for the Hodge number of its scalar extension in $D_{\mathrm{dR}}$. Weak admissibility requires
        \begin{gather*}
          |\det(\varphi|_M)|^{[K:\bbQ_p]}\le p^{-h(M_K)[K_0:\bbQ_p]}
        \end{gather*}
        with equality for $M=D_{\mathrm{st}}$.
        For any second semistable representation and any pair $f,F$ of maps on the semistable and de Rham spaces, assume $f$ commutes with Frobenius and monodromy, $F$ preserves the filtration, and $F$ restricts on the $K$-span of the semistable image to the extension of $f$.
        There is exactly one rectangular matrix $X$ intertwining the two actions on every $g\in G_K$ and inducing $f$.
        For a Fontaine pair $(r,N)$, whenever $g\in G_K$ has a degree witness $(i,j)$, the commutation law is $p^iNr(g)=p^jr(g)N$.
        The pair is multiplicative on products of elements with degree witnesses, and $r(g)=1$ near the identity on elements of degree $(0,0)$.
        For two pairs there is one invertible intertwiner working simultaneously for $N$ and every $r(g)$ with such a witness.

        \phantomsection\label{condition:27203}\emph{Scalar extension and local pairs.} For each period subobject $M$, write $M_K$ for its scalar extension within the de Rham space.
        Its coefficient-space dimension satisfies $\dim(M_K)[K_0:\mathbb Q_p]=\dim(M)[K:\mathbb Q_p]$.
        Each Fontaine pair admits a basis presenting it for every splitting field and choice of embedding, and the Fontaine condition is equivalent to the alternative local Weil--Deligne predicate.
        Both inputs to the full-faithfulness statement must satisfy the local representation predicate and semistability.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Local Arthur shape}\label{stmt:28}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.arthurForm} (source lines 37770--37773). See \zcref{ssec:arthur}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:28.01}\phantomsection\label{data:37477}For every Cartan datum on a finite set and every Chevalley realization, take any number field, finite place $v$ and parameter $g$ in the specified approximate integral-spherical spectrum.
        For every finite-dimensional complex Lie algebra with a based subalgebra of transposed Cartan matrix, there are a Lie automorphism $s$, an $\mathfrak{sl}_2$-triple ($h$,$e$,$f$) with $h$ in the subalgebra, unit phases $u_{i}$ and integers $d_{i}$.
        On the simple raising and lowering vectors $s$ acts by $u_{i}$ and $u_{i}^{-1}$, $h$ acts on the raising vectors by $d_{i}$, $s$ fixes $e$ and $f$, and $g_{i}=u_{i}(\sqrt{q_v})^{d_i}$.
        For each split realization the same conclusion holds for the coroot evaluations of $g$.
        Its central monomials, those with exponents annihilated by every root, also have absolute value one. \textup{(\hyperref[data:37261]{C94}, \hyperref[data:37267]{C95})}

        \phantomsection\label{test:37261}\emph{Finite Cartan type.} The input has a finite index set and an integral square matrix $A$.
        Its diagonal entries are $2$, its off-diagonal entries are nonpositive, and $A_{ij}=0$ iff $A_{ji}=0$.
        There exists a positive integral vector $d$ such that for every nonzero integral vector $x$, $x^{\mathsf T}\operatorname{diag}(d)Ax>0$.
        The positivity test directly quantifies the quadratic form.
  \item[(2)] \phantomsection\label{clause:28.02}\phantomsection\label{data:37608}Every finite split root datum has a realization in some finite matrix size.
        For each $r$ there is a realization in size $r+1$ with consecutive coordinate differences as roots and coroots, adjacent elementary raising and lowering matrices and coordinate weights, whose group of points is all of $\operatorname{GL} (r+1)$ over every field.
        Every realized split group over every number field has a nonzero invariant $\sigma$-finite measure on its adelic quotient.
        At every finite place every tuple of torus parameters of absolute value one belongs to its approximate integral-spherical spectrum.
  \item[(3)] \phantomsection\label{clause:28.03}Fix any finite index set $I$ with decidable equality and any finite Cartan datum $C$ on it.
        Clauses (3)--(5) have this common input.
        There is a finite matrix index set with decidable equality and a Chevalley realization of $C$ on it.
        Its weights and integral raising and lowering matrices satisfy the requirements in \hyperref[data:37267]{the Chevalley realization}.
  \item[(4)] \phantomsection\label{clause:28.04}There exist a finite-dimensional complex Lie algebra, a Lie subalgebra and a Lie-algebra basis of that subalgebra indexed by the original finite set, whose matrix equals the transpose of the given Cartan matrix.
        This copies the entire dual-existence assertion for the fixed $C$.
  \item[(5)] \phantomsection\label{clause:28.05}For every finite matrix index set, every number field $E$, every Chevalley realization of this $C$ on that index set, and every finite place of $E$, every complex unit tuple on $I$ with each coordinate of absolute value one belongs to the approximate spectrum.
        The probability, plane wave and approximation are as in \hyperref[data:37361]{the Chevalley spectrum}.
\end{description}

%%%%%%%%%%%%%%%%%%%%
\subsection{Generic temperedness}\label{stmt:29}
%%%%%%%%%%%%%%%%%%%%
\leanname{Results.genericTempered} (source line 37775). See \zcref{ssec:arthur}.
\begin{description}[leftmargin=2.8em,labelwidth=2.3em,style=multiline,font=\normalfont\itshape]
  \item[(1)] \phantomsection\label{clause:29.01}\phantomsection\label{data:37570}For every Cartan datum on a finite index set and every Chevalley realization, and likewise every split realization with finite torus index set, fix a number field, a finite place and an invariant measure on the adelic quotient.
        The measure is a probability in the Chevalley case and $\sigma$-finite in the split case.
        Suppose the local action is a homomorphism into the linear isometries of a complete complex Hilbert space, is irreducible for closed invariant subspaces, and is weakly contained in the quotient action. Assume the simple-root genericity condition on smooth vectors and the existence of a nonzero vector fixed under the integral-entry and root-weight tests.
        Then for some local Haar measure the action is weakly contained in the left regular action. The definition of the action is a group homomorphism into linear isometries. \textup{(\hyperref[data:37261]{C94}, \hyperref[data:37267]{C95})}

        \phantomsection\label{test:37532}\emph{Same-vector tests for weak containment.} Let $\Gamma$ be the local group.
        For each $f\in H$, compact $Q\subseteq\Gamma$, and $\varepsilon>0$, choose finitely many $\phi_j\in L^2(X,m)$ such that simultaneously for all $g\in Q$,

        \begin{gather*}
          \left|\langle f,\pi(g)f\rangle-\sum_j\int_X\overline{\phi_j(x)}\,\phi_j(g^{-1}\!\cdot x)\,dm(x)\right|<\varepsilon.
        \end{gather*}

        The same $f$ appears twice in its coefficient and each summand uses its own $\phi_j$ twice.
        For local temperedness $X=\Gamma$, the action is left multiplication and the Borel Haar measure $m$ is existentially chosen.

        \phantomsection\label{condition:37544}\emph{The fixed-vector and genericity tests.} There is a nonzero vector fixed by every $g$ in the displayed integral subgroup for which each matrix entry has valuation $<1$ or its row weight minus its column weight belongs to the additive monoid generated by the simple roots.
        Genericity asks for one nontrivial additive character $\psi_i$ per simple root and one complex-linear functional $w$ nonzero on a smooth vector.
        For each allowed unipotent $u$ and root coordinates $c_i$ satisfying $u_{ab}=c_i(e_i)_{ab}$ when $\mathrm{wt}(a)=\mathrm{wt}(b)+\alpha_i$, every smooth $f$ satisfies $w(\pi(u)f)=\prod_i\psi_i(c_i)w(f)$.

        \phantomsection\label{test:37547}\emph{The matrix tests on local vectors.} For the integral subgroup $J$ some nonzero $f$ satisfies $\pi(g)f=f$ for every $g\in J$ for which, at all matrix entries $a,b$, either $v(g_{ab})<1$ in the multiplicative valuation or $\mathrm{wt}(a)-\mathrm{wt}(b)$ lies in the additive submonoid generated by the simple roots.
        Separately, for the genericity test there exist additive characters $\psi_i$ all nontrivial and a complex linear functional $w$ nonzero on some smooth vector.
        For every qualifying unipotent $u$ and every $c_i$ with $u_{ab}=c_i(e_i)_{ab}$ whenever $\mathrm{wt}(a)=\mathrm{wt}(b)+\alpha_i$, one has $w(\pi(u)x)=(\prod_i\psi_i(c_i))w(x)$ for every smooth $x$.
        Smoothness of a vector means its stabilizer is open.
        The Iwahori-fixed vector and the generic test vector have separate quantifiers.
\end{description}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Local and global representation data}\label{sec:localdata}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
The numbered entries are definitions used in Appendix~\ref{sec:statements}. The first two describe archimedean factors and cusp spaces. Entries C6--C11 introduce the pointed finite-place data.
At a finite place $v$ write $q_v$ for the residue cardinality and $g$ for a lift of arithmetic Frobenius.
In the matrix Weil group of \S\ref{ssec:local}, $g$ has degree one and geometric Frobenius $g^{-1}$ has degree minus one.
The corresponding determinant on $(\ker N)^I$ enters the local factor.
The quotient representation and the local correspondences used to match it occur in \S\S\ref{ssec:global}--\ref{ssec:words}.

\paragraph{C1. Archimedean inverse factors}\phantomsection\label{data:344}
For the multiset of pairs (a,$t$) in $\phi$, multiply the inverse factor of a at $s+t$ over all entries, with their multiplicities.

\paragraph{C2.
  The norm-one cusp space}\phantomsection\label{data:682}
A point is a complex subspace $V$ of functions on the adelic general linear group with one central exponent $s$, so $\phi(a(t)g)=e^{st}\phi(g)$ for the distinguished central scalar $a(t)$ for every $\phi \in V$, real $t$ and $g$.
Restrict to $G_1=\ker |\det|$.
For some Haar measure and fundamental domain $D$ for $\Gamma_1$, the restriction consists of continuous left $\Gamma_1$-invariant functions which are square integrable on $D$ and have zero unipotent averages.
It must be nonzero, right invariant, closed inside this space for the $L^2(D)$ distance, and minimal among its nonzero closed invariant subspaces.
For each standard proper maximal block cut and every corresponding unipotent group $U$, integrate $\phi(ug)$ for every $g$ over every fundamental domain of $\Gamma_1\cap U$ in $U$ of mass one contained in a compact set, using every Haar measure and domain meeting these conditions.
Each integral must vanish.
In the quotient function model the block variables are additive adeles.
There one integrates over every additive fundamental domain for the rational block lattice and every additive Haar measure, with neither a mass nor a compact-containment condition.

\paragraph{C3.
  An algebraic closure of the rationals}\phantomsection\label{data:1002}
The chosen coefficient field is the algebraic closure of $\bbQ$.

\paragraph{C4.
  The embedded number field}\phantomsection\label{data:1008}
A field here is an intermediate field $\bbQ \subseteq k\subseteq \overline{\bbQ}$.
The type itself allows infinite extensions. \textup{(\hyperref[data:1002]{C3})}

\paragraph{C5.
  The fixing group of an embedded field}\phantomsection\label{data:1010}
$\operatorname{Gal} (k)$ is the subgroup of automorphisms of $\overline{\bbQ}$ over $\bbQ$ which fix every element of $k$. \textup{(\hyperref[data:1008]{C4})}

\paragraph{C6.
  The chosen degree of a Weil element}\phantomsection\label{data:1129}
For $k$,$P$,$g$ this is a choice of integer $n$ satisfying the degree predicate when such an integer exists.
That predicate requires $g$ to fix $k$ and $n=a-b$ for natural a,$b$ with $(gx)^{q^b}\equiv x^{q^a}$ modulo $P$ for every algebraic integer $x$, with $q$=qq($k$,$P$).
The choice is total even for $g$ outside that condition. \textup{(\hyperref[data:1008]{C4})}

\paragraph{C7.
  A pointed finite place}\phantomsection\label{data:1516}
For a finite place $v$ of $k$, take the point with underlying field $k$, place $v$ and a chosen maximal ideal of the algebraic integers lying over $v$.
Both maximality and the equality of its contraction with $v$ travel with the point. \textup{(\hyperref[data:1008]{C4})}

\paragraph{C8. Compatibility among pointed correspondences}\phantomsection\label{data:1590}
A family $r$ gives a correspondence at each point satisfying the \hyperref[law:1558]{pointed laws}.
For points $x$,$y$, an absolute Galois element $s$ carrying $P_{x}$ to $P_{y}$ and a continuous field isomorphism $c:K_{x}\simeq K_{y}$, require compatibility whenever $s$ carries $k_{x}$ onto $k_{y}$ and $c$ agrees with $s$ on $k_{x}$.
For every finite index type and good representation $\rho$ over $y$, its parameter at $y$ is obtained by conjugate restriction of the bounded characters of the parameter at $x$ of $\rho$ pulled back along $\operatorname{GL}(c)$, as in the \hyperref[law:1590]{point transport law}. \textup{(\hyperref[data:1002]{C3})}

\paragraph{C9.
  The selected correspondence on all points}\phantomsection\label{data:1597}
The global family is a selected family satisfying the all-point conditions when such a family exists.
When a family satisfying that predicate exists, the chosen family satisfies it. \textup{(\hyperref[data:1590]{C8})}

\paragraph{C10. Finite places}\phantomsection\label{data:3939}
A finite place is a height-one prime of the ring of integers of $F$.

\paragraph{C11.
  The local norm}\phantomsection\label{data:3961}
The real number $q$ is the absolute norm of the ideal underlying the selected finite place $v$. \textup{(\hyperref[data:3939]{C10})}

\paragraph{C12.
  A positive-rank cuspidal constituent}\phantomsection\label{data:6018}
An element is a positive integer $n$ together with a cuspidal form $\pi$ on $\operatorname{GL}$ indexed by Fin $n$ over $k$. \textup{(\hyperref[data:682]{C2}, \hyperref[data:1008]{C4})}

\paragraph{C13.
  The rank stored with a cusp form}\phantomsection\label{data:6020}
The rank of $\pi$ is its stored positive integer $n$, viewed as a natural number. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6018]{C12})}

\paragraph{C14.
  The form underlying a constituent}\phantomsection\label{data:6022}
This projection takes the cuspidal form on the index set Fin(rk $\pi$) from the pair $\pi$. \textup{(\hyperref[data:682]{C2}, \hyperref[data:1008]{C4}, \hyperref[data:6018]{C12}, \hyperref[data:6020]{C13})}

\paragraph{C15. Isobaric multisets of cusp forms}\phantomsection\label{data:6026}
An isobaric datum over $k$ is a finite multiset of positive-rank cuspidal data over $k$, including the empty multiset. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6018]{C12})}

\paragraph{C16. Total rank of an isobaric multiset}\phantomsection\label{data:6028}
Sum the ranks of all entries of $A$ with multiplicity. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6020]{C13}, \hyperref[data:6026]{C15})}

\paragraph{C17. Unitary constituents of a multiset}\phantomsection\label{data:6030}
Every cuspidal constituent occurring in $A$ must satisfy its unitarity predicate. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6026]{C15})}
For each constituent separately there is a complex exponent of real part zero with the scalar action of \hyperref[data:682]{C2}. In the quotient model the scalar relation is imposed on $V/W$ at every idele.

\paragraph{C18.
  A Hecke-character twist}\phantomsection\label{data:6032}
Twist each cuspidal constituent by the same Hecke character $\chi$ and keep its rank and multiplicity. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6026]{C15})}
The chosen twist uses the image of the cusp space under multiplication by $\chi\circ\det$ if that image meets the cusp conditions. Otherwise it returns the input cusp.

\paragraph{C19.
  The dual of an isobaric multiset}\phantomsection\label{data:6034}
Replace each cuspidal constituent by its dual at the same rank, retaining multiplicities. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6026]{C15})}
The chosen dual uses pullback by the inverse-transpose involution when the transformed space meets the cusp conditions, and otherwise returns the input.

\paragraph{C20.
  The union of Satake multisets}\phantomsection\label{data:6040}
At the finite place $v$, take the multiset union of the Satake multisets of the localizations of all constituents of $A$, counting repetitions. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6026]{C15})}
The localization and its Satake multiset are chosen values. A realized multiset requires an actual Hecke eigensystem and a realized component requires an intertwiner. Evaluating the chosen functions alone supplies neither witness.

\paragraph{C21.
  A local epsilon function}\phantomsection\label{data:8117}
Such a function assigns a complex number to each local-field datum $x$, additive circle character of its field, and complex-valued function on its Weil group.

\paragraph{C22.
  A Weil-to-multiplicative map}\phantomsection\label{data:8122}
For every local-field datum $x$, a family supplies a group homomorphism from its Weil group to the units of its field.

\paragraph{C23.
  The matrix correspondence}\phantomsection\label{data:8242}
The \hyperref[law:8244]{matrix correspondence} takes each smooth irreducible complex action of $\mathrm{GL}_n(K_x)$ on an arbitrary complex space to an $n$-dimensional pair $(u,N)$.
The Weil action $u$ has open kernel and each $u(w)$ is semisimple. The nilpotent $N$ satisfies $u(w)N=q_x^{\deg w}Nu(w)$.

\paragraph{C24.
  The universal predicate on matching pairs}\phantomsection\label{data:8502}
The input $C$ is a predicate of a coefficient-field isomorphism, a matrix representation of $\operatorname{Gal} (\overline{\bbQ} /F)$ and a cusp form.
For each allowed number field $F$, each $F$-isomorphism $i$ from the source's fixed algebraic closure to the model algebraic closure, each prime $\ell$ and coefficient isomorphism $\sigma$ to $\bbC$, take a positive-rank irreducible geometric representation $\rho$ and a matching cusp form $P$.
Then $C$ holds for $\sigma$, the representation obtained from $\rho$ by transport along $i$, and $P$.
Each application must supply the matching pair. \textup{(\hyperref[data:682]{C2}, \hyperref[data:1002]{C3}, \hyperref[data:1008]{C4})}

\paragraph{C25.
  The global representation as a quotient}\phantomsection\label{data:8638}
The representation consists of stable complex subspaces $W<V$ of adelic functions with every element of $V$ automorphic.
Every stable subspace between $W$ and $V$ equals an endpoint, so the represented quotient is $V/W$.

\paragraph{C26. Cuspidality in the quotient model}\phantomsection\label{data:8648}
The rank is positive, $W=0$, and every adelic function in $V$ has vanishing constant terms. \textup{(\hyperref[data:8638]{C25})}

\paragraph{C27. Unitary central action}\phantomsection\label{data:8650}
For every idele $z$ there is a complex scalar $c$ of modulus one such that right translation by its scalar matrix acts by $c$ on every class in $V/W$. \textup{(\hyperref[data:8638]{C25})}

\paragraph{C28.
  The real central exponent}\phantomsection\label{data:8652}
For each idele $z$ there is a scalar $c$ with $|c|=|z|_{\mathbb A}^{nx}$ such that right translation by its scalar matrix acts as $c$ on all of $V/W$. \textup{(\hyperref[data:8638]{C25})}

\paragraph{C29. Finite and infinite parameter families}\phantomsection\label{data:8796}
A rank-$n$ family gives a Weil--Deligne datum for each finite place $v$ of $F$ and a complex representation of $W_{\tau}$ on $\bbC ^{n}$ for each embedding $\tau :F\to \bbC$. \textup{(\hyperref[data:3939]{C10})}

\paragraph{C30. Realization by local components}\phantomsection\label{data:8813}
At every finite place $v$ there must be a local irreducible representation occurring in $\pi$ whose image under the specified rec is isomorphic to $\phi _{v}$.
At every embedding $\tau$, $\phi \tau$ must be a real parameter for each real completion isomorphism, and a complex parameter for each continuous complex completion isomorphism extending $\tau$, using the corresponding local representation received by $\pi$. \textup{(\hyperref[data:8242]{C23}, \hyperref[data:8638]{C25}, \hyperref[data:8796]{C29})}
Occurrence at a finite place uses an intertwiner nonzero modulo $W$. At infinity one needs a function space mapping nontrivially modulo $W$ by a map intertwining the unitary and Lie algebra actions. An ordered weight basis gives a principal series in the complex case and the function space with the prescribed signs and blocks in the real case.

\paragraph{C31.
  An isobaric sum realized by a family}\phantomsection\label{data:8821}
There are families $\phi _{i}$ corresponding through rec to the cuspidal $\sigma _{i}$.
At every finite place, $\psi$ is their Weil--Deligne sum with shift zero, and at every complex embedding $\psi$ is equivalent to their direct sum.
Each $\sigma _{i}$ has central exponent $x_{i}$. \textup{(\hyperref[data:8242]{C23}, \hyperref[data:8638]{C25}, \hyperref[data:8796]{C29})}

\paragraph{C32.
  A tensor family}\phantomsection\label{data:8851}
At each finite place $\psi$ must be a Weil--Deligne tensor product of the two input fibers.
At each embedding there must be an equivalence from $\psi$ to the tensor product of the two complex Weil representations. \textup{(\hyperref[data:8796]{C29})}

\paragraph{C33. Isomorphism of parameter families}\phantomsection\label{data:9167}
For two rank-$n$ families over $F$, require isomorphic Weil--Deligne data at every finite place and an equivalence between their complex Weil representations at every embedding of $F$ into $\bbC$. \textup{(\hyperref[data:8796]{C29})}

\paragraph{C34.
  The algebraic closure in the parameter group}\phantomsection\label{data:9793}
$\overline{\bbQ}$ denotes the chosen algebraic closure of $\bbQ$.

\paragraph{C35.
  A candidate global parameter group}\phantomsection\label{data:9804}
A datum comprises a topological group $Z$ surjecting onto $G\bbQ$, with open inverse image of each element stabilizer in $\overline{\bbQ}$.
For each prime $p$ it chooses a maximal ideal $P$ above $p$, a function $w_{p}:G\bbQ \to Z$ and a continuous homomorphism $s_p:\mathrm{SU}(2)\to\ker(\mathrm{gal})$.
On degree-bearing elements at $P$, $w_{p}$ lifts the Galois element, respects multiplication and centralizes $s_{p}$.
For every identity neighborhood in $Z$, fixing a suitable finite subset of $\overline{\bbQ}$ forces degree-zero elements to map into that neighborhood.
At infinity it gives $e: \overline{\bbQ} \to \bbC$, a continuous homomorphism $\iota :\bbC ^{x}\to \operatorname{ker}$(gal), and $j\in Z$ with $j^{2}=\iota (-1)$, $j\iota (u)=\iota$(conj $u$)$j$ and $e$(gal($j$)a)=conj($e(a)$) for every a. \textup{(\hyperref[data:9793]{C34})}

\paragraph{C36.
  The product of shifted finite factors}\phantomsection\label{data:9838}
For a multiset of pairs ($\alpha$,$m$) multiply the factors $1-\alpha$ $q^{-(s+m/2)}$ with multiplicity, interpreting the real $q$ in $\bbC$.

\paragraph{C37. Laws imposed on a global datum}\phantomsection\label{data:9890}
The datum $D$ must satisfy the laws for every number field $K$ and every embedding into the fixed algebraic closure.
Every unitary isobaric input with Satake parameters cofinitely often has an attached representation, and conversely every representation over the indicated subgroup has an attached input.
Cofinite common unramified data determine its character on the subgroup.
Attached representations realize every specified good-place multiset and the archimedean exponential trace formula.
Every representation admits local factors and a completion with critical-line zeros.
For a singleton input with all infinite parameters zero, fixing some finite set in the algebraic closure kills the representation on the subgroup.
A rank-one form must exist with cofinite Satake data and a singleton infinitesimal character separating the embeddings. \textup{(\hyperref[data:9793]{C34}, \hyperref[data:9804]{C35})}
Here the matrix function on the whole group must be multiplicative, continuous and unitary on the specified subgroup $H$. One set of witnesses $b,\mu,T,C,\eta,\Lambda$ gives all finite factors, the completion with its zeros, and the real-sign trace test. In that test take any representatives $x_i$ of the cosets $yH$ for which $y^{-1}jy\in H$. For $|u|=e^t$, the sum of the traces at $x_i^{-1}j\iota(u)x_i$ is $\sum_{z\in\mu}\exp(i(\pi\operatorname{Re}z+2t\operatorname{Im}z))$, with the same $\mu$ as in the completion.

\paragraph{C38. Finite parameters of a multiset}\phantomsection\label{data:9917}
For the point $x$ and an isobaric multiset over its underlying field, take the multiset union of the constituents' local parameters at $x$. \textup{(\hyperref[data:6026]{C15})}

\paragraph{C39. Real archimedean components}\phantomsection\label{data:9926}
At the real place $w$ take the multiset union of the real parameters of the constituents of $A$, with their real shifts. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6026]{C15})}

\paragraph{C40. Complex archimedean components}\phantomsection\label{data:9928}
At the complex place $w$ take the multiset union of the constituents' parameters, each entry an integer and a complex number. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6026]{C15})}

\paragraph{C41.
  The distinguished inclusion into the closure}\phantomsection\label{data:9954}
The map is the distinguished inclusion of the intermediate field $k$ into $\overline{\bbQ}$. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:9793]{C34})}

\paragraph{C42.
  A complex dual group indexed by embeddings}\phantomsection\label{data:9976}
An element assigns, for every $1\le i\le s$ and each coset in $\operatorname{Gal} (k)/(\operatorname{Gal} (E_{i})\cap \operatorname{Gal} (k))$, a complex unitary matrix of size $n_{i}$. \textup{(\hyperref[data:1008]{C4})}

\paragraph{C43. Weak automorphy of a multiset system}\phantomsection\label{data:15589}
There exist a single finite set $S$ of places and a finite multiset of systems, each unimodular cuspidal off that same $S$.
At each $v$ outside $S$ the multiset $\gamma (v)$ is the union with multiplicities of their multisets at $v$.
The definition imposes no equality at any $v$ in $S$. \textup{(\hyperref[data:3939]{C10})}

\paragraph{C44. Geometricity over an embedded number field}\phantomsection\label{data:19484}
The Galois representation $\rho$ is continuous and de Rham.
Only finitely many ideals of the integers of $F$ admit a maximal ideal above them in the algebraic closure whose inertia group contains some $g$ with $\rho (g)\ne 1$. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:2775]{D4})}

\paragraph{C45. Semisimplicity}\phantomsection\label{data:19490}
Every $E$-linear subspace of $E^{n}$ stable under every matrix $\tau (g)$ has a complementary $E$-linear subspace which is also stable under every $\tau (g)$.

\paragraph{C46. Irreducibility}\phantomsection\label{data:19494}
The rank is positive and the only $E$-linear subspaces preserved by all matrices $\tau (g)$ are zero and the whole space.

\paragraph{C47. Archimedean algebraicity of a multiset}\phantomsection\label{data:19497}
Each cuspidal constituent of the isobaric multiset $A$ satisfies the specified $L$-algebraicity predicate on its underlying form. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6026]{C15})}
At every embedding each entry of the constituent's infinitesimal-character multiset must be an integer. For a nonreal place use the antiholomorphic exponents at the conjugate embedding.

\paragraph{C48. Matching by geometric Frobenius roots}\phantomsection\label{data:19499}
At all but finitely many finite places $v$, each constituent of $A$ has some local Hecke multiset.
At the same $v$, for every maximal ideal $P$ above $v$ in the algebraic closure and every $g$ inducing the norm-power map on residues modulo $P$, the roots of the characteristic polynomial of $\rho (g^{-1})$, transported through $\sigma$, form the Satake multiset of $A$ at $v$. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6026]{C15}, \hyperref[data:6040]{C20})}

\paragraph{C49. Continuous finite-dimensional unitary representations}\phantomsection\label{data:19676}
A rank-$d$ unitary representation of $\Gamma$ is a continuous group homomorphism to the specified complex unitary group of size $d$.

\paragraph{C50.
  A cuspidal representation in the second function model}\phantomsection\label{data:19719}
A positive rank $n$ accompanies a nonempty set $V$ of functions on the adelic group.
Each $\phi \in V$ generates all of $V$.
Its generated functions are cusp forms sharing every central eigenrelation of $\phi$ and approximable in squared integral norm by finite linear combinations of its right translates, for each invariant probability measure on the indicated quotient.

\paragraph{C51.
  An isobaric datum in the function model}\phantomsection\label{data:19819}
An isobaric datum over $K$ is a finite multiset of the stated cuspidal representations. \textup{(\hyperref[data:19719]{C50})}

\paragraph{C52.
  The total rank of the second isobaric model}\phantomsection\label{data:19825}
The rank is the sum of the ranks of the entries in $P$, counting multiplicity. \textup{(\hyperref[data:19719]{C50}, \hyperref[data:19819]{C51})}

\paragraph{C53.
  Its multiset of characteristic roots}\phantomsection\label{data:19827}
At $v$ take the multiset union of the local roots of every constituent in $P$. \textup{(\hyperref[data:3939]{C10}, \hyperref[data:19819]{C51})}
The roots of a single constituent are chosen by the requirement that every local component have the inverse Euler polynomial of those roots. The definition alone supplies no component or root witness.

\paragraph{C54.
  An unramified Satake multiset}\phantomsection\label{data:19839}
The conductor of $P$ at $v$ is zero and its multiset of roots there equals a. \textup{(\hyperref[data:3939]{C10}, \hyperref[data:19819]{C51}, \hyperref[data:19827]{C53})}

\paragraph{C55.
  The real Weil group in quaternions}\phantomsection\label{data:20101}
In the units of the real quaternions take the subgroup consisting of nonzero complex-plane elements $a+bi$ and nonzero elements $cj+dk$.

\paragraph{C56.
  The closure in the second global group model}\phantomsection\label{data:20133}
The field $\overline{\bbQ}$ is the algebraic closure of $\bbQ$.

\paragraph{C57.
  The split real coordinate of a Langlands group}\phantomsection\label{data:20135}
The group $Z$ is Hausdorff and topological.
Some compact subgroup $C$ gives a topological group isomorphism $Z\simeq (\bbR$,+)$\times C$.
A continuous surjection to $\operatorname{Gal}(\overline{\bbQ}/\bbQ)$ agrees, through a chosen embedding into $\overline{\bbQ}_p$, with the local action of each Weil--Deligne group mapped continuously to $Z$.
A chosen complex embedding and continuous real Weil map agree with complex conjugation when phase is zero and the identity otherwise.
For each embedded number field $F$ and isobaric datum on $F$ the structure supplies a complex-valued function $\chi$ on $Z$. \textup{(\hyperref[data:19819]{C51}, \hyperref[data:20101]{C55}, \hyperref[data:20133]{C56})}

\paragraph{C58.
  A class of base fields}\phantomsection\label{data:20230}
A field class assigns a proposition to each number field $F$, with its field and number-field structures.

\paragraph{C59.
  A global group model over a number field}\phantomsection\label{data:21351}
The candidate Langlands group must have the prescribed shape.
For every embedding of $K$ in the fixed algebraic closure, each isobaric $P$ has a unitary parameter, every unitary representation of the subgroup has exactly one such $P$, and a singleton corresponds to a simple representation.
Its character vanishes off the subgroup and transports by conjugation.
At every prime induced by that embedding, realized Satake parameters are characterized by the power sums of the specified Weil elements.
Its local roots have the stated unit phases and half-integral norm powers, inertia averages determine the factor and Swan exponent gives the conductor correction.
At infinity its character on complex units is the exponential sum from the exponents, and the infinite shifts come from that character in a completion. \textup{(\hyperref[data:19819]{C51}, \hyperref[data:20133]{C56}, \hyperref[data:20135]{C57})}
The local conductor calculation requires compact inertia and compact upper groups at every $s>1$, with integrable Swan integrand on $(1,\infty)$. The conductor exponent is the rank minus the number of roots, counted with multiplicity, plus the Swan exponent. The shape requires a splitting, identifies the kernel of the Galois map with the identity component and generates that component by the closed normal subgroup of the nonzero phases at infinity. A unitary representation of an open subgroup killing their conjugates has finite image. Frobenius elements must exist at each finite place, and equality of traces on every such element cofinitely implies equality everywhere on the subgroup.

\paragraph{C60.
  A second candidate Weil group}\phantomsection\label{data:21396}
A candidate consists of a Hausdorff topological group $W$, a continuous homomorphism to $\operatorname{Gal}(\overline{\bbQ}/\bbQ)$, and, for each embedding of a number field $E$ into $\overline{\bbQ}$, a function from $W$ to the idele class group of $E$. \textup{(\hyperref[data:20133]{C56})}

\paragraph{C61.
  The properties of a candidate Weil group}\phantomsection\label{data:21432}
The Galois map is surjective.
For each embedding $i$ of $E$, the Artin function on the pointwise stabilizer $H_{i}$ of $i(E)$ is a proper surjective homomorphism with kernel the closure of its commutator subgroup, compatible with conjugating $i$ and $H_{i}$.
For each abelian Galois extension $N/K$ and embedding $i$ of $N$, all but finitely many primes $Q$ of $N$ satisfy the local implication from a lifted automorphism and a uniformizer class below $Q$ to Frobenius at $Q$.
For $f:E\to N$ and an inducing adele map, take any family $y_{j}$ carrying $i$ to each embedding $j$ of $N$.
For $w$ fixing $i\circ f$ and an idele $x$ whose class is its Artin value, the class of the image of $x$ equals the product of the $i$-Artin values of $y_{w\cdot j}^{-1}$ $w$ $y_{j}$ over $j$ with $j\circ f=i\circ f$.
Only the identity lies in every stabilizer with trivial Artin value for every embedded number field. \textup{(\hyperref[data:3939]{C10}, \hyperref[data:20133]{C56}, \hyperref[data:21396]{C60})}

\paragraph{C62.
  A compact model of a global group}\phantomsection\label{data:21741}
There must be a compact metrizable Hausdorff topological group $G$ and a topological group isomorphism $Z\simeq (\bbR$,+)$\times G$.
Its real coordinate at $w_{p}(\sigma)s_{p}(c)$ is $n$ $\operatorname{log}$ $p$ whenever $\sigma$ has degree $n$ at $P_{p}$, at $\iota (u)$ is $\log |u|^2$, and at $j$ is zero. \textup{(\hyperref[data:9804]{C35})}

\paragraph{C63.
  The norm twist}\phantomsection\label{data:21805}
Twist the cusp $\pi$ by the complex power $z$ of the adelic norm and retain its positive rank. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6018]{C12}, \hyperref[data:6022]{C14})}
As for the \hyperref[data:6032]{character twist}, failure of cuspidality for the transformed space returns the original cusp.

\paragraph{C64.
  The rank-one norm power}\phantomsection\label{data:21810}
This is the rank-one cusp obtained by applying the norm twist with exponent $z$ to the cusp of the trivial Hecke character. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6018]{C12}, \hyperref[data:21805]{C63})}

\paragraph{C65.
  The pole multiset of norm powers}\phantomsection\label{data:21812}
Inspect every constituent with multiplicity.
If it equals the norm power $|\det|^{-i\tau}$ for some real $\tau$, contribute one chosen such $\tau$.
Otherwise it contributes the empty multiset. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6026]{C15}, \hyperref[data:21810]{C64})}

\paragraph{C66. Tensoring finite parameters}\phantomsection\label{data:21871}
At $v$, apply the parameter tensor product to the finite parameters of $A$ and $B$ at the chosen point above $v$ of $k$. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:1516]{C7}, \hyperref[data:6026]{C15}, \hyperref[data:9917]{C38})}

\paragraph{C67.
  The unitary target of a compact lift}\phantomsection\label{data:21914}
$\operatorname{U} (m)$ is the group of $m$-by-$m$ complex unitary matrices indexed by Fin $m$.

\paragraph{C68.
  The semidirect product used in a compact lift}\phantomsection\label{data:21936}
Take the semidirect product Dual $\rtimes \operatorname{Gal} (k)$ with $i$-th matrix size equal to the total rank of the isobaric multiset $f_{i}$.
The action permutes its coset-indexed coordinates. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6026]{C15}, \hyperref[data:6028]{C16})}

\paragraph{C69. Local parameters for a compact lift}\phantomsection\label{data:21954}
For each finite place $v$ choose a homomorphism $W(k,P_v)\times\mathrm{SU}(2)\to L$.
Its Galois component is the Weil element and its traces at coset coordinates satisfy the finite-character identities whenever the conjugated Weil element fixes the relevant $E_{i}$.
At every infinite place $w$ choose an embedding of $\overline{\bbQ}$ into $\bbC$ extending the specified embedding of $k$ and a homomorphism $\bbC ^{x}\to L$ with trivial Galois component and the prescribed complex traces.
At real $w$ also choose $J$ inducing conjugation, squaring to the image of $-1$, implementing conjugation on $\bbC ^{x}$, and satisfying the prescribed traces on the other coset wherever its conjugated Galois component fixes $E_{i}$. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:1516]{C7}, \hyperref[data:6026]{C15}, \hyperref[data:9793]{C34}, \hyperref[data:21936]{C68})}

\paragraph{C70.
  The local data of putative constituents}\phantomsection\label{data:21964}
For each finite place $v$, store an Artin multiset of complex-number/natural-number pairs and a full local parameter at above $v$ of $k$.
Also store a multiset of real parameter entries with real shifts at each real place, and a multiset of integer/complex-number pairs at each complex place. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:1516]{C7})}

\paragraph{C71. Identifying the constituents of a lift}\phantomsection\label{data:21974}
Compose each local parameter with $r:L\to \operatorname{U} (m)$.
At every finite place the Artin entries have unit-modulus first coordinates and reproduce the trace on inertia invariants for every Weil--$\mathrm{SU}(2)$ pair.
The full entries have shift zero and reproduce the full trace.
At each complex place the listed exponents have zero real part and give the complex trace.
At each real place their complex restrictions give that trace on $\bbC ^{x}$, while $J$ times the image of $u$ has the prescribed trace on the other coset. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:1516]{C7}, \hyperref[data:6026]{C15}, \hyperref[data:21914]{C67}, \hyperref[data:21936]{C68}, \hyperref[data:21954]{C69}, \hyperref[data:21964]{C70})}
For a Weil element $w$ and $c\in\mathrm{SU}(2)$ each Artin entry $(\alpha,m)$ contributes $\alpha^{-\deg w}\operatorname{tr}(\operatorname{Sym}^m c)$ on inertia invariants, counted with multiplicity. The full trace is the character sum of the bounded parameters with shift zero. On the other real coset a two-dimensional entry contributes zero, and a character with parity $e$, frequency $t$ and shift $a$ contributes $(-1)^e|u|^{2(a+it)}$.

\paragraph{C72.
  The archimedean factor of a prospective lift}\phantomsection\label{data:21978}
At $z$ multiply the real-place inverse parameter factors by the product, over complex places and all entries (a,$t$), of $\Gamma_{\bbC}(z+t+|a|/2)^{-1}$, with multiplicities. \textup{(\hyperref[data:344]{C1}, \hyperref[data:1008]{C4}, \hyperref[data:21964]{C70})}

\paragraph{C73. Entire completions and their zeros}\phantomsection\label{data:22055}
There are entire completed functions of order at most one for ($A$,$x$,$T$) and (dual $A$,$-x$,$-T$), satisfying their specified half-plane Euler products and $\Xi (s)=\varepsilon (A,s)\Xi '(1-s)$.
Every zero of $\Xi$ has real part $1/2-x$.
Local epsilon factors equal one at all but finitely many places.
There are a conductor $C$ satisfying the specified local Artin-exponent conditions and a scalar |$\eta$|=$1$ with $\varepsilon (A,s)=\eta$ $C^{1/2-s-x}$ for all $s$.
Duality holds at every finite and real place by contragredience, and negates both coordinates of each complex-place parameter. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:1516]{C7}, \hyperref[data:6026]{C15}, \hyperref[data:6034]{C19}, \hyperref[data:9917]{C38}, \hyperref[data:9926]{C39}, \hyperref[data:9928]{C40})}
Write $P_T(z)=\prod_{t\in T}(z-it)(z-1-it)$. For $\operatorname{Re}s>1-x$, $L_{\infty,\mathrm{inv}}(s)\ne0$ and the product of the reciprocals of the finite inverse factors equals $\Xi(s)L_{\infty,\mathrm{inv}}(s)/P_T(s+x)$. There is a finitely supported family $a_v\in\mathbb N$. At each $v$ at least one Frobenius-semisimple Weil--Deligne pair has the prescribed parameter, and every pair with that parameter gives Artin exponent $a_v$, the asserted inverse factor and the local epsilon function for the specified additive character. Then $C=|\operatorname{disc} k|^{\operatorname{rk}A}\prod_v q_v^{a_v}$.

\paragraph{C74.
  The dual matrix action}\phantomsection\label{data:22387}
The dual representation sends $g$ to the transpose of the inverse matrix $\tau (g)$.

\paragraph{C75. Base change along an inclusion of embedded fields}\phantomsection\label{data:22922}
For the inclusion $k\subseteq K$, each finite place $w$ over $v$ must have the finite parameter of $B$ equal to the transport/restriction of $A$'s $v$-parameter with the specified move mv between the chosen points.
Real parameters agree at each real $w$ above real $v$.
At every embedding $\tau :K\to \bbC$ the embedding parameter of $B$ equals that of $A$ at $\tau$ restricted to $k$. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:1516]{C7}, \hyperref[data:6026]{C15}, \hyperref[data:9917]{C38}, \hyperref[data:9926]{C39})}

\paragraph{C76. Induction of local parameters}\phantomsection\label{data:22927}
At each finite $v$ the parameter of $A$ is the prescribed finite induction of the family of parameters of $B$.
At a real $v$ it is the multiset sum of the real parameters above $v$ and the complex-to-real Weil inductions from complex places above $v$.
At every embedding $\tau$ of $k$ in $\bbC$ its embedding parameter is the multiset sum over all embeddings of $K$ extending $\tau$. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:1516]{C7}, \hyperref[data:6026]{C15}, \hyperref[data:9917]{C38}, \hyperref[data:9926]{C39}, \hyperref[data:9928]{C40})}
The finite induction is a multiset sum over every $w\mid v$: transport the parameter through the chosen local field map for $w$, induce it and include all its multiplicities.

\paragraph{C77. All field extensions in a transfer law}\phantomsection\label{data:22936}
For every pair of intermediate number fields $k$,$K$ of $\overline{\bbQ}$ and every containment $h:k\subseteq K$, require $P(k,K,h)$. \textup{(\hyperref[data:1008]{C4})}

\paragraph{C78.
  A representation of a global parameter group}\phantomsection\label{data:23055}
A rank-$n$ representation is a continuous homomorphism from the inverse image of $\operatorname{Gal} (k)$ under the Galois projection of $D$ to $\operatorname{U} (n)$. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:9804]{C35}, \hyperref[data:21914]{C67})}

\paragraph{C79.
  A parameter for unitary constituents}\phantomsection\label{data:23065}
All constituents of $A$ are unitary.
For each indexed local prime with the indicated maximality witness, choose a finite list of irreducible parameter entries and Weil representations with their characters.
The finite parameter consists of the listed entries with shift zero, and the local matrix function of $\rho$ is equivalent to their block sum after tensoring by the prescribed symmetric powers of $\mathrm{SU}(2)$.
At each conjugating element $x$, list the parameter of the induced complex embedding and diagonalize $\rho$ on $x^{-1}\iota (u)x$ into the corresponding characters.
If this embedding is the chosen one at a real place $w$, its real parameter splits into zero-shift signed one-dimensional entries and positive-index two-dimensional entries, giving the prescribed block form on $x^{-1}\iota (u)x$ and $x^{-1}$jx.
In each comparison the matrix of $\rho$ is extended by zero outside its domain subgroup and equivalence uses one invertible intertwiner for the whole matrix family. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6026]{C15}, \hyperref[data:6030]{C17}, \hyperref[data:9804]{C35}, \hyperref[data:9917]{C38}, \hyperref[data:9926]{C39}, \hyperref[data:9954]{C41}, \hyperref[data:23055]{C78})}

\paragraph{C80. Matching a transported family and multiset}\phantomsection\label{data:23575}
Transport the finite-place parameters of $A$ across $\sigma :k\simeq F$ and compare them with the finite fibers of $\psi$ by FinPar.
At every embedding $\tau$ of $F$, the infinite fiber must have the character class of the real parameter if $\tau \sigma$ defines a real place and the complex parameter otherwise. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6026]{C15}, \hyperref[data:8796]{C29})}
The finite test is conditional for every field model with the specified prime and an extension of $\sigma$ to its closure: its transported parameter must agree. The test does not require such a model to exist. At infinity one basis simultaneously gives the specified diagonal weights on complex elements, in addition to all the character identities.

\paragraph{C81. Isobaric families with prescribed exponents}\phantomsection\label{data:23577}
There are finitely many cuspidal summands of ranks $m_{i}$ and real central exponents $x_{i}\in u$ in nonincreasing order.
Their isobaric parameter sum is $\psi$, their ranks add to $n$, and a representation of that sum rank satisfies the quotient condition for those summands and corresponds through rec to $\psi$ after rank identification. \textup{(\hyperref[data:8242]{C23}, \hyperref[data:8796]{C29}, \hyperref[data:8813]{C30})}

\paragraph{C82. Geometricity over an abstract number field}\phantomsection\label{data:23677}
The Galois representation $\rho$ is continuous and de Rham, and the ideals of the integers of $F$ admitting nontrivial $\rho$ on inertia at some maximal ideal above them form a finite set. \textup{(\hyperref[data:2775]{D4})}

\paragraph{C83. Archimedean algebraicity of a parameter family}\phantomsection\label{data:23711}
At every embedding $\tau$ and each nonzero weight space of the infinite fiber at labels ($l$,$u$), the shifted value $u+l/2$ is an integer. \textup{(\hyperref[data:8796]{C29})}

\paragraph{C84. Matching a matrix family with a Galois representation}\phantomsection\label{data:23713}
There is a multiset $b_{v}$ of complex numbers for each finite place.
At all but finitely many $v$, the finite fiber is unramified and has characteristic roots $b_{v}$ at every degree $-1$ element.
At all but finitely many $v$, for every maximal $P$ above $v$ and every $g$ acting by the norm-power map on residues there, the roots of $\rho (g^{-1})$ after applying $\iota$ are also $b_{v}$. \textup{(\hyperref[data:8796]{C29})}

\paragraph{C85. Real exponents of an isobaric sum}\phantomsection\label{data:24048}
Collect all real numbers $x$ for which $A$ contains the norm twist by $x$ of some unitary cusp over $k$. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6018]{C12}, \hyperref[data:6022]{C14}, \hyperref[data:6026]{C15}, \hyperref[data:21805]{C63})}

\paragraph{C86. Complex poles of a multiset of norm powers}\phantomsection\label{data:24050}
A constituent equal to the norm power $|\det|^{-z}$ for some complex $z$ contributes one chosen such $z$.
Other constituents contribute nothing.
Take the multiset union with the original multiplicities. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6026]{C15}, \hyperref[data:21810]{C64})}

\paragraph{C87. Transport between number-field charts}\phantomsection\label{data:24096}
There is a field isomorphism $J: \overline{\bbQ} \simeq \overline F$ extending $\sigma :k\simeq F$ which induces $\theta$ on the Galois groups, in the sense that $\theta (g)$(Jz)=$J$(gz) for every $g$,$z$. \textup{(\hyperref[data:1002]{C3}, \hyperref[data:1008]{C4})}

\paragraph{C88.
  The zero--one archimedean weight test}\phantomsection\label{data:24555}
For every embedding $\tau$ and every nonzero weight space of the infinite fiber at labels ($l$,$u$), the shifted parameter $u+l/2$ equals either $0$ or $-1$. \textup{(\hyperref[data:8796]{C29})}

\paragraph{C89.
  The coefficient representation for a functorial operation}\phantomsection\label{data:24767}
For prime $\ell$ this is the type of group homomorphisms $\operatorname{Gal} (\overline F /F)\to \operatorname{GL} _{n}(\overline{\bbQ}_{\ell}$).
Continuity belongs to separate predicates. \textup{(\hyperref[data:1008]{C4})}

\paragraph{C90.
  A geometric representation and an algebraic multiset}\phantomsection\label{data:24777}
The representation $\rho$ is geometric and semisimple, $A$ is $L$-algebraic, and they match at all but finitely many finite places through $\sigma$.
There is an integer weight assignment giving exact correspondence after transporting $\rho$ along the chosen algebraic-closure identification $i$.
At each finite $v$ at least one complex Weil--Deligne realization exists, and every such realization satisfies finite local reciprocity for $A$ at $v$. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:6026]{C15}, \hyperref[data:19484]{C44}, \hyperref[data:19490]{C45}, \hyperref[data:19497]{C47}, \hyperref[data:19499]{C48}, \hyperref[data:24767]{C89}, \hyperref[data:19504]{D10})}
Finite local reciprocity here means that the pair is Frobenius-semisimple and has the finite parameter of the multiset.

\paragraph{C91.
  The closed image of a parameter}\phantomsection\label{data:25411}
Given $\phi$ into the topological group $H$, take the topological closure in $H$ of the range subgroup of $\phi$. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:9804]{C35})}

\paragraph{C92.
  The unitary part of a Satake system}\phantomsection\label{data:25439}
Every constituent of $B$ is unitary, and at all but finitely many finite places its Satake multiset is obtained from $a_{v}$ by mapping each $\alpha$ to $\alpha /\Vert \alpha \Vert$, with multiplicity. \textup{(\hyperref[data:1008]{C4}, \hyperref[data:3939]{C10}, \hyperref[data:6026]{C15}, \hyperref[data:6030]{C17}, \hyperref[data:6040]{C20})}

\paragraph{C93. Rigidity of a compact image}\phantomsection\label{data:25573}
For $\Gamma \subseteq \operatorname{U} (n)$, either its central isogeny kernel is trivial, or its standard inclusion is irreducible on the full group and in addition the representation is primitive or $n<2p^3$ for every prime $p$ with $p^2\mid n$, as in the \hyperref[clause:11.12]{rigidity criterion}. \textup{(\hyperref[data:21914]{C67})}
Irreducibility here tests positive dimension and requires every matrix in the commutant on the indicated subgroup to be scalar.

\paragraph{C94.
  The finite Cartan matrix}\phantomsection\label{data:37261}
A Cartan datum is an integer matrix on a finite index set $\iota$ satisfying the \hyperref[test:37261]{diagonal, off-diagonal and positivity tests}.
In the identified Mathlib comparison the diagonal is $2$, off-diagonal entries are nonpositive, and $a_{ij}=0$ exactly when $a_{ji}=0$. Some diagonal matrix $D$ with strictly positive integer entries satisfies $x^{\mathsf T}DAx>0$ for every nonzero integral $x$. The import of the challenge has no recorded revision.

\paragraph{C95.
  A Chevalley matrix realization}\phantomsection\label{data:37267}
For $C$ on $\iota$ and matrix indices $n$, attach to each basis index an integer weight vector with coordinates indexed by $\iota$, spanning the whole weight module over $\bbZ$.
Integer matrices $e_{i}$ and $f_{i}$ have nonzero entries only across weight differences equal respectively to row $i$ of $C$ or its negative.
The commutator [$e_{i}$,$f_{j}$] is zero for $i\ne j$ and is the diagonal of the $i$-th weight coordinates for $i=j$.
Every entry of the $k$-th power of each $e_{i}$ and $f_{i}$ is divisible by $k$! for every natural $k$.
Some positive-definite integer matrix $B$ satisfies $e_i^{\mathsf T}B = Bf_i$ for every $i$. \textup{(\hyperref[data:37261]{C94})}

\paragraph{C96.
  The Chevalley approximate spectrum}\phantomsection\label{data:37361}
A tuple $g$ of nonzero complex parameters lies in the Chevalley spectrum at $v$ when there exist an adelically invariant probability on the quotient and a plane-wave function $f$ on the local group.
On every allowed decomposition $x=u\mu (\varpi)k$, $f$ takes the product of ($g_{i}/q_{v}$) raised to the cocharacter entries.
For each finite set of local group elements and each positive tolerance one common measurable unit $L^{2}$-vector on the quotient is fixed by the integral subgroup.
For each element in that set, applying its Hecke operator differs in $L^{2}$ norm by less than the tolerance from multiplying the vector by the Hecke sum of $f$ at that element. \textup{(\hyperref[data:37261]{C94}, \hyperref[data:37267]{C95})}
The representative has $L^2$ norm one and is fixed pointwise under each integral translate at every point of the quotient. Its Hecke sum uses inverse translates. The probability and the plane wave are common to all finite sets and tolerances.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Adic and geometric data}\label{sec:geometricdata}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
For a finite-dimensional representation $V$ with inertia group $I$, let $V^I$ denote its fixed subspace and $V_I$ the quotient by the span of $ix-x$ for $i\in I$ and $x\in V$.
The duality $(V_I)^\vee=(V^\vee)^I$ explains the change from arithmetic to geometric Frobenius in \S\ref{ssec:purity}.
The period and cohomology constructions used to define geometric realizations appear in \S\S\ref{ssec:periods} and~\ref{ssec:wm}.

\paragraph{D1.
  The absolute local Galois group}\phantomsection\label{data:1840}
For the fixed prime $p$ this is the group of $\bbQ_{p}$-algebra automorphisms of the chosen $p$-adic algebraic closure.

\paragraph{D2.
  An embedding inducing a prime}\phantomsection\label{data:2192}
An embedding $j$ of $\overline{\bbQ}$ into the $\ell$-adic coefficient field induces $P$ when, for every algebraic integer $x$, membership in $P$ is equivalent to $\Vert j(x)\Vert <1$. \textup{(\hyperref[data:1002]{C3})}

\paragraph{D3. Changing the base field in a Galois matrix}\phantomsection\label{data:2645}
Regard a Galois element fixing the base field as an automorphism over $\bbQ$ by restriction of scalars.
On the image, take the matrix of $\rho$ on a chosen preimage.
The extension takes the zero matrix outside the image. \textup{(\hyperref[data:1002]{C3}, \hyperref[data:1008]{C4})}

\paragraph{D4.
  The global de Rham spanning condition}\phantomsection\label{data:2775}
For every embedding $e$ of the algebraic closure of $F$ into the $\ell$-adic algebraic closure, take the tensors in $B_{\mathrm{dR}}\otimes_{\bbQ_\ell}\overline{\bbQ}_\ell^{\,r}$ fixed by $\phi \otimes \rho (\sigma)$ for every compatible triple ($g$,$\sigma$,$\phi$).
Compatibility requires $e\sigma$=ge on all elements and the period algebra map $\phi$ to lift $g$ through the specified integral closure.
These simultaneous fixed tensors must span the full tensor space over $B_{\mathrm{dR}}$.

\paragraph{D5.
  The Fontaine condition on a pointed representation}\phantomsection\label{data:3837}
Witnesses are an embedding $e: \overline{\bbQ} \to \overline{\bbQ}_{\ell}$ inducing $P_{x}$, an open subgroup $H$ of the local Galois group restricting into $\operatorname{Gal} (k_{x})$, a function $\iota$ from the period ring to $\overline{\bbQ}_{\ell}$, and an injective linear map $b$ from the coefficient space into period-ring vectors.
Its range is the prescribed Weil--Deligne period space for $R$,$H$,$\iota$.
It intertwines monodromy, and intertwines the Weil actions for each lift $g$ of $\phi \in W_{x}$ and natural $j$ for which $\phi ^{-1}$ acts on integral residues as the $\ell ^{j}$-power map.
This is the span of vectors fixed by the degree-zero action of every element of $H$ and satisfying $cd=\iota(c)d$ for every period scalar $c$ fixed by $H$.

\paragraph{D6.
  A pure monodromy pair}\phantomsection\label{data:8368}
For matrices $\Phi$,$N$, residue size $Q$ and integer $w$, the supremum of all weight subspaces of $\Phi$ of weights $w+i$, $i\in \bbZ$, must be the whole space.
For every natural $i$, the map $N^{i}$ carries the weight-($w+i$) subspace bijectively onto the weight-($w-i$) subspace.
The weight-$m$ subspace is the sum of maximal generalized eigenspaces for eigenvalues $a$ in the coefficient field with $|e(a)|^2=Q^m$ for every embedding $e$ into $\mathbb C$.

\paragraph{D7.
  The projective variety condition}\phantomsection\label{data:9620}
Over a commutative ring $R$, the structure map of $X$ must be smooth of relative dimension $d$.
In addition, for some $n$ there is a closed immersion into projective $n$-space over $R$ whose composite with its structure morphism is the prescribed map from $X$.
This condition demands a projective embedding over the base.

\paragraph{D8. Which matrix actions realize cohomology}\phantomsection\label{data:9685}
There is a single $\bbQ_\ell$-basis with $r$ elements of the degree-$i$ cohomology of $X$ after base change from $K$ to $\Omega$.
For every $g\in \operatorname{Gal} (\Omega /K)$ the given matrix $\rho (g)$ equals, after coefficient extension to $\overline{\bbQ}_{\ell}$, the matrix in that basis of pullback along the induced scheme endomorphism.

\paragraph{D9.
  A simple abelian variety with a map from its endomorphism center}\phantomsection\label{data:19116}
A pair consists of a simple abelian variety $A$ over $K$ and a function $\phi$ from its center to $k$.
On center elements, the identity endomorphism maps to $1$, the pointwise product of underlying maps gives addition under $\phi$, and composition gives multiplication under $\phi$.

\paragraph{D10. Exact matching at all places and infinity}\phantomsection\label{data:19504}
The total rank is $r$.
For each constituent $\pi$, multiplying its form space by $|\det|^{\mathrm{wt}(\pi)/2}$ gives the space of a unitary tempered cusp.
At every finite place a Weil--Deligne realization of $R$ exists, and every such realization gives the finite parameter of $A$ after transport by $\sigma$.
For every embedding $e: \overline{\bbQ} \to \overline{\bbQ}_{\ell}$ the weight multiset is unique and decomposes as a multiset union of integer multisets $a_{\pi}$, with archimedean entries (wt($\pi$)$-2b$,$-$wt($\pi$)/$2$) for $b\in a_{\pi}$ at the induced embedding.
For every real place and compatible complex embedding and conjugation $c$, $\sigma(\operatorname{tr} R(c))$ equals the sum over $\pi$ of $i^{\mathrm{wt}(\pi)}$ times the sum of the traces of complex conjugation on its real parameters ($+1$ for an even character, $-1$ for an odd character, zero for a two-dimensional block).
Finally there are representations $\tau_{\pi}$ of ranks $\operatorname{rk}(\pi)$.
Each constituent appearing in $A$ has irreducible $\tau_{\pi}$ with the stated exactness, away-from-$\ell$ unramified and above-$\ell$ crystalline conditions, and for every $g$ the characteristic polynomial of $R(g)$ is the product of those of $\tau_{\pi}$ ($g$) with multiplicity. \textup{(\hyperref[data:682]{C2}, \hyperref[data:1002]{C3}, \hyperref[data:1008]{C4}, \hyperref[data:1516]{C7}, \hyperref[data:6018]{C12}, \hyperref[data:6020]{C13}, \hyperref[data:6022]{C14}, \hyperref[data:6026]{C15}, \hyperref[data:6028]{C16}, \hyperref[data:9917]{C38}, \hyperref[data:19494]{C46})}
Away from $\ell$, for each maximal prime upstairs, local sphericity is equivalent to triviality of the entire inertia action. When spherical, some realized Hecke multiset for that prime gives the full transported roots of every inverse-Frobenius lift. Above $\ell$, sphericity is equivalent to crystallinity for every embedding inducing the place. When spherical, a single realized Hecke multiset for the place gives the full transported roots for every Fontaine pair at the chosen point and every degree-minus-one Weil element.

\paragraph{D11.
  A weight at one embedding and infinitely many places}\phantomsection\label{data:22315}
Every finite set of finite places omits some $v$ at which the following holds.
For each maximal $P$ above $v$, every $g$ inducing the norm-power map on integral residues modulo $P$, and every characteristic root $\alpha$ of $R(g^{-1})$, one has $|\sigma(\alpha)|^2=N(v)^w$.
This is frequency in the cofinite filter. \textup{(\hyperref[data:1002]{C3}, \hyperref[data:1008]{C4})}

\paragraph{D12.
  A condition imposed at every pointed prime}\phantomsection\label{data:25611}
For every point $x$ with underlying field equal to $F$, there must exist a Weil--Deligne realization of $R$ and a degree $-1$ element in $W_{x}$.
For every such realization $V$ and every such $\Phi$, require $C(V$.$\rho (\Phi)$,$V$.$N$,$N(v_{x})$). \textup{(\hyperref[data:1002]{C3}, \hyperref[data:1008]{C4}, \hyperref[data:1129]{C6})}

\paragraph{D13. Smooth proper schemes of the given dimension}\phantomsection\label{data:26086}
The scheme morphism $f$ is smooth of relative dimension $d$ and proper. The relative dimension condition is \leanname{AlgebraicGeometry.SmoothOfRelativeDimension}.

\paragraph{D14.
  The local de Rham dimension test}\phantomsection\label{data:27053}
The dimension over the coefficient field $E$ of the de Rham period space fixed by the diagonal action of the subgroup fixing $K$ is $n$ times the $\bbQ_{p}$-dimension of $K$. \textup{(\hyperref[data:1840]{D1})}
Here and in the graded-piece test, dimension means natural-valued rank, which is zero for an infinite-dimensional space. No finite-dimensionality premise occurs in this dimension test.

\paragraph{D15.
  The dimension of a graded piece}\phantomsection\label{data:27070}
For a subspace $M$ and integer $i$ take the $E$-dimension of $M\cap \operatorname{Fil} ^{i}$ minus the $E$-dimension of $M\cap \operatorname{Fil} ^{i+1}$, using natural-number subtraction.
Both ranks use the \hyperref[data:27053]{natural-valued convention} for arbitrary subspaces.

\paragraph{D16.
  An ambient function giving a local representation}\phantomsection\label{data:27079}
The field $K$ has finite degree over $\bbQ_{p}$.
For a,$b$ in its fixing subgroup require $\rho$(ab)=$\rho (a)\rho (b)$, and require the underlying matrix function to be continuous on that subgroup. \textup{(\hyperref[data:1840]{D1})}

\paragraph{D17.
  The embedding part of de Rham periods}\phantomsection\label{data:27084}
Intersect the de Rham period space of ($K$,$\rho$) with the span over the $p$-adic algebraic closure of the vectors $d$ satisfying $(1\otimes j(a))d=\tau(a)d$, where $j$ is the chosen scalar map into the de Rham ring, simultaneously for all $a\in K$. \textup{(\hyperref[data:1840]{D1})}

\paragraph{D18.
  A matrix Galois representation in descent}\phantomsection\label{data:31161}
A rank-$n$ Galois representation with coefficients $E$ is a group homomorphism $\operatorname{Gal} (\overline F /F)\to \operatorname{GL} _{n}(E)$.
Continuity is an additional assumption where imposed.

\paragraph{D19.
  The Frobenius congruence in descent}\phantomsection\label{data:31247}
An element $g$ satisfies the Frobenius congruence at $v$,$P$ when $g\cdot x\equiv x^{N(v)}$ modulo $P$ for every algebraic integer $x$ of $\overline F$.
Maximality of $P$ and its lying above $v$ are separate hypotheses where required.

\paragraph{D20.
  The every-place predicate for descent}\phantomsection\label{data:31274}
For a fixed rank-$r$ representation $\rho$ and a predicate $C$ of ($\Phi$,$N$,$q$), the away-from-$\ell$ condition requires an arithmetic Frobenius lift at every prime above $v$ and one monodromy matrix $N$ at that prime.
For every such lift $g$, $N\rho (g^{-1})=q_{v}\rho (g^{-1})N$ and $C(\rho (g^{-1}),N,q_{v})$ holds.
Above $\ell$, for every localization supplied by the model, the local action is a de Rham representation, a Fontaine pair ($D$,$N$) exists, and some Weil element has the prescribed degree pair ($0$,$f$), where $f$ is the unramified degree.
Every such pair and every such element $\Phi$ satisfy $C(D(\Phi),N,\ell ^{f})$. \textup{(\hyperref[data:31161]{D18})}
At the chosen prime away from $\ell$, $N$ is nilpotent and $\rho(t)=\exp(cN)$ for some inertia element $t$ and some $c\ne0$. On a neighborhood of the identity each inertia element has this form for some scalar, with the same $N$. Above $\ell$ the field in each tested triple is generated over the local base by the embedded global field, and the local action agrees on all elements compatible with the global one under the embedding. Existence of such a triple is a separate question. The degree pair is tested inside the subgroup fixing this local field $K$, both when one element is required and when every element is tested. Here $f$ is the natural-valued rank over $\mathbb Q_\ell$ of the unramified part of $K$.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Internal fields, covers and geometric models}\label{sec:internaldata}
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
The internal field of \S\ref{ssec:cover} is a class of distinguished subgroups.
The point rule of \S\ref{ssec:points} takes values in such subgroups.
The system in \S\ref{ssec:shtuka} has its own base and flow, with reductions of an indexed family of flags.

\paragraph{E1.
  A module with distinguished additive subgroups}\phantomsection\label{data:10215}
A linear system consists of an additive commutative group $M$ and a predicate on additive subgroups of $M^{I}$ for each index type $I$.
For finite index types it selects the whole group, is closed under binary intersections, and is preserved by images and inverse images along the specified matrices.
The matrix transport in finite powers uses rows that are finitely supported integer vectors. It takes the indicated integer linear combinations of the coordinates of the input.

\paragraph{E2.
  A distinguished subobject of a power}\phantomsection\label{data:10226}
A subobject at index set $I$ is an additive subgroup of $M^{I}$ equipped with the assertion that the linear system selects it. \textup{(\hyperref[data:10215]{E1})}

\paragraph{E3. Tensor and completeness data on a world}\phantomsection\label{data:10655}
A world carries tensor, completeness, degree and invariant data.
For every finite nonempty $I$ it has a packing bundle on $I\oplus$\{$\ast$\} of height zero.
For bundles $X$,$Y$ on complementary sites and divisors $D$,$E$, the degree of their tensor for $F(i,j)=D(i)+E(j)$ is $\operatorname{rk}(Y)\deg_D(X)+\operatorname{rk}(X)\deg_E(Y)$.
For subbundles $X'\le X$ and $Y'\le Y$ with the same site conditions, the degree of $X'\otimes Y \vee X\otimes Y'$ is the sum of the two degrees less $\deg_F(X'\otimes Y')$.
Upper relative slope bounds a,$b$ on the two inclusions give bound a+$b$ on its inclusion in $X\otimes Y$. \textup{(\hyperref[data:10215]{E1}, \hyperref[data:10226]{E2})}
For a finite nonempty index set $I$ the packing graph $\Phi$ is a bundle of height zero in the $I\sqcup\{*\}$ power. The first projection has image $Q^I$ for some unary subspace $Q$, the second has full image and each projection has zero kernel on $\Phi$. Degree at a divisor tuple is its volume minus height. A slope bound $a$ on $Y'\subseteq Y$ means $\deg_D X-\deg_D Y'\le a(\mathrm{rk} X-\mathrm{rk} Y')$ for every intervening bundle $X$. The two pairs of nested bundles used in the tensor slope law must each satisfy both the bundle and complementary support conditions. Finite powers have complete subobject spaces, and ranks multiply for independently supported tensor factors. The degree structures include the prescribed density and closedness conditions for bundles of bounded height and invariance under site permutations.

\paragraph{E4.
  A flow and its real coordinate}\phantomsection\label{data:10684}
A flow is a group with a proper metric and isometric left and right translations.
Its position homomorphism to ($\bbR$,+) is $1$-Lipschitz with compact kernel.
It has a central isometric section of position, a homomorphism $\bbR \to Z$.

\paragraph{E5.
  The no-small-subgroups condition}\phantomsection\label{data:10730}
There is a neighborhood $V$ of the identity in the flow group $Z$ such that every subgroup contained in $V$ is trivial. \textup{(\hyperref[data:10684]{E4})}

\paragraph{E6. Sheaf operations on distinguished subgroups}\phantomsection\label{data:10918}
Besides the move operations, there is a product of finite-index sheaves, with index set $I\times J$.
It is zero when the inputs fail to be apart, is commutative and associative under the given reindexings, and commutes with simultaneous moves.
For apart inputs its saturation is the tensor of the saturations and its height obeys the rank-weighted product formula.
It is monotone in the first variable when the larger input is apart from the second, commutes with first-variable matrix images for apart inputs, and equals tensoring for an apart sheaf of a subobject.
The product of ideals of nonnegative divisors $V$,$V'$ is the ideal of $V+V'$ on the product of two singleton index sets. \textup{(\hyperref[data:10215]{E1}, \hyperref[data:10226]{E2}, \hyperref[data:10655]{E3})}
Two sheaves are apart if they are supported on complementary sets of sites. Support on $S$ means invariance under every permutation fixing some countable subset of $S$ pointwise. On apart sheaves,
\begin{gather*}
  h(F\boxtimes G)=\operatorname{rk}(\mathrm{sat}\,G)h(F)+\operatorname{rk}(\mathrm{sat}\,F)h(G)\tx{.}
\end{gather*}
The move maps fix ideals and commute with the passage from subobjects to sheaves.

\paragraph{E7.
  The places of a world}\phantomsection\label{data:11103}
This extension of Smith data relates sheaves to measures at places.
For apart factors, product laws convolve, and the tails of the join of the left and right copies multiply.
For $I$ supported on a set of sites and $F\le G$ supported on its complement the tail of $F\vee (G\wedge I^{\iota })$ is $t_{G}+(t_{F}-t_{G})t_{I}$.
Let $B(p,m,k)$ be the binomial tail, with $B(p,m,0)=1$, $B(p,0,k+1)=0$ and $B(p,m+1,k+1)=(1-p)B(p,m,k+1)+pB(p,m,k)$.
For separated unary inputs, equal tails $s$ yield sorted tail $1-B(1-s,m,k)$, and the law of words is the image of the product law by the minimum sum over all subsets of size $k$, in the extended nonnegative reals. This is zero at $k=0$ and $+\infty$ at $k>m$.
For apart $I$,$F$ the hidden length of $F\vee I^{\iota }$ is corank($I$)hid($F$)+corank($F$)hid($I$).
When the first $m$ unary inputs have mutually disjoint supporting site sets, equal saturation ranks $r$ and hidden lengths $d$ bound the sorted hidden length by $m(1-B(r,m-1,k))d$.
Under the same separation assumption words and sorted inputs have equal hidden length.
Each divisor has a nonnegative measurable integrable order function, and for an effective divisor its integral is the divisor degree.
For two effective divisors, addition and meet give almost-everywhere addition and minimum of orders. For an effective divisor and a nonnegative scalar, the order of the multiple is almost everywhere the scalar times the order. The ideal of each effective divisor has law almost everywhere the Dirac mass at its order.
Length modulo an effective order is the length against the corresponding ideal power.
A fiber at each place has continuous image rank equal almost everywhere to the number of indices minus the zero tail.
For a bundle $Y$, an apart unary $I$ and a matrix $f$ to the singleton, the zero tail of sheaf($Y$)$\wedge f^{-1}I$ is almost everywhere $|\iota|-\operatorname{rk}Y$ plus the product-law mass of pairs (a,$b$) with a<$b$, using the law of the image of sheaf($Y$) under $f$ and that of $I$. \textup{(\hyperref[data:10215]{E1}, \hyperref[data:10226]{E2}, \hyperref[data:10655]{E3}, \hyperref[data:10918]{E6})}

\paragraph{E8.
  The theta data}\phantomsection\label{data:11768}
The datum gives prime divisors and a nonconstant uniformly continuous family $A(t)$ of unary subobjects.
All $A(t)$ are bundles of height at most $Ce^t$ for one constant $C$.
For a possibly different constant $C'$, every $h>0$ and all but finitely many primes $p$, simultaneously for every $t$ and integer $j\ge 1$, $A(t+j$ $\operatorname{log}$ $p$) and $A(t)$ have distance at most $C'h$ at divisor $h$ exp($t$) $\operatorname{log} (p)$ times the prime divisor at $p$.
The finite exceptional set may depend on $h$. \textup{(\hyperref[data:10215]{E1}, \hyperref[data:10226]{E2}, \hyperref[data:10655]{E3})}
The prime divisors are effective, each has degree one and the meet of any two distinct ones is zero. The distance is $2\ell_V(+:X\times Y\to X+Y)/\deg V-\operatorname{rk}X-\operatorname{rk}Y$. The local length of $f$ on $X$ is minus the volume of the graph of $f|_X$ with divisor zero on source coordinates and $-V$ on target coordinates.

\paragraph{E9. Largeness of a world}\phantomsection\label{data:11873}
The neutral class in $L$ has the swap property.
Whenever an extension from $L$ to $L'$ preserves slopes and the neutral class in $L'$ also has swaps, fix sequences of finite-indexed subspaces $X_{n}$ of $L$ and $Y_{n}$ of $L'$ and divisors $V_{n}$ in $L$.
There is one world $P$ with swaps and slope-preserving extensions to both $L'$ and $L$.
Every $Y_{n}$ has a preimage in $P$, and for each $n$ there is a common lift of $X_{n}$ and its transported subspace, and a common lift of $V_{n}$ and its transported divisor. \textup{(\hyperref[data:10215]{E1}, \hyperref[data:10226]{E2}, \hyperref[data:10655]{E3})}
For each permutation fixing a countable site set $S$ pointwise, each subspace in a finite power and each $\varepsilon>0$, one additive automorphism has a neutral graph supported on the complement of $S$ and sends the subspace to within $\varepsilon$ of its permuted image. An extension preserves slopes if each bound $\deg_D X+w\,\mathrm{rk}X\le m$ valid for every bundle between two given bundles remains valid for every bundle between their images with the transported divisors.

\paragraph{E10.
  An absolute internal cover}\phantomsection\label{data:13707}
The field of $N$ is a Galois extension of the field of $\Theta$ in the specified sense.
After every sited field embedding into another complete tensor system, each Galois extension of the image field of $\Theta$ is contained in the image field of $N$. \textup{(\hyperref[data:10215]{E1}, \hyperref[data:10684]{E4}, \hyperref[data:11768]{E8})}
In this Galois condition some compact Hausdorff group acts continuously and faithfully by partial field embeddings of the larger class, in reverse multiplication order. Its fixed class is precisely the smaller class. Separately the flow of the cover extends theta translation on the theta field. Its action on the zero-position subgroup is faithful and fixes the theta field there.

\paragraph{E11. Labels on a cover}\phantomsection\label{data:14087}
The labels choose an open subgroup $H$ of $Z$ of index $[E:\bbQ]$ and a continuous homomorphism $H\to C_E/U_E(1)$. Here $C_E$ is the idèle class group and $U_E(1)$ is the image of the idèles that equal one at infinity and are units at all finite places. Indeed the finite congruence $|x_v-1|_v\le1$ at level one is automatic for a unit.
For all but finitely many rational primes $p$, every Frobenius element $\theta$ admits representatives $g_{\mathfrak p }$ indexed by the primes above $p$.
The cosets $\theta ^{j}g_{\mathfrak p }H$ for $0\le j<f_{\mathfrak p }$ exhaust $Z/H$ bijectively.
Each $g_{\mathfrak p }^{-1}\theta ^{f_\mathfrak p }g_{\mathfrak p }$ belongs to $H$ and maps to the class of $\mathfrak p$ in this same quotient $C_E/U_E(1)$. \textup{(\hyperref[data:10215]{E1}, \hyperref[data:10684]{E4}, \hyperref[data:11768]{E8})}
The cover Frobenius $\theta$ has position $\log p$ and belongs to the period subgroup of some cover point in a tensor system, where that subgroup has length $\log p$.

\paragraph{E12. Representability of a multiset system}\phantomsection\label{data:14109}
The theta datum represents a prescribed prime-indexed family $\alpha$ of multisets when there exist a flow, a cover for theta and that flow, a labeling, a rank $d$ and a continuous representation of the labeled group in $\operatorname{U} (d)$.
At cofinitely many places $v$ every labeled Frobenius at $v$ has characteristic-root multiset $\alpha (v)$.
This predicate alone quantifies universally over Frobenii at those $v$. \textup{(\hyperref[data:10215]{E1}, \hyperref[data:10684]{E4}, \hyperref[data:11768]{E8}, \hyperref[data:14087]{E11})}
At $v$ a labelled Frobenius is an element $u$ of the label group whose image in $C_E/U_E(1)$ is the prime class of $v$. There must be a rational prime $p$ under $v$ and a cover Frobenius $\theta$ at $p$ with $u=\theta^{f_v}$ in the flow group. Representability tests every such $u$ on a cofinite set. The existence of a qualifying $u$ there is the extra condition in \hyperref[clause:02.01]{the eigenform assertion}.

\paragraph{E13.
  An equipped world}\phantomsection\label{data:15257}
The \hyperref[test:15257]{entropy and separation tests} and the following scale condition together define equipment. The world must admit one scale with a compatible family of wide realizations for embeddings of all number fields, normalized by the reciprocal of their degrees and preserved by restriction.
For each integer $\ell >1$ and countably infinite index set there are sited charts satisfying the entropy predicate.
Separation of the neutral class requires one positive $c$ that works for every finite list length and tolerance at arbitrarily large $n$, with a member of that class moved by the swap by at least $c$ and with all the given matrix movements bounded as in the displayed separation inequality. \textup{(\hyperref[data:10215]{E1}, \hyperref[data:10655]{E3})}

\paragraph{E14.
  The ground field in the point construction}\phantomsection\label{data:18719}
The ground field $k$ is algebraically closed, has $2\ne 0$, and comes with a distinguished $i\in k$ satisfying $i^{2}=-1$.

\paragraph{E15. Realizing the scalar operations}\phantomsection\label{data:18726}
Fix a $k$-module structure on the additive group $M$. For every $a\in k$ some binary subobject is the graph of its scalar action $x\mapsto ax$, is neutral and is supported on the empty set of sites. \textup{(\hyperref[data:10215]{E1}, \hyperref[data:10226]{E2}, \hyperref[data:10655]{E3})}

\paragraph{E16.
  The Hilbert realization of point classes}\phantomsection\label{data:18879}
The space $H$ is complete and the complex span of the classes of $N$-rational points is dense.
For rational $P$,$Q$ with sum $R$, $\operatorname{cls}(R)=\operatorname{cls}(P)+\operatorname{cls}(Q)$ and the canonical height of $R$ equals the two heights plus twice the real part of their class inner product.
Turning a rational point multiplies its class by $i$, and permuting its line leaves its class unchanged.
Each $z$ acts by a complex linear isometry $\operatorname{U} (z)$, with $\operatorname{U}$(zz$'$)=$\operatorname{U} (z')\operatorname{U} (z)$ and continuous orbits.
If $Q$'s line is the $z$-translate of the line of rational $P$, then $\operatorname{cls}(Q)=\sqrt{\exp(\operatorname{pos}z)}\,U(z)\operatorname{cls}(P)$. \textup{(\hyperref[data:10215]{E1}, \hyperref[data:10684]{E4}, \hyperref[data:11768]{E8})}
The class map is defined on all internal points. A point is rational if its pulls all belong to the designated cover class and its line is a bundle. The sum condition tests each presentation and requires independent point-lines. Only the two summands must be rational in the class and height formula. Only the starting point must be rational in the turn, copy and translate laws. Turning with the chosen square root of $-1$ acts by $i$ on the Hilbert space. The canonical height is the limiting naive height of the $2^r$-multiple divided by $4^r$.

\paragraph{E17.
  The Galois group in a marked extension}\phantomsection\label{data:29525}
The absolute Galois group of $K$ consists of all $K$-algebra automorphisms of its chosen algebraic closure.

\paragraph{E18. Finite places in the marked-extension model}\phantomsection\label{data:29527}
A place in this namespace is a height-one prime of the ring of integers of the number field $K$.

\paragraph{E19.
  A marked arithmetic extension}\phantomsection\label{data:29580}
An extension of $K$ is a compact Hausdorff totally disconnected topological group $E$ with a continuous surjection onto $\operatorname{Gal} (\overline K /K)$ and a distinguished set of subgroups of $E$ called cusp groups.
The structure by itself imposes no condition on that set. \textup{(\hyperref[data:29525]{E17})}

\paragraph{E20.
  The geometric kernel of a marked extension}\phantomsection\label{data:29599}
The geometric subgroup $\Delta$ is the kernel of the specified projection $E\to \operatorname{Gal} (\overline K /K)$. \textup{(\hyperref[data:29580]{E19})}

\paragraph{E21.
  The marked surface presentation}\phantomsection\label{data:29601}
Choose $a_{i}$,$b_{i}$ ($i<g$) and $c_{j}$ ($j<n$) in $\Delta$ with product of the commutators followed by the $c_{j}$ equal to one.
Every tuple in a finite group satisfying the same relation is their image under a unique locally constant homomorphism from $\Delta$.
The designated cusp groups must be exactly the closures in $E$ of cyclic groups generated by $\Delta$-conjugates of the $c_{j}$. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:29599]{E20})}

\paragraph{E22. Hyperbolicity of a marked extension}\phantomsection\label{data:29608}
Some $g$,$n$ satisfy $2g+n>2$ and $X$ has the designated surface presentation and cusp groups of that type.
The union of the cusp groups is invariant under conjugation by every element of $E$. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:29601]{E21})}

\paragraph{E23. Realization of a marked extension by a curve}\phantomsection\label{data:29715}
There exists a smooth relative-dimension-one, separated, quasi-compact and geometrically connected scheme over $K$ with a geometric point $\xi$ and a topological group isomorphism $f$ from its étale fundamental group to $E$.
Each $\gamma$ lies over the image of $f(\gamma)$ under the projection of $X$, and the set of images under $f$ of the cuspidal inertia subsets equals the set of underlying subsets of the designated cusp groups. \textup{(\hyperref[data:29580]{E19})}
Cuspidal inertia uses a valuation subring over which the structural map to the base extends while the point on the curve fails to extend. Identify the two fibre functors and transport the inertia action on every finite étale fibre by that identification. Lying over a Galois automorphism is likewise an equality of the induced actions on all tested fibres of constant covers.

\paragraph{E24.
  A closed pro-surface kernel}\phantomsection\label{data:36080}
All quotients of $P$ by open normal subgroups are $p$-groups.
There are $g$ pairs of elements satisfying the closed surface relation.
Given any finite $p$-group and any $g$ pairs in it satisfying that relation, there is a unique locally constant homomorphism out of $P$ carrying all the chosen generators to those pairs.
These conditions specify the finite $p$-group quotients and the universal mapping property together.

\paragraph{E25.
  A curve realizing a closed pro-surface extension}\phantomsection\label{data:36097}
Over $K$ itself, there exists a smooth proper geometrically connected relative curve with a geometric point and a continuous map $f$ from its étale fundamental group to $E$ respecting projection to Galois on every element lying above $\sigma$.
The subgroup $D$ of elements above the identity maps onto $\Delta$.
Its kernel under $f$ is exactly the intersection of all open normal subgroups of $D$ with $p$-group quotient. \textup{(\hyperref[data:29580]{E19})}

\paragraph{E26. Unramifiedness of the outer action}\phantomsection\label{data:36101}
For every $e$ in the total group whose projection is in inertia at $v$, conjugation by $e$ on the whole geometric kernel $\Delta$ equals conjugation by some $d$ in $\Delta$.
The element $d$ may depend on $e$ and works for every $x$ in $\Delta$.
This is triviality of the induced outer action of these lifts. \textup{(\hyperref[data:29527]{E18}, \hyperref[data:29580]{E19}, \hyperref[data:29599]{E20})}

\paragraph{E27. Geometricity of the pro-surface extension}\phantomsection\label{data:36104}
At cofinitely many finite places the projected inertia acts by inner automorphisms on $\Delta$.
At every $v$ above $p$ there is an embedding of algebraic closures over $K$ such that a smooth proper geometrically connected curve over $K_{v}$ realizes $X$ along that embedding.
Its geometric fundamental group maps onto $\Delta$ with kernel the intersection of the kernels of all finite $p$-group quotients. \textup{(\hyperref[data:29527]{E18}, \hyperref[data:29580]{E19}, \hyperref[data:36101]{E26})}
For the chosen embedding $\theta$ and an element $\gamma$ lying over $\sigma$, the projection condition tests $\theta(\mathrm{proj}(f\gamma)y)=\sigma(\theta y)$ for every $y$. The kernel uses the intersection of all open normal subgroups of the geometric group $D$ with finite $p$-group quotient.

\paragraph{E28.
  The closed pro-surface group}\phantomsection\label{data:36150}
Start from generators $a_{i}$,$b_{i}$ for $i<g$ with sole relator $\prod _{i}[a_{i},b_{i}]$.
Take the closure of their presented group's diagonal image in the product of its finite quotients by normal subgroups of $p$-power index.

\paragraph{E29. Relative openness inside a profinite kernel}\phantomsection\label{data:36163}
$\operatorname{U}$ is contained in $P$, and the corresponding subset of $P$ is open for the topology induced on $P$.

\paragraph{E30.
  A profinite extension at a tower level}\phantomsection\label{data:36169}
An extension has a profinite total group $Y$ and a continuous surjection $Y\to G$ whose kernel admits a topological group isomorphism to $\Delta$.
The definition asks for the existence of such an isomorphism.

\paragraph{E31.
  A level of a pro-surface tower}\phantomsection\label{data:36189}
At level $k$, the total group surjects continuously onto $G$ with kernel topologically isomorphic to the pro-$p$ surface group modulo its $k$-th closed derived subgroup.
The series starts at the whole surface group and takes the closure of the commutator subgroup at each step. \textup{(\hyperref[data:36150]{E28}, \hyperref[data:36169]{E30})}

\paragraph{E32.
  A lift between successive levels}\phantomsection\label{data:36194}
A lift of $X$ at level $k$ is a level $k+1$ extension with a continuous surjection of total groups down to $X$ commuting with the projections to $G$. \textup{(\hyperref[data:36189]{E31})}

\paragraph{E33. Isomorphism of lifts over one level}\phantomsection\label{data:36198}
Two lifts over the same $X$ are isomorphic when a topological group isomorphism between their total groups commutes with their specified maps to $X$. \textup{(\hyperref[data:36189]{E31}, \hyperref[data:36194]{E32})}

\paragraph{E34.
  The representation above a pro-surface quotient}\phantomsection\label{data:36204}
For prime $p$, the datum consists of a continuous matrix representation on the two copies of Fin $g$ over $\bbZ_{p}$ and a continuous multiplicative multiplier $\lambda :G\to \bbZ_{p}$.
It satisfies $M\gamma$ $J$ $M\gamma ^{T}=\lambda (\gamma)J$, and every matrix in the specified symplectic group occurs as some $M\gamma$.

\paragraph{E35. Integrality of the family on a tower}\phantomsection\label{data:36265}
Write $\Delta$ for the kernel of $X\to G$.
For each normal $N$ of the total group open in $\Delta$, $V(N,-)$ is the trace of some finite-dimensional continuous matrix representation trivial on $N$.
For normal $N'\le N\le \Delta$ with $N'$ open in $\Delta$, $V(N,-)$ is the trivial-character eigenspace trace computed from $V(N',-)$.
On $\Delta$ it equals $2$ off $N$ and $2+(2g-2)[\Delta :N]$ on $N$.
At $N=\Delta$ it recovers the trace of $\rho$ after projection.
If $k\ge 2$ and $N$ contains the closed commutator subgroup of $\Delta$, it equals the homology trace.
For each $e$ and such open normal $N$ (without the commutator condition), $V(N,e)$ is $1+\lambda$(proj $e$) plus a $\bbZ_{p}$ -multiple of the cardinality of the subgroup of the image of $\Delta$ in the group of $X$/$N$ centralizing the class of $e$. \textup{(\hyperref[data:36163]{E29}, \hyperref[data:36189]{E31}, \hyperref[data:36204]{E34})}
The coefficient field is $\overline{\mathbb Q}_p$. For the trivial character the trace at $e$ equals $[N:N']^{-1}\sum_{u\in N/N'}V(N',ue)$. The abelian comparison is imposed at depth at least two for a normal kernel-open $N$ containing the commutator. The integral congruence is imposed for every normal kernel-open $N$ and is an equality after embedding the indicated $p$-adic integer into this coefficient field.

\paragraph{E36.
  The family attached to a lift}\phantomsection\label{data:36281}
At a subgroup $N$ of the group of $X$ and element $e$, pull $N$ back along the lift's downward homomorphism, choose the prescribed section value above $e$ by surjectivity, and evaluate the homology trace for that inverse-image subgroup at the chosen value. \textup{(\hyperref[data:36189]{E31}, \hyperref[data:36194]{E32})}
This downward family is evaluated at every subgroup. If its inverse image is nonnormal the homology trace is zero. Otherwise it is the trace of precomposition by conjugation with the chosen lift acting on continuous additive characters valued in $\overline{\mathbb Q}_p$.

\paragraph{E37.
  A generic twist of a lift}\phantomsection\label{data:36292}
For each cover subgroup $\operatorname{U}$, open in the kernel and containing its ($k-1$)-st closed derived subgroup, there is a finite subset $S\subseteq \operatorname{U}$ outside the first closed derived subgroup of $\operatorname{U}$.
For each character $\chi$ of $\operatorname{U}$ with open kernel and $\chi (s)\ne 1$ for all $s\in S$, there is a continuous character $\psi$ on its stabilizer with $V.\mathrm{member}$($\chi$,$e$)=$\psi (e)W$.member($\chi$,$e$) throughout that stabilizer. \textup{(\hyperref[data:36189]{E31})}
To evaluate the member for $\chi$, take the normal core in the full group of the image of $\ker\chi$, evaluate the family there and use its $\chi$-weighted quotient trace. Its stabilizer consists of all elements of the total group under whose conjugation the extension of $\chi$ by zero to that group is invariant. With $N$ the normal core above, the member evaluated at $e$ is the quotient sum of $\chi(u^{-1})V(N,ue)$ over $u\in U/N$, divided by $[U:N]$.

\paragraph{E38.
  An inverse chain of tower levels}\phantomsection\label{data:36324}
A chain has a level $k+1$ extension for each $k\ge 0$ and a continuous surjection over $G$ from the ($k+1$)-indexed member to the $k$-indexed member. \textup{(\hyperref[data:36189]{E31})}

\paragraph{E39.
  A marked pro-hyperbolic kernel}\phantomsection\label{data:36425}
There are $g$,$n$ with $2g+n>2$ and generators in $\Delta$ satisfying the surface relation with $n$ cusp generators.
All open normal quotients of $\Delta$ are $p$-groups, and the presentation has the unique locally constant mapping property for finite $p$-groups.
The cusp groups are exactly the closed cyclic groups generated by $\Delta$-conjugates of the cusp generators.
Their union is invariant under conjugation by all of $E$. \textup{(\hyperref[data:29580]{E19})}

\paragraph{E40. Realization by a punctured curve}\phantomsection\label{data:36438}
Over $K$ there must be a smooth separated quasi-compact geometrically connected scheme of relative dimension one with geometric point $\xi$ and a continuous map $f:\pi _{1}\to E$ respecting the maps to the absolute Galois group.
The subgroup $D$ above the identity maps onto $\Delta$, with kernel the intersection of all open normal subgroups of $D$ with $p$-group quotient.
The images of the cuspidal inertia subsets must be precisely the underlying sets of the designated cusp groups. \textup{(\hyperref[data:29580]{E19})}

\paragraph{E41.
  The profinite Galois group of the tower}\phantomsection\label{data:36659}
This is the absolute Galois group of $K$ regarded as a profinite group. \textup{(\hyperref[data:29525]{E17})}

\paragraph{E42.
  The cyclotomic multiplier}\phantomsection\label{data:36668}
At each $\sigma \in \operatorname{Gal} (\overline K /K)$ the multiplier of the full representation equals the $p$-adic cyclotomic character evaluated on its underlying field automorphism. \textup{(\hyperref[data:29525]{E17}, \hyperref[data:36204]{E34}, \hyperref[data:36659]{E41})}

\paragraph{E43.
  A tower attached to an eigenform}\phantomsection\label{data:36723}
The datum gives a chain over $\operatorname{Gal} (\overline K /K)$.
Its first kernel admits an equivariant continuous surjection to $\bbZ_{p} ^{2g}$ for the given representation $\rho$.
Each indexed level carries an eigenform satisfying the local Frobenius conditions, matches the family of its downward lift up to generic twist (exactly at depth one), and has its traces extended by the next form along the downward map. \textup{(\hyperref[data:36204]{E34}, \hyperref[data:36324]{E38}, \hyperref[data:36659]{E41})}
At each level there exists an integral family $V$ that matches the form at almost all Frobenii and is a generic twist of the family $W$ induced from above. At depth one the form must also match $W$ exactly in the sense of \hyperref[data:36733]{the Frobenius trace test}. Each form has an Artin system with lists of cusp forms. On a nontrivial constituent type their total rank is $(2g-2)$ times its dimension. At the full kernel the form has almost-all Frobenius trace $\mathrm{tr}\,\rho$. At depth one the Artin system splits and each nontrivial type has product of the determinants of its parameters equal to one cofinitely. At depth at least two, for every normal kernel-open $N$ containing the commutator the trace matches the homology trace. For every normal kernel-open $N$ the difference of the trace and $1+q_v$, divided by the order of the centralizer of $e$ in the image of the kernel modulo $N$, must come from $\mathbb Z_p$ on the almost-all Frobenius test.

\paragraph{E44. Normalization of an eigenform tower}\phantomsection\label{data:36733}
For every chain index $k$, every normal subgroup $N$ open in its kernel, and the prescribed almost-all Frobenius test, the level form has trace equal to the family induced by the surjection from the next level. \textup{(\hyperref[data:36204]{E34}, \hyperref[data:36659]{E41}, \hyperref[data:36723]{E43})}
Fix $k,N$ before taking a cofinite set of $v$. For every prime $\mathfrak P$ upstairs and every $e$ whose projection induces the residue Frobenius power there, the form trace at $(N,\mathfrak P,e)$ in the coefficient chart equals the downward family's value at $(N,e)$. The exceptional set may depend on $k,N$.

\paragraph{E45. Isomorphism between eigenform towers}\phantomsection\label{data:36736}
From each level of $T'$ to the corresponding level of $T$ there is an injective continuous surjection over the base.
These maps commute with successive downward maps, and at each level the form on $T'$ extends the form on $T$ by the stated Frobenius trace identity after subgroup pullback. \textup{(\hyperref[data:36204]{E34}, \hyperref[data:36659]{E41}, \hyperref[data:36723]{E43})}
The extension test takes $N$ in the lower group and tests Frobenii in the upper group. For each $N$ in the \hyperref[data:36733]{normalization test}, the upper trace at $(f^{-1}N,\mathfrak P,e)$ equals the lower trace at $(N,\mathfrak P,f(e))$ on that almost-all test.

\paragraph{E46.
  The arithmetic action at a surface level}\phantomsection\label{data:36754}
A Galois action here is a profinite extension of $\operatorname{Gal} (\overline K /K)$ whose kernel is topologically isomorphic to the full pro-$p$ surface group of genus $g$. \textup{(\hyperref[data:36150]{E28}, \hyperref[data:36169]{E30}, \hyperref[data:36659]{E41})}

\paragraph{E47.
  An action realizing an inverse limit}\phantomsection\label{data:36766}
There exist continuous surjections over the Galois group from $\Phi$ to all levels of the chain of $T$, compatible with the successive downward maps.
The predicate asks for existence of this cone. \textup{(\hyperref[data:36204]{E34}, \hyperref[data:36659]{E41}, \hyperref[data:36723]{E43}, \hyperref[data:36754]{E46})}

\paragraph{E48.
  A quotient of an arithmetic action}\phantomsection\label{data:36771}
There exists a continuous surjective homomorphism from the total group of $Y$ to that of $\Phi$ whose composite with the projection of $\Phi$ equals $Y$'s projection on every element. \textup{(\hyperref[data:29580]{E19}, \hyperref[data:36754]{E46})}

\paragraph{E49. Asymmetry at the second level}\phantomsection\label{data:36911}
Test the chain member of index $1$, which has depth two.
For each $p$-adic unit $m\ne 1$ there must be a normal subgroup $N$ open in its kernel $\Delta$ containing the closed commutator of $\Delta$ and a natural $j$ congruent to $m$ modulo [$\Delta :N$] in $\bbZ_{p}$.
Some $x\in \Delta$ and $n$ in the closed commutator of $\ker(\rho\circ\operatorname{pr})$ give $p$-adic norm one for $(\operatorname{tr}_N(x^j n)-\operatorname{tr}_N(xn))/[\Delta:N]$, with $\operatorname{tr} _{N}$ the homology trace. \textup{(\hyperref[data:36204]{E34}, \hyperref[data:36659]{E41}, \hyperref[data:36723]{E43})}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%% Bibliography
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\vspace{1.5\baselineskip}
\addsec{References}
\label{sec:references}
{
  \sloppy
  \linespread{0.8}
  \DeclareFieldFormat[online]{url}{%
    \iffieldequalstr{entrykey}{MathlibSnapshot}
    {\href{#1}{Mathlib source at this revision}}
    {\mkbibacro{URL}\addcolon\space\url{#1}}%
  }
  \printbibliography[heading=none]
}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
%% Affiliations
%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

\filbreak
\Needspace*{5\baselineskip}
\noindent%
\rule{\textwidth}{0.15em}
\\\nopagebreak

{\small\noindent
  Martin Raum\\\nopagebreak
  Department of Mathematical Sciences\\\nopagebreak
  Chalmers University of Technology and University of Gothenburg\\\nopagebreak
  SE-412 96 Gothenburg, Sweden\\\nopagebreak
  E-mail: \href{mailto:martin@raum-brothers.eu}{\nolinkurl{martin@raum-brothers.eu}}\\\nopagebreak
  Homepage: \url{https://martin.raum-brothers.eu}
}%\vspace{.5\baselineskip}

\end{document}